\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newcommand{\leanrepo}{\url{https://github.com/xttglobal/lorenz-runge-kutta-physical-measure}}
\hypersetup{pdftitle={The Runge--Kutta discretisation of the Lorenz system has a unique physical measure near the attractor for small steps},pdfauthor={Julius Chandler}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{computation}[theorem]{Computation}
\newtheorem*{theoremAx}{Theorem A}
\newtheorem*{theoremBx}{Theorem B}
\makeatletter
\newenvironment{theoremA}{\begin{theoremAx}\phantomsection\def\@currentlabel{A}}{\end{theoremAx}}
\newenvironment{theoremB}{\begin{theoremBx}\phantomsection\def\@currentlabel{B}}{\end{theoremBx}}
\makeatother
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareUrlCommand\code{\urlstyle{tt}\Urlmuskip=0mu\relax}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\flow}{\varphi}
\newcommand{\rk}{\Phi}
\newcommand{\att}{A}
\newcommand{\Lam}{\Lambda}
\newcommand{\Sec}{\Sigma}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\Es}{E^{s}}
\newcommand{\Eu}{E^{u}}
\newcommand{\Ecu}{E^{cu}}
\newcommand{\Wss}{W^{ss}}
\newcommand{\Leb}{\operatorname{Leb}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\interior}{\operatorname{int}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Dp}{\mathcal{D}'}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\grid}{\mathbb{G}}
\newcommand{\Hol}{\operatorname{Hol}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\Area}{\operatorname{Area}}
\newcommand{\ann}{\operatorname{ann}}
\newcommand{\st}{\mathrm{st}}
\newcommand{\pd}{d_{\mathrm{pl}}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cY}{\mathcal{Y}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\nD}{n_{D}}
\newcommand{\Nst}{N^{*}}
\newcommand{\Xb}{\bar X}
\newcommand{\Xt}{\tilde X}
\newcommand{\Ecs}{E^{cs}}
\newcommand{\Tsec}{T_{\Sigma}}
\newcommand{\tmin}{\tau_{\min}}
\newcommand{\Rt}{\tilde R}
\newcommand{\ellt}{\tilde\ell}

\begin{document}
\title[The Runge--Kutta discretisation of the Lorenz system]{The Runge--Kutta discretisation of the Lorenz system\protect\\
has a unique physical measure\protect\\
near the attractor for small steps}
\author{Julius Chandler}
\address{XTT, Dubai, United Arab Emirates}
\email{contact@xtt.com}
\urladdr{https://orcid.org/0009-0002-4023-0380}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\thanks{The results, proofs and Lean formalisation in this paper were produced by AI systems in research directed by the author at XTT}
\date{16 December 2026}

\begin{abstract}
A numerical integration of a flow iterates a map, and the long-run statistics of a simulation are those of the map.
We prove that for the Lorenz system at the classical parameters $(10, 28, 8/3)$ and the classical fourth-order
Runge--Kutta method they are those of the flow when the step is small. There are a compact neighbourhood $U$ of the
Lorenz attractor and $h_0 > 0$ such that for every step $0 < h < h_0$ the Runge--Kutta map sends $U$ into its interior
and has an invariant probability measure $\mu_h$ whose basin contains Lebesgue-almost every point of $U$; and $\mu_h$
converges weakly to the physical measure $\mu$ of the flow as $h \to 0$. In particular $\mu_h$ is the unique physical
measure of the Runge--Kutta map near the attractor. The same conclusions hold for every map that is $C^3$-close, on a
neighbourhood of the attractor, to a suitable time-$T$ map of the flow. The step map need not be the time-$h$
map of any flow, so the proof cannot use a Poincar\'e map or an invariant neutral direction. We
treat a large iterate as a partially hyperbolic map with a one-dimensional stable foliation, and prove a Lasota--Yorke
inequality in a fractional Sobolev space, uniform in the step, for a transfer operator on discs transverse to the
foliation; this follows a transversality idea of Tsujii. Transversality is reduced to a property of the flow, which we
prove on Tucker's return section from the cusp of the return map. The proof rests on published theorems about the
Lorenz flow, stated in the form used, and on six computations in interval and exact rational arithmetic, whose programs and logs are
provided. The threshold $h_0$ is not effective. A Lean 4 formalisation checks the deduction of the Runge--Kutta theorem
from these ingredients and from the steps of the proof that are not formalised, which enter as explicit hypotheses.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A numerical integrator does not follow a flow. With step $h$ it iterates a map $\rk_h$ that is close to the time-$h$
map $\flow^h$ of the flow, and the long-run statistics read off a simulation are averages along orbits of $\rk_h$.
For a chaotic system these averages are what a simulation is run for. Whether they are those of the flow is a
question about the invariant measures of the map $\rk_h$, and the accuracy of a single step does not answer it.

We answer it for the Lorenz system \cite{lorenz}
\[
  \dot x=\sigma(y-x),\qquad \dot y=x(\rho-z)-y,\qquad \dot z=xy-\beta z,\qquad (\sigma,\rho,\beta)=(10,28,8/3),
\]
and the classical fourth-order Runge--Kutta method. Write $f$ for the vector field, $\flow^t$ for its flow, and
\begin{gather*}
  \rk_h(x)=x+\tfrac h6\,(k_1+2k_2+2k_3+k_4),\\
  k_1=f(x),\quad k_2=f\bigl(x+\tfrac h2k_1\bigr),\quad k_3=f\bigl(x+\tfrac h2k_2\bigr),\quad k_4=f(x+hk_3).
\end{gather*}
By Tucker's theorem \cite{tucker99,tucker} the flow has a singular hyperbolic attractor $\att$, and by
Ara\'ujo, Pacifico, Pujals and Viana \cite{appv} it has a unique physical measure $\mu$ on $\att$: the time averages
of Lebesgue-almost every point attracted to $\att$ converge to $\mu$. For a map $G$, a \emph{physical measure} is an
invariant probability $\nu$ whose basin $B(\nu)=\{x:\ \frac1n\sum_{k<n}\delta_{G^kx}\to\nu\}$ has positive Lebesgue
measure.

\begin{theoremA}\label{thm:A}
There are a compact neighbourhood $U$ of the Lorenz attractor $\att$ and $h_0>0$ such that for every $0<h<h_0$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\rk_h(U)\subset\interior U$;
\item $\rk_h$ has an invariant probability measure $\mu_h$ whose basin contains Lebesgue-almost every point of $U$;
\item $\mu_h\to\mu$ in the weak-$*$ topology as $h\to 0$.
\end{enumerate}
In particular $\mu_h$ is a physical measure of $\rk_h$, and it is the only physical measure of $\rk_h$ whose basin meets
$U$ in a set of positive Lebesgue measure.
\end{theoremA}

So for small steps the statistics of the Runge--Kutta map exist, are the same for Lebesgue-almost every initial point
of $U$, and converge to those of the flow as $h\to0$.

The threshold $h_0$ is not effective. Three steps of the proof are by compactness or contradiction
(Proposition~\ref{I:P6}, Lemma~\ref{I:lemG} and Proposition~\ref{I:P11}), and the proof gives no lower bound for $h_0$.
In particular Theorem~\ref{thm:A} says nothing about any particular step size. It gives no rate for the convergence
$\mu_h\to\mu$, and it concerns the map $\rk_h$ evaluated exactly: the rounding errors of a floating-point
implementation are not modelled.

The proof uses the Runge--Kutta structure only to bring a large iterate of $\rk_h$ close to a time-$T$ map of the
flow, and to return from the iterate to $\rk_h$. Apart from that it is a statement about maps near $\flow^T$.

\begin{theoremB}\label{thm:B}
There are compact neighbourhoods $U\subset U''$ of $\att$, a time $T>0$ and $\delta>0$ with the following property.
Let $G$ be a $C^3$ map from a neighbourhood of $U''$ into $\RR^3$ with $\|G-\flow^T\|_{C^3(U'')}<\delta$. Then
$G(U)\subset\interior U$, and $G$ has an invariant probability measure $\mu_G$ whose basin contains Lebesgue-almost
every point of $U$. It is the only physical measure of $G$ whose basin meets $U$ in a set of positive Lebesgue
measure, and $\mu_G\to\mu$ in the weak-$*$ topology as $\|G-\flow^T\|_{C^3(U'')}\to0$.
\end{theoremB}

Here $G$ need not be an iterate of a map close to the identity, and need not be injective. Theorem~\ref{thm:B} is
proved in Section~\ref{sec:classform}, by going through the proof of Theorem~\ref{thm:A}.

\subsection*{Earlier work}
Statistical stability of Lorenz attractors is known under perturbations of the vector field, or of the Poincar\'e map
and its one-dimensional quotient \cite{alvessoufi,araujo21,bahsounruziboev}. The map $\rk_h$ is not of this kind. It is
close to the time-$h$ map of the flow, but it need not be the time-$h$ map of any flow: there is no Poincar\'e map,
and no invariant direction along which the map is known to be neutral. What its large iterates near $\att$ keep is
an invariant contracting line field close to that of the flow (Proposition~\ref{I:S4}).

For limits of maps, Gan, Yang, Yang and Zheng \cite[Theorem~4.1]{gyyz} prove that if diffeomorphisms $f_n$ converge
in $C^1$ to the time-one map of a three-dimensional flow with a singular hyperbolic attractor, then physical-like
measures of $f_n$ supported near the attractor converge to its physical measure. Applied to iterates of $\rk_h$, this
is in substance conclusion (iii) of Theorem~\ref{thm:A} once (ii) is known. It gives neither the existence of a
physical measure of $f_n$, nor its uniqueness, nor its basin. The proof below obtains (iii) together with (ii).

For Anosov flows, Tsujii and Zhang \cite{tsujiizhang} prove that for an open and dense set of volume-preserving
Anosov flows on a closed three-manifold, every $C^\infty$ diffeomorphism in a neighbourhood of the time-one map
has a unique $u$-Gibbs measure, whose basin has full Lebesgue measure. The Lorenz attractor contains an equilibrium and is not
covered. For the Lorenz flow perturbed by impulses on a cross-section, Alves and Bahsoun \cite{alvesbahsoun} obtain
finitely many physical measures whose basins cover Lebesgue-almost every point. We do not know of an earlier result
that gives a unique physical measure with a basin of full measure for a map near a time-$h$ map of a singular
hyperbolic flow.

\subsection*{Method}
Fix a large time $T$ and consider $F_h=\rk_h^{\lfloor T/h\rfloor}$, which converges to $F_0=\flow^T$ in $C^3$ on a
compact neighbourhood $U$ of $\att$ (Section~\ref{sec:setting}). The map $F_0$ contracts a one-dimensional strong
stable direction, and by a bunching inequality this direction persists for $F_h$ as an invariant line field whose
integral curves form a $C^{1+\alpha}$ foliation, uniformly in $h$. Projecting along its plaques onto finitely many
two-dimensional discs, with a partition of unity to choose the disc, gives a Markov chain on the discs whose
transition operator $\cL_{F_h}$ acts on densities. On the discs the dynamics is expanding in one direction only; the
other direction is that of the flow, which $F_h$ need not preserve. Following the idea of Tsujii
\cite{tsujii05} for partially hyperbolic endomorphisms, regularity of $\cL_F^n u$ in the fractional Sobolev space
$H^s$ is governed by a transversality constant $W_n(s;F)$: if $W_n(s;F)<1$ for some $n$, then $\cL_F$ satisfies a
Lasota--Yorke inequality (Proposition~\ref{I:P8}). The constant is upper semicontinuous at $F_0$ along $F_h$
(Lemma~\ref{I:L7}; Lemma~\ref{I:lemG} gives the uniform form that the proof uses), so everything reduces to the
flow.

For the flow, $W_n(s;F_0)<1$ is proved by an entropy argument (Proposition~\ref{I:P6}). If it failed for every $n$,
a limit of nearly extremal families of paths would be a stationary process for which the unstable direction of the
flow, read modulo the strong stable direction, is a function of the strong stable plaque. Proposition~\ref{I:I11}
excludes this for the Lorenz attractor. Its proof (Part~II) works on the return section $\{z=27\}$ of \cite{tucker}:
near the stable manifold of the origin the return map has a cusp, at which the unstable direction modulo the stable
direction cannot be constant along stable leaves, and the one-dimensional map induced on the space of leaves spreads
any interval over the cusp and over a short piece of the orbit of the cusp. The statements about the return map that
this uses are derived from the cone field of \cite{tucker}, the stable foliation of \cite{am17}, and the six
computations of Section~\ref{sec:computations}; they replace the foliation and the locally eventually onto property
of \cite{tucker}, which we do not use.

The Lasota--Yorke inequality gives invariant densities of bounded $H^s$ norm for $\cL_{F_h}$, uniformly in $h$, and a
zero--one law for invariant sets saturated by plaques (Proposition~\ref{I:P11}); with the uniqueness of the invariant
density for the flow (Lemma~\ref{I:L10}) this yields the measure $\mu_h$ and its basin, first for $F_h$ and then for
$\rk_h$ (Section~\ref{sec:statistics}).

\subsection*{Organisation}
Section~\ref{sec:inputs} lists what the proof rests on: the published theorems on the flow, the standard results,
and the certified computations. Section~\ref{sec:lean} says what is checked in Lean. Part~I
(Sections~\ref{sec:setting}--\ref{sec:classform}) proves Theorems~\ref{thm:A} and~\ref{thm:B} from these and from
Proposition~\ref{I:I11}. Part~II (Sections~\ref{II:sec:return}--\ref{sec:I11proof}) studies the return map to Tucker's
section and proves Proposition~\ref{I:I11}. Part~III (Sections~\ref{sec:cert-engines}--\ref{sec:cert-A}) proves the six
computations from the inequalities that the programs check. Appendix~\ref{app:sec:basin} shows that the region $N$ of
Tucker's section (Theorem~\ref{imp:T1}) lies in the topological basin of $\att$, and Appendix~\ref{app:transplant} that
the published theorems, stated on compact manifolds, apply to the Lorenz flow.

\subsection*{Formal verification}
The deduction of Theorem~\ref{thm:A} from its ingredients is checked in Lean~4 with Mathlib: the published theorems,
the outcomes of the computations and the analytic steps of the proof enter as explicit hypotheses, and Lean checks
that the theorem follows from them, together with several self-contained parts of the argument
(Section~\ref{sec:lean}). The Lean project, with build instructions and a table matching each result to its Lean
declaration, and the programs, inputs and logs of the computations are at \leanrepo.

\section{What the proof rests on}\label{sec:inputs}

The proofs of Theorems~\ref{thm:A} and~\ref{thm:B} use published theorems on the Lorenz flow, standard results, and six
certified computations. This section states the published theorems and the computations in the form in which they are
used, and lists the standard results. Nothing else is assumed.

\subsection{Published theorems on the flow}\label{sec:published}

\begin{theorem}[Tucker \cite{tucker}; Morales--Pacifico--Pujals \cite{mpp}; Ara\'ujo--Melbourne \cite{am17}]\label{imp:I1}
The Lorenz flow has a compact invariant set $\att\ni 0$, the Lorenz attractor, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\att$ is transitive and attracting: there is an open set $U_\att\supset\att$ with
  $\flow^t(U_\att)\subset U_\att$ for $t>0$ and $\bigcap_{t\ge 0}\flow^t(U_\att)=\att$.
\item $\att$ is singular hyperbolic: over $\att$ there is a continuous $D\flow^t$-invariant dominated splitting
  $T\RR^3=\Es\oplus\Ecu$ with $\Es$ one-dimensional and uniformly contracted and with area in $\Ecu$ uniformly expanded.
\item There is a forward invariant neighbourhood $U_0$ of $\att$ with $\bigcap_{t\ge 0}\flow^t(U_0)=\att$
  \cite[Section~3.1]{am17}. The bundle $\Es$ extends to a continuous $D\flow^t$-invariant line bundle over $U_0$, and
  there are $c>0$ and $\tilde\lambda\in(0,1)$ with $\|D\flow^t|\Es_x\|\le c^{-1}\tilde\lambda^{t}$ for $x\in U_0$ and
  $t\ge 0$ \cite[Proposition~3.2]{am17}.
\item The origin is the only equilibrium in $\att$. Its eigenvalues are
  $\lambda_u=(-11+\sqrt{1201})/2\approx 11.83$, $\lambda_s=-8/3$ and $\lambda_{ss}=(-11-\sqrt{1201})/2\approx-22.83$.
\end{enumerate}
\end{theorem}

Items (i) and (ii) are Tucker's theorem \cite{tucker} with \cite{mpp}, as recalled in \cite[Section~2]{am17}; (i) is
the definition of an attracting set given there, in which the intersection is over $t\in\RR$: since
$\flow^t(U_\att)\subset U_\att$ for $t>0$, the sets $\flow^{t}(U_\att)$ with $t<0$, where defined, contain $U_\att$, so
the intersection over $t\ge0$ is the same.
Every property in (iii) passes to a smaller forward invariant neighbourhood of $\att$; we take $U_0$ to be the
neighbourhood of \cite[Theorem~4.2]{am17}, so that Theorem~\ref{imp:AMW} below holds on the same set. The constants
of \cite{am17} refer to an adapted metric; in the Euclidean metric, which we use throughout, (iii) holds with
another constant $c$.
For (iv):
by \cite{mpp}, as recalled in \cite[Section~2 and Definition~2.6]{am17}, every equilibrium in $\att$ has real
eigenvalues, and the equilibria $(\pm 6\sqrt2,\pm 6\sqrt2,27)$ have
a pair of complex eigenvalues.

\begin{lemma}[Compact trapping neighbourhood]\label{lem:Kstar}
Every neighbourhood of $\att$ contains a compact neighbourhood $K_*$ of $\att$ with $\flow^t(K_*)\subset K_*$ for
$t\ge0$ and $\bigcap_{t\ge 0}\flow^t(K_*)=\att$.
\end{lemma}

\begin{proof}
Let $V$ be a compact neighbourhood of $\att$ contained in $U_\att$ and in the given neighbourhood. We claim that some
neighbourhood $W$ of $\att$ has $\flow^t(W)\subset\interior V$ for all $t\ge0$. If not, there are points
$x_n\in\interior V$ with $\dist(x_n,\att)\to0$ whose forward orbits leave $\interior V$; let $t_n$ be the first time
with $y_n:=\flow^{t_n}(x_n)\notin\interior V$, so that $y_n\in\partial V$ and $\flow^t(x_n)\in V$ for
$0\le t\le t_n$. Since $\att$ is compact and invariant and lies in $\interior V$, $t_n\to\infty$. Pass to a subsequence
with $y_n\to y\in\partial V$, and let $s\ge0$. For $n$ large the points $z_n:=\flow^{t_n-s}(x_n)$ lie in $V$ and
$\flow^s(z_n)=y_n$, so a limit point $z\in V$ of $(z_n)$ has $\flow^s(z)=y$. Thus
$y\in\flow^s(V)\subset\flow^s(U_\att)$ for every $s\ge0$, so $y\in\att\subset\interior V$, a contradiction. Now put
$K_*:=\cl\bigcup_{t\ge0}\flow^t(W)$. It is compact, it lies in $V$ and contains $W$, and $\flow^t(K_*)\subset K_*$
for $t\ge0$ by continuity. Finally $\bigcap_{t\ge0}\flow^t(K_*)$ contains the invariant set $\att$ and lies in
$\bigcap_{t\ge0}\flow^t(U_\att)=\att$.
\end{proof}

We fix a compact neighbourhood $K_*\subset U_0$ of $\att$ as in Lemma~\ref{lem:Kstar}.

\begin{theorem}[Ara\'ujo--Melbourne \cite{am17}]\label{imp:AMW}
For $x\in U_0$ let $W^s_x$ be the strong stable disc through $x$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The discs $W^s_x$, $x\in U_0$, form a topological foliation of $U_0$, and $\flow^t(W^s_x)\subset W^s_{\flow^t x}$
  for $t\ge 0$ \cite[Theorem~4.2]{am17}.
\item There are $\varepsilon>0$ and a forward invariant neighbourhood $U_0'\subset U_0$ of $\att$ on which this is a
  $C^{1+\varepsilon}$ foliation, in the sense that the foliation charts are $C^{1+\varepsilon}$
  \cite[Theorem~4.12, Remark~4.13(b), Theorem~5.2, Remark~5.3 and Corollary~5.4]{am17}.
\end{enumerate}
The leaves are $C^1$ and tangent to $\Es$ \cite[Theorem~4.2(a),(c)]{am17}.
\end{theorem}

Recall that a \emph{physical measure} of a map $G$ is a $G$-invariant probability $\nu$ whose basin
$B(\nu)=\{x:\ \tfrac1n\sum_{k<n}\delta_{G^kx}\to\nu \text{ weak-}{*}\}$ has positive Lebesgue measure, and likewise for a
flow with time averages. The \emph{topological basin} of $\att$ is the set of points $x$ with
$\dist(\flow^t x,\att)\to 0$ as $t\to\infty$.

\begin{theorem}[Ara\'ujo--Pacifico--Pujals--Viana \cite{appv}]\label{imp:I2}
The attractor $\att$ supports a unique physical measure $\mu$ of the flow. It is ergodic for the flow, and its basin
contains Lebesgue-almost every point of the topological basin of $\att$ \cite[Theorem~B and Corollary~4]{appv}.
Moreover $\mu$ has a positive Lyapunov exponent almost everywhere, has absolutely continuous conditional measures on
strong unstable manifolds, and satisfies the entropy formula for $\flow^1$ \cite[Corollaries~2 and~4]{appv}.
\end{theorem}

The theorems of \cite{appv} assume a $C^{1+\alpha}$ stable foliation on cross-sections; for the Lorenz attractor this is
Theorem~\ref{imp:AMW}. In the terminology of \cite[Definition~1.1]{ly}, an \emph{SRB measure} of a diffeomorphism is an
invariant probability with a positive Lyapunov exponent almost everywhere whose conditional measures on unstable
manifolds are absolutely continuous. By Theorem~\ref{imp:I2} and Abramov's formula, $\mu$ is an SRB measure of
$\flow^\tau$ for every $\tau>0$ (Lemma~\ref{app:srb}).

\begin{theorem}[Leplaideur--Yang \cite{ly}, with Ledrappier--Young \cite{ledyoung}]\label{imp:I3}
\begin{enumerate}[label=\textup{(\roman*)}]
\item A flow-invariant probability on $\att$ that has a positive Lyapunov exponent almost everywhere and whose entropy
  equals the integral of the sum of its positive Lyapunov exponents is $\mu$ \cite[Theorem~1 with Definition~1.1]{ly}.
\item Let $\tau>0$ be such that $\mu$ is ergodic for $\flow^\tau$, and let $\xi$ be a measurable partition subordinate
  to the unstable manifolds of $\flow^\tau$ in the sense of \cite{ledyoung}. Then for $\mu$-almost every $x$ the
  conditional measure of $\mu$ on $\xi(x)$ is equivalent to Lebesgue measure on $\xi(x)$ \cite[Lemma~3.1]{ly}.
\end{enumerate}
\end{theorem}

In (i), \cite[Theorem~1]{ly} gives a unique SRB measure on $\att$, ergodic and physical; by the uniqueness in
Theorem~\ref{imp:I2} it is $\mu$, and the entropy characterisation of SRB measures is that of \cite{ledyoung}, as quoted
in \cite{ly}. In (ii), \cite[Lemma~3.1]{ly} is stated for an ergodic SRB measure of the time-one map of a $C^2$ field
with a singular hyperbolic attractor; we apply it to the field $\tau f$, whose time-one map is $\flow^\tau$.

Theorems~\ref{imp:I1} and~\ref{imp:AMW}--\ref{imp:I3} are stated in their sources for flows on compact manifolds.
Appendix~\ref{app:transplant} shows that they apply to the Lorenz flow on a neighbourhood of $\att$.

\begin{theorem}[Tucker {\cite[Section~2.1]{tucker}}]\label{imp:T1}
Let $\Sec=\{z=27\}$, with the coordinates $(x_1,x_2)$ given by $x=x_1+x_2$, $y=K_2x_1+K_3x_2$,
$K_{2,3}=(9\pm\sqrt{1201})/20$, and let $S(x,y,z)=(-x,-y,z)$. The symmetry $S$ commutes with the flow.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $N\subset\Sec$ is the union of the $7259$ closed grid cells $2^{-8}[u-1,u+1]\times[v-1,v+1]$, in the
  coordinates $(x_1,x_2)$, listed in the data file \code{ResultFile} that accompanies \cite{tucker}, and of their
  images under $S$.
\item For $q\in N$ let $R(q)$ be the first downward crossing of $\Sec$ by the forward orbit of $q$, and let
  $\Gamma\subset N$ be the set of points whose forward orbit tends to $0$ without a downward crossing of $\Sec$. Then
  $R(N\setminus\Gamma)\subset N$.
\item There is a neighbourhood $\Sec_T$ of $N$ in $\Sec$ such that $\Lam:=\bigcap_{n\ge 0}R^n(N)$ equals
  $\att\cap\Sec_T$. Here $R^n(N)$ is the image under $R^n$ of its domain in $N$. Moreover $R$ is topologically
  transitive on $\Lam$: for nonempty relatively open $U,V\subset\Lam$ there are $n\ge0$ and $x\in U$ such that $R^n$ is defined at $x$ and
  $R^n(x)\in V$.
\item To the cell $N_i$ is attached the closed double sector $C_i$ of the directions
  $(\cos\vartheta,\sin\vartheta)$, in the coordinates $(x_1,x_2)$, with $\vartheta\in[a_i,b_i]$; the cells $N_i$ and
  $S(N_i)$ carry the same sector. If $q\in N_i\setminus\Gamma$ and $R(q)\in N_k$ then $DR(q)\,C_i\subset C_k$. There
  are $c>0$ and $\lambda>1$ with $|DR^n(x)v|\ge c\lambda^n|v|$ for $x\in N_i$, $v\in C_i$ and $n\ge 0$, whenever $R^n$
  is defined at $x$.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:T1readings}
We read Theorem~\ref{imp:T1} as follows.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The return map of \cite{tucker} is taken to be the first downward crossing, and $\Gamma$ to be the set of points
  of $N$ that tend to $0$ without one. Computation~\ref{cc:itinerary} gives $N\subset\{xy<72\}$, so $\dot z<0$ on $N$.
\item \cite{tucker} prints $\att\cap\Sec=\bigcap_{n\ge0}R^n(N)$, with $\Sec$ his return section. We read $\Sec$
  there as a neighbourhood $\Sec_T$ of $N$ in the plane $\{z=27\}$. In the whole plane the equality does not hold,
  since $\att$ also crosses the plane upwards, where $xy>72$.
\item Topological transitivity is taken in the open-set sense stated in (iii).
\item The angles $a_i$, $b_i$ are not printed in \cite{tucker}. They are columns 6 and 7 of \code{ResultFile}, in degrees,
  as written by the program of \cite{tucker}, which produces the sectors and enforces their invariance in interval
  arithmetic. The inclusion $DR(q)C_i\subset C_k$ is the one printed in \cite[Section~5]{tucker} for these sectors.
\item \cite{tucker} is computer-assisted. We use its results as stated and have not repeated its computations.
\end{enumerate}
We do not use the foliation of \cite[Section~2.4]{tucker}, its locally eventually onto property, or its
one-dimensional map: the corresponding statements are proved in Part~II from Theorem~\ref{imp:AMW} and the
computations below. We also do not use that $N$ lies in a trapping region of the flow, which \cite{tucker} does not
print: Proposition~\ref{app:basin} proves that $N$ lies in the topological basin of $\att$.
\end{remark}

\subsection{Standard results}\label{sec:standard}
Besides these theorems the proof uses standard results, each cited where it is used. On the side of differential
equations: Wilson's theorem on Lyapunov functions of asymptotically stable compact sets \cite{wilson}; the convergence
theorem for one-step methods \cite[Section~II.3]{hairer}; the Hartman--Grobman theorem and the stable, unstable and
strong stable manifold theorems at a hyperbolic equilibrium \cite{hartman60,hartmanode,hps,palisdemelo}; and
Wa\.zewski's principle \cite{wazewski}. On the side of ergodic theory: the theorems of Birkhoff and of Oseledets
\cite{oseledets}, Ruelle's inequality \cite{ruelle}, the formulas of Abramov \cite{abramov} and of Abramov and Rokhlin
\cite{abramovrokhlin}, the uniform bound for subadditive cocycles all of whose ergodic rates are negative
\cite{schreiber,sturmanstark}, Pesin's unstable manifold theorem \cite{fhy,pesin77}, the characterisation of the
entropy formula by absolutely continuous conditional measures \cite{ledyoung}, the affinity of entropy over the
ergodic decomposition and the entropy of a process given its past \cite{walters}, the invariant measures of
projective cocycles with distinct exponents \cite{viana}, and the uniqueness of barycentric decompositions at
extreme points \cite{phelps}. From analysis: the Fourier form of the
Gagliardo seminorm and the compactness of $H^s$ in $L^2$ on bounded domains \cite{dinezza}. From topology: the polygonal Schoenflies theorem \cite{moise} and the coincidence of
components and quasi-components in compact Hausdorff spaces \cite{engelking}. The theorems of ergodic
theory are stated in their sources for maps of compact manifolds or of compact metric spaces;
Lemma~\ref{app:tools} shows that they apply here.

\subsection{Certified computations}\label{sec:computations}

The following statements are proved in Part~III. Each rests on inequalities that programs check in interval or exact
arithmetic, and on an argument from the inequalities to the statement; the programs, their inputs and their logs are
in the repository at \leanrepo. The arguments use the theorems above and elementary topology, and in three cases
other statements of the paper: the one for Computation~\ref{cc:D} uses Computation~\ref{cc:itinerary},
Proposition~\ref{II:foliation} and Lemma~\ref{II:plaque}; the one for Computation~\ref{cc:A2} uses Computations~\ref{cc:itinerary},
\ref{cc:A1} and~\ref{cc:A3}, Lemma~\ref{II:return} and Proposition~\ref{II:pointform}; the one for
Computation~\ref{cc:A3} uses Computation~\ref{cc:A1}. The statements of Part~II used here are proved there before
the computations that depend on them are used.

We write $h_1,h_2,\dots$ for the successive downward crossings of $\Sec$ by the unstable manifold $W^u(0)$ of the
origin in Computation~\ref{cc:itinerary}, also called \emph{hits}; they occur only here, in Parts~II and~III and in
Appendix~\ref{app:sec:basin}. The letter $h$ also denotes the step size of the integrator, and in Part~I $h_j$ is a
plaque projection and $(h_k)$ a sequence of step sizes; Section~\ref{sec:I11proof}, where plaque projections and hits
both occur, says which is meant.

\begin{computation}[The itinerary of the unstable manifold]\label{cc:itinerary}
The branch of $W^u(0)$ that leaves $0$ into $\{x>0\}$ has successive transversal downward crossings
$h_1,\dots,h_{27}$ of $\Sec$, where $h_1$ is its first downward crossing, with
$h_1\in\{y<x\}$, $h_2,\dots,h_{26}\in\{y>x\}$ and $h_{27}\in\{y<x\}$. No cell of $N$ meets the line $\{y=x\}$, so that
\[
  N=N_R\sqcup N_L,\qquad N_R:=N\cap\{y<x\},\qquad N_L:=N\cap\{y>x\}=S(N_R),
\]
and each of $N_R$, $N_L$ is a union of $7259$ cells. The set $N_R$ is a closed topological disc, and
$N\subset\{xy<72\}$. The points $h_1,\dots,h_{27}$ lie in $N$, and $R(h_k)=h_{k+1}$ for $1\le k\le 26$. We write
$t^-:=h_1$ and $t^+:=S\,t^-$.
\end{computation}

For the next statement, let $\cF$ be the trace on $\Sec$ of the centre-stable foliation of the flow, that is, of the
flow saturation of the strong stable foliation of Theorem~\ref{imp:AMW}; it is a foliation of an open neighbourhood $O$
of $N$ in $\Sec$ (Proposition~\ref{II:foliation}). A \emph{leaf of $N$} is a connected component, in the leaf topology, of the
intersection of a leaf of $\cF$ with $N$.

\begin{computation}[D: points of $\Lam$ mapped to the leaves of three hits]\label{cc:D}
For each $j\in\{9,10,11\}$ there is $q\in\Lam\cap N_R$ with $q\notin\Gamma$ such that $R(q)$ lies on the leaf of $N_L$
through $h_{j+1}$.
\end{computation}

\begin{definition}[The centre curve]\label{def:centre}
$Y\colon[-11/2,8]\to\RR$ is the cubic spline with dyadic rational coefficients given in the file
\code{certificates/h0/centre_curve.txt} of the repository. We put $\eta:=y-Y(x)$ on $\Sec$,
$[x_a',x_b']:=[-87269/16384,\,127673/16384]$, $\bar X_R:=\{(x,Y(x)):x\in[x_a',x_b']\}$ and $\bar X_L:=S\bar X_R$.
\end{definition}

\begin{computation}[A1: the centre curve lies in the cones]\label{cc:A1}
For every cell $r$ of $N_R$ and every $x$ in the $x$-range of $r$, the vector $(1,Y'(x))$ lies in the interior of
$C_r$. There are constants $L_r>0$, listed in \code{certificates/h0/L_r.txt}, such that every non-zero tangent
vector $(\dd x,\dd\eta)$ at a point of $r$ that lies outside the interior of $C_r$ satisfies $|\dd x|<L_r|\dd\eta|$. Moreover $\bar X_R\subset N_R$.
\end{computation}

\begin{computation}[A2: sheared boxes]\label{cc:A2}
Put $\delta=m=2^{-16}$, let $W$ be the open interval with ends $28999/10000$ and $29001/10000$, and write
$\bar X_R(s)=(s,Y(s))$. For a point
$w=(x_w,\eta_w)$ of $\Sec$, in the coordinates $(x,\eta)$, and $L\ge0$, let
\[
  B_L(w):=\{(x,\eta):\ |x-x_w|\le L|\eta_w|,\ \eta \text{ between } 0 \text{ and } \eta_w\}
\]
be the sheared box, and
\[
  B^\delta_L(w):=\bigl\{(x,\eta):\ |x-x_w|\le L|\eta_w|+\delta,\ \ \min(0,\eta_w)-\delta\le\eta\le\max(0,\eta_w)+\delta\bigr\}
\]
the same box enlarged by $\delta$ in each of the coordinates $x$ and $\eta$. Let $w$ be either $t^-$, or a point
$w=R(p)\in N_R$ with $p=\bar X_R(s)$ or $p=S\bar X_R(s)$, $s\in[x_a',x_b']$, $p\notin\Gamma$. Then there is $L\ge0$ such
that $B^\delta_L(w)\subset N_R$, the $x$-range of $B^\delta_L(w)$ lies in $[x_a'+m,\,x_b'-m]$, and, for every cell $r$ of
$N_R$ that meets $B^\delta_L(w)$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item if $w\neq t^-$ and $s\notin W$: $L\ge L_r$, with $L_r$ as in Computation~\ref{cc:A1};
\item if $w=t^-$ or $s\in W$: $r\cap\Gamma=\emptyset$, and for every $z\in r$, every cell $r'$ of $N$ with
  $R(z)\in r'$ and every non-zero tangent vector $v=(\dd x,\dd\eta)$ at $z$ with $DR(z)v\notin\interior C_{r'}$, one
  has $|\dd x|<L|\dd\eta|$.
\end{enumerate}
The image of this statement under $S$ holds for $N_L$.
\end{computation}

\begin{computation}[A3: the centre curve meets $\Gamma$ once]\label{cc:A3}
$\bar X_R\cap\Gamma$ consists of exactly one point $\bar X_R(s_\Gamma)$, and $|s_\Gamma-\tilde s|\le2^{-23}$ with
$\tilde s=12754359902783/2^{42}$; in particular $s_\Gamma$ lies in the interval $W$ of Computation~\ref{cc:A2}.
\end{computation}

\begin{computation}[A4: the strong stable manifold of the origin misses $N$]\label{cc:A4}
$\Wss(0)\cap\cl N=\emptyset$, where $\Wss(0)$ is the strong stable manifold of the origin.
\end{computation}

\section{Formal verification}\label{sec:lean}

A Lean~4 project (Lean v4.32.0, Mathlib \texttt{81a5d257}, tag v4.32.0) is in the repository at \leanrepo. Its final theorem,
\code{theoremA_of_hypotheses} in the file \code{LorenzMap/Main.lean}, has the conclusion of
Theorem~\ref{thm:A}. The conclusion is stated for the concrete objects: the Lorenz field at $(10,28,8/3)$, the map
$\rk_h$, empirical measures, basins, physical measures and weak-$*$ convergence are defined in Lean as in the
Introduction.

The theorem is an implication. Its hypotheses are explicit arguments, not axioms, and are of three kinds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The published theorems of Section~\ref{sec:published}; the existence and smoothness of the flow and Wilson's
  Lyapunov function; and Birkhoff's pointwise ergodic theorem, which is not in the Mathlib version used.
\item The outcomes of the six computations of Section~\ref{sec:computations}.
\item The steps of the proof that are not formalised, each in the form in which it is used: the description of the
  space of leaves and of the map induced on it (Section~\ref{II:sec:leafspace}), the behaviour of the return map at
  $\Gamma$ (Proposition~\ref{II:pointform}), the expansion of the induced map, the analytic part of the proofs of
  Propositions~\ref{I:P6} and~\ref{I:I11}, the construction of the chain on discs (Section~\ref{sec:setting}),
  Lemma~\ref{I:nullsat}, Corollary~\ref{I:C9}, Proposition~\ref{I:P11}, and the limit step in the proof of
  Lemma~\ref{I:conv}.
\end{enumerate}
Lean does not prove any of these. They involve invariant foliations, Lyapunov exponents, entropy and fractional
Sobolev spaces, for which the Mathlib version used has no theory. Several objects of the proof are not
defined in Lean and enter as parameters, constrained only by the hypotheses in which they occur: Tucker's cells and
sectors with the return map and the return time, the centre curve and the constants $L_r$, the unstable branch and its
hits, the leaves of $N$ (Section~\ref{sec:computations}; as a relation between points of $N$) with the leaf coordinate
and the induced map, the chain on discs, and the numbers $W_n(s;\flow^T)$ of Section~\ref{sec:setting} (as a sequence
of reals). In particular the formal proof of Proposition~\ref{I:P6} is linked to Corollary~\ref{I:C9} and
Proposition~\ref{I:P11} only through this reading of the last parameter.

From these hypotheses Lean proves the theorem, and with it the following parts of the argument in full.
\begin{itemize}
\item The one-dimensional argument on the space of leaves (Section~\ref{II:sec:expansion}): Propositions~\ref{II:L1}
  and~\ref{II:L2} from the expansion of the induced map and Computations~\ref{cc:itinerary} and~\ref{cc:D}, and the
  contradiction at the cusp that proves Proposition~\ref{I:I11} and with it Proposition~\ref{I:P6}.
\item The continuity of the return map $R$ on $N\setminus\Gamma$.
\item The inclusion $\rk_h(U)\subset\interior U$ for a sublevel set $U$ of the Lyapunov function, and the uniform
  convergence $\rk_h^{\lfloor t/h\rfloor}\to\flow^t$ on $U$.
\item The passage from Corollary~\ref{I:C9} and Proposition~\ref{I:P11} to the basin of $\mu_h$ for $F_h$
  (Lemmas~\ref{I:onestep}--\ref{I:basinFh}), the passage from $F_h$ to $\rk_h$ (Lemma~\ref{I:Phih}), and the
  identification of the limit in Lemma~\ref{I:conv}.
\end{itemize}
The project has about 5{,}300 lines in 15 modules and contains no \texttt{sorry}; its final theorem depends only on
the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The file \code{README.md} of the repository lists every hypothesis
with its exact content and matches the statements above to Lean declarations; \code{VERIFY.md} records the build and
the axiom check. Theorem~\ref{thm:B} is not formalised.

\bigskip\begin{center}\large\bfseries Part I. From the flow to the Runge--Kutta map\end{center}\medskip

Part~I proves Theorems~\ref{thm:A} and~\ref{thm:B}, taking Proposition~\ref{I:I11} from Part~II.
Section~\ref{sec:setting} fixes the neighbourhoods, the time $T$, the discs and the chain on them, and defines the
transfer operator and the transversality constant. Section~\ref{I:sec:transversality} proves transversality for the
flow, Section~\ref{I:sec:semicont} the semicontinuity of the transversality constant as $h\to0$, and
Section~\ref{I:sec:LY} the Lasota--Yorke inequality. Section~\ref{I:sec:cesaro} obtains invariant densities as
Ces\`aro limits, and Section~\ref{I:sec:zeroone} proves that the transfer operator of $F_0$ has at most one invariant
density and a zero--one law for $F_h$. Section~\ref{sec:statistics} proves Theorem~\ref{thm:A} and
Section~\ref{sec:classform} Theorem~\ref{thm:B}.

\section{The setting}\label{sec:setting}

Throughout Part~I, $f$ is the Lorenz field at $(\sigma,\rho,\beta)=(10,28,8/3)$, $\flow^t$ its flow, $\att$ its
attractor and $\mu$ its physical measure (Theorem~\ref{imp:I2}). $U_0$, the bundle $\Es$ over $U_0$ and the constants
$c>0$, $\tilde\lambda\in(0,1)$ with $\|D\flow^t|\Es_x\|\le c^{-1}\tilde\lambda^t$ are those of
Theorem~\ref{imp:I1}(iii). We use the Euclidean metric of $\RR^3$. For $x\in U_0$ let
\[
  Q_x:=T_x\RR^3/\Es_x ,
\]
with the quotient norm, and let $D\flow^t_Q(x)\colon Q_x\to Q_{\flow^tx}$ be the map induced by $D\flow^t(x)$; for a map
$F$ with $DF(x)\Es_x=\Es_{Fx}$ we write $DF_Q(x)$ in the same way. For $v\in T_x\RR^3$, $[v]$ denotes its class in $Q_x$.
Determinants of linear maps between $Q$-fibres, or between tangent planes of discs, are taken in these norms.
The quotient norm on $Q_x$ is the norm of the orthogonal projection onto $(\Es_x)^\perp$, so for a linear map $L$ with
$L\Es_x=\Es_{y}$,
\begin{equation}\label{eq:I:detsplit}
  |\det L| = \|L|\Es_x\|\cdot|\det L_Q| ,
\end{equation}
where $L_Q\colon Q_x\to Q_y$ is the induced map. The divergence of $f$ is $-(\sigma+1+\beta)=-41/3$, so
$\det D\flow^t(x)=e^{-41t/3}$ for all $x$ and $t$. At the origin the $(x,y)$-block of $Df(0)$ is
$\begin{psmallmatrix}-10&10\\28&-1\end{psmallmatrix}$, with trace $-11$ and determinant $-270$, so the eigenvalues of
$Df(0)$ are $\lambda_u,\lambda_{ss}=(-11\pm\sqrt{1201})/2$ and $\lambda_s=-8/3$, and $\lambda_u+\lambda_{ss}=-11$.

By Theorem~\ref{imp:I1}(ii), the angle between $\Es$ and $\Ecu$ is bounded below on the compact set $\att$, and there
are $C_{\mathrm{a}}\ge1$ and $\gamma>0$ with
\begin{equation}\label{eq:I:area}
  |\det D\flow^t(x)|_{\Ecu_x}|\ge C_{\mathrm{a}}^{-1}e^{\gamma t}\qquad(x\in\att,\ t\ge 0).
\end{equation}
For $x\in\att$ the projection $\Ecu_x\to Q_x$ is an isomorphism whose norm and inverse norm are bounded uniformly on
$\att$.

\subsection{The quotient cocycle over the attractor}

\begin{lemma}\label{I:quotient}
Let $\tau>0$ and let $\nu$ be a $\flow^\tau$-ergodic probability on $\att$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Either $\nu=\delta_0$ or $\nu(\{0\})=0$.
\item For $x\in\att\setminus\{0\}$, $f(x)\in\Ecu_x\setminus\{0\}$; hence $[f(x)]\ne0$, and
  $D\flow^t_Q(x)[f(x)]=[f(\flow^tx)]$.
\item If $\nu(\{0\})=0$, the Lyapunov exponents of the cocycle $D\flow^\tau_Q$ over $(\att,\flow^\tau,\nu)$ are $0$ and
  \[
    \Lambda_\nu:=\int\log|\det D\flow^\tau_Q|\,d\nu\ \ge\ \gamma\tau>0 ,
  \]
  with Oseledets lines $\RR[f]$ (exponent $0$) and a line $\Eu_\nu$ (exponent $\Lambda_\nu$). The Lyapunov exponents of
  $D\flow^\tau$ over $\nu$ are a negative one, along $\Es$, and $0$ and $\Lambda_\nu$.
\item If $\nu=\delta_0$, the exponents of $D\flow^\tau_Q(0)$ are $\tau\lambda_u$ and $\tau\lambda_s$, and $\Es(0)$ is the
  eigenline of $\lambda_{ss}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The origin is the only equilibrium in $\att$ (Theorem~\ref{imp:I1}(iv)); $\{0\}$ is invariant, so
$\nu(\{0\})\in\{0,1\}$ by ergodicity.

(b) Write $f(x)=f_s+f_{cu}$ along $\Es_x\oplus\Ecu_x$. For $t\ge0$, $D\flow^{-t}(x)f(x)=f(\flow^{-t}x)$, which is bounded
on the compact invariant set $\att$. By invariance of the splitting the $\Es$-component of $D\flow^{-t}f(x)$ is
$D\flow^{-t}f_s$, of norm $\ge c\,\tilde\lambda^{-t}|f_s|$, and the angle between $\Es$ and $\Ecu$ is bounded below on
$\att$. So $f_s=0$. As $f(x)\ne0$, $f(x)\in\Ecu_x\setminus\{0\}$, and its class in $Q_x$ is non-zero. The last identity
is $D\flow^t(x)f(x)=f(\flow^tx)$ read modulo $\Es$.

(c) Put $g(x):=\log|[f(x)]|$ on $\att\setminus\{0\}$. Then $g\circ\flow^\tau-g=\log(|D\flow^\tau_Q[f]|/|[f]|)$ is
bounded, since $\|(D\flow^\tau_Q)^{\pm1}\|$ is bounded on $\att$, and $g\le\log\max_{\att}|f|$. By Birkhoff's theorem
$\frac1n(g(\flow^{n\tau}x)-g(x))$ converges $\nu$-a.e.\ to $\int(g\circ\flow^\tau-g)\,d\nu$. Choose $\delta>0$ with
$\nu(\{g\ge\log\delta\})>0$; a $\nu$-typical $x$ returns to this set infinitely often (Poincar\'e recurrence), and along
those times the averages lie between $(\log\delta-g(x))/n$ and $(\log\max|f|-g(x))/n$. So the limit is $0$: the vector
$[f(x)]$ has Lyapunov exponent $0$. The sum of the two exponents of the two-dimensional cocycle $D\flow^\tau_Q$ is
$\Lambda_\nu$ (Oseledets \cite{oseledets}; the determinant is a cocycle). Through the isomorphisms $\Ecu_x\to Q_x$,
whose distortion is bounded on $\att$, and \eqref{eq:I:area},
$\Lambda_\nu=\lim_n\frac1n\int\log|\det D\flow^{n\tau}_Q|\,d\nu\ge\gamma\tau$. So the exponents are $0$ and
$\Lambda_\nu>0$; they are distinct, and the Oseledets line of $0$ contains $[f]$. The exponent of $D\flow^\tau$ on the
invariant line $\Es$ is at most $\tau\log\tilde\lambda<0$, and the exponents on the quotient are those of
$D\flow^\tau_Q$.

(d) $\Es(0)$ is a $Df(0)$-invariant line, hence an eigenline. By domination, the exponent of $D\flow^t(0)$ on $\Es(0)$
is strictly smaller than both exponents on the invariant plane $\Ecu(0)$. The eigenvalues are real and distinct, so
$\Es(0)$ is the eigenline of the smallest eigenvalue $\lambda_{ss}$, and $Q_0\cong\RR^3/\Es(0)$ carries the
eigenvalues $\lambda_u$ and $\lambda_s$.
\end{proof}

\emph{The unstable line of $\mu$.} By Theorem~\ref{imp:I2}, $\mu$ satisfies the entropy formula for $\flow^1$;
$\delta_0$ has entropy $0$ and a positive exponent $\lambda_u$, so $\mu\ne\delta_0$, and $\mu(\{0\})=0$ by ergodicity of
the flow. For $x\in\att$ put
\[
  \Eu(x):=\{0\}\cup\Bigl\{v\in Q_x\setminus\{0\}:\ \limsup_{t\to\infty}\tfrac1t\log|D\flow^{-t}_Q(x)v|<0\Bigr\}.
\]
Let $\tau>0$ be such that $\mu$ is $\flow^\tau$-ergodic. By Lemma~\ref{I:quotient}(c), for $\mu$-a.e.\ $x$ the
Oseledets splitting of $D\flow^\tau_Q$ at $x$ is $\RR[f(x)]\oplus\Eu_\mu(x)$, with exponents $0<\Lambda_\mu$; a vector
with a non-zero $[f]$-component has backward exponent $0$, and a non-zero vector of $\Eu_\mu(x)$ has backward exponent
$-\Lambda_\mu$. Since $\|D\flow^r_Q\|$ is bounded on $\att$ for $r\in[0,\tau]$, this gives $\Eu(x)=\Eu_\mu(x)$, a line,
for $\mu$-a.e.\ $x$, the same for every such $\tau$. We say that \emph{$\Eu(x)$ is defined} when $\Eu(x)$ is a line;
this holds for $\mu$-a.e.\ $x$. Oseledets' theorem \cite{oseledets} gives more: the points at which the splitting
exists as described form a set of full $\mu$-measure on which $x\mapsto\Eu_\mu(x)$ is $\mu$-measurable, as a map into
the compact metric space of lines of $\RR^3$ (a line of $Q_x$ is identified with a line of $(\Es_x)^\perp$). A
$\mu$-measurable map into a compact metric space agrees with a Borel map outside a $\mu$-null set, and every $\mu$-null
set lies in a Borel $\mu$-null set. Hence there is a Borel set $\cR\subset\att\setminus\{0\}$ with $\mu(\cR)=1$,
contained in the set where $\Eu$ is defined, on which $x\mapsto\Eu(x)$ is Borel. On $Q$ the exponents of $\mu$ per
unit time are $\lambda_u(\mu):=\Lambda_\mu/\tau>0$ and $0$.

\subsection{Region, approximation, bunching}

As in the Introduction, the classical Runge--Kutta map of step $h$ is
\[
  \rk_h(x)=x+\tfrac h6(k_1+2k_2+2k_3+k_4),\qquad k_1=f(x),\quad k_2=f(x+\tfrac h2k_1),
\]
\[
  k_3=f(x+\tfrac h2k_2),\qquad k_4=f(x+hk_3).
\]

\begin{proposition}[Region]\label{I:S1}
There are compact neighbourhoods $U''\supset U\supset U_1$ of $\att$ and, for each $T>0$, an $h_0(T)>0$ with the
following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U''\subset U_0$, $U\subset\interior U''$, $U_1\subset\interior U$, and $U=\{V\le c_U\}$ and $U''=\{V\le c''\}$
  are sublevel sets of a smooth Lyapunov function $V$ of $\att$.
\item $\flow^t(U)\subset\interior U$ and $\flow^t(U'')\subset\interior U''$ for $t>0$, and $\flow^T(U)\subset U_1$.
\item For $0<h<h_0(T)$: $\rk_h(U)\subset\interior U$, $\rk_h(U'')\subset\interior U''$, and
  $\rk_h^{\lfloor T/h\rfloor}(U)\subset U_1$, $\rk_h^{\lfloor T/h\rfloor}(U'')\subset U''$.
\end{enumerate}
$U_1$ depends on $T$; $U$ and $U''$ do not. $U$ may be replaced by a smaller sublevel set of $V$.
\end{proposition}

\begin{proof}
\emph{Asymptotic stability.} Let $K$ be any compact neighbourhood of $\att$ as in Lemma~\ref{lem:Kstar}; this step
and the next use no other property of $K$. The sets $\flow^t(K)$, $t\ge0$, are compact and decrease in $t$, with
intersection $\att$. So for every open $W\supset\att$ there is $t_W$ with $\flow^t(K)\subset W$ for $t\ge t_W$. The set
$\flow^{t_W}(\interior K)$ is open (as $\flow^{t_W}$ is an injective local diffeomorphism of $\RR^3$) and is a
neighbourhood of $\att=\flow^{t_W}(\att)$ whose forward orbits stay in $W$, and
every point of $K$ converges to $\att$. So $\att$ is asymptotically stable, with an open basin $B(\att)$.

\emph{Lyapunov function.} By Wilson's theorem \cite{wilson} there is a smooth proper $V\colon B(\att)\to[0,\infty)$ with
$V^{-1}(0)=\att$ and $\nabla V\cdot f<0$ on $B(\att)\setminus\att$. The sublevel sets $\{V\le c'\}$ are compact,
decrease to $\att$ as $c'\downarrow0$, and so lie in $\interior U_0$ for $c'\le\bar c$. Fix $0<c_U<c''\le\bar c$ and put
$U:=\{V\le c_U\}$, $U'':=\{V\le c''\}$. Then (a) holds except for $U_1$.

\emph{Paths in $U''$.} Since $\nabla V\cdot f<0$ on $\{V=c''\}$, $c''$ is a regular value of $V$, and $U''$ is a compact
domain with smooth boundary. Hence there are $r''>0$ and $C''\ge1$ such that any $x,y\in U''$ with $|x-y|<r''$ are
joined by a $C^1$ path in $U''$ of length at most $C''|x-y|$. Integrating along such paths: for a $C^3$ map $F$ from a
neighbourhood of $U''$ into $\RR^3$, the Lipschitz constant of $F$ on $U''$ and the H\"older constants of $DF$ and
$D^2F$ on $U''$ at scales below $r''$ are bounded in terms of $\|F\|_{C^3(U'')}$, $C''$, $r''$ and
$\operatorname{diam}F(U'')$. We refer to this as the path property of $U''$.

\emph{Flow.} For $x\in U$, $t\mapsto V(\flow^tx)$ is non-increasing and strictly decreasing off $\att$, so
$\flow^t(U)\subset\{V<c_U\}\subset\interior U$ for $t>0$; likewise for $U''$. For fixed $T$, $m_T:=\max_UV\circ\flow^T<c_U$.
Choose $c_1\in(\max(m_T,0),c_U)$ and $U_1:=\{V\le c_1\}$, a compact neighbourhood of $\att$ with $U_1\subset\interior U$
and $\flow^T(U)\subset\{V\le m_T\}\subset\interior U_1$.

\emph{One step.} The $k_i$ are polynomials in $(x,h)$, so $\rk_h(x)=x+hf(x)+R_1(x,h)$ with $|R_1|\le Ch^2$ on $U''$ for
$h\le1$. Since $V$ is smooth on a compact neighbourhood of $U''$ in $B(\att)$,
$V(\rk_hx)=V(x)+h\nabla V(x)\cdot f(x)+R$ with $|R|\le Ch^2$. Let $0<\eta<c_U$. On the compact set
$\{c_U-\eta\le V\le c_U\}$, which is disjoint from $\att$, $\nabla V\cdot f\le-m_\eta<0$, so
$V(\rk_hx)\le V(x)-hm_\eta+Ch^2<V(x)\le c_U$ for $h<m_\eta/C$. On $\{V\le c_U-\eta\}$,
$V(\rk_hx)\le c_U-\eta+C'h<c_U$ for $h<\eta/C'$. So $\rk_h(U)\subset\{V<c_U\}\subset\interior U$ for $h$ small,
independently of $T$; likewise for $U''$.

\emph{Time $T$.} The flow keeps $U''$ for $t\in[0,T]$ and $f$ is smooth, so the global error bound for a one-step method
of order four on a compact set \cite[Section~II.3]{hairer} gives $C_T,h_T>0$ with $|\rk_h^nx-\flow^{nh}x|\le C_Th^4$
for $x\in U''$, $nh\le T$ and $h<h_T$. With $n=\lfloor T/h\rfloor$, $|\flow^{nh}x-\flow^Tx|\le h\max_{U''}|f|$. Hence
$\rk_h^{\lfloor T/h\rfloor}\to\flow^T$ uniformly on $U''$. Since $\flow^T(U)$ is a compact subset of $\interior U_1$ and
$\flow^T(U'')$ is a compact subset of $\interior U''$, (c) follows.
\end{proof}

\noindent From now on $U''$, $U$ and $V$ are fixed, $F_0:=\flow^T$ and $F_h:=\rk_h^{\lfloor T/h\rfloor}$. ``For $h$ small''
means for $0<h<h_0(T)$ with some $h_0(T)>0$. $C^k(U)$-norms of maps defined on $\RR^3$ are suprema over $U$ of the
derivatives of order at most $k$.

\begin{proposition}[Approximation]\label{I:S2}
For each fixed $T>0$, $F_h\to F_0$ in $C^3(U'')$, hence in $C^3(U)$, as $h\to0$.
\end{proposition}

\begin{proof}
The derivative of an explicit Runge--Kutta step with respect to its initial point is the same step applied to the
variational system $\dot x=f(x)$, $\dot Y=Df(x)Y$: differentiating the formulas for $k_1,\dots,k_4$ gives, term by term,
the stages of the step for that system. Iterating, the $3$-jet of $\rk_h$ at $x$ is the Runge--Kutta step of the
$3$-jet prolongation of $f$, which is again a polynomial field. The $3$-jets of $\flow^t$ on $U''$ for $t\in[0,T]$ form
a compact set. The global error bound for a method of order four \cite[Section~II.3]{hairer}, applied to the prolonged
system, gives $\|\rk_h^n-\flow^{nh}\|_{C^3(U'')}\le C_Th^4$ for $nh\le T$ and $h$ small. With $n=\lfloor T/h\rfloor$ we
have $T-h<nh\le T$, and $t\mapsto\flow^t$ is continuous, indeed Lipschitz, into $C^3(U'')$, so
$\|\flow^{nh}-\flow^T\|_{C^3(U'')}\le C_T'h$. Hence $\|F_h-F_0\|_{C^3(U'')}=O(h)$.
\end{proof}

\begin{proposition}[Bunching]\label{I:S3}
There are $\alpha\in(0,1)$ and $T_0$ such that for $T\ge T_0$, at every point of $U''$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\|D\flow^T|\Es\|\cdot\|D\flow^T\|^{1+\alpha}\cdot\|(D\flow^T_Q)^{-1}\|\le 1/10$;
\item $\|D\flow^T\|\ge1$, and hence $\kappa_T:=\|D\flow^T|\Es\|\cdot\|(D\flow^T_Q)^{-1}\|\le1/10$;
\item $c^{-1}\tilde\lambda^T\le1/400$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put
$a(x,t):=\log\|D\flow^t|\Es_x\|+(1+\alpha)\log\|D\flow^t(x)\|+\log\|(D\flow^t_Q(x))^{-1}\|$. The first term is additive
in $t$ along orbits ($\Es$ is a line), the other two are subadditive; all are continuous on $U''\times[0,\infty)$,
because $\Es$ is continuous on $U_0$. So $a$ is a continuous subadditive cocycle over $\flow^1$ on the compact
forward invariant set $U''$. Every $\flow^1$-invariant probability $\nu$ on $U''$ is carried by
$\bigcap_n\flow^n(U'')=\att$, since $\nu(\flow^n(U''))=\nu(\flow^{-n}\flow^n(U''))\ge\nu(U'')=1$.

Let $\nu$ be $\flow^1$-ergodic. If $\nu(\{0\})=0$, Lemma~\ref{I:quotient}(c) with $\tau=1$ gives the exponents
$\chi_{ss}<0$ on $\Es$ and $0<\chi_1:=\Lambda_\nu$ on $Q$. The sum of all exponents is
$\int\log\det D\flow^1\,d\nu=-41/3$, so $\chi_{ss}=-41/3-\chi_1$. The growth rate of $a$ is
$\chi_{ss}+(1+\alpha)\chi_1-0=-41/3+\alpha\chi_1\le-41/3+\alpha\Lambda_1$, with
$\Lambda_1:=\max_{U''}\log\|D\flow^1\|$. If $\nu=\delta_0$, Lemma~\ref{I:quotient}(d) gives the rate
$\lambda_{ss}+(1+\alpha)\lambda_u-\lambda_s=-11+8/3+\alpha\lambda_u=-25/3+\alpha\lambda_u$, which is negative if and only
if $\alpha<25/(3\lambda_u)\approx0.7046$. Choose $\alpha\in(0,\min(25/(3\lambda_u),41/(3\Lambda_1)))$. Then every
ergodic measure gives a negative rate, and the subadditive sup lemma \cite{schreiber,sturmanstark} gives $c_1>0$ and
$N$ with $\sup_{U''}a(\cdot,n)\le-c_1n$ for $n\ge N$. For real $T=n+r$, $r\in[0,1)$,
$a(x,T)\le a(x,n)+\max_{U''\times[0,1]}a\le-c_1n+C$. So $a(\cdot,T)\le\log(1/10)$ on $U''$ for $T$ large, which is (a).

For (b), by \eqref{eq:I:detsplit}, $\log|\det D\flow^T_Q|=-41T/3-\log\|D\flow^T|\Es\|$ is a continuous additive cocycle.
Its rate is $\Lambda_\nu>0$ for ergodic $\nu\ne\delta_0$ (Lemma~\ref{I:quotient}(c)) and $\lambda_u+\lambda_s>0$ at
$\delta_0$. The sup lemma applied to its negative gives $|\det D\flow^T_Q|\ge1$ on $U''$ for $T$ large, and then
$\|D\flow^T\|\ge\|D\flow^T_Q\|\ge|\det D\flow^T_Q|^{1/2}\ge1$. So $\kappa_T\le\kappa_T\|D\flow^T\|^{1+\alpha}\le1/10$.
(c) holds for $T$ large. Enlarge $T_0$ accordingly.
\end{proof}

\noindent Part (b) is not contained in (a) pointwise; it is used in the proof of Proposition~\ref{I:S4}.

\subsection{The stable line field of $F$}

Fix $T\ge T_0$. In this subsection $F$ is $F_0$ or $F_h$ with $h$ small. Since $F_h\to F_0$ in $C^1(U'')$ and $DF_0$
is invertible, $DF(x)$ is invertible for $x\in U''$, and $F(U'')\subset U''$ (Proposition~\ref{I:S1}).

\begin{proposition}[Foliation]\label{I:S4}
Let $T\ge T_0$ and $F=F_0$ or $F=F_h$ with $h$ small.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a line field $\Es_F$ on $U''$ with $DF(x)\Es_F(x)=\Es_F(Fx)$, whose $C^{1+\alpha}$ norm is bounded
  uniformly in $h$, with $\|DF|\Es_F(x)\|\le2\|D\flow^T|\Es_x\|$, with $\Es_{F_0}=\Es$, and with $\Es_{F_h}\to\Es$ in
  $C^1(U'')$ as $h\to0$.
\item \emph{Plaques.} For $x\in U$ and $0<r\le r_0$ (a fixed $r_0>0$ depending only on $\Es$, $U$ and $U''$), let $W^s_{F,r}(x)$ be the arc of the integral
  curve of $\Es_F$ through $x$ consisting of the points at arc length at most $r/2$ from $x$; it lies in $U''$. Then
  $F\,W^s_{F,r}(x)\subset W^s_{F,r}(Fx)$, and lengths along plaques are contracted by $F$ by the factor
  $\lambda_F:=\sup_{U''}\|DF|\Es_F\|\le2c^{-1}\tilde\lambda^T<1$.
\item \emph{Holonomies.} Local holonomies along the integral curves of $\Es_F$ between $C^{1+\alpha}$ (for instance
  smooth) transversals are $C^{1+\alpha}$, uniformly in $h$, and converge in $C^1$ as $h\to0$.
\item \emph{The flow's plaques.} $F_0$-plaques are pieces of strong stable leaves of the flow.
\end{enumerate}
\end{proposition}

The relation ``$y\in W^s_{F,r}(x)$'' is symmetric in $x$ and $y$. We write $\pd(x,y)$ for the arc length between two points
of one integral curve of $\Es_F$ and call it the plaque distance.

\begin{proof}
\emph{The graph transform.} A line field on $U''$ is a map $\sigma\colon U''\to\RR P^2$. Give $\RR P^2$ its standard
metric and finitely many fixed smooth charts. Put $\Xi_F(x,\ell):=DF(x)^{-1}\ell$ and
$(\Gamma_F\sigma)(x):=\Xi_F(x,\sigma(Fx))$; this uses only $F(U'')\subset U''$. The $DF$-invariant line fields are the
fixed points of $\Gamma_F$. Let $e$ be a unit vector of $\Es_{Fx}$ and $M:=DF(x)^{-1}$. The differential of
$\ell\mapsto M\ell$ at $\ell=\RR e$ sends a tangent vector, represented by $w\perp e$, to the vector represented by
$\pi_{(Me)^\perp}Mw/|Me|$. When $M\Es_{Fx}=\Es_x$ (which holds for $F=F_0$), $|Me|^{-1}=\|DF|\Es_x\|$ and
$\pi_{(\Es_x)^\perp}M|_{(\Es_{Fx})^\perp}$ is $(DF_Q(x))^{-1}$ in the quotient norms. So the differential has norm
\[
  \kappa(x):=\|DF|\Es_x\|\cdot\|(DF_Q(x))^{-1}\| ,
\]
and the Lipschitz constant of $\Xi_F(x,\cdot)$ on the ball of radius $r'$ about $\Es_{Fx}$ is
$\kappa(x)(1+O_T(r'))$.

\emph{$F=F_0$.} $\Es$ is $D\flow^T$-invariant (Theorem~\ref{imp:I1}(iii)), so it is a fixed point of $\Gamma_{F_0}$.
By Proposition~\ref{I:S3}(b), $\kappa\le1/10$, so $\Gamma_{F_0}$ is a contraction in the $C^0$ distance on a $C^0$-ball
about $\Es$. Let $\sigma_0$ be a smooth line field $C^0$-close to $\Es$ and $\sigma_n:=\Gamma_{F_0}^n\sigma_0$; then
$\sigma_n\to\Es$ uniformly. By the chain rule
\[
  D(\Gamma\sigma)(x)=\partial_x\Xi(x,\sigma(Fx))+\partial_\ell\Xi(x,\sigma(Fx))\,D\sigma(Fx)\,DF(x).
\]
Hence $\|D\sigma_{n+1}\|\le C+\kappa\|DF\|(1+o(1))\|D\sigma_n\|$, and $\kappa\|DF\|\le\kappa\|DF\|^{1+\alpha}\le1/10$
because $\|DF\|\ge1$ (Proposition~\ref{I:S3}(a),(b)). For the $\alpha$-H\"older seminorm of $D\sigma$, taken over pairs
at distance less than a fixed $r_*$, the same formula gives
$[D\sigma_{n+1}]_\alpha\le C'(\|\sigma_n\|_{C^1})+\kappa\|DF\|^{1+\alpha}(1+o(1))[D\sigma_n]_\alpha$. Pairs $x,y$ with
$|x-y|<r_*$ but $|Fx-Fy|\ge r_*$ are not controlled by the factor $\kappa\|DF\|^{1+\alpha}$; for them
$|D\sigma_n(Fx)-D\sigma_n(Fy)|\le2\|D\sigma_n\|_\infty r_*^{-\alpha}\|DF\|_\infty^\alpha|x-y|^\alpha$, so they contribute at
most a bounded multiple of $2\|D\sigma_n\|_\infty r_*^{-\alpha}\|DF\|_\infty^\alpha$ to the seminorm, and are included in
$C'$. The lower-order terms need $D^2F$ bounded and $\alpha$-H\"older and $DF$ $\alpha$-H\"older on $U''$ at scales below
$r_*$, uniformly in $F$; this holds by the path property of $U''$ (proof of Proposition~\ref{I:S1}), with $r_*\le r''$,
since $\|F\|_{C^3(U'')}$ is bounded uniformly in $F$ and $F(U'')\subset U''$. So $\|\sigma_n\|_{C^{1+\alpha}}$ is
bounded, and by Arzel\`a--Ascoli $\Es\in C^{1+\alpha}(U'')$.

\emph{$F=F_h$.} $\|\Gamma_{F_h}\Es-\Es\|_{C^0}\to0$, since $F_h\to F_0$ in $C^1$ and $\Es$ is Lipschitz. For $h$ small,
$\Gamma_{F_h}$ is a contraction with constant at most $1/5$ on a $C^0$-ball about $\Es$ (its fibre Lipschitz constant
is close to that of $\Gamma_{F_0}$), so it has a unique fixed point $\Es_{F_h}$ there, and $\Es_{F_h}\to\Es$ in $C^0$.
The chain-rule estimates hold for $F_h$ with constants close to those for $F_0$, since $F_h\to F_0$ in $C^3$
(Proposition~\ref{I:S2}) and the iterates stay $C^0$-close to $\Es$; this gives a $C^{1+\alpha}$ bound uniform in $h$.
A uniform $C^{1+\alpha}$ bound with $C^0$ convergence gives $C^1$ convergence (Arzel\`a--Ascoli and uniqueness of the
limit). Finally $\|DF_h|\Es_{F_h}(x)\|\to\|D\flow^T|\Es_x\|$ uniformly, and the latter has a positive minimum on $U''$,
so $\|DF_h|\Es_{F_h}(x)\|\le2\|D\flow^T|\Es_x\|$ for $h$ small. Invariance is the fixed-point equation.

\emph{Plaques.} $\Es_F$ is $C^1$, hence locally Lipschitz: integral curves exist and are unique. Fix
$r_0\le\dist(U,\partial U'')$ with $r_0(2\|\Es\|_{C^1(U'')}+1)<\pi$; it depends only on $\Es$, $U$ and $U''$, not on
$T$. For $h$ small $\|\Es_{F_h}\|_{C^1(U'')}\le2\|\Es\|_{C^1(U'')}+1$ by (a). An integral curve $\gamma$, parametrised by
arc length, satisfies $\gamma'=X(\gamma)$ for a local unit field $X$ spanning $\Es_F$, so its curvature is at most
$\|\Es_F\|_{C^1(U'')}$, and an integral arc of length at most $r_0$ has total curvature less than $\pi$. Such an arc is
embedded: if $\gamma(a)=\gamma(b)$ with $a<b$, the tangent curve $\gamma'|_{[a,b]}$ on the unit sphere has length less
than $\pi$, so all its points lie within spherical distance less than $\pi/2$ of its midpoint $e$, and
$0=\langle\gamma(b)-\gamma(a),e\rangle=\int_a^b\langle\gamma',e\rangle>0$, a contradiction. An arc of length at most
$r_0/2$ that starts in $U$ lies in $U''$. By invariance $F$ maps an
integral arc to a $C^1$ curve tangent to $\Es_F$, hence into the integral curve through the image point, and lengths
are multiplied by at most $\lambda_F\le2\|D\flow^T|\Es\|\le2c^{-1}\tilde\lambda^T<1$ (Proposition~\ref{I:S3}(c)). So
$F\,W^s_{F,r}(x)\subset W^s_{F,r}(Fx)$.

\emph{Holonomies.} On a contractible open set a unit vector field $X$ spanning $\Es_F$ exists; it is $C^{1+\alpha}$, so
its flow $X_t$ is $C^{1+\alpha}$ in space (variational equation with $C^\alpha$ coefficients), uniformly in $h$, and
converges in $C^1$ as $h\to0$ (Gronwall). The holonomy from a transversal $\tau_1$ to a transversal $\tau_2$ is
$p\mapsto X_{t(p)}(p)$ with $X_{t(p)}(p)\in\tau_2$. If $\tau_2=\{g=0\}$ with $g\in C^{1+\alpha}$ and $dg(X)\ne0$, the
implicit function theorem gives $t\in C^{1+\alpha}$ near the base point, with bounds uniform in $h$ and $C^1$
convergence as $h\to0$; hence the holonomy, restricted to the $C^{1+\alpha}$ curve or surface $\tau_1$, is $C^{1+\alpha}$
uniformly in $h$ and converges in $C^1$. (For a transversal that is only $C^1$ the conclusion fails: for the vertical
foliation of a box and the graph of a $C^1$ function that is not $C^{1+\alpha}$, the holonomy from a horizontal line is
not $C^{1+\alpha}$.)

\emph{The flow's plaques.} By Theorem~\ref{imp:AMW} the leaves $W^s_x$, $x\in U_0$, are $C^1$ curves tangent to $\Es$.
A $C^1$ curve tangent to a Lipschitz line field is an integral curve, by uniqueness. So $F_0$-plaques, which lie in
$U''\subset U_0$, are pieces of these leaves.
\end{proof}

\noindent Consequently a set saturated by strong stable leaves of the flow is saturated by $F_0$-plaques. We also record:
if $y\in W^s_{F,r}(x)$ with $x,y\in U$, then $F^ky\in W^s_{F,r}(F^kx)$ and $\pd(F^kx,F^ky)\le\lambda_F^k\pd(x,y)$ for
$k\ge0$, so $|F^kx-F^ky|\to0$ uniformly.

\subsection{Discs, partition of unity, the time $T$, the chain}

All discs below are flat: $D$ is a closed round disc in an affine plane of $\RR^3$, with the planar coordinates and
area $dA$ of that plane. $\mathrm{Lip}(\theta):=\max_j\mathrm{Lip}\,\theta_j$.

\begin{proposition}[Discs and chain]\label{I:S5}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Choices depending on the flow alone.} There are finitely many flat closed discs $D_j\subset\interior U$
  ($1\le j\le J$) transverse to $\Es$, concentric smaller closed discs $D_j'\subset\interior D_j$, a number $\varepsilon>0$,
  smooth functions $\theta_j\ge0$ on $\RR^3$ and a number $d_*>0$ with the following properties. $\sum_j\theta_j=1$ on
  a neighbourhood $U_2\subset\interior U$ of $\flow^1(U)$. For $F=F_0$, and for $F=F_h$ with $h$ small, the map
  \[
    \Psi_j^F\colon D_j\times[-2\varepsilon,2\varepsilon]\to\RR^3,
  \]
  sending $(p,t)$ to the point at signed arc length $t$ from $p$ on the integral curve of $\Es_F$, is a $C^{1+\alpha}$ embedding with invertible derivative and image $B_j^F:=\bigcup_{p\in D_j}W^s_{F,4\varepsilon}(p)$
  contained in $\interior U$. Its inverse defines the plaque projection $h_j=h_j^F:=\mathrm{pr}_1\circ(\Psi_j^F)^{-1}$ of
  $B_j^F$ onto $D_j$, a $C^{1+\alpha}$ submersion on the interior of $B_j^F$ with $\ker Dh_j(y)=\Es_F(y)$. Finally
  $\supp\theta_j\subset\Psi_j^{F_0}(K_j)$ for a compact $K_j\subset\interior D_j'\times(-\varepsilon/2,\varepsilon/2)$,
  and $h_j^{F_0}(\supp\theta_j)$ lies at distance at least $2d_*$ from $\partial D_j'$.
\item \emph{Convergence of the boxes.} $\Psi_j^{F_h}\to\Psi_j^{F_0}$ in $C^1$ as $h\to0$. For every compact
  $K\subset\Psi_j^{F_0}(\interior D_j\times(-2\varepsilon,2\varepsilon))$ we have $K\subset B_j^{F_h}$ for $h$ small,
  and $(\Psi_j^{F_h})^{-1}\to(\Psi_j^{F_0})^{-1}$, hence $h_j^{F_h}\to h_j^{F_0}$, in $C^1(K)$.
\item \emph{The time $T$, chosen last.} There is $T_1$ such that every $T\ge T_1$ outside a countable set has the
  following properties: $T\ge\max(T_0,2)$; the plaque contraction $\lambda:=\lambda_F$ satisfies $\lambda\le1/100$ and
  $2\varepsilon\lambda\,\mathrm{Lip}(\theta)\le1/(4J)$, for $F_0$ and for $F_h$ with $h$ small; and $\flow^T$ is
  $\mu$-ergodic.
\item \emph{For such $T$ and $h$ small}, with $F=F_0$ or $F=F_h$:
  \begin{enumerate}[label=\textup{(\alph*)}]
  \item $F(U)\subset U_2$; every $y\in\supp\theta_j$ lies in $B_j^F$ with $\pd(y,h_j(y))<\varepsilon$, and
    $h_j(\supp\theta_j)\subset D_j'$, at distance at least $d_*$ from $\partial D_j'$.
  \item Put $\rho_1:=\frac13\min_i\dist(D_i',\partial D_i)$ and, with $\Dp:=\bigsqcup_iD_i'$,
    \[
      \dom_j:=\{p\in\Dp:\ Fp\in\supp\theta_j\},\qquad
      \dom_j^+:=\{p\in{\textstyle\bigsqcup_i}D_i:\ \dist(p,D_i')\le\rho_1,\ Fp\in\supp\theta_j\}.
    \]
    The map $G_j:=h_j\circ F$ is defined and $C^{1+\alpha}$ on the $r_2$-neighbourhood of $\dom_j^+$ in $\bigsqcup_iD_i$, for
    a fixed $r_2\in(0,\rho_1]$, with $DG_j$ invertible, $\|DG_j\|,\|DG_j^{-1}\|\le K_0$ and $[DG_j]_\alpha\le H_0$ there.
  \item There is $\delta_0>0$ such that $G_j$ is injective on the ball of radius $\delta_0$ about each point of $\dom_j^+$.
  \item There is $M$ such that every point of $\Dp$ has at most $M$ preimages under the maps $G_j|_{\dom_j}$,
    $1\le j\le J$, taken together.
  \end{enumerate}
  The constants $r_2$, $K_0$, $H_0$, $\delta_0$, $M$ are uniform for $h$ small.
\end{enumerate}
\end{proposition}

Here $\Dp$ is the disjoint union: a point of $\Dp$ carries its disc label, and similarly for $\cD:=\bigsqcup_jD_j$.
$G_j$ takes values in $D_j$, and on $\dom_j^+$ in $D_j'$.

\begin{proof}
(i) Let $K\subset\interior U$ be a compact neighbourhood of $\flow^1(U)$ ($\flow^1(U)\subset\interior U$ by
Proposition~\ref{I:S1}). By uniform continuity of $\Es$ on $U''$ and of the line fields $\Es_{F_h}$, which converge to
$\Es$ uniformly (Proposition~\ref{I:S4}), there are $\varrho>0$ and $\varepsilon\in(0,\min(\varrho/16,r_0/4))$ such that for every
$p\in K$, with $n_p$ a unit vector of $\Es(p)$: the ball $B(p,2\varrho)$ lies in $\interior U$, and on it the lines
$\Es_F$ make an angle less than $\pi/8$ with $\Es(p)$, for $F=F_0$ and for $F=F_h$ with $h$ small. Let $D_p$ be the flat
closed disc of radius $\varrho$ centred at $p$ orthogonal to $\Es(p)$, and $D_p''\subset D_p'\subset D_p$ the concentric
discs of radii $\varrho/4$ and $\varrho/2$. On $B(p,2\varrho)$ a unit field $X$ spanning $\Es_F$ with
$\langle X,n_p\rangle>0$ exists, and along an integral curve the coordinate $\langle\cdot-p,n_p\rangle$ is strictly
monotone. Hence an integral arc of length at most $4\varepsilon$ meets the plane of $D_p$ at most once, and
$\Psi_p^F(d,t):=X_t(d)$ is injective on $D_p\times[-2\varepsilon,2\varepsilon]$, with image in $B(p,2\varrho)$. It is
$C^{1+\alpha}$, as the flow of a $C^{1+\alpha}$ field. Its derivative at $(d,t)$ is
$[DX_t(d)|_{T_dD_p},\,X(X_td)]$; since $DX_t(d)$ maps $\Es_F(d)$ onto $\Es_F(X_td)=\RR X(X_td)$ and $T_dD_p$ is
transverse to $\Es_F(d)$, it is invertible. So $\Psi_p^F$ is an embedding with invertible derivative, and
$h_p^F:=\mathrm{pr}_1\circ(\Psi_p^F)^{-1}$ is a $C^{1+\alpha}$ submersion on the interior of its image whose kernel is
$DX_t\,\RR\partial_t=\Es_F$. The open sets
$W_p:=\Psi_p^{F_0}(\interior D_p''\times(-\varepsilon/2,\varepsilon/2))$, $p\in K$, cover $K$; choose a finite subcover
$W_1,\dots,W_J$, with discs $D_j:=D_{p_j}$, $D_j':=D_{p_j}'$, and a smooth partition of unity $(\theta_j)$ on a
neighbourhood $U_2\subset\interior K$ of $\flow^1(U)$ with $\supp\theta_j$ a compact subset of $W_j$. Then
$\supp\theta_j=\Psi_j^{F_0}(K_j)$ with $K_j$ compact in $\interior D_j''\times(-\varepsilon/2,\varepsilon/2)$, and
$2d_*:=\min_j\dist(D_j'',\partial D_j')>0$. None of these choices depends on $T$ or $h$.

(ii) The unit fields $X^h$ spanning $\Es_{F_h}$, oriented by $\langle X^h,X^0\rangle>0$, converge to $X^0$ in $C^1$
(Proposition~\ref{I:S4}(a)), so their flows converge in $C^1$ on compact time intervals (Gronwall for the
variational equation), and $\Psi_j^{F_h}\to\Psi_j^{F_0}$ in $C^1$. Let $K$ be compact in the interior of the image,
$K':=(\Psi_j^{F_0})^{-1}(K)$, and let $\Psi_h:=\Psi_j^{F_h}$. The derivatives $D\Psi_h$ have inverses bounded by some
$L$ and a common modulus of continuity on $D_j\times[-2\varepsilon,2\varepsilon]$, so there is $r>0$ such that each
$\Psi_h$ maps $B(a,r)$ injectively onto a set containing $B(\Psi_ha,r/L)$, for every $a\in K'$ (quantitative inverse
function theorem). Since $\sup|\Psi_h-\Psi_0|\to0$, for $h$ small every $y\in K$ lies in $\Psi_h(B(\Psi_0^{-1}y,r))$, so
$K\subset B_j^{F_h}$. Moreover $|\Psi_0(\Psi_h^{-1}y)-y|=|(\Psi_0-\Psi_h)(\Psi_h^{-1}y)|\to0$ uniformly on $K$, and
$\Psi_0^{-1}$ is uniformly continuous, so $\Psi_h^{-1}\to\Psi_0^{-1}$ uniformly on $K$; then
$D(\Psi_h^{-1})=(D\Psi_h\circ\Psi_h^{-1})^{-1}\to D(\Psi_0^{-1})$ uniformly on $K$.

(iii) With $\varepsilon$, $J$ and $\mathrm{Lip}(\theta)$ fixed, $\lambda_{F_0}\le c^{-1}\tilde\lambda^T$
(Theorem~\ref{imp:I1}(iii)) and $\lambda_{F_h}\le2c^{-1}\tilde\lambda^T$ (Proposition~\ref{I:S4}(a)), so the two
inequalities hold for $T\ge T_1$, for some $T_1\ge\max(T_0,2)$. It remains to show that $\flow^T$ is $\mu$-ergodic for
all $T>0$ outside a countable set. The flow is $\mu$-ergodic (Theorem~\ref{imp:I2}). The Koopman group
$U_tu:=u\circ\flow^t$ on $L^2(\mu)$ is a strongly continuous unitary group (continuity holds for continuous $u$ by
dominated convergence, and these are dense). Suppose $u\in L^2(\mu)$, $\int u\,d\mu=0$, $u\ne0$, and $U_Tu=u$. By the
spectral theorem the spectral measure $\sigma_u$ of $u$ is carried by $\{\omega:e^{i\omega T}=1\}=(2\pi/T)\ZZ$, and
$\sigma_u(\{0\})$ is the squared norm of the projection of $u$ onto the $U$-invariant vectors, which are the constants;
so $\sigma_u(\{0\})=0$, and $\sigma_u(\{\omega\})>0$ for some $\omega=2\pi k/T$, $k\ne0$. Then the spectral projection
of $u$ at $\omega$ is an eigenvector: $\omega$ is an eigenvalue of the group. Eigenvectors of distinct eigenvalues are
orthogonal and $L^2(\mu)$ is separable, so the set $\Omega$ of eigenvalues is countable, and
$T\in\{2\pi k/\omega:\ k\in\ZZ\setminus\{0\},\ \omega\in\Omega\setminus\{0\}\}$, a countable set.

(iv)(a) $F_0(U)=\flow^1(\flow^{T-1}U)\subset\flow^1(U)\subset U_2$, as $T\ge2$ and $\flow^t(U)\subset U$; since
$F_h\to F_0$ uniformly on $U$ and $U_2$ is open, $F_h(U)\subset U_2$ for $h$ small. For $F_0$ the rest is (i). For $F_h$:
by (ii) applied to a compact neighbourhood of $\supp\theta_j$ inside $\Psi_j^{F_0}(\interior D_j''\times(-\varepsilon/2,
\varepsilon/2))$, for $h$ small $\supp\theta_j\subset B_j^{F_h}$ and $(\Psi_j^{F_h})^{-1}(\supp\theta_j)$ lies within any
prescribed distance of $K_j$; so $\pd(y,h_j(y))<\varepsilon$ and $h_j(y)$ lies at distance at least $d_*$ from
$\partial D_j'$.

(b) Let $K_j'$ be a compact neighbourhood of $\supp\theta_j$ and $K_j''$ a compact neighbourhood of $K_j'$, both inside
$\Psi_j^{F_0}(\interior D_j\times(-\varepsilon,\varepsilon))$. By (ii) applied to $K_j''$, for $h$ small
$K_j''\subset B_j^F$, so $K_j'\subset\interior B_j^F$; and $D\Psi_j^F$, $(D\Psi_j^F)^{-1}$ are bounded on
$(\Psi_j^F)^{-1}(K_j'')$ uniformly in $h$, with $D\Psi_j^F$ $\alpha$-H\"older uniformly in $h$, since $\Psi_j^F$ is the
flow of a unit field spanning $\Es_F$, whose $C^{1+\alpha}$ norm is bounded uniformly in $h$ (Proposition~\ref{I:S4}(a)
and the proof of (c)). Hence $Dh_j=\mathrm{pr}_1\circ(D\Psi_j^F\circ(\Psi_j^F)^{-1})^{-1}$ is bounded on $K_j'$ and
$\alpha$-H\"older there at scales below a fixed radius, uniformly in $h$. Moreover, for $y\in K_j'$ and $w\in T_y\RR^3$,
writing $w=D\Psi_j^F(v,\tau)$ we have $v=Dh_j(y)w$ and $w-\tau X=D\Psi_j^F(v,0)$ with $X\in\Es_F(y)$, so
$|Dh_j(y)w|\ge\dist(w,\Es_F(y))/\|D\Psi_j^F\|_\infty$. Choose $r_2\in(0,\rho_1]$ with $r_2\Lip(F)<\dist(\supp\theta_j,
\RR^3\setminus K_j')$ for all $j$ and all $F$ considered (the Lipschitz constants of $F$ on $U$ are bounded uniformly
in $h$). For $p\in\dom_j^+$, $Fp\in\supp\theta_j$, so $F$ maps the $r_2$-neighbourhood of $p$ in its disc $D_i$ into
$K_j'$, where $G_j=h_j\circ F$ is defined and $C^{1+\alpha}$. Let $p'$ be in that neighbourhood and $v\in T_{p'}D_i$ a
unit vector. For $u\in\Es_F(Fp')$, $DF(p')^{-1}u\in\Es_F(p')$ by invariance, so
$|DF(p')v-u|\ge|v-DF(p')^{-1}u|/\|DF(p')^{-1}\|$, and $\Es_F(p')$ makes an angle less than $\pi/8$ with the normal of
$D_i$ (proof of (i)), so
\[
  \dist(DF(p')v,\Es_F(Fp'))\ge\dist(v,\Es_F(p'))/\|DF(p')^{-1}\|\ge\sin(3\pi/8)/\|DF(p')^{-1}\| .
\]
Hence $DG_j(p')$ is invertible, and, with sup norms over $U$ and $K_j'$,
\begin{gather*}
  \|DG_j\|\le\|Dh_j\|_\infty\|DF\|_\infty,\qquad
  \|DG_j^{-1}\|\le\frac{\|D\Psi_j^F\|_\infty\|DF^{-1}\|_\infty}{\sin(3\pi/8)},\\
  [DG_j]_\alpha\le[Dh_j]_\alpha\Lip(F)^\alpha\|DF\|_\infty+\|Dh_j\|_\infty[DF]_\alpha .
\end{gather*}
All right sides are bounded uniformly in $h$, by the bounds above and the $C^3$ convergence of $F_h$
(Proposition~\ref{I:S2}). Let $K_0$ and $H_0$ be the resulting bounds.

(c) Choose $\delta_0\le r_2$ such that $2\delta_0$ and $2\delta_0\Lip(F)$ are below the radius at which the H\"older
seminorms above are taken, and with $H_0(2\delta_0)^\alpha K_0<1$. For $x,y$ in the ball $B$ of radius $\delta_0$ about
$p\in\dom_j^+$ (convex, in the plane of the disc), $G_jx-G_jy=DG_j(p)(x-y)+E$ with $|E|\le H_0(2\delta_0)^\alpha|x-y|$,
and $|DG_j(p)(x-y)|\ge|x-y|/K_0$. So $|G_jx-G_jy|\ge(K_0^{-1}-H_0(2\delta_0)^\alpha)|x-y|$, and $G_j$ is injective on
$B$.

(d) Two preimages of one point under $G_j|_{\dom_j}$ in one disc $D_i'$ are at distance at least $\delta_0$, by (c).
So there are at most $N(\delta_0)$ of them, the maximal cardinality of a $\delta_0$-separated set in a disc $D_i'$. A
point of $D_j'$ is a value of $G_j$ only, so $M:=J\,N(\delta_0)$ works.
\end{proof}

From now on $T$ is fixed as in Proposition~\ref{I:S5}(iii), and so are the discs, $\theta_j$, $\varepsilon$, $d_*$,
$\lambda$, $\delta_0$ and $M$. We write $h_j^0:=h_j^{F_0}$, $G_j^0:=h_j^0\circ F_0$, and similarly with the index $h$.

\subsection{The chain and shadowing}

A \emph{state} is a pair $\st=(j,p)$ with $p\in D_j'$, that is, a point of $\Dp$. From $\st=(i,p)$ the chain moves to
$(j,G_j(p))$ with probability $\theta_j(Fp)$; by Proposition~\ref{I:S5}(iv)(a) these numbers sum to $1$. A \emph{path of
the chain} is a sequence $(p_k)$ (finite, one-sided or bi-infinite) with $p_k\in\dom_{j_{k+1}}$ and
$p_{k+1}=G_{j_{k+1}}(p_k)$, where $j_k$ is the disc of $p_k$. It is \emph{admissible} if moreover
$\theta_{j_{k+1}}(Fp_k)>0$ for all $k$. An admissible $n$-path is an admissible path $p_0\to p_1\to\dots\to p_n$.

\begin{proposition}[Shadowing]\label{I:S6}
Let $F=F_0$ or $F=F_h$ with $h$ small.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $x_0\in U$, let $p_0$ lie on the plaque of $x_0$ with $\pd(p_0,x_0)\le2\varepsilon$, and $x_k:=F^kx_0$. Then for
  every path $(p_k)_{k\ge0}$ of the chain started at $p_0$, $p_k$ and $x_k$ lie on one integral curve of $\Es_F$ with
  $\pd(p_k,x_k)\le2\varepsilon$, for all $k$.
\item Let $(p_k)_{k\in\ZZ}$ be a bi-infinite path. Then $x_k:=\lim_nF^n(p_{k-n})$ exists and lies in
  $\bigcap_nF^n(U)$, $Fx_k=x_{k+1}$, $p_k$ and $x_k$ lie on one integral curve with $\pd(p_k,x_k)\le2\varepsilon$, so
  $x_k\in B_{j_k}$ and $p_k=h_{j_k}(x_k)$, and $x_k$ is a Borel function of $(p_l,j_l)_{l<k}$.
\end{enumerate}
\end{proposition}

\begin{proof}
We use: ($\alpha$) for $y\in\supp\theta_j$, $\pd(y,h_j(y))<\varepsilon$ (Proposition~\ref{I:S5}(iv)(a)); ($\beta$) if
$u,v$ lie on one integral curve with $\pd(u,v)\le r_0$, then $Fu,Fv$ lie on one integral curve with
$\pd(Fu,Fv)\le\lambda\,\pd(u,v)$ (Proposition~\ref{I:S4}(b)); ($\gamma$) $\lambda\le1/100$.

(a) Induction on $k$; $k=0$ is the hypothesis. If $\pd(p_k,x_k)\le2\varepsilon$ on one curve, then $Fp_k,x_{k+1}$ are
on one curve with $\pd\le2\varepsilon\lambda$, and $p_{k+1}=h_{j_{k+1}}(Fp_k)$ is on the curve of $Fp_k$ with
$\pd<\varepsilon$, by ($\alpha$), since $Fp_k\in\supp\theta_{j_{k+1}}$. So $\pd(p_{k+1},x_{k+1})\le\varepsilon+
2\varepsilon\lambda\le2\varepsilon$. The points $x_k$ stay in $U$ since $F(U)\subset U$.

(b) Put $y_n:=F^n(p_{k-n})$, $n\ge0$. By ($\alpha$), $Fp_{k-n-1}$ and $p_{k-n}$ lie on one curve with $\pd<\varepsilon$;
applying $F^n$ and ($\beta$), $\pd(y_{n+1},y_n)\le\lambda^n\varepsilon$ on one curve. So $(y_n)$ is Cauchy along a single
integral curve through $p_k$, the limit $x_k$ exists, and $\pd(p_k,x_k)\le\varepsilon/(1-\lambda)\le2\varepsilon$. For
$m\ge n$, $y_m\in F^m(U)\subset F^n(U)$, which is compact, so $x_k\in\bigcap_nF^n(U)$. By continuity
$Fx_k=\lim_nF^{n+1}(p_{(k+1)-(n+1)})=x_{k+1}$. As $p_k\in D_{j_k}'$ and $x_k$ is on the plaque of $p_k$ within
$2\varepsilon$, $x_k\in B_{j_k}$ and $h_{j_k}(x_k)=p_k$, since $\Psi_{j_k}$ is injective. Finally $x_k$ is the pointwise
limit of $F^n(p_{k-n})$, a continuous function of finitely many of the $(p_l)_{l<k}$; so it is Borel.
\end{proof}

For $F=F_0$, $\bigcap_nF_0^n(U)=\att$: $U\subset U_0$ is forward invariant and $\bigcap_{t\ge0}\flow^t(U_0)=\att$, while
$\att=\flow^{nT}(\att)\subset\flow^{nT}(U)$.

\subsection{The transfer operator, the transversality constant, the space $H^s$}

Let $F=F_0$ or $F=F_h$ with $h$ small. For a bounded Borel function $g$ on $\Dp$ put
\[
  P_Fg(p):=\sum_j\theta_j(Fp)\,g(G_j(p)),
\]
where the $j$-th term is $0$ when $\theta_j(Fp)=0$. For $u\in L^1(\Dp)$ and $q\in D_j'$ put
\[
  \cL_Fu(q):=\sum_{p\in\dom_j:\ G_j(p)=q}\frac{\theta_j(Fp)\,u(p)}{|\det DG_j(p)|},
\]
a sum of at most $M$ terms. We write $\cL_h:=\cL_{F_h}$ and $\cL_0:=\cL_{F_0}$.

\begin{lemma}\label{I:duality}
For $u\in L^1(\Dp)$ and bounded Borel $g$: $\cL_Fu\in L^1(\Dp)$ and $\int(\cL_Fu)\,g\,dA=\int u\,P_Fg\,dA$. Moreover
$P_F1=1$, $|P_Fg|\le\|g\|_\infty$, $\cL_F$ is positive, $\int\cL_Fu\,dA=\int u\,dA$, $|\cL_Fu|\le\cL_F|u|$ and
$\|\cL_Fu\|_{L^1}\le\|u\|_{L^1}$. Iterating,
\begin{equation}\label{eq:I:Ln}
  \cL_F^nu(q)=\sum_{p_0\to\dots\to p_n=q}\ w(p_0)\,\frac{u(p_0)}{|\det DG(p_0)|},\qquad
  w(p_0):=\prod_{k<n}\theta_{j_{k+1}}(Fp_k),
\end{equation}
the sum over the admissible $n$-paths ending at $q$, with $G$ the composed map along the path; and $P_F^kg(p)$ is the
expectation of $g(p_k)$ for the chain started at $p$.
\end{lemma}

\begin{proof}
On the relatively open set $\{p\in D_i':\theta_j(Fp)>0\}\subset\dom_j$ the map $G_j$ is a $C^1$ local diffeomorphism,
injective on balls of radius $\delta_0$ (Proposition~\ref{I:S5}(iv)). Cut this set into countably many disjoint Borel
pieces of diameter less than $\delta_0$; on each, $G_j$ is a $C^1$ diffeomorphism onto its image, and the change of
variables formula gives, for $u,g\ge0$,
$\int_{\text{piece}}\theta_j(Fp)u(p)g(G_jp)\,dA(p)=\int_{G_j(\text{piece})}g(q)\,\theta_j(Fp)u(p)|\det DG_j(p)|^{-1}dA(q)$,
$p$ the preimage of $q$ in the piece. Summing over pieces, $i$ and $j$ gives the duality for $u,g\ge0$ (Tonelli), and
for general $u$ and $g$ by splitting into positive and negative parts. Points $p\in\Dp$ lie in $U$, so
$Fp\in F(U)\subset U_2$ and $\sum_j\theta_j(Fp)=1$: this is $P_F1=1$, and $|P_Fg|\le\|g\|_\infty$ follows. Positivity
is clear; $g=1$ gives preservation of the integral; $|\cL_Fu|\le\cL_F|u|$ follows from positivity, and then
$\|\cL_Fu\|_{L^1}\le\int\cL_F|u|=\|u\|_{L^1}$. Formula \eqref{eq:I:Ln} follows by induction from the chain rule
$\det DG(p_0)=\prod_k\det DG_{j_{k+1}}(p_k)$, and the last claim is the definition of the chain.
\end{proof}

\begin{definition}[The transversality constant]
For $s>0$, $q\in\Dp$ and $\xi\in T_q^*\Dp\setminus\{0\}$ let
\[
  Z_n(q,\xi;F):=\sum_{p_0\to\dots\to p_n=q}\ \prod_{k<n}\theta_{j_{k+1}}(Fp_k)\cdot|\det DG(p_0)|^{-1}\cdot
  \Bigl(\frac{|\xi|}{|DG(p_0)^t\xi|}\Bigr)^{2s},
\]
the sum over the admissible $n$-paths ending at $q$ with $p_0\in\Dp$, $G$ the composed map along the path; and
$W_n(s;F):=\sup_{q,\xi}Z_n(q,\xi;F)$. There are at most $M^n$ paths and each term is bounded, so $W_n(s;F)<\infty$.
\end{definition}

\begin{definition}[The space $H^s$]
For a function $v$ on $\RR^2$ put $[v]^2:=\iint|v(x)-v(y)|^2|x-y|^{-2-2s}\,dx\,dy$ and
$\|v\|_{H^s}^2:=\|v\|_{L^2}^2+[v]^2$. A function $u$ on $\Dp$ is a tuple $(u_j)$, $u_j$ on $D_j'$; each $u_j$ is extended
by $0$ to the plane of $D_j$, and $[u]^2:=\sum_j[u_j]^2$, $\|u\|_{H^s}^2:=\sum_j\|u_j\|_{H^s}^2$.
\end{definition}

\begin{definition}[Plaque-saturated sets]
A set $Y\subset U$ is \emph{plaque-saturated} for $F$ if $x\in Y$, $y\in U$ and $y\in W^s_{F,4\varepsilon}(x)$ imply
$y\in Y$.
\end{definition}

\begin{lemma}\label{I:nullsat}
Let $F=F_0$ or $F=F_h$ with $h$ small, and let $Y\subset U$ be Borel, plaque-saturated for $F$, with $\Leb(Y)=0$. Then
$\Area(Y\cap D_j')=0$ for every $j$.
\end{lemma}

\begin{proof}
If $p\in Y\cap D_j'$ and $|t|<\varepsilon$, then $\Psi_j(p,t)\in W^s_{F,4\varepsilon}(p)$ and $\Psi_j(p,t)\in B_j\subset U$,
so $\Psi_j(p,t)\in Y$. Hence $\Psi_j^{-1}(Y\cap B_j)\supset(Y\cap D_j')\times(-\varepsilon,\varepsilon)$. Since $\Psi_j$
is a $C^1$ diffeomorphism of $\interior D_j\times(-2\varepsilon,2\varepsilon)$ onto an open set
(Proposition~\ref{I:S5}(i)), $\Psi_j^{-1}(Y\cap B_j)$ is null, and by Fubini $2\varepsilon\Area(Y\cap D_j')=0$.
\end{proof}

\subsection{Linear holonomy}

In this subsection $F=F_0$, so plaques are pieces of strong stable leaves of the flow and $\Es_{F_0}=\Es$. For $a,b$ on
one integral curve of $\Es$ with $\pd(a,b)\le4\varepsilon$, choose smooth discs $\tau_a\ni a$, $\tau_b\ni b$ transverse to
$\Es$, and let $\mathrm{hol}\colon\tau_a\to\tau_b$ be the plaque holonomy near $a$, which is $C^{1+\alpha}$
(Proposition~\ref{I:S4}(c)). Let $\iota_a\colon T_a\tau_a\to Q_a$ be the quotient map, an isomorphism by transversality.
Define
\[
  \Hol_{a\to b}:=\iota_b\circ D\,\mathrm{hol}(a)\circ\iota_a^{-1}\colon Q_a\to Q_b .
\]

\begin{lemma}\label{I:linhol}
$\Hol_{a\to b}$ does not depend on the transversals. It is bounded with bounded inverse, uniformly for
$\pd(a,b)\le4\varepsilon$, $\Hol_{b\to c}\Hol_{a\to b}=\Hol_{a\to c}$, and
\begin{equation}\label{eq:I:holcomm}
  DF_{0,Q}(b)\circ\Hol_{a\to b}=\Hol_{F_0a\to F_0b}\circ DF_{0,Q}(a).
\end{equation}
\end{lemma}

\begin{proof}
Let $X$ be a unit $C^{1+\alpha}$ field spanning $\Es$ near the arc from $a$ to $b$, and $b=X_{t_0}(a)$. Then
$\mathrm{hol}(y)=X_{t(y)}(y)$ with $t$ of class $C^1$ (Proposition~\ref{I:S4}(c)), so for $v\in T_a\tau_a$,
$D\,\mathrm{hol}(a)v=DX_{t_0}(a)v+dt(v)\,X(b)$. Modulo $\Es_b=\RR X(b)$ this is $DX_{t_0}(a)v$, and $DX_{t_0}(a)$ maps
$\Es_a$ onto $\Es_b$. So $\Hol_{a\to b}$ is the map induced on quotients by $DX_{t_0}(a)$, which does not involve the
transversals; the only other unit field spanning $\Es$ near the arc is $-X$, and $(-X)_{-t_0}=X_{t_0}$. Boundedness of $\Hol^{\pm1}$ follows from continuity of $DX_t(a)$ in
$(a,t)$ on a compact set, and the composition rule from $X_{s+t}=X_s\circ X_t$. For \eqref{eq:I:holcomm}: $F_0\tau_a$ and
$F_0\tau_b$ are smooth discs transverse to $\Es$ at $F_0a$, $F_0b$ ($DF_0$ is invertible and preserves $\Es$), and $F_0$
maps plaques into plaques, so $F_0\circ\mathrm{hol}=\mathrm{hol}'\circ F_0$ near $a$ on $\tau_a$, with $\mathrm{hol}'$
the holonomy from $F_0\tau_a$ to $F_0\tau_b$. Differentiating at $a$ and reading modulo $\Es$ gives
$DF_{0,Q}(b)\Hol_{a\to b}\iota_a=\Hol_{F_0a\to F_0b}\iota_{F_0a}DF_0(a)|_{T_a\tau_a}=\Hol_{F_0a\to F_0b}DF_{0,Q}(a)\iota_a$.
\end{proof}

For $x\in B_j=B_j^{F_0}$ let $\iota_{h_j(x)}\colon T_{h_j(x)}D_j\to Q_{h_j(x)}$ be the quotient isomorphism and
\[
  H_j(x):=\iota_{h_j(x)}^{-1}\circ\Hol_{x\to h_j(x)}\colon Q_x\to T_{h_j(x)}D_j .
\]
By Lemma~\ref{I:linhol}, $H_j(x)$ is bounded with bounded inverse, uniformly on $B_j$. Both $h_j$ and $H_j$ are
continuous on $B_j$: by the proof of Lemma~\ref{I:linhol}, $\Hol_{x\to h_j(x)}$ is the map induced on quotients by
$DX_{t}(x)$, where $-t$ is the second coordinate of $(\Psi_j^{F_0})^{-1}(x)$, which is continuous in $x$. For
$x\in\interior B_j$, $h_j$ restricted to a transversal through $x$ is the plaque holonomy onto $D_j$, so $Dh_j(x)$
vanishes on $\Es_x$ and induces $H_j(x)$ on $Q_x$; this applies in particular on $\supp\theta_j\subset\interior B_j$.

\begin{lemma}[Holonomy conjugacy]\label{I:holconj}
Let $(p_k)_{k\in\ZZ}$ be a bi-infinite path of the chain for $F=F_0$, with discs $j_k$, and $(x_k)$ the orbit of
Proposition~\ref{I:S6}(b). Then for every $k$
\[
  DG_{j_{k+1}}(p_k)=H_{j_{k+1}}(x_{k+1})\circ DF_{0,Q}(x_k)\circ H_{j_k}(x_k)^{-1}.
\]
\end{lemma}

\begin{proof}
By Proposition~\ref{I:S6}(b), $p_k=h_{j_k}(x_k)$ with $\pd(p_k,x_k)\le2\varepsilon$; $F_0p_k$ lies on the plaque of
$x_{k+1}=F_0x_k$ with $\pd\le2\varepsilon\lambda$, and $p_{k+1}=h_{j_{k+1}}(F_0p_k)$ with $\pd(F_0p_k,p_{k+1})<\varepsilon$.
All plaque distances below are at most $4\varepsilon$. Near $p_k$, $G_{j_{k+1}}=h_{j_{k+1}}\circ F_0$, so
\[
  DG_{j_{k+1}}(p_k)=\iota_{p_{k+1}}^{-1}\Hol_{F_0p_k\to p_{k+1}}\,DF_{0,Q}(p_k)\,\iota_{p_k}.
\]
By \eqref{eq:I:holcomm} with $a=x_k$, $b=p_k$, $DF_{0,Q}(p_k)=\Hol_{x_{k+1}\to F_0p_k}DF_{0,Q}(x_k)\Hol_{p_k\to x_k}$. With
$\Hol_{F_0p_k\to p_{k+1}}\Hol_{x_{k+1}\to F_0p_k}=\Hol_{x_{k+1}\to p_{k+1}}$ and
$\Hol_{p_k\to x_k}\iota_{p_k}=(\iota_{p_k}^{-1}\Hol_{x_k\to p_k})^{-1}=H_{j_k}(x_k)^{-1}$ this is the claim.
\end{proof}

\subsection{The unstable direction is not a function of the plaque}

The following proposition is proved in Section~\ref{sec:I11proof}.

\begin{proposition}\label{I:I11}
Let $T$, the discs and the $\theta_j$ be as in Proposition~\ref{I:S5}, and $F=F_0=\flow^T$. There do not exist a
$\mu$-null set $E$ and Borel maps $e_j$ from $D_j$ to the lines of $TD_j$ $(1\le j\le J)$ such that for every
$x\in\att\setminus E$ with $\Eu(x)$ defined and every $j$ with $\theta_j(x)\ge1/(2J)$,
\[
  H_j(x)\,\Eu(x)=e_j(h_j(x)).
\]
\end{proposition}

\section{Transversality for the flow}\label{I:sec:transversality}

\begin{proposition}\label{I:P6}
For $F_0=\flow^T$ and every $s\in(0,1]$ there is $n\ge1$ with $W_n(s;F_0)<1$.
\end{proposition}

The proof is by contradiction. If $W_n(s;F_0)\ge1$ for all $n$, a limit of Gibbs measures on paths gives a stationary
process of states and covectors with an entropy bound (Lemma~\ref{I:lemV}); the bound forces the orbit law to be $\mu$,
the covector to annihilate $\Eu$ and the disc choices to follow the chain (Lemma~\ref{I:lemE}); and then the covector is a
function of the state (Lemma~\ref{I:lemF}), which is the configuration that Proposition~\ref{I:I11} excludes. Throughout
this section $F=F_0$, $s\in(0,1]$, and entropies are Shannon entropies; for a finite-valued variable $A$ and a random
variable or $\sigma$-algebra $Y$, $H(A\,|\,Y)$ is the conditional entropy.

\subsection{Path--covector processes}

Let $\cS:=\Dp$, the space of states, a compact metric space, and let $\cP$ be the projective cotangent bundle of $\cS$:
its points are pairs $(\st,[\xi])$ with $\st=(j,p)$ and $[\xi]$ a line of $T_p^*D_j'$. $\cP$ is compact.
$\dom_j$ is closed, $G_j$ is $C^{1+\alpha}$ with invertible derivative on a neighbourhood of $\dom_j$, injective on
balls of radius $\delta_0$ about points of $\dom_j$, and every state has at most $M$ predecessors
(Proposition~\ref{I:S5}(iv)).

\begin{definition}
A \emph{path--covector process} is a stationary process $(\st_k,[\xi_k])_{k\in\ZZ}$ with values in $\cP$,
$\st_k=(j_k,p_k)$, such that almost surely, for every $k$: $p_k\in\dom_{j_{k+1}}$, $p_{k+1}=G_{j_{k+1}}(p_k)$, and
$[\xi_k]=[DG_{j_{k+1}}(p_k)^t\xi_{k+1}]$.
\end{definition}

The set $\cA\subset\cP^\ZZ$ of sequences satisfying the three conditions for every $k$ is closed in the product topology,
since each condition is closed. Covector norms $|\xi|$ are taken in the planar metric of the discs.

\emph{The cost.} For $\st=(j,p)$, $\st'=(j',p')$ with $p\in\dom_{j'}$, $p'=G_{j'}(p)$, and $[\zeta]$ a covector class at
$p'$, put
\[
  \cost(\st,\st',[\zeta]):=-\log\theta_{j'}(Fp)+\log|\det DG_{j'}(p)|+2s\log\frac{|DG_{j'}(p)^t\zeta|}{|\zeta|}
  \in(-\infty,+\infty],
\]
and $\cost:=+\infty$ at all other points of $\cP^2$ and of $\cP^\ZZ$ (as a function of the coordinates $0,1$). The
last two terms are continuous and bounded on the closed set of admissible triples, the ratio depends only on $[\zeta]$,
and the first term is at least $0$. The \emph{cost} of a path--covector process is
$c:=\EE\,\cost(\st_0,\st_1,[\xi_1])\in(-\infty,+\infty]$.

\emph{Block entropy.} Let $\cQ$ be a finite Borel partition of $\cS$ that refines the partition into discs, has cells of
diameter less than $\delta_0$, and has boundaries null for the laws considered. Given $\st_{k+1}$, the state $\st_k$ is
determined by $\cQ(\st_k)$: two predecessors of $p_{k+1}$ under $G_{j_{k+1}}$ in one cell lie in one ball of radius
$\delta_0$ about a point of $\dom_{j_{k+1}}$, where $G_{j_{k+1}}$ is injective. Iterating, given $\st_N$ the block
$(\st_0,\dots,\st_{N-1})$ is determined by $(\cQ(\st_0),\dots,\cQ(\st_{N-1}))$ and takes at most $M^N$ values. Put
\[
  a_N:=H(\st_0,\dots,\st_{N-1}\,|\,\st_N,[\xi_N]):=H(\cQ(\st_0)\vee\dots\vee\cQ(\st_{N-1})\,|\,\st_N,[\xi_N]).
\]
It does not depend on $\cQ$, since two such partitions generate the same $\sigma$-algebra given $\st_N$, and
$0\le a_N\le N\log M$.

\emph{The orbit.} By Proposition~\ref{I:S6}(b), a path--covector process determines $x_k\in\bigcap_nF^n(U)=\att$ with
$Fx_k=x_{k+1}$, $p_k=h_{j_k}(x_k)$, $\pd(p_k,x_k)\le2\varepsilon$, and $x_k$ a Borel function of $(\st_l)_{l<k}$. The law
$\nu$ of $x_0$ is $F$-invariant by stationarity, and $\cX:=\sigma(x_k:k\in\ZZ)=\sigma(x_0)\subset\sigma(\st_l:l<0)$,
since $F$ is invertible on $\att$.

\begin{lemma}[Stationary limit]\label{I:lemV}
If $W_n(s;F_0)\ge1$ for every $n\ge1$, there is a path--covector process with
\begin{equation}\label{eq:I:entbound}
  a_N\ge N\,c\qquad\text{for every }N\ge1.
\end{equation}
\end{lemma}

\begin{proof}
(a) \emph{Path laws.} For each $n$ choose $(q_n,\xi_n)$ with $Z_n(q_n,\xi_n;F_0)\ge1/2$. The admissible $n$-paths $\gamma$
ending at $q_n$ are at most $M^n$. Let $\tau(\gamma)$ be the term of $\gamma$ in $Z_n$, and $P_n(\gamma):=\tau(\gamma)/Z_n$.
Along $\gamma$ put $\xi_k:=DG_{j_{k+1}}(p_k)^t\xi_{k+1}$ for $k<n$, with $\xi_n$ the given covector. By the chain rule,
$\det DG(p_0)=\prod_{k<n}\det DG_{j_{k+1}}(p_k)$ and $|\xi_n|/|DG(p_0)^t\xi_n|=\prod_{k<n}|\xi_{k+1}|/|\xi_k|$, so
$\log\tau(\gamma)=-\sum_{k<n}\cost_k$ with $\cost_k:=\cost(\st_k,\st_{k+1},[\xi_{k+1}])$. Since
$\log Z_n=H(P_n)+\EE_{P_n}\log\tau$ and $Z_n\ge1/2$,
\begin{equation}\label{eq:I:a1}
  H(P_n)\ge-\log2+\sum_{k<n}\EE_{P_n}\cost_k .
\end{equation}

(b) \emph{Blocks.} Fix $N\le n$. Since $\st_n=q_n$ is fixed, $H(P_n)=H(\st_0,\dots,\st_{n-1})$. Fix an offset
$r\in\{0,\dots,N-1\}$ and cut $\{0,\dots,n-1\}$ into $[0,r)$, the full blocks $[k,k+N)$ with $k\equiv r\pmod N$ and
$k+N\le n$, and a last piece of length less than $N$. By the chain rule from the end, $H(P_n)$ is the sum over the pieces
of $H(\text{piece}\,|\,\text{all later states})$. For a full block the later states determine
$(\st_{k+N},[\xi_{k+N}])$, since $\xi_n$ is fixed, so its term is at most
$b_k:=H_{P_n}(\st_k,\dots,\st_{k+N-1}\,|\,\st_{k+N},[\xi_{k+N}])$. A piece of length $m<N$ takes at most $M^m$ values
given the later states, so its term is at most $N\log M$. Hence $H(P_n)\le\sum_{\text{full blocks}}b_k+2N\log M$. Each
$k\in\{0,\dots,n-N\}$ starts a full block for exactly one offset; averaging over $r$,
\begin{equation}\label{eq:I:b1}
  H(P_n)\le\frac1N\sum_{k=0}^{n-N}b_k+2N\log M .
\end{equation}

(c) \emph{The averaged law.} Fix a point $\star\in\cP$. For a path $\gamma$ with its covectors let
$\gamma^{(k)}\in\cP^\ZZ$ be the sequence whose $i$-th term is $(\st_{k+i},[\xi_{k+i}])$ for $0\le k+i\le n$ and $\star$
otherwise, and $\varpi_n:=\frac1n\sum_{k=0}^{n-1}\mathrm{law}_{P_n}(\gamma^{(k)})$. Choose a subsequence with
$\varpi_n\to\varpi$ weak-$*$ ($\cP^\ZZ$ is compact metrisable). $\varpi$ is shift-invariant, since $\varpi_n$ and its
shift differ by at most $2/n$ in total variation. $\varpi$ is carried by $\cA$: for $L\ge1$ let $\cC_L$ be the closed
set where the three conditions hold for $-L\le k<L$; every $\gamma^{(k)}$ with $L\le k\le n-L$ lies in $\cC_L$, so
$\varpi_n(\cP^\ZZ\setminus\cC_L)\le2L/n$, and since $\cP^\ZZ\setminus\cC_L$ is open,
$\varpi(\cP^\ZZ\setminus\cC_L)\le\liminf\varpi_n(\cP^\ZZ\setminus\cC_L)=0$. Under $\varpi$ the coordinate process is
therefore a path--covector process.

(d) \emph{Passing to the limit.} Fix $N$ and choose $\cQ$ with boundaries null for the one-dimensional marginal of
$\varpi$; this is possible because in a one-parameter family of candidate cell boundaries only countably many carry
mass. Write $\cA_N:=\cQ(\st_0)\vee\dots\vee\cQ(\st_{N-1})$ and $Y:=(\st_N,[\xi_N])$. For $k\le n-N$ the window of
$\gamma^{(k)}$ on $[0,N]$ is a genuine path segment, so the block is a function of $\cA_N$ and $\st_N$ and
$b_k=H_{\mathrm{law}(\gamma^{(k)})}(\cA_N\,|\,Y)$. Conditional entropy is concave in the joint law: for a mixture
$\sum_iw_i\varpi_i$, introducing the mixture index $I$ gives
$H(\cA_N|Y)\ge H(\cA_N|Y,I)=\sum_iw_iH_{\varpi_i}(\cA_N|Y)$. With $H\ge0$,
\[
  \frac1n\sum_{k=0}^{n-N}b_k\le\frac1n\sum_{k=0}^{n-1}H_{\mathrm{law}(\gamma^{(k)})}(\cA_N|Y)\le H_{\varpi_n}(\cA_N|Y).
\]
For $k\le n-1$ the window of $\gamma^{(k)}$ on $[0,1]$ is a genuine step, so
$\frac1n\sum_{k<n}\EE_{P_n}\cost_k=\EE_{\varpi_n}\cost$. From \eqref{eq:I:a1} and \eqref{eq:I:b1}, divided by $n$,
\[
  \frac1NH_{\varpi_n}(\cA_N|Y)+\frac{2N\log M}{n}\ge\EE_{\varpi_n}\cost-\frac{\log2}{n}.
\]
\emph{Left side.} $H(\cA_N|Y)=\inf_{\cP'}H(\cA_N|\cP'(Y))$, the infimum over finite Borel partitions $\cP'$ of $\cP$ with
$\varpi$-null boundaries: conditioning on less raises entropy, and along a refining sequence of such partitions that
generates the Borel $\sigma$-algebra the conditional laws converge by martingale convergence. Each
$H_{\varpi_n}(\cA_N|\cP'(Y))$ is a continuous function of finitely many cell probabilities, which converge to their
$\varpi$-values because all boundaries are $\varpi$-null. With $H_{\varpi_n}(\cA_N|Y)\le H_{\varpi_n}(\cA_N|\cP'(Y))$
this gives $\limsup H_{\varpi_n}(\cA_N|Y)\le H_\varpi(\cA_N|Y)$. \emph{Right side.} $\cost$ is lower semicontinuous
and bounded below: off the closed set of admissible triples it is $+\infty$; on it, $-\log\theta_{j_1}(Fp_0)\in[0,\infty]$
is lower semicontinuous and the other terms are continuous and bounded. By the portmanteau theorem
$\liminf\EE_{\varpi_n}\cost\ge\EE_\varpi\cost=c$. Hence $\frac1NH_\varpi(\cA_N|Y)\ge c$, and
$H_\varpi(\cA_N|Y)=a_N$ since $\varpi$ is carried by $\cA$.
\end{proof}

\begin{lemma}[Equality case]\label{I:lemE}
Let $(\st_k,[\xi_k])$ be a path--covector process satisfying \eqref{eq:I:entbound} for every $N$. Then:
\begin{enumerate}[label=\textup{(E\arabic*)},start=0]
\item $c<\infty$, and almost surely $\theta_{j_{k+1}}(Fp_k)>0$ for all $k$;
\item $\nu=\mu$;
\item almost surely, for every $k$, $x_k\in\cR$ (so $\Eu(x_k)$ is defined) and $\eta_k:=H_{j_k}(x_k)^t\xi_k\in Q^*_{x_k}$ annihilates
  $\Eu(x_k)$, that is, $\xi_k(H_{j_k}(x_k)\Eu(x_k))=0$;
\item almost surely, for every $k$, the conditional law of $j_{k+1}$ given $\sigma(\st_l:l\le k)$ is
  $(\theta_j(Fp_k))_{j\le J}$;
\item $c=h(S,\cQ)=h(S)$, where $h(S)$ is the entropy of the shift on the process $(\st_k)_{k\in\ZZ}$ and $h(S,\cQ)$ that
  of the finite-valued process $(\cQ(\st_k))_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\cQ_k:=\cQ(\st_k)$ and $\st_{\le k}:=(\st_l)_{l\le k}$.

(E0) \eqref{eq:I:entbound} at $N=1$ gives $c\le a_1\le\log M$. The determinant and covector terms of $\cost$ are
bounded, so $\EE[-\log\theta_{j_1}(Fp_0)]<\infty$ and $\theta_{j_1}(Fp_0)>0$ a.s.; stationarity gives every $k$.

\emph{Step 1: an entropy inequality for the orbit.} By \eqref{eq:I:entbound}, $Nc\le a_N\le H(\cQ_0\vee\dots\vee\cQ_{N-1})$,
so $c\le h(S,\cQ)\le h(S)$. Since $p_k=h_{j_k}(x_k)$, $\sigma(\st_k:k\in\ZZ)=\cX\vee\sigma(j_k:k\in\ZZ)$. $\cX$ is
shift-invariant and $x_0\circ S=x_1=F_0x_0$, so $\cX$ is a factor isomorphic to $(\att,F_0,\nu)$. By the
Abramov--Rokhlin formula \cite{abramovrokhlin}, with the relative entropy formula for the finite variable $j_0$, which
generates over $\cX$,
\[
  h(S)=h_\nu(F_0)+H(j_1\,|\,\cX\vee\sigma(j_k:k\le0))=h_\nu(F_0)+H(j_1\,|\,\st_{\le0}),
\]
the second equality because $\cX\subset\sigma(\st_{<0})$ and $p_k=h_{j_k}(x_k)$. As $p_0\in U$, $Fp_0\in U_2$, so
$(\theta_j(Fp_0))_j$ is a probability vector, and it is $\sigma(\st_0)$-measurable. Let $\pi$ be the conditional law of
$j_1$ given $\st_{\le0}$. Gibbs' inequality gives
$\EE[-\log\theta_{j_1}(Fp_0)\,|\,\st_{\le0}]=\sum_j\pi_j(-\log\theta_j(Fp_0))\ge-\sum_j\pi_j\log\pi_j$, with equality if
and only if $\pi=\theta_\cdot(Fp_0)$, on the almost sure set where the left side is finite. Taking expectations,
$H(j_1|\st_{\le0})\le\EE[-\log\theta_{j_1}(Fp_0)]$. Since
$c=\EE[-\log\theta_{j_1}(Fp_0)]+\EE\log|\det DG_{j_1}(p_0)|+2s\chi$ with $\chi:=\EE\log(|\xi_0|/|\xi_1|)$, where
$\xi_0:=DG_{j_1}(p_0)^t\xi_1$, the chain $c\le h(S)\le h_\nu(F_0)+\EE[-\log\theta_{j_1}(Fp_0)]$ gives
\begin{equation}\label{eq:I:ent2}
  h_\nu(F_0)\ge\EE\log|\det DG_{j_1}(p_0)|+2s\chi .
\end{equation}

\emph{Step 2: transfer to the quotient cocycle.} By Lemma~\ref{I:holconj}, almost surely
\[
  DG_{j_{k+1}}(p_k)=H_{j_{k+1}}(x_{k+1})\,DF_Q(x_k)\,H_{j_k}(x_k)^{-1},
\]
and the maps $H_{j_k}(x_k)^{\pm1}$ are bounded.
So $\log|\det DG_{j_1}(p_0)|=\log|\det DF_Q(x_0)|+\beta_1-\beta_0$ with $\beta_k:=\log|\det H_{j_k}(x_k)|$ bounded and
stationary, and $\EE\log|\det DG_{j_1}(p_0)|=\int\log|\det DF_Q|\,d\nu$. Put $\eta_k:=H_{j_k}(x_k)^t\xi_k$, with the
representatives chosen so that $\xi_k=DG_{j_{k+1}}(p_k)^t\xi_{k+1}$ along a finite stretch. Then
$\eta_k=DF_Q(x_k)^t\eta_{k+1}$, and $\log(|\xi_0|/|\xi_1|)=\log(|\eta_0|/|\eta_1|)+g_0-g_1$, where
$g_k:=\log(|H_{j_k}(x_k)^{-t}\eta_k|/|\eta_k|)$ is bounded, depends only on $(\st_k,x_k,[\eta_k])$ and is stationary. So
$\chi=\EE\log(|\eta_0|/|\eta_1|)$. On the projective bundle $\mathbf P(Q^*)$ over $\att$ let
$\Upsilon(x,[\eta]):=(F_0x,[DF_Q(x)^{-t}\eta])$, and let $m$ be the law of $(x_0,[\eta_0])$. Since
$(x_1,[\eta_1])=\Upsilon(x_0,[\eta_0])$, $m$ is $\Upsilon$-invariant with base projection $\nu$, and
$\chi=\int\psi\,dm$ with
$\psi(x,[\eta]):=\log(|\eta|/|DF_Q(x)^{-t}\eta|)$. So \eqref{eq:I:ent2} reads
\begin{equation}\label{eq:I:ent2p}
  h_\nu(F_0)\ge\int\log|\det DF_Q|\,d\nu+2s\int\psi\,dm .
\end{equation}

\emph{Step 3: the ergodic components.} Decompose $m=\int m_e\,dP(e)$ into $\Upsilon$-ergodic measures. Each base projection
$\nu_e$ is $F_0$-ergodic and $\nu=\int\nu_e\,dP(e)$; by uniqueness this is the ergodic decomposition of $\nu$, and
$h_\nu(F_0)=\int h_{\nu_e}(F_0)\,dP(e)$ by Jacobs' theorem (affinity of entropy over the ergodic decomposition, \cite{walters}). Write
$R_e:=\int\log|\det DF_Q|\,d\nu_e+2s\int\psi\,dm_e$, so the right side of \eqref{eq:I:ent2p} is $\int R_e\,dP(e)$. By
Lemma~\ref{I:quotient}(a), $\nu_e=\delta_0$ or $\nu_e(\{0\})=0$.

(a) $\nu_e=\delta_0$. By Lemma~\ref{I:quotient}(d), $DF_Q(0)=e^{TL}$ where $L$ has the eigenvalues $\lambda_u\approx11.828$
and $-8/3$ on distinct lines. An invariant probability of the projective action of the hyperbolic map $DF_Q(0)^{-t}$ on
$\mathbf P(Q_0^*)\cong\RR P^1$ is carried by its two fixed points, since every other point is carried by iteration towards
the attracting fixed point and recurrence excludes it. So $\int\psi\,dm_e\in\{\lambda_uT,-\tfrac83T\}$ and
$R_e\ge(\lambda_u-\tfrac83)T-2s\cdot\tfrac83T\ge(9.161-5.334)T>0=h_{\delta_0}(F_0)$ for $s\le1$.

(b) $\nu_e(\{0\})=0$. By Lemma~\ref{I:quotient}(b),(c) with $\tau=T$, $[f]$ is a non-zero section of $Q$ over
$\att\setminus\{0\}$ with $DF_Q[f(x)]=[f(F_0x)]$, the exponents of $DF_Q$ over $\nu_e$ are $0$ and
$\Lambda_e:=\int\log|\det DF_Q|\,d\nu_e>0$, with Oseledets lines $\RR[f]$ and $\Eu_{\nu_e}$. The dual cocycle
$DF_Q^{-t}$ preserves $\ann([f])$ and $\ann(\Eu_{\nu_e})$. For $\eta\in\ann(\Eu_{\nu_e}(x))$ and the iterates
$\eta_n:=(DF_Q^n(x))^{-t}\eta$, $\eta_n([f(F_0^nx)])=\eta([f(x)])$, so
$|\eta([f(x)])|/|[f(F_0^nx)]|\le|\eta_n|\le|\eta([f(x)])|/(|[f(F_0^nx)]|\sin\angle_n)$, where $\angle_n$ is the angle
between the Oseledets lines at $F_0^nx$, which is subexponential; so the exponent on $\ann(\Eu_{\nu_e})$ is $0$, and the
exponent on $\ann([f])$ is $-\Lambda_e$ in the same way. By the fact that an invariant measure of a two-dimensional
projective cocycle over an invertible ergodic base with distinct exponents is carried by the two Oseledets lines
\cite{viana}, $m_e$ is carried by $\ann([f])\cup\ann(\Eu_{\nu_e})$. Both sets are $\Upsilon$-invariant, so by ergodicity $m_e$
is carried by one of them. By Birkhoff's theorem,
$\int\psi\,dm_e=\lim_n\frac1n\log(|\eta|/|(DF_Q^n)^{-t}\eta|)$, which is $\Lambda_e$ on $\ann([f])$ and $0$ on
$\ann(\Eu_{\nu_e})$. The exponents of $DF_0$ over $\nu_e$ are a negative one and $0$, $\Lambda_e$
(Lemma~\ref{I:quotient}(c)), so Ruelle's inequality \cite{ruelle} gives $h_{\nu_e}(F_0)\le\Lambda_e$. Hence: if $m_e$ is
carried by $\ann([f])$, $R_e=(1+2s)\Lambda_e>\Lambda_e\ge h_{\nu_e}(F_0)$; if $m_e$ is carried by $\ann(\Eu_{\nu_e})$,
$R_e=\Lambda_e\ge h_{\nu_e}(F_0)$.

\emph{Step 4: equality.} In every case $h_{\nu_e}(F_0)\le R_e$, so $h_\nu(F_0)\le\int R_e\,dP$; all quantities are
bounded. With \eqref{eq:I:ent2p}, $h_{\nu_e}(F_0)=R_e$ for $P$-a.e.\ $e$. This excludes case (a) and the
$\ann([f])$ alternative of (b): for $P$-a.e.\ $e$, $\nu_e(\{0\})=0$, $m_e$ is carried by $\ann(\Eu_{\nu_e})$, and
$h_{\nu_e}(F_0)=\Lambda_e$.

(E1) Fix such an $e$ and put $\bar\nu_e:=\frac1T\int_0^T\flow^t_*\nu_e\,dt$. It is $\flow^t$-invariant for every $t$,
since $\flow^{t+T}_*\nu_e=\flow^t_*\nu_e$. Each $\flow^t_*\nu_e$ is $\flow^T$-ergodic, being conjugate to $\nu_e$ by
$\flow^t$, so $t\mapsto\flow^t_*\nu_e$ gives the ergodic decomposition of $\bar\nu_e$ for $\flow^T$, and by Jacobs'
theorem and conjugacy invariance $h_{\bar\nu_e}(\flow^T)=\frac1T\int_0^Th_{\flow^t_*\nu_e}(\flow^T)\,dt=\Lambda_e$. By
Abramov's formula \cite{abramov}, $h_{\bar\nu_e}(\flow^1)=\Lambda_e/T$. At $y=\flow^tx$ with $x$ $\nu_e$-typical, the
exponents of the flow per unit time are those of $\flow^T$ at $x$ divided by $T$: negative on $\Es$, $0$ along $f$, and
$\Lambda_e/T>0$ in the remaining direction. So $\bar\nu_e$ has a positive exponent a.e.\ and its entropy for $\flow^1$ is
the integral of the sum of its positive exponents. By Theorem~\ref{imp:I3}(i), $\bar\nu_e=\mu$. The measure $\mu$ is
$\flow^T$-ergodic by the choice of $T$, hence an extreme point of the compact convex set of $\flow^T$-invariant
probabilities, and a probability on that set with barycentre at an extreme point is the Dirac mass there
\cite{phelps}. So $\flow^t_*\nu_e=\mu$ for a.e.\ $t\in[0,T]$, hence for all $t$ by weak-$*$ continuity, and
$\nu_e=\mu$. Therefore $\nu=\int\nu_e\,dP=\mu$.

(E2) For $P$-a.e.\ $e$, $\nu_e=\mu$ and $m_e$ is carried by $\ann(\Eu_{\nu_e})$. The line $\Eu_{\nu_e}(x)$ is the
Oseledets line of positive exponent of $DF_Q=D\flow^T_Q$ over $(\att,F_0,\mu)$; at $\mu$-a.e.\ $x$ it is the set of
vectors contracted exponentially under backward iteration, as is $\Eu(x)$ (the paragraph after Lemma~\ref{I:quotient},
with $\|D\flow^r_Q\|$ bounded on $\att$ for $r\in[0,T]$), so $\Eu_{\nu_e}=\Eu$ $\mu$-a.e. Let
$S:=\{(x,[\eta]):\ x\in\cR,\ \eta(\Eu(x))=0\}$; it is Borel, since $\cR$ is Borel and $x\mapsto\Eu(x)$ is Borel on
$\cR$. As $\mu(\cR)=1$, $\Eu_{\nu_e}=\Eu$ $\mu$-a.e.\ and the base projection of $m_e$ is $\nu_e=\mu$, $m_e(S)=1$ for $P$-a.e.\ $e$, and so $m(S)=1$. So a.s.\ $x_0\in\cR$ and $\eta_0$ annihilates
$\Eu(x_0)$, that is, $\xi_0(H_{j_0}(x_0)\Eu(x_0))=0$; stationarity gives every $k$.

(E3), (E4) Now \eqref{eq:I:ent2p} holds with equality and $\chi=0$:
$h_\nu(F_0)=\int\log|\det DF_Q|\,d\nu=\EE\log|\det DG_{j_1}(p_0)|$. So the chain of Step~1 closes,
\[
  c\le h(S,\cQ)\le h(S)=h_\nu(F_0)+H(j_1|\st_{\le0})\le h_\nu(F_0)+\EE[-\log\theta_{j_1}(Fp_0)]=c,
\]
and all these are equal, which is (E4). Equality in the expected Gibbs inequality, with the conditional inequality
holding pointwise, forces equality a.s.: $\pi=\theta_\cdot(Fp_0)$ a.s. Stationarity gives every $k$, which is (E3).
\end{proof}

\begin{lemma}[The covector is a function of the state]\label{I:lemF}
Let the process satisfy \eqref{eq:I:entbound} for every $N$. Then there is a Borel map $e$ on $\cS$, with
$e(j,p)\in\mathbf P(T_p^*D_j')$, such that $[\xi_1]=e(\st_1)$ a.s. Consequently there are a $\mu$-null set $E$ and Borel
maps $e_j$ from $D_j$ to the lines of $TD_j$ such that for every $x\in\att\setminus E$ with $\Eu(x)$ defined and every $j$
with $\theta_j(x)\ge1/(2J)$, $H_j(x)\Eu(x)=e_j(h_j(x))$.
\end{lemma}

\begin{proof}
Lemma~\ref{I:lemE} applies. Write $\st_{\ge k}:=(\st_l)_{l\ge k}$.

\emph{Step 1: monotone conditional entropies.} For $m\ge1$ let $t_m:=H(\cQ_0\,|\,\st_1,\dots,\st_m,[\xi_m])$. Given
$\st_1,\dots,\st_m$, the classes $[\xi_1]$ and $[\xi_m]$ determine each other (pullback along the path is invertible),
so $t_m=H(\cQ_0|\st_1,\dots,\st_m,[\xi_1])$, which is non-increasing in $m$. By the chain rule and stationarity, using
that $\st_i$ is a function of $\cQ_i$ and $\st_{i+1}$,
$a_N=\sum_{i=0}^{N-1}H(\cQ_i|\st_{i+1},\dots,\st_N,[\xi_N])=\sum_{m=1}^Nt_m$. Let $t_\infty:=\lim t_m$; by
\eqref{eq:I:entbound} the Ces\`aro means $\frac1N\sum_{m\le N}t_m$ are at least $c$, so $t_\infty\ge c$. By martingale
convergence for the finite variable $\cQ_0$, $t_\infty=H(\cQ_0|\st_{\ge1},[\xi_1])$. On the other hand, conditioning on
less raises entropy, so
$H(\cQ_0|\st_{\ge1},[\xi_1])\le H(\cQ_0|\st_{\ge1})\le H(\cQ_0|\cQ_l:l\ge1)=h(S,\cQ)=c$, by
\cite[Theorem~4.14]{walters} and (E4). Hence
\begin{equation}\label{eq:I:F1}
  H(\cQ_0|\st_{\ge1},[\xi_1])=H(\cQ_0|\st_{\ge1})=c .
\end{equation}

\emph{Step 2: the covector is conditionally independent of the past.} For $i\ge0$,
$\sigma(\st_{\ge-i+1},[\xi_1])=\sigma(\st_{\ge-i+1},[\xi_{-i+1}])$, by the same invertible pullback. So, by
\eqref{eq:I:F1} shifted by stationarity, $H(\cQ_{-i}|\st_{\ge-i+1},[\xi_1])=c=H(\cQ_{-i}|\st_{\ge-i+1})$. Summing over
$i=0,\dots,m$ by the chain rule,
$H(\cQ_{-m},\dots,\cQ_0|\st_{\ge1},[\xi_1])=H(\cQ_{-m},\dots,\cQ_0|\st_{\ge1})$. So the conditional mutual information
of $(\cQ_{-m},\dots,\cQ_0)$ and $[\xi_1]$ given $\st_{\ge1}$ is $0$. Given $\st_{\ge1}$, the block
$(\st_{-m},\dots,\st_0)$ is a function of $(\cQ_{-m},\dots,\cQ_0)$. Hence $[\xi_1]$ is conditionally independent of
$(\st_{-m},\dots,\st_0)$ given $\st_{\ge1}$, for every $m$, and so of $\st_{\le0}$.

\emph{A measurability fact.} If $Z$ is $\cA'\vee\cB'$-measurable and conditionally independent of $\cA'$ given $\cB'$,
then $Z$ is $\cB'$-measurable modulo null sets. Indeed, for bounded Borel $u$,
$u(Z)=\EE[u(Z)|\cA'\vee\cB']=\EE[u(Z)|\cB']$ a.s., and this for a countable separating family of $u$ gives the claim.

\emph{Step 3: $[\xi_1]=e(\st_1)$.} (i) By (E2), a.s.\ $x_1\in\cR$ and $[\xi_1]$ is the class of covectors at $p_1$ vanishing on the
line $H_{j_1}(x_1)\Eu(x_1)$. On $\{x_1\in\cR\}$ this is a Borel function of $(j_1,x_1)$, since $x\mapsto\Eu(x)$ is Borel
on $\cR$ and $h_j$, $H_j$ are continuous on $B_j$; and $x_1$ is a Borel function of $\st_{\le0}$. So $[\xi_1]$ is
$\sigma(\st_{\le1})$-measurable. (ii) By (i), Step~2 and the measurability fact with $\cA'=\sigma(\st_{\le0})$,
$\cB'=\sigma(\st_{\ge1})$, $[\xi_1]$ is $\sigma(\st_{\ge1})$-measurable. (iii) By (E3), given $\st_{\le k}$ the next state
is $(j_{k+1},G_{j_{k+1}}(p_k))$ with $j_{k+1}$ of law $\theta_\cdot(Fp_k)$, which depends on $\st_k$ only; by induction on
the length of the block, the conditional law of $(\st_2,\dots,\st_m)$ given $\st_{\le1}$ is a function of $\st_1$, so
$\st_{\ge2}$ is conditionally independent of $\st_{\le1}$ given $\st_1$. (iv) By (i) and (iii), $[\xi_1]$ is
conditionally independent of $\st_{\ge2}$ given $\st_1$; by (ii) it is $\sigma(\st_1)\vee\sigma(\st_{\ge2})$-measurable.
The measurability fact with $\cA'=\sigma(\st_{\ge2})$, $\cB'=\sigma(\st_1)$, and the Doob--Dynkin lemma give
$[\xi_1]=e(\st_1)$ a.s.\ for a Borel map $e$.

\emph{Step 4: the configuration.} Let $e_j(p):=\ker e(j,p)$ for $p\in D_j'$, a line of $T_pD_j$, and let $e_j$ be a fixed
line on $D_j\setminus D_j'$; each $e_j$ is Borel. By (E2) and Step~3, a.s.\ $x_1\in\cR$ and
$H_{j_1}(x_1)\Eu(x_1)=\ker[\xi_1]=e_{j_1}(p_1)=e_{j_1}(h_{j_1}(x_1))$. For $j\le J$ let $B_j'$ be the set of $x\in\cR$
with $\theta_j(x)\ge1/(2J)$ and $H_j(x)\Eu(x)\ne e_j(h_j(x))$; $H_j(x)$ and $h_j(x)$ are defined there since
$x\in\supp\theta_j\subset B_j$, and $B_j'$ is Borel because $\cR$ is Borel and $x\mapsto\Eu(x)$ is Borel on $\cR$. Suppose $\mu(B_j')>0$. Since $\pd(p_0,x_0)\le2\varepsilon$ and $F_0$
contracts plaques by $\lambda$, $|Fp_0-x_1|\le2\varepsilon\lambda$, and on $\{x_1\in B_j'\}$,
$\theta_j(Fp_0)\ge\theta_j(x_1)-2\varepsilon\lambda\,\mathrm{Lip}(\theta)\ge1/(2J)-1/(4J)=1/(4J)$. By (E3), with
$x_1=F_0x_0$ measurable for $\sigma(\st_{\le0})$ and of law $\mu$ by (E1),
\[
  \PP(x_1\in B_j',\ j_1=j)=\EE[1_{B_j'}(x_1)\theta_j(Fp_0)]\ge\mu(B_j')/(4J)>0 .
\]
But on $\{j_1=j\}$ the identity above gives $H_j(x_1)\Eu(x_1)=e_j(h_j(x_1))$ a.s., so $x_1\notin B_j'$ a.s.: a
contradiction. Hence $\mu(B_j')=0$ for every $j$. Put $E:=\bigcup_jB_j'\cup(\att\setminus\cR)$; it is $\mu$-null, as
$\mu(\cR)=1$. If $x\in\att\setminus E$ and $\theta_j(x)\ge1/(2J)$, then $x\in\cR\setminus B_j'$, so $\Eu(x)$ is defined
and $H_j(x)\Eu(x)=e_j(h_j(x))$. This is the stated property.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{I:P6}]
Let $s\in(0,1]$ and suppose $W_n(s;F_0)\ge1$ for all $n$. Lemma~\ref{I:lemV} gives a path--covector process satisfying
\eqref{eq:I:entbound}, and Lemma~\ref{I:lemF} gives a $\mu$-null set $E$ and Borel maps $e_j$ as excluded by
Proposition~\ref{I:I11}. Hence $W_n(s;F_0)<1$ for some $n$.
\end{proof}

\section{Semicontinuity of the transversality constant}\label{I:sec:semicont}

\begin{lemma}\label{I:L7}
For each $n\ge1$ and $s\in(0,1]$, $\limsup_{h\to0}W_n(s;F_h)\le W_n(s;F_0)$.
\end{lemma}

Lemma~\ref{I:lemG} below strengthens this to the version, uniform in a neighbourhood of the discs, that the proof of
Proposition~\ref{I:P8} uses.

In this section $h_k\ge0$ is a sequence tending to $0$ with every $h_k>0$ below the thresholds ``$h$ small'' of
Section~\ref{sec:setting}; $h_k=0$ is allowed and means $F_0$. Write $F_k:=F_{h_k}$, $h_j^k:=h_j^{F_k}$ and
$G_j^k:=h_j^k\circ F_k$.

\begin{lemma}\label{I:L7A}
Let $x\in\supp\theta_j$ and $y_k\to x$. Then $h_j^k(y_k)\to h_j^0(x)$ and $Dh_j^k(y_k)\to Dh_j^0(x)$, and
$Dh_j^0(x)$ maps $T_x\RR^3$ onto $T_{h_j^0(x)}D_j$ with kernel $\Es_x$.
\end{lemma}

\begin{proof}
$\supp\theta_j$ is a compact subset of $\Psi_j^{F_0}(\interior D_j\times(-2\varepsilon,2\varepsilon))$
(Proposition~\ref{I:S5}(i)); let $K$ be a compact neighbourhood of it there. By Proposition~\ref{I:S5}(ii),
$h_j^k\to h_j^0$ in $C^1(K)$, and $y_k\in K$ for $k$ large; continuity of $h_j^0$ and $Dh_j^0$ gives the convergence. The
kernel of $Dh_j^0(x)$ is $\Es_x$ by Proposition~\ref{I:S5}(i), and $Dh_j^0(x)$ is onto since $h_j^0\circ\Psi_j^{F_0}$ is
the first projection.
\end{proof}

\begin{lemma}\label{I:L7B}
Let $p_k\in D_i$ with $\theta_j(F_kp_k)>0$ for all $k$, and $p_k\to p$. Then $F_0p\in\supp\theta_j$, $G_j^0(p)$ is
defined, $G_j^k(p_k)\to G_j^0(p)$, $\theta_j(F_kp_k)\to\theta_j(F_0p)$, and $DG_j^k(p_k)\to DG_j^0(p)$ as maps
$TD_i\to TD_j$, with $DG_j^0(p)$ invertible.
\end{lemma}

\begin{proof}
$F_k\to F_0$ in $C^1(U)$ (Proposition~\ref{I:S2}), so $F_kp_k\to F_0p$ and $DF_k(p_k)\to DF_0(p)$. Since
$F_kp_k\in\supp\theta_j$, a closed set, $F_0p\in\supp\theta_j$, and $\theta_j(F_kp_k)\to\theta_j(F_0p)$ by continuity.
Lemma~\ref{I:L7A} at $x=F_0p$, $y_k=F_kp_k$, with the chain rule $DG_j^k(p_k)=Dh_j^k(F_kp_k)\circ DF_k(p_k)|_{TD_i}$,
gives the convergence. By Lemma~\ref{I:L7A}, $DG_j^0(p)v=0$ if and only if $DF_0(p)v\in\Es_{F_0p}$, that is, since $\Es$ is
$D\flow^T$-invariant and $D\flow^T$ invertible, $v\in\Es_p$. As $D_i$ is transverse to $\Es$, $v=0$. Both planes are
two-dimensional, so $DG_j^0(p)$ is invertible.
\end{proof}

\begin{lemma}\label{I:L7C}
(1) For every $q$ and every $k$ there are at most $M^n$ admissible $n$-paths of $F_k$ ending at $q$.
(2) Let $(P^a_k)_k$ and $(P^b_k)_k$ be admissible $n$-paths of $F_k$ ending at $q_k$, with $P^a_k\ne P^b_k$ for every
$k$. Then they do not converge, pointwise in $\Dp$, to the same limit sequence.
\end{lemma}

\begin{proof}
(1) A path ending at $q$ is obtained by choosing a predecessor of $q$, then one of that point, $n$ times; each state has
at most $M$ predecessors (Proposition~\ref{I:S5}(iv)(d)). The disc of each step is the disc of the next point, so a path
is the sequence of its points in $\Dp$.
(2) Let $i(k)<n$ be the largest index with $p^a_{i,k}\ne p^b_{i,k}$, and pass to a subsequence with $i(k)=i$. Then
$p^a_{i+1,k}=p^b_{i+1,k}$ lies in some $D_j'$, so $p^a_{i,k}$ and $p^b_{i,k}$ are $G_j^k$-preimages of one point, both in
$\dom_j$. If both converged to the same point of $\Dp$, then for $k$ large they would lie in the same disc within
$\delta_0$ of each other, and injectivity of $G_j^k$ on the ball of radius $\delta_0$ about $p^a_{i,k}$
(Proposition~\ref{I:S5}(iv)(c)) would give $p^a_{i,k}=p^b_{i,k}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{I:L7}]
Fix $n$ and $s$. Let $L:=\limsup_{h\to0}W_n(s;F_h)$ and choose $h_k\to0$, $h_k>0$, with $W_n(s;F_k)\to L$. $Z_n(q,\xi)$
is unchanged under $\xi\mapsto c\xi$, $c\ne0$, so choose $(q_k,\xi_k)$ with $|\xi_k|=1$ and
$Z_n(q_k,\xi_k;F_k)\ge\min(W_n(s;F_k)-1/k,\,k)$. It suffices to show that along a subsequence
$\lim Z_n(q_k,\xi_k;F_k)\le Z_n(q,\xi;F_0)$ for some $(q,\xi)$; this gives $L\le W_n(s;F_0)$ and excludes $L=\infty$.

$\Dp$ is a finite disjoint union of compact discs and the unit cosphere is compact, so along a subsequence $q_k\to q$ and
$\xi_k\to\xi$, $|\xi|=1$. By Lemma~\ref{I:L7C}(1) the number of admissible paths ending at $q_k$ is eventually a
constant $N'\le M^n$; list them as $P^1_k,\dots,P^{N'}_k$ and, by compactness, let each
$P^a_k=(p^a_{0,k},\dots,p^a_{n,k})$ converge to $P^a=(p^a_0,\dots,p^a_n)$, with $p^a_n=q$ and each $p^a_{i,k}$ eventually in
the disc of $p^a_i$.

By Lemma~\ref{I:L7B}, applied step by step, $p^a_{i+1}=G^0_{j_{i+1}}(p^a_i)$, each weight converges,
$\theta_{j_{i+1}}(F_kp^a_{i,k})\to\theta_{j_{i+1}}(F_0p^a_i)\ge0$, and each one-step derivative converges to an
invertible limit. So $DG^k(p^a_{0,k})\to DG^0(p^a_0)$, which is invertible; hence
$|\det DG^k(p^a_{0,k})|^{-1}\to|\det DG^0(p^a_0)|^{-1}<\infty$ and, as $DG^0(p^a_0)^t\xi\ne0$,
$(|\xi_k|/|DG^k(p^a_{0,k})^t\xi_k|)^{2s}\to(|\xi|/|DG^0(p^a_0)^t\xi|)^{2s}<\infty$. The term of $P^a_k$ converges to
\[
  \tau_a:=\prod_{i<n}\theta_{j_{i+1}}(F_0p^a_i)\cdot|\det DG^0(p^a_0)|^{-1}\cdot(|\xi|/|DG^0(p^a_0)^t\xi|)^{2s}.
\]
If some $\theta_{j_{i+1}}(F_0p^a_i)=0$, then $\tau_a=0$. Otherwise $P^a$ is an admissible $n$-path of $F_0$ ending at $q$,
and $\tau_a$ is its term in $Z_n(q,\xi;F_0)$. By Lemma~\ref{I:L7C}(2) the limits $P^a$ are pairwise distinct, so no
admissible path of $F_0$ is counted twice. All terms are non-negative, so
$\lim_kZ_n(q_k,\xi_k;F_k)=\sum_a\tau_a\le Z_n(q,\xi;F_0)\le W_n(s;F_0)$.
\end{proof}

\section{The Lasota--Yorke inequality}\label{I:sec:LY}

\begin{proposition}\label{I:P8}
Fix $s\in(0,\alpha)$ and $n$ with $W:=W_n(s;F_0)<1$ (Proposition~\ref{I:P6}). For every $\eta>0$ there are $C$ and
$h_0>0$ such that for $F=F_h$ with $0<h<h_0$, for $F=F_0$, and for every $u\in L^1(\Dp)$ with $[u]<\infty$,
\[
  [\cL_F^nu]^2\le(W_n(s;F_0)+\eta)[u]^2+C\|u\|_{L^1}^2 .
\]
\end{proposition}

Functions are real-valued. Throughout this section $s$, $n$ and $W$ are fixed as in the statement; $F$ ranges over
$\{F_0\}\cup\{F_h:0<h<h_1\}$ for an $h_1>0$ fixed in Lemma~\ref{I:branchgeom}.

\subsection{Words and branches}

A \emph{word} is $b=(i;j_1,\dots,j_n)$. For $p_0\in D_i$ put $p_k:=G_{j_k}(p_{k-1})$, $G_b:=G_{j_n}\circ\dots\circ G_{j_1}$
and $w_b(p_0):=\prod_{k<n}\theta_{j_{k+1}}(Fp_k)$, with the convention that the product is $0$ as soon as a factor is $0$
(later steps are then not needed); $G_j=h_j\circ F$ makes sense wherever $Fp\in B_j$, and $\theta_j(Fp)>0$ implies
$Fp\in\supp\theta_j\subset B_j$. By \eqref{eq:I:Ln}, with $u$ extended by $0$ off $\Dp$,
\begin{equation}\label{eq:I:words}
  \cL_F^nu(q)=\sum_b\ \sum_{p_0\in D_i':\ G_bp_0=q,\ w_b(p_0)>0}\ \frac{w_b(p_0)\,u(p_0)}{|\det DG_b(p_0)|}.
\end{equation}
Let $\rho_1$ be as in Proposition~\ref{I:S5}(iv) and $S_b:=\cl\{p_0\in D_i:\dist(p_0,D_i')\le\rho_1,\ w_b(p_0)>0\}$.

\begin{lemma}\label{I:branchgeom}
\leavevmode
\begin{enumerate}[label=\textup{(R\arabic*)},start=0]
\item For $F$ as above and $x\in D_i$, $\sum_{\text{words }b\text{ from }i}w_b(x)=1$; and $0\le\theta_j(Fp)\le1$.
\item There are $K\ge1$, $r_1>0$, $H$ and $h_1>0$ such that for $F\in\{F_0\}\cup\{F_h:0<h<h_1\}$, every word $b$ and
  every $s_0\in S_b$: every step of $b$ is defined on $B(s_0,2r_1)\subset D_i$, and $G_b$ is $C^{1+\alpha}$ and injective
  there; $\|DG_b\|,\|DG_b^{-1}\|\le K$ and $\|DG_b(x)-DG_b(y)\|\le K|x-y|^\alpha$; $w_b$ is $C^1$ with $|Dw_b|\le K$; and
  $|\det DG_b|^{-1}$ is $\alpha$-H\"older with constant at most $H$.
\item For each $j$ and each $p^*\in\bigsqcup_iD_i$ with $\theta_j(F_0p^*)>0$, and $h_k\to0$, $p_k\to p^*$:
  $G_j^{F_{h_k}}(p_k)\to G_j^{F_0}(p^*)$ and $DG_j^{F_{h_k}}(p_k)\to DG_j^{F_0}(p^*)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(R0) Every point $p$ of a disc $D_l$ lies in $U$, so $Fp\in F(U)\subset U_2$ (Proposition~\ref{I:S5}(iv)(a)) and
$\sum_j\theta_j(Fp)=1$; and $p_k\in D_{j_k}$ whenever it is defined. Induction on $n$ gives the sum.

(R1) Let $s_0\in S_b$. By closedness, $Fp_k(s_0)\in\supp\theta_{j_{k+1}}$ for $k<n$; for $k\ge1$,
$p_k(s_0)\in h_{j_k}(\supp\theta_{j_k})\subset D_{j_k}'$, and $\dist(s_0,D_i')\le\rho_1$. So $p_k(s_0)\in\dom^+_{j_{k+1}}$
for every $k<n$. Let $K_0$, $H_0$, $r_2\le\rho_1$, $\delta_0$ be as in Proposition~\ref{I:S5}(iv) and choose $r_1$ with
$2r_1K_0^n\le\min(r_2,\delta_0)$. Inductively, $p_k$ maps $B(s_0,2r_1)$ into $B(p_k(s_0),2r_1K_0^k)$, which lies in the
$r_2$-neighbourhood of $\dom^+_{j_{k+1}}$ in $D_{j_k}$ (the ball is convex and $G_{j_k}$ is $K_0$-Lipschitz there), and
$G_{j_{k+1}}$ is injective on it, since its radius is at most $\delta_0$. $B(s_0,2r_1)\subset D_i$ because
$2r_1+\rho_1<\dist(D_i',\partial D_i)$. So $G_b$ is defined, $C^{1+\alpha}$ and injective on $B(s_0,2r_1)$, with
$\|DG_b^{\pm1}\|\le K_0^n$; $DG_b$ is a product of $n$ factors that are bounded and $\alpha$-H\"older along maps with
bounded derivative, hence $\alpha$-H\"older; on the ball $w_b$ is the product of the $C^1$ functions
$\theta_{j_{k+1}}\circ F\circ p_k$, with $C^3$ bounds on $F$ uniform in $h$; and $|\det DG_b|\ge K_0^{-2n}$ with $DG_b$
$\alpha$-H\"older. Take $K$ and $H$ to be the resulting bounds, which are uniform in $h$ by Proposition~\ref{I:S5}(iv).

(R2) Lemma~\ref{I:L7B} applies, since $\theta_j(F_{h_k}p_k)>0$ for $k$ large.
\end{proof}

\begin{lemma}\label{I:branches}
Let $r\le r_1/(8K)$ and let $q$ lie in the plane of a disc $D_j$. A \emph{branch of the word $b$ at $q$} is a map
$g\colon B(q,2r)\to D_i$ with $G_b\circ g=\id$, $g(B(q,2r))\subset B(s_0,r_1)$ for some $s_0\in S_b$, and
$g(B(q,2r))\cap S_b\ne\emptyset$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item every $p_0\in D_i'$ with $w_b(p_0)>0$ and $G_bp_0\in B(q,2r)$ equals $g(G_bp_0)$ for exactly one branch $g$ of $b$
  at $q$;
\item distinct branches of $b$ at $q$ have disjoint images, and their centres $a_g:=g(q)$ are pairwise at distance at
  least $r_1/2$;
\item the number of branches at $q$, over all words, is at most a constant $N_1$ independent of $q$, $r$ and $h$;
\item $g(B(q,\rho'))\subset B(a_g,K\rho')$ for $\rho'\le2r$; $Dg=(DG_b\circ g)^{-1}$; and the distance from
  $g(\bar B(q,r))$ to $\partial g(B(q,2r))$ is at least $r/K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $p_0\in S_b$. By Lemma~\ref{I:branchgeom}, $G_b$ is $C^1$ and injective on $B(p_0,2r_1)$ with $\|DG_b^{-1}\|\le K$,
so its image contains $B(G_bp_0,2r_1/K)\supset B(q,2r)$ (quantitative inverse function theorem). The local inverse on
$B(q,2r)$ is $K$-Lipschitz, so its image lies in $B(p_0,4Kr)\subset B(p_0,r_1)$, and it contains $p_0$: it is a branch.
Two branches that agree at one point agree on an open and closed subset of the connected ball $B(q,2r)$ (by local
injectivity of $G_b$), so they coincide.
(b) Disjointness follows in the same way. If $a,a'$ are centres of two branches, $a$ lies within $r_1/2$ of a point
$s\in S_b$ (the image has diameter at most $4Kr\le r_1/2$ and meets $S_b$); if $|a-a'|<r_1/2$, both lie in $B(s,r_1)$,
where $G_b$ is injective, so $a=a'$.
(c) By (b), a word has at most $C/r_1^2$ branches at $q$, by the bounded area of $D_i$; there are $J^{n+1}$ words.
(d) From $\|Dg\|\le K$ and convexity of balls; for the last claim, a point $y$ of $\partial g(B(q,2r))$ has
$|G_by-x|\ge r$ for $|x-q|\le r$, and $G_b$ is $K$-Lipschitz.
\end{proof}

By \eqref{eq:I:words} and Lemma~\ref{I:branches}(a), for $v:=\cL_F^nu$ and $x\in B(q,2r)$,
\begin{equation}\label{eq:I:branchsum}
  v(x)=\sum_gw_b(gx)\,|\det Dg(x)|\,u(gx),
\end{equation}
the sum over all branches $g$ at $q$ of all words, with $u$ extended by $0$ off $\Dp$; a point $g(x)\notin D_i'$
contributes $0$, and so does $w_b(gx)=0$. In particular $\|v\|_{L^2}\le C\|u\|_{L^2}$: by Cauchy--Schwarz over the at
most $N_1$ branches, $\int_{B(q,r)}|v|^2\le N_1K^2\sum_g\int_{g(B(q,2r))}|u|^2$, and summing over the balls of the grid
used below (each point lies in boundedly many of the sets $g(B(q,2r))$, see step 2 of the assembly) gives the bound.

\subsection{Seminorm identities}

Write $\hat v(\zeta)=\int v(x)e^{-ix\cdot\zeta}dx$. For an invertible linear map $B$ of $\RR^2$ let
$[v]_B^2:=\iint|v(x)-v(y)|^2|B(x-y)|^{-2-2s}\,dx\,dy$, so $[v]=[v]_{\id}$.

\begin{lemma}[Anisotropic Fourier form]\label{I:fourier}
For $v\in L^2(\RR^2)$,
\[
  [v]_B^2=(2\pi)^{-2}c_s|\det B|^{-1}\int|B^{-t}\zeta|^{2s}|\hat v(\zeta)|^2\,d\zeta,
\]
where
$c_s:=\int|e^{iz\cdot e_1}-1|^2|z|^{-2-2s}dz\in(0,\infty)$. In particular, for invertible $A$,
\begin{equation}\label{eq:I:fourierA}
  (2\pi)^{-2}c_s\int|A^t\zeta|^{2s}|\hat X(\zeta)|^2\,d\zeta=|\det A|^{-1}[X]_{A^{-1}}^2 .
\end{equation}
\end{lemma}

\begin{proof}
Put $y=x+z$ and use Plancherel in $x$:
$[v]_B^2=\int dz\,|Bz|^{-2-2s}(2\pi)^{-2}\int|e^{iz\cdot\zeta}-1|^2|\hat v(\zeta)|^2d\zeta$. Substituting $z=B^{-1}z'$,
$\int|e^{iz\cdot\zeta}-1|^2|Bz|^{-2-2s}dz=|\det B|^{-1}\int|e^{iz'\cdot B^{-t}\zeta}-1|^2|z'|^{-2-2s}dz'
=|\det B|^{-1}c_s|B^{-t}\zeta|^{2s}$ by rotation invariance and scaling. $c_s$ is finite because $0<s<1$. For $B=\id$
this is the Fourier form of the Gagliardo seminorm \cite{dinezza}. With $B=A^{-1}$ we get \eqref{eq:I:fourierA}.
\end{proof}

\begin{lemma}[Interpolation]\label{I:interp}
For $u\in L^1(\RR^2)$ with $[u]<\infty$ and every $\epsilon>0$: $u\in L^2$ and
$\|u\|_{L^2}^2\le\epsilon[u]^2+C_\epsilon\|u\|_{L^1}^2$.
\end{lemma}

\begin{proof}
For a.e.\ $z$, $u(\cdot+z)-u$ lies in $L^1$, and in $L^2$ since
$\int dz\,|z|^{-2-2s}\|u(\cdot+z)-u\|_{L^2}^2=[u]^2<\infty$; its Fourier transform is $(e^{iz\cdot\zeta}-1)\hat u$. So
Plancherel applies to the differences and Tonelli gives $[u]^2=(2\pi)^{-2}c_s\int|\zeta|^{2s}|\hat u|^2$ without assuming
$u\in L^2$. Let $R>0$. Then $\hat u\in L^2$: it is bounded by $\|u\|_{L^1}$ on $\{|\zeta|\le R\}$, and
$\int_{|\zeta|>R}|\hat u|^2\le R^{-2s}(2\pi)^2c_s^{-1}[u]^2$. A function in $L^1$ whose Fourier transform lies in $L^2$
lies in $L^2$, with $(2\pi)^2\|u\|_{L^2}^2=\|\hat u\|_{L^2}^2$. Hence
$(2\pi)^2\|u\|_{L^2}^2=\int_{|\zeta|\le R}|\hat u|^2+\int_{|\zeta|>R}|\hat u|^2\le\pi R^2\|u\|_{L^1}^2+R^{-2s}(2\pi)^2c_s^{-1}[u]^2$.
Choose $R$ with $c_s^{-1}R^{-2s}=\epsilon$.
\end{proof}

\begin{lemma}[Localisation of the output]\label{I:locout}
Let $\tilde\psi\ge0$ be smooth with support in $B(0,1)$ and $\sum_{m\in\grid}\tilde\psi(\cdot-m)>0$, where
$\grid:=\frac12\ZZ^2$, and $\psi:=\tilde\psi/(\sum_m\tilde\psi(\cdot-m)^2)^{1/2}$, so that $\sum_m\psi(y-m)^2=1$ for
all $y$. Let $N_0$ be the maximal number of $m$ with $\psi(y-m)\ne0$, and $\psi_m(x):=\psi(x/r-m)$. For real
$v\in L^2(\RR^2)$, $\bigl|[v]^2-\sum_m[\psi_mv]^2\bigr|\le C_0r^{-2s}\|v\|_{L^2}^2$ with $C_0=C_0(\psi,s)$.
\end{lemma}

\begin{proof}
Since $\sum_m\psi_m^2\equiv1$, $\sum_m\psi_m(x)\psi_m(y)=1-\frac12\sum_m(\psi_m(x)-\psi_m(y))^2$, so pointwise
$\sum_m(\psi_m(x)v(x)-\psi_m(y)v(y))^2=(v(x)-v(y))^2+v(x)v(y)\sum_m(\psi_m(x)-\psi_m(y))^2$. Moreover
$\sum_m(\psi_m(x)-\psi_m(y))^2\le2N_0\min(\|D\psi\|_\infty^2|x-y|^2/r^2,4)$. Use $|v(x)v(y)|\le\frac12(v(x)^2+v(y)^2)$
and $\int\min(c|z|^2/r^2,4)|z|^{-2-2s}dz=C(c)r^{-2s}$. All integrands are non-negative except the last term, which is
absolutely integrable, so the inequality holds in both directions, $[v]=\infty$ allowed.
\end{proof}

\begin{lemma}[Weighted localisation of the input]\label{I:locin}
Let $\Psi_k\colon\RR^2\to\RR$ with $|\Psi_k|\le1$, $\mathrm{Lip}(\Psi_k)\le L$, at most $N_2$ of them non-zero at any
point, $c_k\in[0,2]$, and $\sum_kc_k\Psi_k(x)^2\le1+\delta'$ for all $x$. Then for every $\delta>0$ and real
$u\in L^2$ with $[u]<\infty$,
$\sum_kc_k[\Psi_ku]^2\le(1+\delta)(1+\delta')[u]^2+C(\delta,N_2,s)L^{2s}\|u\|_{L^2}^2$.
\end{lemma}

\begin{proof}
$\Psi_ku(x)-\Psi_ku(y)=\Psi_k(x)(u(x)-u(y))+u(y)(\Psi_k(x)-\Psi_k(y))$. Square with
$(a+b)^2\le(1+\delta)a^2+(1+1/\delta)b^2$ and sum with the weights $c_k$: the first part gives at most
$(1+\delta)(1+\delta')|u(x)-u(y)|^2$, the second at most $(1+1/\delta)u(y)^2\cdot2\cdot2N_2\min(L^2|x-y|^2,4)$.
Integrate against $|x-y|^{-2-2s}$.
\end{proof}

\begin{lemma}[H\"older multiplier]\label{I:holder}
Let $V\subset\RR^2$ be open with $\mathrm{diam}\,V\le1$, $\beta\in L^2$ with $\beta=0$ outside $S\subset V$, and
$\varrho\colon V\to\RR$ with $|\varrho(x)-\varrho(y)|\le H'|x-y|^\alpha$ on $V$ and $|\varrho|\le R$ on $S$. Extend
$\varrho\beta$ by $0$ outside $V$. Then for every $\delta>0$
\[
  [\varrho\beta]^2\le(1+\delta)R^2[\beta]^2+(1+1/\delta)H'^2\,\frac{2\pi(\mathrm{diam}\,V)^{2\alpha-2s}}{2\alpha-2s}\,
  \|\beta\|_{L^2}^2 .
\]
\end{lemma}

\begin{proof}
Pointwise, $|\varrho\beta(x)-\varrho\beta(y)|\le R|\beta(x)-\beta(y)|+1_{x,y\in V}|\beta(y)||\varrho(x)-\varrho(y)|$: if
$\beta(x)\ne0$ write $\varrho(x)(\beta(x)-\beta(y))+\beta(y)(\varrho(x)-\varrho(y))$ with $x\in S$, and if $y\notin V$
then $\beta(y)=0$; if $\beta(x)=0\ne\beta(y)$ the difference is $\varrho(y)(\beta(x)-\beta(y))$ with $y\in S$; if both
vanish it is $0$. Square, and integrate the second term over $x\in V$: $\int_{|z|\le\mathrm{diam}V}|z|^{2\alpha-2-2s}dz$
is finite because $\alpha>s$.
\end{proof}

\subsection{Uniform semicontinuity}

For $\rho\ge0$, $q$ in the plane of a disc and $\xi\ne0$ let
\[
  Z^{(\rho)}_F(q,\xi):=\sum_b\ \sum_{\substack{p_0\in D_i,\ \dist(p_0,D_i')\le\rho,\\ w_b(p_0)>0,\ G_bp_0=q}}
  w_b(p_0)\,|\det DG_b(p_0)|^{-1}\Bigl(\frac{|\xi|}{|DG_b(p_0)^t\xi|}\Bigr)^{2s},
\]
and $\hat W(\rho,F):=\sup_{q,\xi}Z^{(\rho)}_F(q,\xi)$.
Since $D_j'$ is closed and $h_j(\supp\theta_j)\subset D_j'$, $\hat W(0,F)=W_n(s;F)$, and $\hat W$ is non-decreasing in
$\rho$.

\begin{lemma}\label{I:lemG}
For every $\eta'>0$ there are $\rho_0>0$ and $h_0'>0$ with $\hat W(\rho_0,F)\le W_n(s;F_0)+\eta'$ for $F=F_0$ and for
$F=F_h$, $0<h<h_0'$.
\end{lemma}

\begin{proof}
Suppose not. Then there are $F_k\in\{F_0,F_{h_k}\}$ with $h_k\to0$, $\rho_k\to0$, and $q_k$, $\xi_k$ with $|\xi_k|=1$ (the
summand is homogeneous of degree $0$ in $\xi$), such that $Z^{(\rho_k)}_{F_k}(q_k,\xi_k)>W+\eta'$. For $\rho_k\le\rho_1$
every $p_0$ in the sum lies in $S_b$, so by Lemma~\ref{I:branchgeom}(R1) the $p_0$ of one word are pairwise at distance
at least $2r_1$, and the number of terms is bounded. Pass to a subsequence along which, for each word, the number of terms
is constant, each $p_0^{(k)}$ converges to some $p^*\in D_i'$ ($D_i'$ is closed and $\rho_k\to0$), $q_k\to q^*$ and
$\xi_k\to\xi^*$. Distinct terms of one word have distinct limits, being $2r_1$ apart; terms of distinct words are distinct
paths.

Follow one term along its path. At step $t$, suppose $p^{(k)}_{t-1}\to p^*_{t-1}$. If $\theta_{j_t}(F_0p^*_{t-1})=0$,
then $\theta_{j_t}(F_kp^{(k)}_{t-1})\to0$, since $F_k\to F_0$ uniformly and $\theta$ is continuous; the other weights
are at most $1$ by (R0), and $|\det DG_b|^{-1}(|\xi|/|DG_b^t\xi|)^{2s}\le K^{2+2s}$ by (R1); so the term tends to $0$.
Otherwise $\theta_{j_t}(F_0p^*_{t-1})>0$, and by (R2) $p^{(k)}_t\to p^*_t:=G^{F_0}_{j_t}(p^*_{t-1})$ and
$DG^{F_k}_{j_t}(p^{(k)}_{t-1})\to DG^{F_0}_{j_t}(p^*_{t-1})$. If no weight tends to $0$, the limit is an admissible
$n$-path of $F_0$ from $p^*\in\Dp$ to $q^*$; $DG_b^{F_k}(p^{(k)}_0)\to DG_b^{F_0}(p^*)$, which is invertible, and the
summand is continuous in $(DG,\xi)$ for $DG$ invertible and $|\xi|=1$; so the term converges to the corresponding term of
$Z_n(q^*,\xi^*;F_0)$. Hence $\limsup_kZ^{(\rho_k)}_{F_k}(q_k,\xi_k)\le Z_n(q^*,\xi^*;F_0)\le W$, a contradiction.
\end{proof}

\subsection{One output ball}

\begin{lemma}\label{I:lemH}
Let $u\in L^1(\Dp)$ be real with $[u]<\infty$ (so $u\in L^2$ by Lemma~\ref{I:interp}), $v:=\cL_F^nu$, and
$r\le\min(r_1/(8K),\rho_1/K)$ with $4Kr\le1$. Fix a disc $D_j$ and $m\in\grid$, with centre $q:=rm$, so that
$\supp\psi_m\subset B(q,r)$. For each branch $g$ at $q$ of a word $b$ put $V_g:=g(B(q,2r))$, $a_g:=g(q)$,
$A_g:=DG_b(a_g)$, $\Psi_g:=\psi_m\circ G_b$ on $V_g$ and $0$ off $V_g$, and $\varrho_g:=w_b/|\det DG_b|$ on $V_g$. Let
$H':=K^3+H$, $\tau:=K^2H'(Kr)^\alpha$ and $c_g:=w_b(a_g)+\tau$. Then for every $\delta>0$,
\[
  [\psi_mv]^2\le S_m\Bigl[(1+\varepsilon_3)(1+\delta)\sum_gc_g[\Psi_gu]^2+C(r,\delta)\sum_g\|u\|^2_{L^2(V_g)}\Bigr],
\]
where
\[
  S_m:=\sup_\zeta\sum_gc_g|\det A_g|^{-1}\Bigl(\frac{|\zeta|}{|A_g^t\zeta|}\Bigr)^{2s},
\]
the sums over the branches $g$ for which $X_g:=\psi_m\,(w_b\circ g)\,|\det Dg|\,(u\circ g)$ (on $B(q,2r)$, $0$
elsewhere) is not identically $0$. Here $\varepsilon_3=\varepsilon_3(r)\to0$ as $r\to0$, depending only on
$(K,\alpha,s)$, and $S_m\le\hat W(Kr,F)+\tau N_1K^{2+2s}$.
\end{lemma}

\begin{proof}
On $V_g$ ($\mathrm{diam}\le4Kr\le1$), $\varrho_g$ is $\alpha$-H\"older with constant $H'$, since $|w_b|\le1$, $w_b$ is
$K$-Lipschitz, $|\det DG_b|^{-1}\le K^2$ and $|\det DG_b|^{-1}$ is $\alpha$-H\"older with constant $H$; and
$|\varrho_g|\le\varrho_g(a_g)+H'(Kr)^\alpha$ on $g(\bar B(q,r))\subset B(a_g,Kr)$. By \eqref{eq:I:branchsum},
$\psi_mv=\sum_gX_g$. If $X_g\not\equiv0$ then $g(B(q,r))$ meets $D_i'$, so $\dist(a_g,D_i')\le Kr$.

\emph{Step 1 (Fourier Cauchy--Schwarz).} Put $\omega_g(\zeta):=c_g|\det A_g|^{-1}(|\zeta|/|A_g^t\zeta|)^{2s}$. By
Lemma~\ref{I:fourier} with $B=\id$, $|\sum\hat X_g|^2\le(\sum\omega_g)(\sum|\hat X_g|^2/\omega_g)$ and
\eqref{eq:I:fourierA},
\begin{align*}
  [\psi_mv]^2&=(2\pi)^{-2}c_s\int|\zeta|^{2s}\Bigl|\sum_g\hat X_g\Bigr|^2\\
  &\le S_m\sum_gc_g^{-1}|\det A_g|(2\pi)^{-2}c_s\int|A_g^t\zeta|^{2s}|\hat X_g|^2=S_m\sum_gc_g^{-1}[X_g]^2_{A_g^{-1}}.
\end{align*}

\emph{Step 2 (nonlinearity, in real space).} Write $A=A_g$, $X=X_g$, which vanishes outside $B(q,r)$. Pairs with one
point in $B(q,r)$ and the other outside $B(q,2r)$ have $|x-y|\ge r$ and $|A^{-1}(x-y)|\ge|x-y|/K$, so they contribute
at most $2K^{2+2s}(\pi/s)r^{-2s}\|X\|_{L^2}^2$. For pairs in $B(q,2r)^2$ substitute $x=G_bx'$, $y=G_by'$ with
$x',y'\in V_g\subset B(a_g,2Kr)\subset B(s_0,2r_1)$; then $X(G_bx')=(\varrho_g\Psi_gu)(x')=:\Phi_g(x')$. By (R1),
$|A^{-1}(G_bx'-G_by')-(x'-y')|\le K\cdot K(2Kr)^\alpha|x'-y'|=:\varepsilon_1|x'-y'|$, and
$|\det DG_b(x')|\le(1+\varepsilon_2)|\det A|$ with $\varepsilon_2\le2K^4(2Kr)^\alpha+K^4(2Kr)^{2\alpha}$, because
$|\det M-\det A|\le2\|A\|\|M-A\|+\|M-A\|^2$ for $2\times2$ matrices and $|\det A|\ge K^{-2}$. Hence, with
$1+\varepsilon_3:=(1-\varepsilon_1)^{-2-2s}(1+\varepsilon_2)^2$,
\[
  [X_g]^2_{A_g^{-1}}\le(1+\varepsilon_3)|\det A_g|^2[\Phi_g]^2+2K^{2+2s}(\pi/s)r^{-2s}\|X_g\|_{L^2}^2 .
\]

\emph{Step 3 (weights).} Lemma~\ref{I:holder} with $V=V_g$, $\beta=\Psi_gu$, $S=g(\bar B(q,r))$ and
$R=\varrho_g(a_g)+H'(Kr)^\alpha$ gives
$[\Phi_g]^2\le(1+\delta)R^2[\Psi_gu]^2+(1+1/\delta)H'^2C r^{2\alpha-2s}\|u\|^2_{L^2(V_g)}$. Since
$\varrho_g(a_g)=w_b(a_g)/|\det A_g|$ and $|\det A_g|\le K^2$, $|\det A_g|R\le w_b(a_g)+\tau=c_g$, so
$c_g^{-1}|\det A_g|^2R^2\le c_g$. For the lower-order terms use $c_g^{-1}\le1/\tau$, $|\det A_g|\le K^2$ and
$\|X_g\|_{L^2}^2\le K^6\|u\|^2_{L^2(V_g)}$. This gives the inequality, with $C(r,\delta)$ depending only on $K$, $H$, $s$,
$\alpha$, $r$, $\delta$.

\emph{Step 4 ($S_m$).} The centres $a_g$ of one word are distinct preimages of $q$ (Lemma~\ref{I:branches}(b)) with
$\dist(a_g,D_i')\le Kr\le\rho_1$. The terms $w_b(a_g)|\det A_g|^{-1}(\cdots)^{2s}$ with $w_b(a_g)>0$ are terms of
$Z^{(Kr)}_F(q,\zeta)$, and the others vanish. The $\tau$-part is at most $\tau N_1K^2K^{2s}$ by Lemma~\ref{I:branches}(c),
since $|\det A|^{-1}\le K^2$ and $|\zeta|/|A^t\zeta|\le\|A^{-1}\|\le K$.
\end{proof}

\subsection{Proof of Proposition~\ref{I:P8}}

Let $\eta>0$, and let $F\in\{F_0\}\cup\{F_h:0<h<h_0\}$ with $h_0:=\min(h_1,h_0')$, where $h_0'$ and $\rho_0$ are given by
Lemma~\ref{I:lemG} with $\eta'=\eta/4$. Let $u\in L^1(\Dp)$ with $[u]<\infty$ and $v:=\cL_F^nu$.

1. \emph{Output localisation.} Lemma~\ref{I:locout} on each output disc gives
$[v]^2\le\sum_m[\psi_mv]^2+C_0r^{-2s}\|v\|_{L^2}^2$, and $\|v\|_{L^2}^2\le C\|u\|_{L^2}^2$.

2. \emph{The balls.} By Lemma~\ref{I:lemH}, with $S:=\sup_mS_m\le W+\eta/4+\tau N_1K^{2+2s}$ once $Kr\le\rho_0$,
\[
  \sum_m[\psi_mv]^2\le S(1+\varepsilon_3)(1+\delta)\sum_{m,g}c_g[\Psi_{m,g}u]^2+C(r,\delta)\sum_{m,g}\|u\|^2_{L^2(V_g)} .
\]
Each $x$ lies in $V_g$ for at most $64J^{n+1}$ pairs $(m,g)$: for one word and one $m$ the branch images are disjoint, and
$x\in V_g$ forces $|m-G_bx/r|<2$, which holds for at most $64$ points $m$ of $\grid=\frac12\ZZ^2$ (they lie in an open
square of side $4$). So the last sum is at most
$C\|u\|_{L^2}^2$.

3. \emph{Input localisation.} Apply Lemma~\ref{I:locin} on each input disc $D_i$ to the family $\{\Psi_{m,g}\}$ of the
branches of words from $i$, with weights $c_g\le1+\tau\le2$ (we take $\tau\le1$). The family satisfies
$|\Psi_{m,g}|\le1$; $\mathrm{Lip}(\Psi_{m,g})\le K\max(\|D\psi\|_\infty,1)/r$, also for the extension by $0$: within $V_g$ the bound
$K\|D\psi\|_\infty/r$ holds along segments in the convex ball $B(s_0,r_1)$, where $G_b$ is defined and $K$-Lipschitz,
and $\Psi_{m,g}$ vanishes on the collar $V_g\setminus g(\bar B(q,r))$ of width at least $r/K$, so for $x$ in its support
and $y\notin V_g$, $|\Psi_{m,g}(x)-0|\le1\le(K/r)|x-y|$; at most
$N_2:=J^{n+1}N_0$ of them are non-zero at a point; and for every $x$,
\[
  \sum c_g\Psi_{m,g}(x)^2\le\sum_b\bigl(w_b(x)+K^2r+\tau\bigr)\sum_m\psi_m(G_bx)^2\le1+J^{n+1}(K^2r+\tau)=:1+\delta'.
\]
The middle bound holds because $\Psi_{m,g}(x)\ne0$ forces $x\in B(a_g,Kr)\subset B(s_0,r_1)$, where $|Dw_b|\le K$, so
$w_b(a_g)\le w_b(x)+K^2r$; the last because $\sum_m\psi_m^2=1$ and $\sum_bw_b(x)=1$ on $D_i$ by (R0). Hence
$\sum c_g[\Psi_{m,g}u]^2\le(1+\delta)(1+\delta')[u]^2+C(\delta)r^{-2s}\|u\|_{L^2}^2$.

4. \emph{Together.}
$[\cL_F^nu]^2\le(W+\eta/4+\tau N_1K^{2+2s})(1+\varepsilon_3)(1+\delta)^2(1+\delta')[u]^2+C_1(r,\delta)\|u\|_{L^2}^2$.

5. \emph{Choice of parameters.} $K$, $r_1$, $\rho_1$, $H$, $N_1$, $N_0$, $J$, $n$, $s$, $\alpha$ do not depend on $h$.
Choose $r$ so small that $Kr\le\min(\rho_0,\rho_1)$, $r\le r_1/(8K)$, $4Kr\le1$, $\tau\le1$,
$\tau N_1K^{2+2s}\le\eta/4$ and $(W+\eta/2)(1+\varepsilon_3)(1+\delta')\le W+5\eta/8$; this is possible since $W\le1$ and
$\varepsilon_3,\delta'\to0$ as $r\to0$. Then choose $\delta$ with
$(W+\eta/2)(1+\varepsilon_3)(1+\delta)^2(1+\delta')\le W+3\eta/4$. Finally Lemma~\ref{I:interp} with
$\epsilon=\eta/(4C_1)$ gives $[\cL_F^nu]^2\le(W_n(s;F_0)+\eta)[u]^2+C\|u\|_{L^1}^2$ with $C:=C_1C_\epsilon$, for $F=F_0$
and for $F=F_h$, $0<h<h_0$. \qed

\section{Ces\`aro limits}\label{I:sec:cesaro}

\begin{corollary}\label{I:C9}
Let $s\in(0,\alpha)$ and $n$ be as in Proposition~\ref{I:P8}. There are $C$ and $h_0>0$ such that for $0\le h<h_0$ and
$u\in L^1(\Dp)$ the averages $\frac1m\sum_{k<m}\cL_h^ku$ converge in $L^1$, as $m\to\infty$, to some $\Pi_hu$ with
$\cL_h\Pi_hu=\Pi_hu$, $\|\Pi_hu\|_{H^s}\le C\|u\|_{L^1}$, $\int\Pi_hu\,dA=\int u\,dA$, and $\Pi_hu\ge0$ when $u\ge0$.
\end{corollary}

Here $h=0$ means $F_0$ and $\cL_0=\cL_{F_0}$. In this section $\|\cdot\|$ is the norm of $L^1(\Dp)$. By
Lemma~\ref{I:duality}, $\cL_F$ is an $L^1$ contraction, positive and integral-preserving, for $F=F_0$ and for $F=F_h$ with
$h$ small. By Lemma~\ref{I:interp} with $\epsilon=1$, applied on each disc, there is $K_s$ with
\begin{equation}\label{eq:I:L2}
  \|u\|_{L^2}^2\le K_s(\|u\|^2+[u]^2)\qquad\text{for }u\in L^1(\Dp)\text{ with }[u]<\infty,
\end{equation}
using $\sum_j\|u_j\|_{L^1}^2\le\|u\|^2$.

\begin{lemma}\label{I:dense}
\textup{(a)} $\cS_s:=\{u\in L^1(\Dp):[u]<\infty\}$ is a dense linear subspace of $L^1(\Dp)$.
\textup{(b)} If $w_i\to w$ in $L^1(\Dp)$, then $[w]\le\liminf_i[w_i]$.
\end{lemma}

\begin{proof}
(a) $[\cdot]$ is a seminorm, being an $L^2$ norm of $(x,y)\mapsto v(x)-v(y)$, so $\cS_s$ is linear. $C_c^\infty(\interior D_j')$
is dense in $L^1(D_j')$, since $\partial D_j'$ is a circle and Lebesgue-null. For $\varphi\in C_c^\infty(\RR^2)$ with support
$K'$, $|\varphi(x)-\varphi(y)|\le\min(\mathrm{Lip}\,\varphi\,|x-y|,2\|\varphi\|_\infty)$, and the integrand vanishes unless
$x$ or $y$ lies in $K'$, so
$[\varphi]^2\le2\int_{K'}\int_{\RR^2}\min(\mathrm{Lip}(\varphi)^2|x-y|^2,4\|\varphi\|_\infty^2)|x-y|^{-2-2s}\,dy\,dx<\infty$,
as $0<s<1$.
(b) Choose a subsequence along which $[w_i]\to\liminf[w_i]$, then a further one converging a.e., and apply Fatou's lemma
to the double integral.
\end{proof}

\begin{lemma}[Iterated Lasota--Yorke]\label{I:iterLY}
Put $\eta:=(1-W_n(s;F_0))/2$, $\varrho:=W_n(s;F_0)+\eta<1$, and let $C_{\mathrm{LY}}$, $h_{\mathrm{LY}}$ be the constants $C$, $h_0$ of
Proposition~\ref{I:P8} for this $\eta$. Let $L:=\cL_F^n$ with $F=F_0$ or $F=F_h$, $0<h<h_{\mathrm{LY}}$. For $u\in\cS_s$ and $k\ge0$,
$L^ku\in\cS_s$ and
\[
  [L^ku]^2\le\varrho^k[u]^2+C'\|u\|^2,\qquad C':=C_{\mathrm{LY}}/(1-\varrho);
\]
hence $[L^ku]\le\varrho^{k/2}[u]+\sqrt{C'}\|u\|$. $C'$ depends on $F_0$, $s$ and $n$ only.
\end{lemma}

\begin{proof}
Induction on $k$. Proposition~\ref{I:P8} applied to $L^ku\in\cS_s$ gives $[L^{k+1}u]^2\le\varrho[L^ku]^2+C_{\mathrm{LY}}\|L^ku\|^2$, and
$\|L^ku\|\le\|u\|$. So $[L^{k+1}u]^2\le\varrho^{k+1}[u]^2+(\varrho C'+C_{\mathrm{LY}})\|u\|^2=\varrho^{k+1}[u]^2+C'\|u\|^2$.
\end{proof}

\begin{lemma}[Mean ergodic step]\label{I:meanerg}
Let $F$ and $L$ be as in Lemma~\ref{I:iterLY}. For every $v\in L^1(\Dp)$, $A_qv:=\frac1q\sum_{i<q}L^iv$ converges in $L^1$
as $q\to\infty$ to some $Pv$, with $LPv=Pv$, $\|Pv\|\le\|v\|$ and $[Pv]\le\sqrt{C'}\|v\|$.
\end{lemma}

\begin{proof}
(1) Let $u\in\cS_s$. By Lemma~\ref{I:iterLY} and the triangle inequality for $[\cdot]$,
$[A_qu]\le\frac1q\sum_{i<q}[L^iu]\le[u]/(q(1-\varrho^{1/2}))+\sqrt{C'}\|u\|$, bounded in $q$. With $\|A_qu\|\le\|u\|$
and \eqref{eq:I:L2}, $(A_qu)_q$ is bounded in $L^2(\Dp)$, so a subsequence converges weakly in $L^2$ to some $y$; since
$\Dp$ has finite area, $L^\infty\subset L^2$, and $A_{q_i}u\to y$ weakly in $L^1$ too.

(2) $Ly=y$: $LA_qu-A_qu=(L^qu-u)/q\to0$ in $L^1$, and $L$ is $L^1$-bounded, hence weakly continuous; so
$Ly-y=\text{weak-}\lim(LA_{q_i}u-A_{q_i}u)=0$.

(3) $u-y$ lies in the $L^1$-closure of $(I-L)L^1$. Otherwise the Hahn--Banach theorem gives $\psi\in(L^1)^*$ with $\psi=0$
on $(I-L)L^1$ and $\psi(u-y)\ne0$. Then $\psi\circ L=\psi$, so $\psi(A_qu)=\psi(u)$ for all $q$, and
$\psi(y)=\lim\psi(A_{q_i}u)=\psi(u)$, a contradiction.

(4) For $w=(I-L)z$, $\|A_qw\|=\|z-L^qz\|/q\le2\|z\|/q\to0$; since $\|A_q\|\le1$, $A_qw\to0$ for every $w$ in the closure.
So $A_qu=A_qy+A_q(u-y)=y+o(1)$ in $L^1$. Put $Pu:=y$. By Lemma~\ref{I:dense}(b) and (1),
$[Pu]\le\liminf_q[A_qu]\le\sqrt{C'}\|u\|$.

(5) Let $v\in L^1$ be arbitrary. Given $\epsilon>0$ choose $u\in\cS_s$ with $\|v-u\|<\epsilon$ (Lemma~\ref{I:dense}(a)). Then
$\|A_qv-A_qu\|<\epsilon$ for all $q$ and $(A_qu)$ is Cauchy in $L^1$, so $(A_qv)$ is Cauchy and converges to some $Pv$, with
$\|Pv\|\le\|v\|$ and $LPv=Pv$ ($L$ is continuous and $LA_qv-A_qv\to0$). $P$ is linear with $\|P\|\le1$, so for
$u_i\in\cS_s$ with $u_i\to v$, $Pu_i\to Pv$ in $L^1$, and Lemma~\ref{I:dense}(b) gives
$[Pv]\le\liminf\sqrt{C'}\|u_i\|=\sqrt{C'}\|v\|$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{I:C9}]
Let $h_0:=h_{\mathrm{LY}}$, shrunk if necessary so that the chain and the operator are defined for $F_h$, $0<h<h_0$. Let
$0\le h<h_0$, $\cL:=\cL_h$, $L:=\cL^n$, $u\in L^1(\Dp)$ and $B_mu:=\frac1m\sum_{k<m}\cL^ku$.

\emph{Convergence.} $\sum_{k<qn}\cL^k=\sum_{r<n}\cL^r\sum_{i<q}L^i$, so $B_{qn}u=\frac1n\sum_{r<n}\cL^rA_qu\to\Pi u:=
\frac1n\sum_{r<n}\cL^rPu$ by Lemma~\ref{I:meanerg}, each $\cL^r$ being an $L^1$ contraction. For $qn\le m<(q+1)n$,
$B_mu-B_{qn}u=(qn/m-1)B_{qn}u+\frac1m\sum_{qn\le k<m}\cL^ku$ has $L^1$ norm at most $2n\|u\|/m\to0$.

\emph{Invariance.} $\cL B_mu-B_mu=(\cL^mu-u)/m\to0$ in $L^1$, and $\cL$ is $L^1$-continuous, so $\cL\Pi u=\Pi u$.

\emph{Integral and sign.} $\int B_mu\,dA=\int u\,dA$, and $B_mu\ge0$ if $u\ge0$; both pass to the $L^1$ limit. Also
$\|\Pi u\|\le\|u\|$.

\emph{The bound in $H^s$.} From $\cL\Pi u=\Pi u$ we get $L\Pi u=\Pi u$, so $A_q(\Pi u)=\Pi u$ for every $q$ and
$P(\Pi u)=\Pi u$. Lemma~\ref{I:meanerg} gives $[\Pi u]=[P(\Pi u)]\le\sqrt{C'}\|\Pi u\|\le\sqrt{C'}\|u\|$, and
\eqref{eq:I:L2} gives $\|\Pi u\|_{H^s}^2\le(K_s+1)(1+C')\|u\|^2$. So $C:=((K_s+1)(1+C'))^{1/2}$ works; it depends on $s$, $n$
and $F_0$, through $C_{\mathrm{LY}}$ and $W_n(s;F_0)$, and not on $h$ or $u$.
\end{proof}

\section{One invariant density for the flow, and a zero--one law}\label{I:sec:zeroone}

\subsection{At most one invariant density for $F_0$}

\begin{lemma}\label{I:L10}
There is at most one $\rho\in L^1(\Dp)$ with $\rho\ge0$, $\int\rho\,dA=1$ and $\cL_{F_0}\rho=\rho$.
\end{lemma}

By Corollary~\ref{I:C9} at $h=0$ there is one: $\Pi_0u$ for $u$ the normalised area on $\Dp$. In this subsection $F=F_0$.

\begin{lemma}[The basin of $F_0$]\label{I:basinF0}
Let $\cB_0$ be the set of $x\in U$ with $\frac1n\sum_{k<n}\delta_{F_0^kx}\to\mu$ weak-$*$. Then every $x\in U$ in the basin of
$\mu$ for the flow lies in $\cB_0$, $\Leb(U\setminus\cB_0)=0$, and $U\setminus\cB_0$ is plaque-saturated for $F_0$.
\end{lemma}

\begin{proof}
Let $x$ be in the flow basin, and $m$ a weak-$*$ limit point of $m_n:=\frac1n\sum_{k<n}\delta_{F_0^kx}$; $m$ is
$F_0$-invariant. Since $\frac1{nT}\int_0^{nT}\delta_{\flow^tx}\,dt=\frac1T\int_0^T\flow^s_*m_n\,ds$, letting $n\to\infty$
along the subsequence gives $\frac1T\int_0^T\flow^s_*m\,ds=\mu$. Each $\nu_s:=\flow^s_*m$ is $F_0$-invariant, as $\flow^s$
commutes with $F_0$, and $s\mapsto\nu_s$ is weak-$*$ continuous. The map $F_0$ is $\mu$-ergodic by the choice of $T$
(Proposition~\ref{I:S5}(iii)). Let $\cG$ be the set of points at which the $F_0$-Birkhoff averages of each $\psi$ in a
countable dense subset of $C(U)$ converge to $\int\psi\,d\mu$; $\mu(\cG)=1$ by Birkhoff's theorem. Then
$\frac1T\int_0^T\nu_s(\cG)\,ds=1$, so $\nu_s(\cG)=1$ for a.e.\ $s$. For such $s$, Birkhoff's theorem for $\nu_s$ and
dominated convergence give $\int\psi\,d\nu_s=\int\psi\,d\mu$ for the dense family, so $\nu_s=\mu$; by continuity
$\nu_0=m=\mu$. So $m_n\to\mu$.

$U$ lies in the topological basin of $\att$: $\flow^t(U)\subset U\subset U_0$, so the compact sets $\flow^t(U)$ decrease to
a subset of $\bigcap_t\flow^t(U_0)=\att$ (Theorem~\ref{imp:I1}(iii)) and eventually lie in every neighbourhood of $\att$. By
Theorem~\ref{imp:I2}, Lebesgue-a.e.\ point of $U$ lies in the flow basin, hence in $\cB_0$.

If $x\in\cB_0$, $y\in U$ and $y\in W^s_{F_0,4\varepsilon}(x)$, then $\pd(F_0^kx,F_0^ky)\le2\varepsilon\lambda^k$
(Proposition~\ref{I:S4}(b)), so the averages of every uniformly continuous function along the two orbits have the same
limit, and $y\in\cB_0$. By the symmetry of the plaque relation, $U\setminus\cB_0$ is plaque-saturated. It is Borel, as
the set where the averages of a countable dense family converge to given limits.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{I:L10}]
\emph{Step 1: the stationary chain and its orbit.} Let $\rho$ be an invariant probability density. By
Lemma~\ref{I:duality}, the chain started from $\rho\,dA$ has $\rho\,dA$ as the law of every $\st_k$, so by Kolmogorov's
extension theorem there is a stationary process $(\st_k)_{k\in\ZZ}$, $\st_k=(j_k,p_k)$, with one-dimensional law
$\rho\,dA$ and with the conditional law of $\st_{k+1}$ given $\sigma(\st_l:l\le k)$ equal to the transition kernel at
$\st_k$: $j_{k+1}=j$ with probability $\theta_j(F_0p_k)$ and $p_{k+1}=G_j(p_k)$. Almost surely it is an admissible
bi-infinite path. Let $(x_k)$ be its orbit (Proposition~\ref{I:S6}(b)): $x_k\in\att$, $F_0x_k=x_{k+1}$,
$\pd(p_k,x_k)\le2\varepsilon$, $p_k=h_{j_k}(x_k)$, and $x_k$ is a Borel function of $(\st_l)_{l<k}$. Let $\nu$ be the law of
$x_0$; it is $F_0$-invariant by stationarity.

\emph{Step 2: $\nu=\mu$.} Let $A_0:=U\setminus\cB_0$. By Lemma~\ref{I:basinF0} it is Borel, Lebesgue-null and
plaque-saturated, so $\Area(A_0\cap D_j')=0$ for every $j$ (Lemma~\ref{I:nullsat}). Since $p_0\in W^s_{F_0,4\varepsilon}(x_0)$
and both lie in $U$, saturation gives $x_0\in A_0\iff p_0\in A_0$, so $\PP(x_0\in A_0)=\PP(p_0\in A_0)=\int_{A_0\cap\Dp}\rho\,dA=0$.
So $\nu$-a.e.\ point is generic for $\mu$ under $F_0$, and for continuous $g$, by Birkhoff's theorem for $\nu$ and dominated
convergence, $\int g\,d\nu=\int\lim_n\frac1n\sum_{k<n}g\circ F_0^k\,d\nu=\int g\,d\mu$. So $\nu=\mu$.

\emph{Step 3: the chain given the orbit.} $F_0=\flow^T$ is invertible on $\att$, so $\cX:=\sigma(x_k:k\in\ZZ)=\sigma(x_0)$, and
$x_0=F_0^{-(k+1)}x_{k+1}$ is a Borel function of $(\st_l)_{l\le k}$, for every $k\in\ZZ$. Hence
$\cX\vee\sigma(\st_l:l\le k)=\sigma(\st_l:l\le k)$, and the conditional law of $\st_{k+1}$ given $\cX\vee\sigma(\st_l:l\le k)$
is still the transition kernel at $\st_k$. Since $p_k=h_{j_k}(x_k)$, the state is determined by $j_k$ and the orbit. For
$x\in\att$ let $I(x)$ be the set of $i$ with $x\in B_i$, $h_i(x)\in D_i'$ and $\pd(x,h_i(x))\le2\varepsilon$, and for
$i\in I(x)$ put $\Pi(x)_{ij}:=\theta_j(F_0h_i(x))$. Since $h_i(x)\in U$ and $F_0(U)\subset U_2$, $\Pi(x)_i$ is a probability vector.
If $i\in I(x)$ and $\Pi(x)_{ij}>0$, then $j\in I(F_0x)$: $F_0h_i(x)$ lies on the plaque of $F_0x$ within $2\varepsilon\lambda$,
and $h_j(F_0h_i(x))\in D_j'$ lies on the same plaque within $\varepsilon$ (Proposition~\ref{I:S5}(iv)(a)), so
$h_j(F_0x)=h_j(F_0h_i(x))$ and $\pd(F_0x,h_j(F_0x))\le2\varepsilon$. Let $\pi_k(x_0)$ be the conditional law of $j_k$ given
$\cX$, a probability vector carried by $I(x_k)$, since $p_k=h_{j_k}(x_k)\in D_{j_k}'$ with $\pd(p_k,x_k)\le2\varepsilon$. As
$x_k$ is $\cX$-measurable,
$\PP(j_{k+1}=j\,|\,\cX)=\EE[\theta_j(F_0p_k)\,|\,\cX]=\sum_i\pi_k(x_0)_i\,\Pi(x_k)_{ij}$, that is
$\pi_{k+1}=\pi_k\Pi(x_k)$. Hence, for $n\ge1$,
\begin{equation}\label{eq:I:condlaw}
  \pi_0(x_0)=\pi_{-n}(x_0)\,\Pi(x_{-n})\,\Pi(x_{-n+1})\cdots\Pi(x_{-1})\qquad\text{a.s.}
\end{equation}

\emph{Step 4: coupling.} For $i,i'\in I(x)$, both $F_0h_i(x)$ and $F_0h_{i'}(x)$ lie on the plaque of $F_0x$ within
$2\varepsilon\lambda$, so $|F_0h_i(x)-F_0h_{i'}(x)|\le4\varepsilon\lambda$ and
$|\Pi(x)_{ij}-\Pi(x)_{i'j}|\le4\varepsilon\lambda\,\mathrm{Lip}(\theta)\le1/(2J)$ (Proposition~\ref{I:S5}(iii)). Hence
$\sum_j\min(\Pi(x)_{ij},\Pi(x)_{i'j})=1-\frac12\sum_j|\Pi(x)_{ij}-\Pi(x)_{i'j}|\ge3/4\ge1/2$: two chains over the same orbit,
in states $i$ and $i'$, can be coupled to choose the same next disc $j$ with probability at least $1/2$, and when they do,
their next states coincide, both being $(j,h_j(x_{k+1}))$; afterwards they move together. In terms of laws: if $a,b$ are
probability vectors carried by $I(x)$, write $a-b=c^+-c^-$ with $c^\pm\ge0$ of mass $\sigma:=\frac12\|a-b\|_1$; then
$(a-b)\Pi(x)=\sigma^{-1}\sum_{i,i'}c^+_ic^-_{i'}(\Pi(x)_i-\Pi(x)_{i'})$ and
$\|\Pi(x)_i-\Pi(x)_{i'}\|_1=2(1-\sum_j\min(\Pi(x)_{ij},\Pi(x)_{i'j}))\le1$, so
$\|(a-b)\Pi(x)\|_1\le\frac12\|a-b\|_1$.

Now let $\rho'$ be a second invariant probability density, with process $(\st_k')$, orbit $(x_k')$ and conditional laws
$\pi_k'$. By Step~2 both $x_0$ and $x_0'$ have law $\mu$, and the $\pi_k$, $\pi_k'$ are Borel functions on $\att$ defined
$\mu$-a.e.; \eqref{eq:I:condlaw} holds for both, with $x_{-l}=F_0^{-l}x_0$. Applying the contraction $n$ times,
$\|\pi_0(x)-\pi_0'(x)\|_1\le2\cdot2^{-n}$ for $\mu$-a.e.\ $x$ and every $n$, so $\pi_0=\pi_0'$ $\mu$-a.e. Finally, since
$p_0=h_{j_0}(x_0)$, for every Borel $B\subset\Dp$
\[
  \int_B\rho\,dA=\PP(\st_0\in B)=\int\sum_j\pi_0(x)_j\,1_B(j,h_j(x))\,d\mu(x),
\]
and the same with $\rho'$ and $\pi_0'$. So $\rho=\rho'$ a.e.
\end{proof}

\subsection{The zero--one law}

\begin{proposition}\label{I:P11}
There is $h_0>0$ such that for $0<h<h_0$: every Borel set $Y\subset U$ that is invariant on $U$, that is $x\in Y\iff F_hx\in Y$
for $x\in U$, and plaque-saturated for $F_h$, has $\Leb(Y)=0$ or $\Leb(Y)=\Leb(U)$.
\end{proposition}

Let $h_1>0$ be such that for $0<h<h_1$ Corollary~\ref{I:C9} holds (constant $C$) and all statements of
Section~\ref{sec:setting} hold for $F_h$; in particular $F_h(U)\subset U_2$ and $\det DF_h\ne0$ on $U$ (since $F_h\to F_0$ in
$C^1(U)$ and $\det D\flow^T\ne0$ on the compact $U$). In Lemmas~\ref{I:P11comp}--\ref{I:P11two}, $0<h<h_1$, $F=F_h$, and
$Y$ is as in Proposition~\ref{I:P11}; $\tilde Y:=\bigsqcup_j(Y\cap D_j')\subset\Dp$.

\begin{lemma}\label{I:P11comp}
$U\setminus Y$ is Borel, invariant on $U$ and plaque-saturated for $F$.
\end{lemma}

\begin{proof}
For $x\in U$, $Fx\in U$, and $x\notin Y\iff Fx\notin Y$. Let $x\in U\setminus Y$, $y\in U$ and $y\in W^s_{F,4\varepsilon}(x)$. If
$y\in Y$, then $x\in W^s_{F,4\varepsilon}(y)$ by symmetry, and $x\in U$, so $x\in Y$, a contradiction.
\end{proof}

\begin{lemma}\label{I:P11chain}
If $u\in L^1(\Dp)$ vanishes a.e.\ off $\tilde Y$, so does $\cL_Fu$. The same holds with $\Dp\setminus\tilde Y$ in place of
$\tilde Y$.
\end{lemma}

\begin{proof}
Let $p\in\tilde Y$ and $\theta_j(Fp)>0$. As $p\in U$, $Fp\in Y$ by invariance. $Fp\in\supp\theta_j\subset B_j$, so
$Fp\in W^s_{F,4\varepsilon}(G_jp)$ with $G_jp=h_j(Fp)\in D_j'\subset U$; by symmetry $G_jp\in W^s_{F,4\varepsilon}(Fp)$, and
saturation gives $G_jp\in Y$. Hence $P_Fg=0$ on $\tilde Y$ for $g:=1_{\Dp\setminus\tilde Y}$. Since $|\cL_Fu|\le\cL_F|u|$
we may take $u\ge0$; then $\int(\cL_Fu)1_{\Dp\setminus\tilde Y}\,dA=\int u\,P_Fg\,dA=0$ (Lemma~\ref{I:duality}), and
$\cL_Fu\ge0$, so $\cL_Fu=0$ a.e.\ off $\tilde Y$. The second sentence follows by applying the first to $U\setminus Y$
(Lemma~\ref{I:P11comp}).
\end{proof}

\begin{lemma}\label{I:P11pos}
If $\Leb(Y)>0$, then $\Area(Y\cap D_j')>0$ for some $j$.
\end{lemma}

\begin{proof}
(a) $\Leb(Y\cap U_2)>0$. Since $F(U)\subset U_2$ and $Y$ is invariant on $U$, $Y=F^{-1}(Y\cap U_2)\cap U$. The map
$F=\rk_h^{\lfloor T/h\rfloor}$ is a polynomial map of $\RR^3$, since $\rk_h$ is, and $\det DF\ne0$ on $U$, hence on an open
neighbourhood of $U$, where $F$ is a local $C^1$ diffeomorphism. Finitely many balls on which $F$ is a diffeomorphism cover
$U$, and on each the preimage of a null set is the image of a null set under a $C^1$ map, hence null. So $\Leb(Y\cap U_2)=0$
would give $\Leb(Y)=0$.

(b) $\sum_j\theta_j=1$ on $U_2$, so $U_2\subset\bigcup_j\supp\theta_j$, and $\Leb(Y\cap\supp\theta_j)>0$ for some $j$.

(c) For $x\in Y\cap\supp\theta_j$: $x\in B_j$ and $x=\Psi_j(p,t)$ with $p=h_j(x)\in D_j'$ and $|t|<\varepsilon$
(Proposition~\ref{I:S5}(iv)(a)). Since $x\in W^s_{F,4\varepsilon}(p)$, symmetry gives $p\in W^s_{F,4\varepsilon}(x)$, and
$p\in U$, so $p\in Y$. Hence $Y\cap\supp\theta_j\subset\Psi_j((Y\cap D_j')\times[-2\varepsilon,2\varepsilon])$. If
$\Area(Y\cap D_j')=0$, the product set is null in $D_j\times\RR$, and its image under the $C^1$ map $\Psi_j$ is Lebesgue-null,
contradicting (b).
\end{proof}

\begin{lemma}\label{I:P11two}
If $0<\Leb(Y)<\Leb(U)$, then $\cL_h$ has invariant probability densities $\rho_Y$, $\rho_Y'$ with
$\|\rho_Y\|_{H^s},\|\rho_Y'\|_{H^s}\le C$, $\rho_Y=0$ a.e.\ off $\tilde Y$ and $\rho_Y'=0$ a.e.\ on $\tilde Y$.
\end{lemma}

\begin{proof}
By Lemma~\ref{I:P11pos} and its application to $U\setminus Y$ (Lemma~\ref{I:P11comp}), $a:=\Area(\tilde Y)>0$ and
$b:=\Area(\Dp\setminus\tilde Y)>0$. Put $u:=a^{-1}1_{\tilde Y}$ and $u':=b^{-1}1_{\Dp\setminus\tilde Y}$. By
Lemma~\ref{I:P11chain} every $\cL_h^ku$ vanishes a.e.\ off $\tilde Y$ and every $\cL_h^ku'$ a.e.\ on $\tilde Y$; so do the
Ces\`aro averages and their $L^1$ limits $\rho_Y:=\Pi_hu$, $\rho_Y':=\Pi_hu'$. By Corollary~\ref{I:C9} they are invariant,
non-negative, of integral $1$ and of $H^s$ norm at most $C$.
\end{proof}

\begin{lemma}\label{I:P11lim}
Let $h_k\to0$, $\rho_k\in L^1(\Dp)$ with $\cL_{h_k}\rho_k=\rho_k$ and $\rho_k\to\rho$ in $L^1$. Then $\cL_{F_0}\rho=\rho$.
\end{lemma}

\begin{proof}
Let $g\in C(\Dp)$ and $p\in\Dp$; we show $P_{F_{h_k}}g(p)\to P_{F_0}g(p)$. For a term $j$ with $\theta_j(F_0p)>0$:
$F_{h_k}p\to F_0p$, so $\theta_j(F_{h_k}p)\to\theta_j(F_0p)$, and $G_j^{F_{h_k}}(p)=h_j^{F_{h_k}}(F_{h_k}p)\to h_j^{F_0}(F_0p)$
by Lemma~\ref{I:L7A}; the term converges by continuity of $g$. For a term with $\theta_j(F_0p)=0$ the term is at most
$\theta_j(F_{h_k}p)\sup|g|\to0$. Also $|P_{F_{h_k}}g|\le\sup|g|$. For $v\in L^1$, dominated convergence and
Lemma~\ref{I:duality} give $\int(\cL_{h_k}v)g\to\int(\cL_0v)g$. Then
$\int\rho_kg=\int(\cL_{h_k}\rho_k)g=\int\cL_{h_k}(\rho_k-\rho)g+\int(\cL_{h_k}\rho)g\to\int(\cL_0\rho)g$, since
$\cL_{h_k}$ is an $L^1$ contraction, while $\int\rho_kg\to\int\rho g$. So $\int(\cL_0\rho-\rho)g=0$ for every
$g\in C(\Dp)$, and $\cL_0\rho=\rho$ a.e.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{I:P11}]
Suppose no $h_0$ works. Then there are $h_k\to0$, $h_k<h_1$, and sets $Y_k$ as in the statement for $F_{h_k}$ with
$0<\Leb(Y_k)<\Leb(U)$. Lemma~\ref{I:P11two} gives invariant probability densities $\rho_k,\rho_k'$ of $\cL_{h_k}$, bounded
by $C$ in $H^s$, with $\rho_k\rho_k'=0$ a.e. They are functions on the fixed bounded set $\Dp$, extended by $0$, so by the
Rellich compactness theorem for $H^s$ on bounded domains \cite{dinezza} a subsequence converges in $L^1$:
$\rho_k\to\rho$, $\rho_k'\to\rho'$. The limits are non-negative with integral $1$. Since
$|\min(a,b)-\min(a',b')|\le|a-a'|+|b-b'|$, $\int\min(\rho,\rho')=\lim\int\min(\rho_k,\rho_k')=0$, so $\rho\ne\rho'$. By
Lemma~\ref{I:P11lim} both are invariant probability densities of $\cL_{F_0}$, contradicting Lemma~\ref{I:L10}.
\end{proof}

\section{Proof of Theorem~\ref{thm:A}}\label{sec:statistics}

Let $U$ be as in Proposition~\ref{I:S1}, $T$ as in Proposition~\ref{I:S5}(iii), $s\in(0,\alpha)$ and $n$ as in
Proposition~\ref{I:P8}, and let $h_0>0$ be smaller than the thresholds of Sections~\ref{sec:setting}--\ref{I:sec:zeroone}
(Proposition~\ref{I:S1}(c) for this $T$, Corollary~\ref{I:C9} and Proposition~\ref{I:P11} included) and such that, for
$0<h<h_0$, $\det D\rk_h\ne0$ on $U$; this is possible because $\rk_h\to\id$ in $C^1(U)$ as $h\to0$, $\rk_h$ being a
polynomial in $(x,h)$ with $\rk_0=\id$. Fix $0<h<h_0$ and put $F:=F_h$, $N:=\lfloor T/h\rfloor$, so $F=\rk_h^N$. By
Proposition~\ref{I:S1}(c), $\rk_h(U)\subset\interior U$, which is the first clause of Theorem~\ref{thm:A}.

A map $\Phi$ defined on an open set containing $U$ is \emph{nonsingular on $U$} if $\Leb(\Phi^{-1}(Z)\cap U)=0$ for every
Lebesgue-null $Z$. A polynomial map $\Phi$ of $\RR^3$ with $\det D\Phi\ne0$ on $U$ is nonsingular on $U$, by the argument of
Lemma~\ref{I:P11pos}(a): $\det D\Phi\ne0$ on a neighbourhood of $U$, finitely many balls on which $\Phi$ is a $C^1$
diffeomorphism cover $U$, and on each the preimage of a null set is its image under a $C^1$ map. This applies to $\rk_h$,
to $\rk_h^j$ for $j\ge1$ (chain rule, $\rk_h(U)\subset U$), and to $F$.

\subsection{The process started from Lebesgue measure}

Let $m$ be normalised Lebesgue measure on $U$. Let $x_0$ have law $m$; given $x_0$, choose $j_1=j$ with probability
$\theta_j(Fx_0)$ and put $p_1:=h_{j_1}(Fx_0)$; then continue with the chain, $p_{k+1}:=G_{j_{k+1}}(p_k)$ with
$j_{k+1}=j$ with probability $\theta_j(Fp_k)$. Put $x_k:=F^kx_0$. Since $Fx_0\in U_2$, the weights sum to $1$.

\begin{lemma}\label{I:onestep}
The law of $\st_1=(j_1,p_1)$ has a density $u\in L^1(\Dp)$ with $u\ge0$, $\int u\,dA=1$, and the law of $\st_k$ is
$\cL_F^{k-1}u\,dA$ for $k\ge1$. For $k\ge1$, $p_k$ and $x_k$ lie on one integral curve of $\Es_F$ with
$\pd(p_k,x_k)\le2\varepsilon$.
\end{lemma}

\begin{proof}
Let $Z\subset D_j'$ with $\Area(Z)=0$. Then $\PP(j_1=j,\ p_1\in Z)\le m(\{x:\ Fx\in\supp\theta_j,\ h_j(Fx)\in Z\})$. For
$y\in\supp\theta_j$ with $h_j(y)\in Z$, $y=\Psi_j(h_j(y),t)$ with $|t|<\varepsilon$ (Proposition~\ref{I:S5}(iv)(a)), so
$\{y\in\supp\theta_j:\ h_j(y)\in Z\}\subset\Psi_j(Z\times[-\varepsilon,\varepsilon])$, which is Lebesgue-null as the image of
a null set under a $C^1$ map. Since $F$ is nonsingular on $U$, the probability is $0$. So the law of $\st_1$ is absolutely
continuous with respect to $dA$ and has a density $u$; its mass is $1$. By the definition of the chain and
Lemma~\ref{I:duality}, for bounded Borel $g$ and $k\ge1$, $\EE g(\st_{k})=\EE\,P_F^{k-1}g(\st_1)=\int u\,P_F^{k-1}g\,dA
=\int(\cL_F^{k-1}u)g\,dA$. Finally $p_1=h_{j_1}(x_1)$ lies on the plaque of $x_1\in U$ within $\varepsilon$, and
Proposition~\ref{I:S6}(a), started at $x_1$ and $p_1$, gives the last claim.
\end{proof}

Let $R_F\subset U\times\Dp$ be the set of pairs $(x,p)$ such that $p$ and $x$ lie on one integral curve of $\Es_F$ with
$\pd(p,x)\le2\varepsilon$. It is compact: covering $U''$ by finitely many balls carrying unit fields $X$ spanning
$\Es_F$, it is a finite union of images of compact sets $\{(x,t):\ x\in K,\ |t|\le2\varepsilon\}$ under the continuous maps
$(x,t)\mapsto(x,X_t(x))$, intersected with the closed set $U\times\Dp$. For $(x,p)\in R_F$, both $x$ and $p$ lie in $U$, and
$p\in W^s_{F,4\varepsilon}(x)$, $x\in W^s_{F,4\varepsilon}(p)$.

Let $\omega_n$ be the law of $(x_k,p_k)$ averaged over $1\le k\le n$, a probability on the compact set $U\times\Dp$ carried
by $R_F$. Choose a subsequence $n_i\to\infty$ with $\omega_{n_i}\to\omega=\omega_h$ weak-$*$. Then $\omega(R_F)=1$. The
$p$-marginal of $\omega_n$ is $\frac1n\sum_{k<n}\cL_F^ku\,dA$, which converges in $L^1$ to $\rho_h\,dA$ with
$\rho_h:=\Pi_hu$ (Corollary~\ref{I:C9}); so the $p$-marginal of $\omega$ is $\rho_h\,dA$ and $\|\rho_h\|_{H^s}\le C$, with
$C$ independent of $h$. The $x$-marginal of $\omega_n$ is $\frac1n\sum_{k=1}^nF^k_*m$; its limit $\mu_h$ is $F$-invariant,
since $F$ is continuous on $U$ and $F_*$ moves the averages by at most $2/n$ in total variation.

\begin{lemma}\label{I:star}
If $Y\subset U$ is Borel, plaque-saturated for $F$ and Lebesgue-null, then $\mu_h(Y)=0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{I:nullsat}, $\Area(Y\cap D_j')=0$ for all $j$, so $\omega(p\in Y)=\int_{Y\cap\Dp}\rho_h\,dA=0$. On $R_F$,
$x\in Y\iff p\in Y$, by saturation. As $\omega(R_F)=1$, $\mu_h(Y)=\omega(x\in Y)=\omega(p\in Y)=0$.
\end{proof}

\subsection{The basin of $\mu_h$}

\begin{lemma}\label{I:basinFh}
Lebesgue-a.e.\ $x\in U$ satisfies $\frac1n\sum_{k<n}\delta_{F^kx}\to\mu_h$ weak-$*$.
\end{lemma}

\begin{proof}
Let $g\in C(U)$ and $A_g:=\{x\in U:\ \frac1n\sum_{k<n}g(F^kx)\text{ converges}\}$, a Borel set. It is invariant on $U$, as
$F(U)\subset U$. It is plaque-saturated for $F$: if $x\in A_g$, $y\in U$ and $y\in W^s_{F,4\varepsilon}(x)$, then
$\pd(F^kx,F^ky)\le2\varepsilon\lambda^k$ (Proposition~\ref{I:S4}(b)), so $|g(F^kx)-g(F^ky)|\to0$ by uniform continuity, and
$y\in A_g$. By Birkhoff's theorem $\mu_h(A_g)=1$, so by Lemma~\ref{I:star} $A_g$ is not Lebesgue-null, and by
Proposition~\ref{I:P11} $\Leb(A_g)=\Leb(U)$. Let $g^*$ be the limit on $A_g$. For rational $t$ the set
$\{x\in A_g:\ g^*(x)>t\}$ is Borel, invariant on $U$ and plaque-saturated, by the same two arguments, so by
Proposition~\ref{I:P11} it is null or full in $U$. Hence $g^*$ equals a constant $c_g$ Lebesgue-a.e.\ on $U$. By
dominated convergence,
\[
  \int g\,d\mu_h=\lim_i\int\frac1{n_i}\sum_{k=1}^{n_i}g(F^kx)\,dm(x)=\int g^*\,dm=c_g .
\]
Applying this to a countable dense subset of $C(U)$ gives the claim.
\end{proof}

\subsection{From $F_h$ to $\rk_h$}

\begin{lemma}\label{I:Phih}
$\mu_h$ is $\rk_h$-invariant, and Lebesgue-a.e.\ $x\in U$ satisfies $\frac1n\sum_{k<n}\delta_{\rk_h^kx}\to\mu_h$ weak-$*$. So
$\mu_h$ is a physical measure of $\rk_h$, and it is the only physical measure of $\rk_h$ whose basin meets $U$ in a set of
positive Lebesgue measure.
\end{lemma}

\begin{proof}
Let $\cB_h\subset U$ be the full-measure set of Lemma~\ref{I:basinFh}. Since each $\rk_h^j$, $0\le j<N$, is nonsingular on
$U$ and maps $U$ into $U$, the set $\cB_h':=\bigcap_{j<N}(\rk_h^j)^{-1}(\cB_h)\cap U$ has full measure in $U$. For
$x\in\cB_h'$ and $g\in C(U)$,
\[
  \frac1{qN}\sum_{k<qN}g(\rk_h^kx)=\frac1N\sum_{j<N}\frac1q\sum_{i<q}g\bigl(F^i(\rk_h^jx)\bigr)\to\int g\,d\mu_h,
\]
using $\rk_h^{iN+j}=F^i\circ\rk_h^j$; for $qN\le k'<(q+1)N$ the averages up to $k'$ differ from those up to $qN$ by at most
$2N\sup|g|/k'$. So the $\rk_h$-averages of $x$ converge to $\mu_h$. For $g\in C(U)$, $g\circ\rk_h\in C(U)$, and the
$\rk_h$-averages of $g\circ\rk_h$ and of $g$ along the orbit of $x\in\cB_h'$ differ by $O(1/k)$; so
$\int g\circ\rk_h\,d\mu_h=\int g\,d\mu_h$, and $\mu_h$ is $\rk_h$-invariant. Its basin contains $\cB_h'$, of positive
measure, so $\mu_h$ is physical. If $\nu$ is a physical measure of $\rk_h$ whose basin meets $U$ in positive measure, the
basin meets $\cB_h'$, and at a common point the averages converge to both $\nu$ and $\mu_h$; so $\nu=\mu_h$.
\end{proof}

\subsection{Convergence}

\begin{lemma}\label{I:conv}
$\mu_h\to\mu$ weak-$*$ as $h\to0$.
\end{lemma}

\begin{proof}
It suffices to show that every sequence $h_k\to0$ has a subsequence along which $\mu_{h_k}\to\mu$. The measures are
probabilities on the compact set $U\times\Dp$, so we may pass to a subsequence with $\omega_{h_k}\to\omega'$ and hence
$\mu_{h_k}\to\mu'$, the $x$-marginal of $\omega'$.

\emph{$\mu'$ is flow invariant.} Fix $t>0$. Proposition~\ref{I:S2}, applied with $t$ in place of $T$, gives
$\rk_h^{\lfloor t/h\rfloor}\to\flow^t$ uniformly on $U$. Each $\mu_{h_k}$ is $\rk_{h_k}$-invariant, hence
$\rk_{h_k}^{\lfloor t/h_k\rfloor}$-invariant. For $g\in C(U)$, uniformly continuous,
$\int g\circ\flow^t\,d\mu'=\lim_k\int g\circ\flow^t\,d\mu_{h_k}=\lim_k\int g\circ\rk_{h_k}^{\lfloor t/h_k\rfloor}\,d\mu_{h_k}
=\lim_k\int g\,d\mu_{h_k}=\int g\,d\mu'$.

\emph{$\omega'$ is carried by $R_{F_0}$.} Let $(x_k,p_k)\in R_{F_{h_k}}$ converge to $(x,p)$. Near $x$ take unit fields
$X^{h_k}$ spanning $\Es_{F_{h_k}}$, oriented so that $\langle X^{h_k},X^0\rangle>0$; they converge uniformly to $X^0$
(Proposition~\ref{I:S4}(a)), and $X^0$ is Lipschitz, so by Gronwall's inequality their flows converge uniformly on
$[-2\varepsilon,2\varepsilon]$. With $p_k=X^{h_k}_{t_k}(x_k)$, $|t_k|\le2\varepsilon$, and a further subsequence
$t_k\to t$, we get $p=X^0_t(x)$, so $(x,p)\in R_{F_0}$. Hence for every open $O\supset R_{F_0}$, $R_{F_{h_k}}\subset O$
for $k$ large, by compactness; so $\omega'(\cl O)\ge\limsup_k\omega_{h_k}(\cl O)=1$, and, $R_{F_0}$ being the intersection
of the closures of its $1/l$-neighbourhoods, $\omega'(R_{F_0})=1$.

\emph{The $p$-marginal of $\omega'$ is absolutely continuous.} The $p$-marginals of $\omega_{h_k}$ are $\rho_{h_k}\,dA$
with $\|\rho_{h_k}\|_{L^2}\le C$. A subsequence converges weakly in $L^2(\Dp)$ to some $\rho'$, and testing against
continuous functions shows that the $p$-marginal of $\omega'$ is $\rho'\,dA$.

\emph{$\mu'=\mu$.} Let $Y$ be the set of $x\in U$ whose flow averages $\frac1t\int_0^t\delta_{\flow^sx}\,ds$ do not converge
weak-$*$ to $\mu$. It is Borel, and Lebesgue-null by Theorem~\ref{imp:I2}, since $U$ lies in the topological basin of
$\att$ (proof of Lemma~\ref{I:basinF0}). It is plaque-saturated for $F_0$: $F_0$-plaques are pieces of strong stable
leaves of the flow (Proposition~\ref{I:S4}(d)), and if $y\in W^s_{F_0,4\varepsilon}(x)$, the arc joining them is tangent to
$\Es$, and its image under $\flow^t$ is tangent to $\Es$ of length at most $c^{-1}\tilde\lambda^t\cdot2\varepsilon$
(Theorem~\ref{imp:I1}(iii)); so $|\flow^tx-\flow^ty|\to0$, and the flow averages of every uniformly continuous function
along the two orbits have the same limit. By Lemma~\ref{I:nullsat} for $F_0$, $\Area(Y\cap D_j')=0$ for all $j$, so
$\omega'(p\in Y)=0$; on $R_{F_0}$, $x\in Y\iff p\in Y$; hence $\mu'(Y)=\omega'(x\in Y)=0$. So $\mu'$-a.e.\ point is
flow-generic for $\mu$, and for $g\in C(U)$, by flow-invariance of $\mu'$ and dominated convergence,
$\int g\,d\mu'=\int\frac1t\int_0^tg(\flow^sx)\,ds\,d\mu'(x)\to\int g\,d\mu$ as $t\to\infty$. So $\mu'=\mu$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Take $U$ and $h_0$ as at the beginning of this section. For $0<h<h_0$: $\rk_h(U)\subset\interior U$ by
Proposition~\ref{I:S1}(c); Lemma~\ref{I:Phih} gives the invariant probability $\mu_h$ of $\rk_h$, its basin containing
Lebesgue-a.e.\ point of $U$, and its uniqueness among physical measures whose basins meet $U$ in positive measure; and
Lemma~\ref{I:conv} gives $\mu_h\to\mu$ weak-$*$.
\end{proof}

\section{Maps near the time-$T$ map}\label{sec:classform}

We prove Theorem~\ref{thm:B}, with $U\subset U''$ as in Proposition~\ref{I:S1}, $T$, the discs and $\theta_j$ as in
Proposition~\ref{I:S5}, and $s$, $n$ as in Proposition~\ref{I:P8}. For a $C^3$ map $G$ from an open set $W\supset U''$
into $\RR^3$ write $d(G):=\|G-F_0\|_{C^3(U'')}$.

\emph{The standing replacement.} Choose $\bar\delta\in(0,1]$ with
\[
  \bar\delta\le\min\bigl(\dist(F_0(U''),\RR^3\setminus\interior U''),\ \dist(F_0(U),\RR^3\setminus\interior U_1),\
  \dist(F_0(U),\RR^3\setminus U_2)\bigr)
\]
and $6(\|DF_0\|_{C^0(U'')}+1)^2\bar\delta<e^{-41T/3}$ (operator norms). The three distances are positive: $F_0(U'')$ is a compact subset of
$\interior U''$ (Proposition~\ref{I:S1}(b)), $F_0(U)$ is a compact subset of $\interior U_1$ (proof of
Proposition~\ref{I:S1}), and $F_0(U)\subset\flow^1(U)\subset U_2$ with $U_2$ open (proof of
Proposition~\ref{I:S5}(iv)(a)). Let $d(G)<\bar\delta$. Then $G(U'')\subset U''$, $G(U)\subset U_1\subset\interior U$ and
$G(U)\subset U_2$. Since $\det DF_0=e^{-41T/3}$ and $|\det(A+E)-\det A|\le3\|E\|(\|A\|+\|E\|)^2$ for $3\times3$ matrices,
$|\det DG|\ge\frac12e^{-41T/3}$ on $U''$, so $\det DG\ne0$ on an open neighbourhood of $U''$, where $G$ is a local $C^1$
diffeomorphism. Since $\|G\|_{C^3(U'')}\le\|F_0\|_{C^3(U'')}+1$ and $G(U'')\subset U''$, the path property of $U''$
(proof of Proposition~\ref{I:S1}) bounds the Lipschitz constant of $G$ on $U''$ and the H\"older constants of $DG$ and
$D^2G$ on $U''$ at scales below $r''$, uniformly for $d(G)<\bar\delta$, as for $F_h$.

\emph{Sections~\ref{sec:setting}--\ref{I:sec:zeroone} for $G$.} In these sections $F_h$ enters only through the
following. (1) Proposition~\ref{I:S1}(c) and Proposition~\ref{I:S2}, which give $F_h\to F_0$ in $C^3(U'')$,
$F_h(U'')\subset U''$, $F_h(U)\subset U$, and, in the proof of Proposition~\ref{I:S5}(iv)(a), $F_h(U)\subset U_2$; for
$G$ these are the hypothesis and the standing replacement. (2) Statements ``for $h$ small'' proved by explicit estimates
in terms of $\|F_h-F_0\|_{C^3(U'')}$ and the inclusions in (1): in Proposition~\ref{I:S4}, the contraction of
$\Gamma_F$, the $C^{1+\alpha}$ bounds and the bound $\|\Es_F\|_{C^1(U'')}\le2\|\Es\|_{C^1(U'')}+1$; in
Proposition~\ref{I:S5}, the bounds on $\lambda_F$, $r_2$, $K_0$, $H_0$, $\delta_0$, $M$; the constants of (R1) in
Lemma~\ref{I:branchgeom}; and the thresholds at the start of the proof of Proposition~\ref{I:P11}, where
$\det DF\ne0$ on $U$ now comes from the standing replacement. These hold for $G$ with $d(G)$ small, with the same
proofs. (3) Statements ``as $h\to0$'', or ``for $h$ small'' proved by contradiction, whose proofs take a sequence $h_k\to0$
and use only $F_{h_k}\to F_0$ in $C^3(U'')$ (or in $C^1(U)$) and the inclusions in (1): the $C^1$ convergence and the
bound $\|DF|\Es_F\|\le2\|D\flow^T|\Es\|$ in Proposition~\ref{I:S4}(a), Proposition~\ref{I:S4}(c),
Proposition~\ref{I:S5}(i) (angles), (ii) and (iv)(a); Lemmas~\ref{I:L7}, \ref{I:L7A}, \ref{I:L7B} and \ref{I:L7C};
(R2) of Lemma~\ref{I:branchgeom}; Lemma~\ref{I:lemG}; Lemma~\ref{I:P11lim} and the proof of Proposition~\ref{I:P11}.
They hold along every sequence $G_k$ with $d(G_k)\to0$ and $d(G_k)<\bar\delta$; and the negation of a statement ``for
$d(G)$ small'' yields such a sequence. (4) The only use of the polynomial structure of $F_h$, in
Lemma~\ref{I:P11pos}(a): there it suffices that $F$ is a local $C^1$ diffeomorphism on an open neighbourhood of $U$,
which holds for $G$ by the standing replacement. Everything else in these sections concerns $F_0$ alone or uses $F$
only through the objects just listed. Finitely many thresholds occur; let $\delta\le\bar\delta$ be smaller than all of
them. Then every statement of Sections~\ref{sec:setting}--\ref{I:sec:zeroone} made for $F_h$ with $h$ small holds for
$G$ with $d(G)<\delta$, with constants independent of $G$; in particular Corollary~\ref{I:C9} gives $\Pi_G$ with
$\|\Pi_Gu\|_{H^s}\le C\|u\|_{L^1}$, and Proposition~\ref{I:P11} holds for $F=G$.

\emph{Section~\ref{sec:statistics} for $F:=G$, $d(G)<\delta$.} By the standing replacement $G(U)\subset\interior U$, and
$G$ is nonsingular on $U$, by the argument of the second paragraph of Section~\ref{sec:statistics}. The construction of
$\omega_G$ and $\mu_G$, Lemmas~\ref{I:onestep}, \ref{I:star} and \ref{I:basinFh} and their proofs use of $F$ only its
nonsingularity on $U$, $F(U)\subset U$, $F(U)\subset U_2$, continuity on $U$, and the results of
Sections~\ref{sec:setting}--\ref{I:sec:zeroone}; they hold verbatim. So $\mu_G$ is $G$-invariant and Lebesgue-a.e.\ point
of $U$ lies in its basin. If $\nu$ is a physical measure of $G$ whose basin meets $U$ in positive measure, its basin
meets the full-measure set of Lemma~\ref{I:basinFh}, and at a common point the averages converge to both $\nu$ and
$\mu_G$; so $\nu=\mu_G$. In particular $\mu_G$ does not depend on the subsequence used to construct it.

\begin{lemma}\label{I:convB}
$\mu_G\to\mu$ weak-$*$ as $d(G)\to0$.
\end{lemma}

\begin{proof}
It suffices to show that every sequence $G_k$ with $d(G_k)<\delta$ and $d(G_k)\to0$ has a subsequence along which
$\mu_{G_k}\to\mu$. Pass to a subsequence with $\omega_{G_k}\to\omega'$ weak-$*$, so that $\mu_{G_k}\to\mu'$, the
$x$-marginal of $\omega'$.

\emph{$\mu'$ is $F_0$-invariant.} Let $g\in C(U)$. Since $G_k\to F_0$ uniformly on $U$, $G_k(U)\subset U$,
$F_0(U)\subset U$ and $g$ is uniformly continuous, $g\circ G_k\to g\circ F_0$ uniformly on $U$. Each $\mu_{G_k}$ is
$G_k$-invariant, so
$\int g\circ F_0\,d\mu'=\lim_k\int g\circ F_0\,d\mu_{G_k}=\lim_k\int g\circ G_k\,d\mu_{G_k}=\lim_k\int g\,d\mu_{G_k}
=\int g\,d\mu'$.

\emph{$\omega'$ is carried by $R_{F_0}$.} Let $(x_k,p_k)\in R_{G_k}$ converge to $(x,p)$. Near $x$ take unit fields $X^k$
spanning $\Es_{G_k}$, oriented so that $\langle X^k,X^0\rangle>0$; they converge uniformly to $X^0$
(Proposition~\ref{I:S4}(a) for $G$), and $X^0$ is Lipschitz, so by Gronwall's inequality their flows converge uniformly
on $[-2\varepsilon,2\varepsilon]$. With $p_k=X^k_{t_k}(x_k)$, $|t_k|\le2\varepsilon$, and a further subsequence
$t_k\to t$, we get $p=X^0_t(x)$, so $(x,p)\in R_{F_0}$. Hence for every open $O\supset R_{F_0}$, $R_{G_k}\subset O$ for
$k$ large, by compactness; so $\omega'(\cl O)\ge\limsup_k\omega_{G_k}(\cl O)=1$, and, $R_{F_0}$ being the intersection of
the closures of its $1/l$-neighbourhoods, $\omega'(R_{F_0})=1$.

\emph{The $p$-marginal of $\omega'$ is absolutely continuous.} The $p$-marginals of $\omega_{G_k}$ are $\rho_{G_k}\,dA$
with $\|\rho_{G_k}\|_{L^2}\le C$, $C$ independent of $k$. A subsequence converges weakly in $L^2(\Dp)$ to some $\rho'$,
and testing against continuous functions shows that the $p$-marginal of $\omega'$ is $\rho'\,dA$.

\emph{$\mu'=\mu$.} Let $\cB_0$ be as in Lemma~\ref{I:basinF0} and $Y:=U\setminus\cB_0$. By that lemma $Y$ is Borel,
Lebesgue-null and plaque-saturated for $F_0$. By Lemma~\ref{I:nullsat} for $F_0$, $\Area(Y\cap D_j')=0$ for all $j$, so
$\omega'(p\in Y)=\int_{Y\cap\Dp}\rho'\,dA=0$. On $R_{F_0}$, $x\in Y\iff p\in Y$, so $\mu'(Y)=\omega'(x\in Y)=0$. Thus
for $\mu'$-a.e.\ $x$ and every $g\in C(U)$, $\frac1N\sum_{k<N}g(F_0^kx)\to\int g\,d\mu$ as $N\to\infty$. By
$F_0$-invariance of $\mu'$ and dominated convergence,
$\int g\,d\mu'=\int\frac1N\sum_{k<N}g\circ F_0^k\,d\mu'\to\int g\,d\mu$. So $\mu'=\mu$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Take $U\subset U''$ from Proposition~\ref{I:S1}, $T$ from Proposition~\ref{I:S5}(iii) and $\delta$ as above. For
$d(G)<\delta$, $G(U)\subset\interior U$ by the standing replacement; the preceding paragraph gives the invariant
probability $\mu_G$, its basin containing Lebesgue-a.e.\ point of $U$, and its uniqueness among physical measures
whose basins meet $U$ in positive measure; and Lemma~\ref{I:convB} gives $\mu_G\to\mu$.
\end{proof}

\bigskip\begin{center}\large\bfseries Part II. Tucker's section\end{center}\medskip

Part~II proves what the proof of Theorem~\ref{thm:A} needs about the return map $R$ of the Lorenz flow to Tucker's
section, and ends with the proof of Proposition~\ref{I:I11}. Section~\ref{II:sec:return} collects the elementary
properties of $R$ and the behaviour of $R$ near the set $\Gamma$ of points that fall into the origin.
Section~\ref{II:sec:foliation} constructs the foliation $\cF$ of a neighbourhood of $N$ in $\Sec$, the trace of the
centre-stable foliation of the flow, with the help of Computation~\ref{cc:A4}. Section~\ref{II:sec:leafspace} reduces
$R$ to a one-dimensional map $g$ on a space of leaves, with the help of Computations~\ref{cc:A1}--\ref{cc:A3}. Section~\ref{II:sec:expansion} proves the
expansion of $g$ and the two statements (L1) and (L2) about forward invariant open sets of leaves, the second with the
help of Computations~\ref{cc:itinerary} and~\ref{cc:D}.
Section~\ref{sec:I11proof} proves Proposition~\ref{I:I11}.

Throughout, $f$ is the Lorenz field at $(10,28,8/3)$, $\flow^t$ its flow, $\att$ its attractor and $\mu$ its physical
measure. We use the objects of Theorems~\ref{imp:I1}, \ref{imp:AMW} and \ref{imp:T1}. The constants $c>0$, $\lambda>1$
of Theorem~\ref{imp:T1}(iv) are written $c_T$, $\lambda_T$, and the constants of Theorem~\ref{imp:I1}(iii) are
$c>0$, $\tilde\lambda\in(0,1)$, so that $\|D\flow^t|\Es_x\|\le c^{-1}\tilde\lambda^t$ for $x\in U_0$ and $t\ge0$.
Norms are Euclidean. On $\Sec$ we use the coordinates $(x,y)$ and, where cells and sectors are concerned, Tucker's
coordinates $(x_1,x_2)$ of Theorem~\ref{imp:T1}.

\section{The return map}\label{II:sec:return}

\subsection{Conventions}

A \emph{downward crossing} of $\Sec=\{z=27\}$ by an orbit is a time $t$ at which $z(\flow^tq)=27$ and
$\frac{\dd}{\dd t}z(\flow^tq)<0$. On $\Sec$, $\dot z=xy-72$, so by Computation~\ref{cc:itinerary}, $\dot z<0$ on $N$;
in particular every point of the orbit of $q$ that lies in $N$ is a downward crossing. Statement (ii) of
Theorem~\ref{imp:T1} is used in the following form (Remark~\ref{rem:T1readings}(a)): every $q\in N\setminus\Gamma$ has
a downward crossing at some positive time; the first one is $R(q)=\flow^{\tau(q)}q$, $\tau(q)>0$; and $R(q)\in N$.
A point of $\Gamma$ has no downward crossing at any positive time. For $m\ge0$ put
\[
  N_m:=\{q\in N:\ R^iq\notin\Gamma\text{ for }0\le i<m\},
\]
the domain of $R^m$, and read $R^m(N)$ in Theorem~\ref{imp:T1}(iii) as $R^m(N_m)$; thus
$\Lam=\bigcap_{m\ge0}R^m(N_m)=\att\cap N$. Topological transitivity of $R$ on $\Lam$ is read as in
Theorem~\ref{imp:T1}(iii): for nonempty relatively open $U,V\subset\Lam$ there is $n\ge0$ with
$R^n(U\cap N_n)\cap V\ne\emptyset$ (Remark~\ref{rem:T1readings}(c)).

The symmetry $S(x,y,z)=(-x,-y,z)$ commutes with $\flow^t$, preserves $\Sec$ and the function $\dot z=xy-72$, and maps
$N_R$ onto $N_L$ and $N_L$ onto $N_R$. Hence $S(\Gamma)=\Gamma$, $S(N_m)=N_m$, $R\circ S=S\circ R$ on $N\setminus\Gamma$ and
$S(\Lam)=\Lam$. In Tucker's coordinates $S$ acts as $(x_1,x_2)\mapsto(-x_1,-x_2)$, so $DS=-\id$ on $T\Sec$; a closed
double sector is invariant under $-\id$, and the cells $N_i$ and $S(N_i)$ carry the same sector
(Theorem~\ref{imp:T1}(iv)).

\subsection{Return times and the local form of $R$}

\begin{lemma}\label{II:return}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is $\tmin>0$ such that no orbit starting in $N$ meets $\Sec$ at a time in $(0,\tmin]$. In particular
  $\tau\ge\tmin$ on $N\setminus\Gamma$.
\item Let $q\in N\setminus\Gamma$. There are an open neighbourhood $V_q$ of $q$ in $\Sec$ and a smooth function
  $\tilde\tau\colon V_q\to(0,\infty)$ with $\tilde\tau(q)=\tau(q)$ and $\flow^{\tilde\tau(w)}w\in\Sec$, a downward
  crossing, for $w\in V_q$, such that every $w\in N\cap V_q$ lies outside $\Gamma$ and has $\tau(w)=\tilde\tau(w)$.
  The map $\Rt_q:=\flow^{\tilde\tau}\colon V_q\to\Sec$ is a smooth diffeomorphism onto an open subset of $\Sec$, and
  $R=\Rt_q$ on $N\cap V_q$.
\item $\Gamma$ is closed, and $R$ is continuous on $N\setminus\Gamma$.
\item $R(\Lam\setminus\Gamma)\subset\Lam$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $N$ is compact and $\dot z<0$ on $N$. Choose $r>0$ such that $\dot z\le-\kappa<0$ on the closed
$r$-neighbourhood $N^r$ of $N$ in $\RR^3$, and let $M:=\max_{N^r}|f|$. For $q\in N$ and $0<t\le r/M$ the orbit segment
$\flow^{[0,t]}q$ lies in $N^r$, so $z(\flow^tq)\le27-\kappa t<27$. Put $\tmin:=r/M$.

(b) The crossing at $R(q)\in N$ is transversal, since $\dot z(R(q))<0$. By the implicit function theorem there are
an open neighbourhood $V$ of $q$ in $\Sec$ and a smooth $\tilde\tau$ on $V$ with $\tilde\tau(q)=\tau(q)$ and
$z(\flow^{\tilde\tau(w)}w)=27$; shrinking $V$, $\dot z<0$ at $\flow^{\tilde\tau(w)}w$, and there is $\varepsilon_0>0$
such that $t\mapsto z(\flow^tw)$ is strictly decreasing on $|t-\tilde\tau(w)|<\varepsilon_0$ for $w\in V$. So every
$w\in V$ has a downward crossing at $\tilde\tau(w)$ and no other crossing of $\Sec$ within $\varepsilon_0$ of it. A point
$w\in N\cap V$ therefore is not in $\Gamma$, and its first downward crossing satisfies $\tau(w)\le\tilde\tau(w)$.
Suppose there were $w_k\in N\cap V$ with $w_k\to q$ and $\tau(w_k)\le\tilde\tau(w_k)-\varepsilon_0$. Then
$R(w_k)=\flow^{\tau(w_k)}w_k\in N$, and $\tau(w_k)\in[\tmin,\tilde\tau(w_k)-\varepsilon_0]$ by (a). Along a subsequence
$\tau(w_k)\to\tau^*\in[\tmin,\tau(q)-\varepsilon_0]$, and $\flow^{\tau^*}q=\lim R(w_k)\in N$, since $N$ is closed. This
point of $N$ is a downward crossing of the orbit of $q$ before $\tau(q)$, which is impossible. So there is a
neighbourhood $V_q\subset V$ of $q$ with $\tau=\tilde\tau$ on $N\cap V_q$. The map $\flow^{\tilde\tau}$ is smooth on
$V_q$; its inverse near $R(q)$ is the crossing map of the backward flow from $\Sec$ to $\Sec$ near $q$, which is smooth
by the same implicit function argument. Shrinking $V_q$, $\Rt_q$ is a diffeomorphism onto an open subset of $\Sec$.

(c) By (b), $N\setminus\Gamma$ is relatively open in $N$, and $R$ is continuous on it. $N$ is closed.

(d) If $q\in\Lam\setminus\Gamma=\att\cap N\setminus\Gamma$, then $R(q)=\flow^{\tau(q)}q$ lies in $\att$, since $\att$ is
invariant, and in $N$. So $R(q)\in\att\cap N=\Lam$.
\end{proof}

\subsection{The linearising box at the origin}\label{II:sec:box}

The origin is a hyperbolic equilibrium with real eigenvalues $\lambda_u>0>\lambda_s=-8/3>\lambda_{ss}$
(Theorem~\ref{imp:I1}(iv)). Let $(\xi_1,\xi_2,\xi_3)$ be linear coordinates along eigenvectors of $Df(0)$ for
$\lambda_u,\lambda_{ss},\lambda_s$, so that $Df(0)=A:=\mathrm{diag}(\lambda_u,\lambda_{ss},\lambda_s)$. By the
$C^0$ linearisation theorem of Hartman and Grobman \cite{hartman60} (see also \cite{palisdemelo}) there are a
neighbourhood $V_0$ of $0$ and a homeomorphism $\mathbf h$ of $V_0$ onto a neighbourhood of $0\in\RR^3$ with
$\mathbf h(0)=0$ and $\mathbf h(\flow^tp)=e^{tA}\mathbf h(p)$ whenever the orbit segment between $p$ and $\flow^tp$ lies
in $V_0$. For $\varepsilon>0$ small put
\[
  B_\varepsilon:=\mathbf h^{-1}\bigl([-\varepsilon,\varepsilon]^3\bigr)\subset V_0 ,
\]
and fix $\varepsilon_B>0$ so small that $B:=B_{\varepsilon_B}$ is disjoint from $\Sec$ (it is a small neighbourhood
of $0$, and $0\notin\Sec$). In the coordinates $\xi=\mathbf h(p)$ the linear flow
$e^{tA}\xi=(e^{\lambda_ut}\xi_1,e^{\lambda_{ss}t}\xi_2,e^{\lambda_st}\xi_3)$ has the following properties on the cube
$[-\varepsilon,\varepsilon]^3$, all immediate:
\begin{enumerate}[label=\textup{(B\arabic*)}]
\item the forward orbit of $\xi$ stays in the cube if and only if $\xi_1=0$, and then it tends to $0$;
\item if $\xi_1\ne0$, the forward orbit stays in the cube until the time
  $s=\lambda_u^{-1}\log(\varepsilon/|\xi_1|)$ and leaves it at the point
  $(\varepsilon\operatorname{sign}\xi_1,\ \xi_2e^{\lambda_{ss}s},\ \xi_3e^{\lambda_ss})$;
\item the backward orbit of $\xi$ stays in the cube if and only if $\xi_2=\xi_3=0$.
\end{enumerate}
Let $W^s(0)$ and $W^u(0)$ be the sets of points whose forward, respectively backward, orbits tend to $0$. By (B1) and
(B3), $W^s_\varepsilon:=\mathbf h^{-1}(\{\xi_1=0\}\cap[-\varepsilon,\varepsilon]^3)$ is the set of points of
$B_\varepsilon$ whose forward orbits stay in $B_\varepsilon$, and an orbit that tends to $0$ eventually stays in
$B_\varepsilon$; so $W^s(0)=\bigcup_{k\ge0}\flow^{-k}(W^s_\varepsilon)$. By the stable manifold theorem at a hyperbolic
equilibrium \cite{hartmanode,palisdemelo}, the local stable manifold of $0$ is an embedded $C^\infty$ surface, and for
$\varepsilon$ small $W^s_\varepsilon$ is a compact subset of it, homeomorphic to a closed disc. Likewise $W^u(0)\setminus\{0\}$ consists of the two orbits through $q^\pm:=\mathbf
h^{-1}(\pm\varepsilon_Be_1)$, the two \emph{branches} of $W^u(0)$. We orient $e_1$ so that the branch through $q^+$ is
the branch that leaves $0$ into $\{x>0\}$. Since $S$ fixes $0$, commutes with the flow and maps $\{x>0\}$ onto
$\{x<0\}$, it exchanges the two branches.

\subsection{The unstable manifold of the origin}

Let $h_1,h_2,\dots$ be the successive downward crossings of $\Sec$ by the branch through $q^+$, in the order in which
the orbit meets them, and put $\cH:=\{h_k,Sh_k:\ k\ge1\}$.

\begin{lemma}\label{II:hits}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $W^u(0)\subset\att$.
\item Every $h_k$ lies in $N$. If $h_k\notin\Gamma$, then $h_{k+1}$ exists and $h_{k+1}=R(h_k)$; if $h_k\in\Gamma$, then
  $h_k$ is the last downward crossing of the branch. The points $Sh_k$ are the successive downward crossings of the other
  branch, and $Sh_1=t^+$ is its first downward crossing.
\item $\cH\subset\Lam$ and $R(\cH\setminus\Gamma)\subset\cH$. In particular $t^\pm\in\Lam$, and
  $h_1,\dots,h_{26}\notin\Gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $p\in W^u(0)$. The set $U_0$ of Theorem~\ref{imp:I1}(iii) is a forward invariant neighbourhood of $0\in\att$,
so $\flow^{-t}p\in U_0$ for $t\ge t_p$, and $p=\flow^t(\flow^{-t}p)\in\flow^t(U_0)$ for $t\ge t_p$. The sets
$\flow^t(U_0)$ decrease in $t$, so $p\in\bigcap_{t\ge0}\flow^t(U_0)=\att$.

(b) $h_1=t^-\in N$ by Computation~\ref{cc:itinerary}. If $h_k\in N\setminus\Gamma$, the next downward crossing of the
branch is the first downward crossing of the orbit of $h_k$, that is $R(h_k)$, and it lies in $N$. If $h_k\in\Gamma$,
the orbit of $h_k$ has no further downward crossing. The statement about $Sh_k$ follows because $S$ exchanges the
branches and preserves downward crossings.

(c) By (a) and (b), $\cH\subset\att\cap N=\Lam$, and by (b) and symmetry $R(\cH\setminus\Gamma)\subset\cH$. By
Computation~\ref{cc:itinerary}, $R(h_k)=h_{k+1}$ for $k\le26$, so $h_k\notin\Gamma$ for $k\le26$.
\end{proof}

\subsection{The point form of the cusp limit}

\begin{proposition}[Point form of the cusp limit]\label{II:pointform}
Let $x_k\in N\setminus\Gamma$ with $x_k\to x\in\Gamma$. Then every limit point of $(R(x_k))$ is $t^-$ or $t^+$.
More precisely, there are $T_0>0$ and a continuous function $s$ on a neighbourhood of $x$ in $N$ with
$s=\xi_1\circ\mathbf h\circ\flow^{T_0}$, $s(x_k)\ne0$ for $k$ large, and $R(x_k)\to t^-$ along every subsequence on which
$s(x_k)>0$, $R(x_k)\to t^+$ along every subsequence on which $s(x_k)<0$.
\end{proposition}

\begin{proof}
\emph{Step 1: entry into the box.} The orbit of $x$ tends to $0$, so there is $T_0>0$ with $\flow^tx\in\mathbf
h^{-1}((-\varepsilon_B,\varepsilon_B)^3)$ for all $t\ge T_0$. Put $p:=\flow^{T_0}x$; its forward orbit stays in $B$, so
$\xi_1(\mathbf h(p))=0$ by (B1). The set $\mathbf h^{-1}((-\varepsilon_B,\varepsilon_B)^3)$ is open, so
$p_k:=\flow^{T_0}x_k$ lies in it for $k$ large, $p_k\to p$, and $s:=\xi_1\circ\mathbf h\circ\flow^{T_0}$ is defined
and continuous near $x$.

\emph{Step 2: no crossing before the box.} For $k$ large the orbit of $x_k$ has no downward crossing in $(0,T_0]$.
Otherwise, along a subsequence, the first downward crossing $\tau(x_k)$ lies in $(0,T_0]$, $R(x_k)=\flow^{\tau(x_k)}x_k\in
N$, and $\tau(x_k)\ge\tmin$ (Lemma~\ref{II:return}(a)). A further subsequence has $\tau(x_k)\to\tau^*\in[\tmin,T_0]$, and
$\flow^{\tau^*}x=\lim R(x_k)\in N$. Since $\dot z<0$ on $N$, this is a downward crossing of the orbit of $x$, which
contradicts $x\in\Gamma$. Moreover $s(x_k)\ne0$: if $\xi_1(\mathbf h(p_k))=0$, the forward orbit of $p_k$ stays in $B$,
which is disjoint from $\Sec$, and tends to $0$ (B1), so $x_k\in\Gamma$.

\emph{Step 3: linear exit.} Let $\xi^k:=\mathbf h(p_k)\to\mathbf h(p)$, so $\xi^k_1\to0$. By (B2) the orbit of $p_k$
stays in $B$ for the time $s_k:=\lambda_u^{-1}\log(\varepsilon_B/|\xi^k_1|)\to\infty$ and leaves $B$ at
$e_k:=\flow^{s_k}p_k=\mathbf h^{-1}(\pm\varepsilon_B,\ \xi^k_2e^{\lambda_{ss}s_k},\ \xi^k_3e^{\lambda_ss_k})$, with the sign
of $\xi_1^k$. Since $\xi^k$ is bounded and $s_k\to\infty$, $e_k-q^\pm\to0$ along a subsequence on which the sign is
constant. In $[T_0,T_0+s_k]$ the orbit of $x_k$ is in $B$ and does not meet $\Sec$.

\emph{Step 4: to the section.} Fix the sign, say $+$; the other case is the same with $q^-$ and $t^+$. The arc of the
branch from $0$ to $q^+$ lies in $B$, so the first downward crossing of the orbit of $q^+$ is $h_1=t^-$, at a time
$t^*>0$, and it is transversal since $t^-\in N$. By the implicit function theorem there is a continuous function
$\sigma$ near $q^+$ with $\sigma(q^+)=t^*$ such that $\flow^{\sigma(e)}e\in\Sec$ is a downward crossing, and there is
$\varepsilon_0>0$ such that this is the only crossing of $\Sec$ within $\varepsilon_0$ of $\sigma(e)$. By Steps 2 and 3,
the first downward crossing of the orbit of $x_k$ is the first downward crossing of the orbit of $e_k$, and by
Theorem~\ref{imp:T1}(ii) it is the point $R(x_k)\in N$. Suppose that along a subsequence it occurs at a time
$\sigma_k'\le\sigma(e_k)-\varepsilon_0$ after $e_k$. Passing to a limit $\sigma_k'\to\sigma'\in[0,t^*-\varepsilon_0]$,
$\flow^{\sigma'}q^+=\lim R(x_k)\in N$. If $\sigma'=0$ this says $q^+\in N\subset\Sec$, which is false since $q^+\in B$;
if $\sigma'>0$ it is a downward crossing of the orbit of $q^+$ before $t^-$, which is false. So for $k$ large,
$R(x_k)=\flow^{\sigma(e_k)}e_k\to\flow^{t^*}q^+=t^-$.

Every subsequence of $(x_k)$ has a further subsequence of constant sign of $s(x_k)$, so every limit point of
$(R(x_k))$ is $t^-$ or $t^+$.
\end{proof}

\subsection{Closures of the images and preimages in $\Lam$}

\begin{lemma}\label{II:closure}
For every $m\ge0$, $\cl R^m(N_m)\subset R^m(N_m)\cup\cH$, and $R^{m+1}(N_{m+1})\subset R^m(N_m)$.
\end{lemma}

\begin{proof}
If $q\in N_{m+1}$, then $R(q)\in N$ and $R^i(Rq)\notin\Gamma$ for $i<m$, so $R(q)\in N_m$ and
$R^{m+1}(q)=R^m(Rq)\in R^m(N_m)$. The inclusion of the closure is proved by induction on $m$; for $m=0$ it holds since
$N$ is closed. Let $m\ge1$ and $y=\lim R(w_k)$ with $w_k\in R^{m-1}(N_{m-1})\setminus\Gamma$; the points $R(w_k)$ are
the general points of $R^m(N_m)$. By compactness of $N$ we may assume $w_k\to w$, and $w\in R^{m-1}(N_{m-1})\cup\cH$
by induction. If $w\notin\Gamma$, $R$ is continuous at $w$ (Lemma~\ref{II:return}(c)), so $y=R(w)$, which lies in
$R^m(N_m)$ if $w\in R^{m-1}(N_{m-1})$ and in $\cH$ if $w\in\cH$ (Lemma~\ref{II:hits}(c)). If $w\in\Gamma$, then
$y\in\{t^-,t^+\}\subset\cH$ by Proposition~\ref{II:pointform}.
\end{proof}

\begin{lemma}[Preimages in $\Lam$]\label{II:preimage}
Every $x\in\Lam\setminus\{t^-,t^+\}$ equals $R(x')$ for some $x'\in\Lam\setminus\Gamma$.
\end{lemma}

\begin{proof}
For each $m\ge1$, $x\in R^m(N_m)$, so $x=R(x_m)$ with $x_m\in R^{m-1}(N_{m-1})\setminus\Gamma$. Let $x^*$ be a limit
point of $(x_m)$. Since the sets $R^k(N_k)$ decrease (Lemma~\ref{II:closure}), $x^*\in\cl R^k(N_k)\subset R^k(N_k)\cup\cH$
for every $k$, so $x^*\in\Lam\cup\cH=\Lam$ (Lemma~\ref{II:hits}(c)). If $x^*\notin\Gamma$, continuity of $R$ gives
$R(x^*)=x$. If $x^*\in\Gamma$, Proposition~\ref{II:pointform} gives $x\in\{t^-,t^+\}$, which is excluded.
\end{proof}

\section{The trace foliation}\label{II:sec:foliation}

\subsection{A neighbourhood of the attractor}

Let $K_*\subset U_0$ be the compact neighbourhood of $\att$ fixed after Lemma~\ref{lem:Kstar}, with $\flow^t(K_*)\subset K_*$
for $t\ge0$ and $\bigcap_{t\ge0}\flow^t(K_*)=\att$. Let $U_0'$ be the
neighbourhood of Theorem~\ref{imp:AMW}(ii). The sets $\flow^t(K_*)$ are compact and decrease to $\att\subset\interior
U_0'$, so $\flow^{s_0}(K_*)\subset\interior U_0'$ for some $s_0\ge0$. Put
\[
  W:=\flow^{s_0}(\interior K_*).
\]
Then $W$ is an open neighbourhood of $\att$, $\flow^t(W)=\flow^{s_0}(\flow^t(\interior K_*))\subset W$ for $t\ge0$ (a
homeomorphism maps $\interior K_*$ into an open subset of $K_*$, hence into $\interior K_*$), and $\cl W\subset
\flow^{s_0}(K_*)$ is a compact subset of $K_*\cap\interior U_0'$. We shrink the box $B$ of
Section~\ref{II:sec:box} so that $B\subset W$; nothing in Section~\ref{II:sec:return} depends on its size. The points
$q^\pm$ change when $B$ is shrunk, but the branches of $W^u(0)$ and the hits $h_k$, in particular $h_1=t^-$, do not.

By Theorem~\ref{imp:AMW}(ii), every point of $W$ has a $C^1$ foliation chart of the strong stable foliation: a $C^1$
diffeomorphism $\Psi\colon(-1,1)^3\to V$ onto an open set $V\subset W$ whose plaques $\Psi((-1,1)\times\{(b,c)\})$
are arcs of leaves. The leaves are $C^1$ and tangent to $\Es$, so the transverse coordinate
$(b,c)\circ\Psi^{-1}$ is a $C^1$ submersion whose kernel is $\Es$. Hence:
\begin{enumerate}[label=\textup{(W\arabic*)}]
\item a $C^1$ curve in $V$ tangent to $\Es$ has constant transverse coordinate, so lies in one plaque; consequently a
  connected $C^1$ curve in $W$ tangent to $\Es$ lies in one leaf of the restriction of the strong stable foliation to $W$.
\end{enumerate}
For $p\in W$ let $\Wss(p)$ be the leaf through $p$ of this restriction, in its leaf topology. Since $D\flow^t\Es=\Es$, the
image under $\flow^t$ of a $C^1$ curve tangent to $\Es$ is again one, and (W1) gives:
\begin{enumerate}[label=\textup{(W\arabic*)},resume]
\item $\flow^t(\Wss(p))\subset\Wss(\flow^tp)$ for $p\in W$ and $t\ge0$; and if $\Psi$, $\Psi'$ are charts and
  $|t|$ is small, $\flow^t$ maps a plaque of $\Psi$ contained in $\flow^{-t}(V')$ into a plaque of $\Psi'$.
\item If $\beta\subset\Wss(p)$ is an arc, then $\flow^t(\beta)$ has length at most $c^{-1}\tilde\lambda^t\,
  \mathrm{length}(\beta)$ for $t\ge0$.
\end{enumerate}
(W3) is Theorem~\ref{imp:I1}(iii) applied to the tangent vectors of $\beta$. Let $\Wss(0)$ be the strong stable manifold of
the origin, the set of points $p$ with $\limsup_{t\to\infty}t^{-1}\log|\flow^tp|<\lambda_s$. By the strong stable
manifold theorem at a hyperbolic equilibrium \cite{hartmanode,hps}, near $0$ it is a $C^1$ curve tangent to the
$\lambda_{ss}$-eigenline, contained in the local stable manifold.

\emph{Node asymptotics at $0$: every orbit of $W^s_\varepsilon\setminus\Wss(0)$ other than $0$ tends to $0$ tangent to the
$\lambda_s$-eigenline.} The local stable manifold is a $C^\infty$ surface tangent at $0$ to the sum of the eigenlines of
$\lambda_{ss}$ and $\lambda_s$ and invariant under the flow (Section~\ref{II:sec:box}); the linear projection along the
$\lambda_u$-eigenline onto that sum, followed by the coordinates $(\zeta_1,\zeta_2)$ along eigenvectors of $\lambda_{ss}$
and $\lambda_s$, is a $C^\infty$ chart of it near $0$ with derivative of rank two at $0$. In this chart the restricted field is
$\dot\zeta_1=\lambda_{ss}\zeta_1+R_1(\zeta)$, $\dot\zeta_2=\lambda_s\zeta_2+R_2(\zeta)$ with $|R_i(\zeta)|\le C_N|\zeta|_\infty^2$
for $|\zeta|_\infty\le r_N$, where $|\zeta|_\infty:=\max(|\zeta_1|,|\zeta_2|)$; we take $r_N<(\lambda_s-\lambda_{ss})/(4C_N)$.
Let $p\in W^s_\varepsilon$, $p\ne0$; its orbit tends to $0$ by (B1), so $|\zeta(t)|_\infty\le r_N$ for $t\ge t_0$. On the cone
$K_s:=\{|\zeta_1|\le|\zeta_2|\}$, where $\zeta\ne0$ forces $\zeta_2\ne0$, the ratio $r:=|\zeta_1|/|\zeta_2|\le1$ satisfies, in
the sense of upper Dini derivatives,
\[
  r'\le-(\lambda_s-\lambda_{ss})\,r+2C_N|\zeta_2| .
\]
At $r=1$ the right side is at most $-(\lambda_s-\lambda_{ss})/2<0$, so an orbit that is in $K_s$ at a time $t\ge t_0$
stays in $K_s$; and then $r(t)\to0$, since $|\zeta_2(t)|\to0$. If instead the orbit lies outside $K_s$ for all
$t\ge t_1\ge t_0$, then $|\zeta|_\infty=|\zeta_1|$ there and $|\zeta_1|'\le(\lambda_{ss}+C_N\bar\zeta)|\zeta_1|$ with
$\bar\zeta:=\sup_{t\ge t_1}|\zeta(t)|_\infty$, which can be made arbitrarily small by increasing $t_1$; so
$\limsup_{t\to\infty}t^{-1}\log|\flow^tp|\le\lambda_{ss}<\lambda_s$ and $p\in\Wss(0)$. Hence for
$p\in W^s_\varepsilon\setminus(\Wss(0)\cup\{0\})$ the orbit enters $K_s$, $\zeta_1/\zeta_2\to0$, and $\flow^tp/|\flow^tp|$
tends to the $\lambda_s$-eigenline.

\begin{lemma}[Where the flow is strong stable]\label{II:fEs}
Let $p\in W$ with $f(p)\ne0$ and $f(p)\in\Es(p)$. Then $p\in\Wss(0)$.
\end{lemma}

\begin{proof}
By invariance $f(\flow^tp)=D\flow^t(p)f(p)\in\Es(\flow^tp)$, so $|f(\flow^tp)|\le c^{-1}\tilde\lambda^t|f(p)|$ for $t\ge0$.
The orbit has finite length, so $\flow^tp$ converges to a point $q$ with $f(q)=0$. For $t\ge s$,
$\flow^tp\in\flow^s(K_*)$, which is closed, so $q\in\bigcap_s\flow^s(K_*)=\att$, and $q=0$ by
Theorem~\ref{imp:I1}(iv). The line $\RR f(\flow^tp)=\Es(\flow^tp)$ tends to $\Es(0)$, which is the
$\lambda_{ss}$-eigenline (Lemma~\ref{I:quotient}(d)). If $p\notin\Wss(0)$, then for large $t$ the point $\flow^tp$ lies
in $W^s_\varepsilon\setminus\Wss(0)$ and, by the node asymptotics, $\flow^tp/|\flow^tp|$ tends to the $\lambda_s$-eigenline;
since $f(\flow^tp)=Df(0)\flow^tp+o(|\flow^tp|)$, so does $\RR f(\flow^tp)$. The two eigenlines differ, so
$p\in\Wss(0)$.
\end{proof}

\subsection{The section neighbourhood and the line field}\label{II:sec:choices}

By Proposition~\ref{app:basin}, $N$ is contained in the open set $B_U$ of points whose forward orbits enter
$\interior U$, where $U$ is the region of Proposition~\ref{I:S1}; all of them lie in the topological basin of $\att$.
Choose an open neighbourhood $O_1$ of $N$ in $\Sec$ with compact closure $\cl O_1\subset B_U$ and $\dot z\le-\kappa_0<0$ on $\cl O_1$. Every point of $\cl O_1$
enters the open set $W$ at some time, and then stays in it; by compactness there is $\Tsec>0$ with
$\flow^{\Tsec}(\cl O_1)\subset W$. For $z\in\cl O_1$ put
\[
  \Es(z):=D\flow^{-\Tsec}\,\Es(\flow^{\Tsec}z),
\]
a continuous line field (for $z\in W$ it agrees with $\Es$, by invariance). If $z\in N$, then $f(z)\notin\Es(z)$:
otherwise $f(\flow^{\Tsec}z)\in\Es(\flow^{\Tsec}z)$, so $\flow^{\Tsec}z\in\Wss(0)$ by Lemma~\ref{II:fEs}, hence
$z\in\Wss(0)$ ($\Wss(0)$ is invariant), against Computation~\ref{cc:A4}. By continuity and compactness of $N$ we may
fix an open neighbourhood $O\subset O_1$ of $N$ in $\Sec$ with $f\notin\Es$ on $\cl O$. On $\cl O$ the vectors
$f(z)$ and $\Es(z)$ are then uniformly independent, and $f(z)\notin T_z\Sec$. Put
\[
  \Ecs(z):=\Es(z)\oplus\RR f(z),\qquad L(z):=\Ecs(z)\cap T_z\Sec\qquad(z\in\cl O).
\]
$\Ecs(z)$ is a plane, and since $f(z)\notin T_z\Sec$, $L(z)$ is a line; $L$ is continuous on $\cl O$. Along forward
orbits, $D\flow^t\Ecs(z)=\Es(\flow^tz)\oplus\RR f(\flow^tz)$. For $t\ge0$ the point $\flow^{\Tsec+t}z$ lies in $W$, and
$f\notin\Es$ there: $f(z)\notin\Es(z)$, and $D\flow^{\Tsec+t}$ maps $f(z)$ to $f(\flow^{\Tsec+t}z)$ and $\Es(z)$ onto
$\Es(\flow^{\Tsec+t}z)$.

\begin{lemma}[Centre-stable charts]\label{II:cscharts}
Let $p\in W$ with $f(p)\notin\Es(p)$. There are an open neighbourhood $V$ of $p$ in $W$ and a $C^1$ diffeomorphism
$\Theta\colon(-1,1)^3\to V$ of the form $\Theta(s,a,t)=\flow^t\Psi(a,\sigma(s))$, where $\Psi$ is a strong stable chart
at $p$ and $\sigma$ a $C^1$ curve in the transverse coordinates, such that the curves $a\mapsto\Theta(s,a,t)$ lie in
strong stable leaves, $\flow^{t'}\Theta(s,a,t)=\Theta(s,a,t+t')$ whenever $(s,a,t+t')\in(-1,1)^3$, and the surfaces
$\{s=\mathrm{const}\}$ are tangent to $\Ecs=\Es\oplus\RR f$. In particular $s\circ\Theta^{-1}$ is a $C^1$ submersion
with kernel $\Ecs$.
\end{lemma}

\begin{proof}
Take a strong stable chart $\Psi$ at $p$ with $\Psi(0)=p$. By (W2), for $|t|$ small and $(a,b,c)$ near $0$, the transverse
coordinate of $\flow^t\Psi(a,b,c)$ does not depend on $a$; call it $F^t(b,c)$. $F$ is $C^1$ in $(t,b,c)$, as a
composite of $C^1$ maps, and $\partial_tF^t(0,0)|_{t=0}=D\bigl((b,c)\circ\Psi^{-1}\bigr)(p)f(p)\ne0$, since the kernel
of this derivative is $\Es(p)$ and $f(p)\notin\Es(p)$. Let $\sigma$ be a $C^1$ curve through $(0,0)$ transverse to this
vector. By the inverse function theorem $(s,t)\mapsto F^t(\sigma(s))$ is a $C^1$ diffeomorphism near $0$. In
$\Psi$-coordinates, $\Theta(s,a,t)$ has transverse coordinate $F^t(\sigma(s))$ and leaf coordinate a $C^1$ function
with non-zero $a$-derivative, since $\flow^t$ maps the plaque diffeomorphically into a plaque. So $D\Theta$ is
invertible at $0$ and, after rescaling the variables, $\Theta$ is a $C^1$ diffeomorphism of $(-1,1)^3$ onto an open
set. The other properties hold by construction; $\{s=\mathrm{const}\}$ is the union over $t$ of the images under
$\flow^t$ of one strong stable plaque, so it is tangent to $\Es$ and to $f$.
\end{proof}

\subsection{The foliation}

Let $q\in O$ and $p:=\flow^{\Tsec}q$. Then $p\in W$ and $f(p)\notin\Es(p)$, so Lemma~\ref{II:cscharts} gives a chart
$\Theta$ at $p$. On the open set $\Sec\cap\flow^{-\Tsec}(V)$ put $\kappa_q:=s\circ\Theta^{-1}\circ\flow^{\Tsec}$. Its
derivative on $T_w\Sec$ has kernel $D\flow^{-\Tsec}\Ecs(\flow^{\Tsec}w)\cap T_w\Sec=\Ecs(w)\cap T_w\Sec=L(w)$, and it is
non-zero, because $T_w\Sec\ne\Ecs(w)$ ($f(w)\in\Ecs(w)\setminus T_w\Sec$). So $\kappa_q$ is a $C^1$ submersion of a
neighbourhood of $q$ in $\Sec$ whose level curves are tangent to $L$. Consequently $L$ is the tangent field of a $C^1$
foliation $\cF$ of $O$: its charts are $(\kappa_q,\vartheta)$ with $\vartheta$ a $C^1$ function and
$\dd\kappa_q\wedge\dd\vartheta\ne0$, its plaques are the connected components of the level sets of $\kappa_q$, and a
$C^1$ curve in $O$ tangent to $L$ has $\kappa_q$ locally constant, so it lies in one leaf. A \emph{leaf of $N$} is a
connected component of the intersection of a leaf of $\cF$ with $N$, taken in the leaf topology. Since $N_R$ and $N_L$
are disjoint and closed, a leaf of $N$ lies in $N_R$ or in $N_L$; we speak of leaves of $N_R$ and of $N_L$.

\begin{lemma}[Plaques]\label{II:plaque}
Let $V$ be the domain of a chart of $\cF$ with transverse coordinate $\kappa$. A subset of a leaf of $\cF$ that lies in
$V$ and is connected in the leaf topology lies in one plaque.
\end{lemma}

\begin{proof}
A leaf meets $V$ in at most countably many plaques, since the leaf, a connected $1$-manifold, is second countable,
and $\kappa$ is constant on each plaque. So $\kappa$ restricted to the set is continuous in the leaf topology with values
in a countable set, hence constant.
\end{proof}

\begin{proposition}[The trace foliation]\label{II:foliation}
Let $\cF$ be the foliation of $O$ just constructed, the trace on $\Sec$ of the centre-stable foliation of the flow.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Charts.} $\cF$ is a $C^1$ foliation of $O$ with $C^1$ charts, tangent to $L$. If $\alpha$ is a $C^1$ arc in
  $O$ transverse to $L$ and $\beta$ a compact leaf arc from $q$ to a point of $\alpha$, the holonomy along $\beta$ is a
  $C^1$ map $\ell_\beta$ from a neighbourhood of $q$ in $O$ to $\alpha$ with $\ker D\ell_\beta(w)=L(w)$.
\item \emph{Invariance.} Let $q\in N\setminus\Gamma$ and let $\Rt_q$ be the continuation of Lemma~\ref{II:return}(b).
  Then $D\Rt_q(w)L(w)=L(\Rt_qw)$ for every $w$ in the domain of $\Rt_q$ with $w,\Rt_qw\in O$; in particular
  $DR(q)L(q)=L(R(q))$. A connected $C^1$ arc of a leaf of $N$ that avoids $\Gamma$ is mapped by $R$ into one leaf of
  $\cF$.
\item \emph{Contraction.} There are $C_L$ and $\varrho<1$ with $|DR^n(q)v|\le C_L\varrho^n|v|$ for $q\in N_n$ and
  $v\in L(q)$.
\item \emph{Leaf-tangent exclusion.} For every cell $N_i$ and every $x\in N_i$, the line $L(x)$ does not lie in the
  interior of the sector $C_i$.
\item \emph{Saturation.} $\Gamma$ is a union of leaves of $N$.
\item \emph{Centre-stable leaves.} $\flow^{\Tsec}$ maps every plaque of a chart $(\kappa_q,\vartheta)$ into a surface
  $\{s=\mathrm{const}\}$ of the chart $\Theta$ of Lemma~\ref{II:cscharts}, a union of flow images of one strong stable
  plaque.
\end{enumerate}
\end{proposition}

Statement (f) says that each leaf of $\cF$ lies in one leaf of the centre-stable foliation of the flow; it is the
property used in Section~\ref{sec:I11proof}. The rest of this section proves (a)--(e); (f) holds by construction.

\begin{proof}[Proof of \textup{(a)}]
The charts were constructed above. Holonomy of a $C^1$ foliation of a surface with $C^1$ charts, along a compact leaf
arc, between $C^1$ transversals, is $C^1$: it is a composite of finitely many maps of the form
$w\mapsto$ (the point of a transversal with the same value of $\kappa$), each $C^1$ by the implicit function theorem.
Each of these maps is constant along plaques, so its derivative vanishes on $L$; it is non-zero on vectors transverse to
$L$, since its restriction to a transversal is a local diffeomorphism.
\end{proof}

\begin{proof}[Proof of \textup{(b)}]
Let $w$ be as stated and $t:=\tilde\tau(w)$, so $\Rt_q(w)=\flow^tw$ and, for $v\in T_w\Sec$,
\[
  D\Rt_q(w)v=D\flow^t(w)v+(D\tilde\tau(w)v)\,f(\flow^tw).
\]
If $v\in L(w)\subset\Ecs(w)$, then $D\flow^t(w)v\in\Ecs(\flow^tw)$, and $f\in\Ecs$, so $D\Rt_q(w)v\in\Ecs(\Rt_qw)\cap
T\Sec=L(\Rt_qw)$; $D\Rt_q(w)$ is injective, so it maps the line $L(w)$ onto $L(\Rt_qw)$. Let $\gamma$ be a connected
$C^1$ arc of a leaf of $N$ avoiding $\Gamma$. By Lemma~\ref{II:return}(b), near each of its points $R$ coincides on $N$
with a smooth $\Rt$, so $R\circ\gamma$ is a $C^1$ curve tangent to $L$, and it lies in one leaf of $\cF$.
\end{proof}

\begin{proof}[Proof of \textup{(c)}]
Let $q\in N_n$, $v\in L(q)$, and write $v=v_s+af(q)$ with $v_s\in\Es(q)$. Uniform independence of $\Es$ and $f$ on
$\cl O$ gives $|v_s|\le C_1|v|$. Let $\tau_n$ be the time with $R^nq=\flow^{\tau_n}q$; $\tau_n\ge n\tmin$ by
Lemma~\ref{II:return}(a). Iterating the formula in the proof of (b), $DR^n(q)v=D\flow^{\tau_n}v+b f(R^nq)$ for some
$b$, and $D\flow^{\tau_n}(af(q))=af(R^nq)$, so $DR^n(q)v=P\bigl(D\flow^{\tau_n}(q)v_s\bigr)$, where $P$ is the projection
of $\RR^3$ onto $T\Sec$ along $f$ at $R^nq$. On $N$, $\|P\|\le1+\max_N|f|/\kappa_0$. If $\tau_n\ge\Tsec$, then
$D\flow^{\Tsec}v_s\in\Es(\flow^{\Tsec}q)$ with $\flow^{\Tsec}q\in W\subset U_0$, so
$|D\flow^{\tau_n}v_s|\le c^{-1}\tilde\lambda^{\tau_n-\Tsec}\|D\flow^{\Tsec}(q)\||v_s|$; if $\tau_n<\Tsec$ the left side
is at most $\max\{\|D\flow^t(y)\|:y\in N,\,0\le t\le\Tsec\}|v_s|$. With $\varrho:=\tilde\lambda^{\tmin}$ this gives the
claim.
\end{proof}

\begin{proof}[Proof of \textup{(d)}]
Let $G$ be the set of $y\in N$ with $R^ky\notin\Gamma$ for all $k\ge0$. A point of $N\setminus G$ has an iterate in
$\Gamma$, so its orbit tends to $0$ and it lies in $W^s(0)\cap\Sec=\bigcup_{k\ge0}\flow^{-k}(W^s_{\varepsilon_B})\cap\Sec$
(Section~\ref{II:sec:box}, with $\varepsilon=\varepsilon_B$). Each set $Z_k:=\flow^{-k}(W^s_{\varepsilon_B})\cap\cl O$ is
closed. It has empty interior in $\Sec$: if an open disc $D'\subset\Sec$ lay in $Z_k$, its flow-out
$\flow^{(-1/2,1/2)}(D')$, which is open in $\RR^3$ since $f$ is transverse to $\Sec$, would lie in
$\flow^{-k-1}(\flow^{1+(-1/2,1/2)}W^s_{\varepsilon_B})\subset\flow^{-k-1}(W^s_{\varepsilon_B})$, a subset of the image under the
diffeomorphism $\flow^{-k-1}$ of an embedded $C^\infty$ surface, which has Lebesgue measure zero. By Baire's
theorem in the open subsets $\interior N_i$ of $\Sec$, $G\cap\interior N_i$ is dense in $N_i$ for every cell.

Let $y\in G\cap\interior N_i$ and $v\in L(y)\cap C_i$. $R^n$ is defined at $y$ for every $n$, so (c) and
Theorem~\ref{imp:T1}(iv) give $c_T\lambda_T^n|v|\le|DR^n(y)v|\le C_L\varrho^n|v|$ for all $n$, so $v=0$. Thus
$L(y)\cap C_i=\{0\}$ for $y$ in a dense subset of $N_i$. The set of lines contained in $\interior C_i$ is open in the
projective line, $L$ is continuous, and $L(y)$ is not in it for $y$ in a dense subset of $N_i$; so $L(x)$ is not in it
for any $x\in N_i$.
\end{proof}

\begin{proof}[Proof of \textup{(e)}]
Let $\gamma$ be a leaf of $N$ meeting $\Gamma$. $\gamma$ is connected in the leaf topology, so it suffices to show that
$\gamma\cap\Gamma$ is closed and open in $\gamma$. It is closed because $\Gamma$ is closed (Lemma~\ref{II:return}(c))
and the leaf topology is finer than the topology of $\Sec$.

\emph{Open.} Let $z'\in\gamma\cap\Gamma$. Let $B':=B_{\varepsilon_B/4}$, a compact neighbourhood of $0$ in the interior of
$B$, and let $\delta_B>0$ be the distance from $B'$ to $\RR^3\setminus B$. The orbit of $z'$ tends to $0$; fix
$T'\ge\Tsec+1$ with $\flow^tz'\in B'$ for $t\ge T'-1$, and put $p:=\flow^{T'}z'$, a point of $W$ different from $0$.

\emph{Step 1.} Let $\varepsilon\in(0,1)$ and let $P_\varepsilon$ be the set of points $\flow^s(q)$ with $|s|<\varepsilon$
and $q$ on the arc of $\Wss(p)$ of length $\varepsilon$ centred at $p$. For such $q$ and $t\ge0$, (W2) and (W3) give
$|\flow^tq-\flow^tp|\le c^{-1}\tilde\lambda^t\varepsilon\le c^{-1}\varepsilon$, so
$|\flow^{t+s}q-\flow^{t+s}p|\le C'\varepsilon$, with $C'$ a Lipschitz constant of $\flow^s$, $|s|\le1$, on a
neighbourhood of $\cl W$. Since $\flow^{t+s}p\in B'$ for $t+s\ge-1$, for $\varepsilon$ small the whole forward orbit of
every point of $P_\varepsilon$ stays in $B$; by (B1), $P_\varepsilon\subset W^s_{\varepsilon_B}$.

\emph{Step 2.} Let $\Theta$ be a chart of Lemma~\ref{II:cscharts} at $\flow^{\Tsec}z'$. By (f), the plaque of $\cF$
through $z'$ in the chart $\kappa_{z'}$ is carried by $\flow^{\Tsec}$ into $\{s=s(z')\}$, the set of points
$\flow^t(q)$ with $q$ on one strong stable plaque through $\flow^{\Tsec}z'$. By (W2) and (W3), $\flow^{T'-\Tsec}$ maps
$\flow^t(q)$, for $q$ close to $\flow^{\Tsec}z'$ on its strong stable leaf and $|t|$ small, to a point $\flow^t(q')$ with
$q'\in\Wss(p)$ close to $p$. So there is a neighbourhood of $z'$ in its plaque that $\flow^{T'}$ maps into
$P_\varepsilon$. By Lemma~\ref{II:plaque}, the points of $\gamma$ close to $z'$ in the leaf topology lie in this plaque
neighbourhood. Their forward orbits after time $T'$ stay in $B$, tend to $0$ and do not meet $\Sec$.

\emph{Step 3.} Suppose $w_k\in\gamma$, $w_k\to z'$ in the leaf topology, and each $w_k$ has a downward crossing. By Step 2
the first one occurs at a time $\tau_k\in(0,T')$, and $\tau_k\ge\tmin$; since $w_k\in N\setminus\Gamma$,
$R(w_k)=\flow^{\tau_k}w_k\in N$. A subsequence has $\tau_k\to\tau^*\in[\tmin,T']$, and $\flow^{\tau^*}z'\in N$ is a
downward crossing of the orbit of $z'$, which contradicts $z'\in\Gamma$. So the points of $\gamma$ close to $z'$ have no
downward crossing and tend to $0$: they lie in $\Gamma$.
\end{proof}

\begin{remark}
The construction uses Computation~\ref{cc:A4} only to have $f\notin\Es$ on $N$, and so on $\cl O$. On
$\Wss(0)\setminus\{0\}$ the flow direction lies in $\Es$, the plane $\Es\oplus\RR f$ degenerates to a line, and the flow
saturation of the strong stable foliation is not a surface foliation there.
\end{remark}

\section{The leaf space}\label{II:sec:leafspace}

\subsection{Coordinates}

Let $Y$, $\eta=y-Y(x)$, $[x_a',x_b']$ and $\Xb_R$, $\Xb_L$ be as in Definition~\ref{def:centre}. On $\Sec$ we use the
coordinates $(x,\eta)$; the change from $(x,y)$ is a $C^1$ shear. Let $\Xt:=\{(x,Y(x)):x\in[-11/2,8]\}$, a $C^1$ arc
containing $\Xb_R$ in its relative interior, and $\Xt_L:=S\Xt$. On the side of $N_L$ we use $\eta_L:=\eta\circ S$, so that
$\Xb_L=S\Xb_R\subset\{\eta_L=0\}$. Since $DS=-\id$ preserves the sectors and $N_i$, $S(N_i)$ carry the same sector,
applying $S$ to Computation~\ref{cc:A1} gives: for every cell $S(r)$ of $N_L$, the tangent of $\Xb_L$ at points with
$-x$ in the $x$-range of $r$ lies in $\interior C_r$, every non-zero vector $v$ outside $\interior C_r$ at such points satisfies
$|\dd x(v)|<L_r|\dd\eta_L(v)|$, and $\Xb_L\subset N_L$. Likewise $\Xb_L\cap\Gamma=S(\Xb_R\cap\Gamma)$ is one point, by
Computation~\ref{cc:A3}. Every statement below for $N_R$ has its image under $S$ for $N_L$, proved by the same argument
with $\eta_L$ in place of $\eta$ and the $S$-images of Computations~\ref{cc:A1}--\ref{cc:A3}; we write the proofs for
$N_R$. We do not use that $\cF$ is $S$-invariant. Put $L_{\max}:=\max_rL_r$ over the cells of $N_R$.

\begin{lemma}[Leaves are arcs]\label{II:arcs}
Every leaf $\lambda$ of $N_R$ is a compact arc on which $\eta$ is strictly monotone: in the coordinates $(x,\eta)$ it is the
graph $\{(X(\eta),\eta):\eta\in I\}$ of a $C^1$ function on a compact interval $I$, with $|X'|<L_r$ at points of a cell
$r$. In particular a leaf of $N_R$ meets $\{\eta=0\}$ at most once.
\end{lemma}

\begin{proof}
Let $z\in\lambda$, in a cell $r$. By Proposition~\ref{II:foliation}(d), $L(z)\not\subset\interior C_r$, so by
Computation~\ref{cc:A1} every $v\in L(z)\setminus\{0\}$ has $|\dd x(v)|<L_r|\dd\eta(v)|$; in particular
$\dd\eta(v)\ne0$. Let $\hat\lambda$ be the leaf of $\cF$ containing $\lambda$, a connected $C^1$ curve. The restriction of
$\eta$ to $\hat\lambda$ has non-zero derivative at every point of $\lambda$. $\lambda$ is connected in $\hat\lambda$; if it
were all of $\hat\lambda$ and $\hat\lambda$ a circle, $\eta$ would have a critical point on it. So $\lambda$ is an interval
of $\hat\lambda$, $\eta$ is strictly monotone on it,
and $\lambda$ is a graph $x=X(\eta)$ over an interval $I$ with $|X'|<L_r$ in $r$. $I$ is bounded since $N$ is. $\lambda$
is closed in $\hat\lambda$, being a component of the closed set $\hat\lambda\cap N$. Let $\eta^*$ be an endpoint of $\cl I$ and
$\eta_k\to\eta^*$ in $I$. $X$ is Lipschitz, so $(X(\eta_k),\eta_k)\to p\in N$. Take a product chart of $\cF$ at $p$ with
transverse coordinate $\kappa$. For $\eta\in I$ close to $\eta^*$ the points of $\lambda$ lie in the chart and form a set
connected in the leaf topology, so by Lemma~\ref{II:plaque} they lie in one plaque $\{\kappa=\kappa_1\}$; by continuity
$\kappa(p)=\kappa_1$, so $p$ lies on that plaque, and the points of $\lambda$ converge to $p$ in the leaf topology. Since
$\lambda$ is closed in $\hat\lambda$, $p\in\lambda$ and $\eta^*\in I$.
\end{proof}

\begin{lemma}[Limits of leaf arcs]\label{II:limits}
For $k\ge1$ let $\beta_k\subset N_R$ be an arc of a leaf of $\cF$ that is a graph $x=X_k(\eta)$ over the closed interval
$I_k$ between $0$ and $\eta_k$, with $|X_k'|<L_{\max}$. Extend $X_k$ to $\RR$ by constants. Suppose $\eta_k\to\eta^*$ and
$X_k\to X^*$ uniformly on the interval $I^*$ between $0$ and $\eta^*$. Then $\beta^*:=\{(X^*(\eta),\eta):\eta\in I^*\}$ is a
path in one leaf of $\cF$, contained in $N_R$.
\end{lemma}

\begin{proof}
$\beta^*\subset N_R$ since $N_R$ is closed. Fix $\eta_0\in I^*$, $p:=(X^*(\eta_0),\eta_0)\in O$, a product chart of $\cF$
at $p$ with transverse coordinate $\kappa$, and $\rho>0$ with $B(p,2\rho)$ in its domain (Euclidean balls in $(x,y)$). Let
$I'\ni\eta_0$ be a relatively open sub-interval of $I^*$ of length less than $\rho/((1+L_{\max})(1+\sup|Y'|))$. For $\eta\in I'$,
$|X_k(\eta)-X^*(\eta_0)|\le L_{\max}|\eta-\eta_0|+o(1)$ and, since $y=\eta+Y(x)$, the $y$-coordinates differ by at most
$|\eta-\eta_0|+\sup|Y'|(L_{\max}|\eta-\eta_0|+o(1))$; so for $k$ large the pieces $\beta_k|_{I'\cap I_k}$ lie in $B(p,2\rho)$.
They are connected in the leaf topology, so each lies in one plaque, $\kappa\equiv\kappa_k$ there
(Lemma~\ref{II:plaque}). Every point of $\beta^*|_{I'}$ is a limit of points of these pieces, so $\kappa_k$ converges to
some $\kappa^*$ and $\beta^*|_{I'}$ lies in $\{\kappa=\kappa^*\}\cap B(p,2\rho)$; being connected, it lies in one plaque.
So $\beta^*$ is locally a path in a plaque, hence continuous in the leaf topology, and the leaf of $\beta^*(\eta)$ is
locally constant in $\eta$, so constant on the connected $I^*$.
\end{proof}

\subsection{The set $\Nst$ and the leaf projection}

Let $\Nst_X$ ($X\in\{R,L\}$) be the union of the leaves of $N_X$ that meet $\Xb_X$, and $\Nst:=\Nst_R\sqcup\Nst_L$. By
Lemma~\ref{II:arcs} each leaf of $\Nst_X$ meets $\Xb_X$ in exactly one point; let $\ell\colon\Nst\to\Xb_R\sqcup\Xb_L$ send
$z$ to that point of its leaf. We identify the set of leaves of $\Nst_X$ with
\[
  J_X:=\Xb_X\cong[x_a',x_b'],
\]
by the coordinate $x$ for $X=R$ and $-x$ for $X=L$, and put $J:=J_R\sqcup J_L$. ``Length'', ``null'' and ``almost every''
on $J$ refer to Lebesgue measure in this coordinate. For $y\in J$ we also write $y$ for the leaf, and call $y$
\emph{regular} if $y\notin\{0_R,0_L\}$ (defined in Proposition~\ref{II:leafspace}). For $z\in\Nst_X$ the \emph{leaf arc of
$z$} is the arc of its leaf from $z$ to $\ell(z)$; by Lemma~\ref{II:arcs} it is the graph of a function over the interval
between $\eta(z)$ and $0$.

\begin{lemma}\label{II:Nclosed}
$\Nst$ is closed.
\end{lemma}

\begin{proof}
Let $z_k\in\Nst_R$, $z_k\to z$, and let $\beta_k$ be the leaf arc of $z_k$, a graph $x=X_k(\eta)$ over the interval
between $\eta(z_k)$ and $0$ with $|X_k'|<L_{\max}$. The $X_k$ are uniformly bounded and $L_{\max}$-Lipschitz, so by the theorem of
Arzel\`a and Ascoli a subsequence converges uniformly. By Lemma~\ref{II:limits} the limit $\beta^*$ is a path in one
leaf of $\cF$, inside $N_R$, from $z$ to the point $(X^*(0),0)$, where $X^*(0)=\lim X_k(0)\in[x_a',x_b']$. So $\beta^*$
joins $z$ to a point of $\Xb_R$ inside $N_R$, and is connected in the leaf topology, so it lies in one leaf of $N_R$,
which meets $\Xb_R$. Hence $z\in\Nst_R$.
\end{proof}

\begin{lemma}[Holonomy and the leaf projection]\label{II:holagree}
Let $q_0\in\Nst_R$ and $\beta_0$ its leaf arc. $\Xt$ is transverse to $L$ at $\ell(q_0)$, and the holonomy
$\ellt_{q_0}$ along $\beta_0$ to $\Xt$ is a $C^1$ map on a neighbourhood $V$ of $q_0$ in $O$ with
$\ker D\ellt_{q_0}=L$. There is a neighbourhood $V'\subset V$ of $q_0$ with $\ellt_{q_0}=\ell$ on $\Nst\cap V'$. In
particular $\ell$ is continuous.
\end{lemma}

\begin{proof}
$\ell(q_0)$ lies in a cell $r$ of $N_R$, the tangent $(1,Y')$ of $\Xt$ there is in $\interior C_r$
(Computation~\ref{cc:A1}) and $L(\ell(q_0))$ is not (Proposition~\ref{II:foliation}(d)); so $\Xt$ is transverse to $L$ near
$\ell(q_0)$, and Proposition~\ref{II:foliation}(a) gives $\ellt_{q_0}$.

At every point of $\beta_0\subset N_R$, $\dd\eta\ne0$ on $L$ (proof of Lemma~\ref{II:arcs}). $L$ is continuous and $\beta_0$
compact, so $\dd\eta\ne0$ on $L$ throughout a neighbourhood $A_0$ of $\beta_0$ in $O$. For $p'$ close to $q_0$, the lift of
$\beta_0$ from $p'$ through a chain of plaques, which runs in the leaf of $p'$ from $p'$ to $\ellt_{q_0}(p')\in\Xt$, lies
in $A_0$, so $\eta$ is strictly monotone along it, and it ends at the first point where $\eta=0$.

Let $p'\in\Nst\cap V'$ with $V'$ small, and let $\beta'$ be its leaf arc, along which $\eta$ is strictly monotone from
$\eta(p')$ to $0$ (Lemma~\ref{II:arcs}). If $\eta(p')=0$ both paths are $\{p'\}$. Otherwise $\dd\eta\ne0$ on $L(p')$,
so exactly one of the two directions of the leaf of $p'$ at $p'$ decreases $|\eta|$; let $c$ be the integral curve of
$L$ from $p'$ in that direction. The lift and $\beta'$ are injective paths in the leaf from $p'$ along which $|\eta|$
strictly decreases, so both are initial segments of $c$, and both end at the first zero of $\eta\circ c$. So
$\ellt_{q_0}(p')=\ell(p')$.
\end{proof}

\subsection{Leaf reach}

\begin{lemma}[Leaf reach]\label{II:reach}
Let $\Omega\subset N_R$ be open in $\Sec$, and $L'>0$ such that $|\dd x(v)|<L'|\dd\eta(v)|$ for every $z\in\Omega$ and
$v\in L(z)\setminus\{0\}$. Let $w\in\Omega$ be such that the sheared box $B_{L'}(w):=\{(x,\eta):|x-x_w|\le L'|\eta_w|,\ \eta
\text{ between }0\text{ and }\eta_w\}$ lies in $\Omega$. Then the leaf of $N_R$ through $w$ contains an arc from $w$ to a point
$(x,0)$ with $|x-x_w|\le L'|\eta_w|$, contained in $B_{L'}(w)$.
\end{lemma}

\begin{proof}
Let $\eta_w>0$ (the case $\eta_w<0$ is symmetric, and $\eta_w=0$ is trivial). Near each point of $\Omega$ the leaf of $\cF$ is a
graph $x=X(\eta)$ with $|X'|<L'$. Let $\eta_0$ be the infimum of the $\eta_1\in[0,\eta_w]$ for which the leaf of $w$
contains such a graph over $[\eta_1,\eta_w]$ through $w$ inside $\Omega$. On $(\eta_0,\eta_w]$,
$|X(\eta)-x_w|<L'(\eta_w-\eta)$, so the graph lies in $B_{L'}(w)$; its limit point at $\eta_0$ exists ($X$ is Lipschitz),
lies in the compact set $B_{L'}(w)\subset\Omega$, and lies on the same leaf, by the plaque argument of the proof of
Lemma~\ref{II:arcs}. If $\eta_0>0$, the leaf continues through that point as a graph over a neighbourhood of $\eta_0$,
against the definition of $\eta_0$. So $\eta_0=0$, attained. The arc lies in $B_{L'}(w)\subset N_R$ and is connected in
the leaf topology, so it lies in the leaf of $N_R$ through $w$.
\end{proof}

\begin{corollary}\label{II:A2use}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $w\in R(\Xb_R\setminus\Gamma)\cup R(\Xb_L\setminus\Gamma)$ with $w\in N_R$, or $w=t^-$. Then the leaf of $N_R$
  through $w$ meets $\Xb_R$, at a point whose $x$-coordinate lies in $[x_a'+m,x_b'-m]$, with $m$ as in
  Computation~\ref{cc:A2}.
\item $t^-$ lies in the interior of $\Nst_R$ in $\Sec$, and $t^+$ in the interior of $\Nst_L$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $L'$ be the number $L$ that Computation~\ref{cc:A2} gives for $w$, and $\Omega$ the interior of
$B^\delta_{L'}(w)$; $\Omega\subset N_R$. We show that $|\dd x(v)|<L'|\dd\eta(v)|$ for $z\in\Omega$ and
$v\in L(z)\setminus\{0\}$. Let $r$ be a cell of $N_R$ containing $z$; it meets $B^\delta_{L'}(w)$. In case (i) of the
computation, $L'\ge L_r$, and the bound holds by Proposition~\ref{II:foliation}(d) and Computation~\ref{cc:A1}. In case
(ii), $z\notin\Gamma$; let $r'$ be a cell of $N$ containing $R(z)$. The line $DR(z)L(z)=L(R(z))$
(Proposition~\ref{II:foliation}(b)) does not meet $\interior C_{r'}$ (Proposition~\ref{II:foliation}(d)), so the bound
holds by (ii). The box $B_{L'}(w)$ lies in $\Omega$. By Lemma~\ref{II:reach} the leaf of $N_R$ through $w$ reaches
$\{\eta=0\}$ at a point with $x$ in the $x$-range of the box, which lies in $[x_a'+m,x_b'-m]$; that point is on
$\Xb_R$.

(b) Let $L'$ and $\Omega$ be as in (a) for $w=t^-$. For $w'$ close to $t^-$, the box $B_{L'}(w')$ lies in $\Omega$. The
slope bound on $\Omega$ established in (a) is a property of the points of $\Omega$ and does not depend on the base
point. By Lemma~\ref{II:reach}, the leaf of $N_R$ through $w'$ reaches $\{\eta=0\}$ at a point whose $x$-coordinate lies
in the $x$-range of $B^\delta_{L'}(t^-)$, inside $[x_a'+m,x_b'-m]$; so $w'\in\Nst_R$. The statement for $t^+=St^-$ is
its image under $S$ (Computation~\ref{cc:A2}, last sentence).
\end{proof}

\subsection{The reduction}

\begin{proposition}[The leaf space]\label{II:leafspace}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every leaf of $N$ is a compact arc on which $\eta$ (on $N_R$), respectively $\eta_L$ (on $N_L$), is strictly
  monotone; every leaf of $\Nst$ meets $\Xb_R\sqcup\Xb_L$ exactly once. The leaf projection $\ell\colon\Nst\to J$ is
  continuous and onto, and near each point of $\Nst$ it agrees on $\Nst$ with a $C^1$ map $\ellt$ defined on an open
  subset of $O$, with $\ker D\ellt=L$.
\item $\Nst$ is closed, $t^\pm\in\interior\Nst$, $R(\Nst\setminus\Gamma)\subset\Nst$, and $\Lam\subset\Nst$.
\item For $X\in\{R,L\}$, $\Gamma\cap\Nst_X$ is a single leaf $0_X$, which is an interior point of $J_X$. The two
  components $J_X^+$, $J_X^-$ of $J_X\setminus\{0_X\}$ both contain leaves that meet $\Lam$; $R$ maps the leaves of
  $J_X^+$ into $N_R$ and those of $J_X^-$ into $N_L$. The map
  \[
    g:=\ell\circ R\colon J\setminus\{0_R,0_L\}\to J
  \]
  is well defined (for regular $y$, $R$ maps the leaf $y$ into one leaf of $\Nst$), $C^1$ with $g'\ne0$ on each
  $J_X^\pm$, with one-sided derivatives, also non-zero, at the endpoints of $J_X$. As $y\to0_X$ in $J_X^+$,
  $g(y)\to c_0:=\ell(t^-)$, and as $y\to0_X$ in $J_X^-$, $g(y)\to c_0':=\ell(t^+)$.
\item $\ell(\Lam)\cup g(J\setminus\{0_R,0_L\})$ lies in the sub-interval $[x_a'+m,x_b'-m]$ of each $J_X$. In particular the
  smallest closed interval $J_X^\Lam$ containing the leaves of $J_X$ that meet $\Lam$ lies in $\interior J_X$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) is Lemmas~\ref{II:arcs} and~\ref{II:holagree}; $\ell$ is onto since $\Xb_X\subset N_X$ (Computation~\ref{cc:A1}).

(ii) $\Nst$ is closed by Lemma~\ref{II:Nclosed}, and $t^\pm\in\interior\Nst$ by Corollary~\ref{II:A2use}(b). Let
$z\in\Nst\setminus\Gamma$ and let $\beta$ be its leaf arc, from $z$ to $\bar x:=\ell(z)$. By
Proposition~\ref{II:foliation}(e), $\beta\cap\Gamma=\emptyset$, so by Proposition~\ref{II:foliation}(b), $R(\beta)$ is a connected
$C^1$ curve tangent to $\cF$ inside $N$; it lies in one leaf of $N$, which contains $R(z)$ and $w:=R(\bar x)$. By
Corollary~\ref{II:A2use}(a), or its image under $S$ if $w\in N_L$, the leaf of $w$ meets $\Xb$. So $R(z)\in\Nst$. Next,
$\Lam_0:=\Lam\cap\interior\Nst$ is a relatively open subset of $\Lam$ containing $t^-$ (Lemma~\ref{II:hits}(c)). For
every nonempty relatively open $V\subset\Lam$ there is $n$ with $R^n(\Lam_0\cap N_n)\cap V\ne\emptyset$ (transitivity),
and $R^n(\Lam_0\cap N_n)\subset\Nst$. So $\Nst\cap\Lam$ is dense in $\Lam$, and $\Lam\subset\Nst$ since $\Nst$ is closed.

(iii) By Computation~\ref{cc:A3}, $\Xb_R\cap\Gamma$ is one point $b_0$. Its leaf $0_R$ lies in $\Gamma$, and every other leaf
of $\Nst_R$ meets $\Xb_R$ outside $\Gamma$, so is disjoint from $\Gamma$ (Proposition~\ref{II:foliation}(e)). So
$\Gamma\cap\Nst_R=0_R$. Let $J^a$ be a component of $J_R\setminus\{0_R\}$. The set $\ell^{-1}(J^a)$ is connected (a union of
connected leaf arcs, each meeting the connected set $J^a\subset\Xb_R$) and lies in $N\setminus\Gamma$, where $R$ is
continuous. So $R(\ell^{-1}(J^a))$ is connected and lies in $N_R$ or in $N_L$. By Computation~\ref{cc:itinerary},
$h_2,h_3\in\{y>x\}\cap N=N_L$, so $Sh_2,Sh_3\in N_R$; the points $t^-$ and $Sh_2$ lie in $\Lam\cap N_R\setminus\Gamma$
(Lemma~\ref{II:hits}), hence in $\Nst_R\setminus0_R$, and $R(t^-)=h_2\in N_L$, $R(Sh_2)=Sh_3\in N_R$. So they lie in
different components; both components are nonempty and contain leaves meeting $\Lam$, and $b_0$ is an interior point of
$\Xb_R$. Let $J_R^+$ be the component containing $\ell(Sh_2)$ and $J_R^-$ the one containing $\ell(t^-)$. For $X=L$ the
same argument with $t^+=St^-\in N_L$, $R(t^+)=Sh_2\in N_R$, and $h_2\in N_L$, $R(h_2)=h_3\in N_L$, gives $J_L^+\ni\ell(t^+)$
and $J_L^-\ni\ell(h_2)$.

For regular $y$, the proof of (ii) shows that $R$ maps the leaf $y$ into one leaf of $\Nst$, so $g$ is well defined
and $g(y)=\ell(R(z))$ for any $z$ on $y$. Let $\bar x\in\Xb_X\setminus\Gamma$. By Lemma~\ref{II:return}(b), $R=\Rt$ on
$N$ near $\bar x$, with $\Rt$ smooth; by (ii), $R$ maps $\Xb_X$ near $\bar x$ into $\Nst$; by Lemma~\ref{II:holagree},
$\ell=\ellt$ on $\Nst$ near $R(\bar x)$. So $g=\ellt\circ\Rt$ on $\Xb_X$ near $\bar x$, a $C^1$ function of the parameter,
also at the endpoints of $\Xb_X$, where $\ellt\circ\Rt$ is defined on an open set. The tangent of $\Xb_X$ at $\bar x$ is
not in $L(\bar x)$ (it lies in $\interior C_r$, $L(\bar x)$ does not), $D\Rt(\bar x)$ maps $L(\bar x)$ isomorphically onto
$L(R\bar x)$ (Proposition~\ref{II:foliation}(b)), and $\ker D\ellt=L$. So $g'\ne0$.

Let $y_k\to0_X$ in $J_X^+$, and let $b_k\in\Xb_X$ be the base point of the leaf $y_k$. Then $b_k\in N\setminus\Gamma$, $b_k$ tends to the point of $\Xb_X\cap\Gamma$, and $R(b_k)\in N_R$. By Proposition~\ref{II:pointform}
every limit point of $(R(b_k))$ is $t^-$ or $t^+$; since $N_R$ is closed and $t^+\in N_L$, $R(b_k)\to t^-$. As
$R(b_k)\in\Nst$ and $\ell$ is continuous on $\Nst$, $g(y_k)=\ell(R(b_k))\to\ell(t^-)=c_0$. The side $J_X^-$ is the same
with $N_L$ and $t^+$.

(iv) Let $x\in\Lam$. If $x=t^-$, $\ell(x)$ lies in $[x_a'+m,x_b'-m]$ by Corollary~\ref{II:A2use}(a), and likewise for $t^+$
by symmetry. Otherwise $x=R(x')$ with $x'\in\Lam\setminus\Gamma$ (Lemma~\ref{II:preimage}). Then $\bar x:=\ell(x')\in
\Xb\setminus\Gamma$ (Proposition~\ref{II:foliation}(e)), $\ell(x)=g(\ell(x'))=\ell(R(\bar x))$, and $R(\bar x)\in
R(\Xb\setminus\Gamma)$; Corollary~\ref{II:A2use}(a) or its $S$-image places $\ell(R(\bar x))$ in $[x_a'+m,x_b'-m]$. The same
argument applies to $g(y)=\ell(R(y))$ for every regular $y\in\Xb$.
\end{proof}

\begin{lemma}[The derivative identity]\label{II:derivid}
Let $n\ge1$, $z\in\Nst\cap N_n$ and $\bar x:=\ell(z)$. There are an open neighbourhood $U_z$ of $z$ in $O$, a $C^1$ map
$\Rt^n$ on $U_z$ that equals $R^n$ on $N\cap U_z$, $C^1$ maps $\ellt$ on $U_z$ and $\ellt'$ on a neighbourhood of
$R^nz$, both with values in $\Xt\sqcup\Xt_L$, with kernel $L$, agreeing with $\ell$ on $\Nst$ near $z$, respectively
$R^nz$, and a $C^1$ map $\tilde g^n$ on a neighbourhood of $\bar x$ in $\Xt\sqcup\Xt_L$ that equals $g^n$ on $J$ near
$\bar x$, such that $\ellt'\circ\Rt^n=\tilde g^n\circ\ellt$ on $U_z$. Consequently, for every $u\in T_z\Sec$,
\[
  (\tilde g^n)'(\bar x)\,D\ellt(z)u=D\ellt'(R^nz)\,D\Rt^n(z)u ,
\]
where at an endpoint of $J_X$, $(\tilde g^n)'(\bar x)$ is the one-sided derivative of $g^n$.
\end{lemma}

\begin{proof}
\emph{The maps $\ellt$, $\ellt'$.} Let $\gamma_z$ be the leaf arc of $z$ and $\gamma'$ that of $R^nz$. Take $\ellt$ the
holonomy along $\gamma_z$ and $\ellt'$ the holonomy along $\gamma'$, to the extended transversals, as in
Lemma~\ref{II:holagree}; they agree with $\ell$ on $\Nst$ near $z$, respectively $R^nz$.

\emph{The map $\Rt^n$.} The leaf of $z$ is not in $\Gamma$, nor are those of $R^kz$ for $k<n$; by
Proposition~\ref{II:foliation}(e) and the proof of Proposition~\ref{II:leafspace}(ii), $R^k(\gamma_z)$ is a compact arc in
$N\setminus\Gamma$ for $k<n$. Along it the crossing time $\tau$ is continuous, and a flow box of uniform size at the
compact set of crossings gives $\varepsilon_0>0$ such that every point near $R^k(\gamma_z)$ has exactly one downward
crossing within $\varepsilon_0$ of the value of $\tau$ at a nearby point of the arc. So the local continuations of
Lemma~\ref{II:return}(b) along $R^k(\gamma_z)$ agree on overlaps and define a smooth map $\Rt$ on a neighbourhood of
$R^k(\gamma_z)$, equal to $R$ on $N$ there. Composing, $\Rt^n$ is defined and $C^1$ on a thin neighbourhood $U_z$ of
$\gamma_z$, equals $R^n$ on $N\cap U_z$, and, by Proposition~\ref{II:foliation}(b), maps $L$ to $L$, so it maps each plaque
into one leaf of $\cF$.

\emph{The map $\tilde g^n$.} Let $\ellt''$ be the holonomy along the leaf arc of $R^n\bar x$ and put
$\tilde g^n:=\ellt''\circ\Rt^n$ on the extended transversal near $\bar x$. Points of $\Xb$ near $\bar x$ lie in
$N_n$ ($\Gamma$ is closed), so $R^n$ maps them into $\Nst$ (Proposition~\ref{II:leafspace}(ii)), where $\ellt''=\ell$. Since
$R$ maps each regular leaf into one leaf, $\ell\circ R^n=(\ell\circ R)^n=g^n$ on $\Xb$ near $\bar x$. So $\tilde g^n=g^n$
on $J$ near $\bar x$.

\emph{The identity.} Let $w\in U_z$, and let $\beta_w$ be the lift of $\gamma_z$ from $w$, a path in the leaf of $w$ from
$w$ to $\ellt(w)$, close to $\gamma_z$. Then $\Rt^n(\beta_w)$ is a path in one leaf from $\Rt^nw$ to $\Rt^n\ellt(w)$,
close to $R^n(\gamma_z)$. Follow it by the lift of the leaf arc of $R^n\bar x$ from $\Rt^n\ellt(w)$, which ends at
$\tilde g^n(\ellt(w))$. The concatenation is a path in one leaf from $\Rt^nw$ to a point of the extended transversal,
close to $R^n(\gamma_z)$ followed by the leaf arc from $R^n\bar x$ to $g^n(\bar x)$. That path lies in the leaf of $N$
through $R^nz$, an arc, and runs from $R^nz$ to $\ell(R^nz)=g^n(\bar x)$; it is homotopic in the leaf, with fixed end
points, to $\gamma'$. Holonomy depends only on the homotopy class of the leaf path, so $\ellt'(\Rt^nw)=\tilde
g^n(\ellt(w))$. Both sides are $C^1$ on $U_z$; differentiate at $z$.
\end{proof}

\begin{lemma}\label{II:uniform}
$\sup\{\dist(p,0_X):p\in y\}\to0$ as $y\to0_X$ in $J_X$.
\end{lemma}

\begin{proof}
Otherwise there are $y_k\to0_X$ and $p_k\in y_k$ with $\dist(p_k,0_X)\ge\varepsilon$; pass to $p_k\to p$. The leaf arcs
of the $p_k$ end at the base points $y_k$, which converge to the base point of $0_X$. By Arzel\`a--Ascoli and
Lemma~\ref{II:limits}, a subsequence of these arcs converges to a path in one leaf of $\cF$, inside $N$, from $p$ to the
base point of $0_X$. So $p$ lies on the leaf of $N$ of that base point, which is $0_X$, against
$\dist(p,0_X)\ge\varepsilon$.
\end{proof}

\section{Expansion and forward invariant sets of leaves}\label{II:sec:expansion}

\subsection{Expansion of $g$}

\begin{lemma}[Stable rate near the attractor]\label{II:rate}
There are constants $C_1,\omega>0$ and $t_\sharp\ge0$ such that for every $t_1\ge t_\sharp$ the set
$U_\star:=\flow^{t_1}(\interior K_*)$ is an open neighbourhood of $\att$ with $\flow^t(U_\star)\subset U_\star$ for $t\ge0$
and $\cl U_\star\subset K_*$, and $\|D\flow^t|\Es_y\|\le C_1e^{-(41/3+\omega)t}$ for $y\in U_\star$ and $t\ge0$.
\end{lemma}

\begin{proof}
For $x\in\att$ let $\vartheta(x)$ be the sine of the angle between $\Es_x$ and the plane $\Ecu_x$; it is continuous and
positive on the compact set $\att$, so $\vartheta\ge\vartheta_0>0$. Since $\det D\flow^t=e^{-41t/3}$ (the divergence of
$f$ is $-41/3$) and the splitting is invariant,
\[
  e^{-41t/3}=\|D\flow^t|\Es_x\|\cdot|\det D\flow^t|_{\Ecu_x}|\cdot\vartheta(\flow^tx)/\vartheta(x).
\]
By Theorem~\ref{imp:I1}(ii) there are $K,\omega_0>0$ with $|\det D\flow^t|_{\Ecu_x}|\ge Ke^{\omega_0t}$ on $\att$, so
$\|D\flow^t|\Es_x\|\le(K\vartheta_0)^{-1}e^{-(41/3+\omega_0)t}$. Fix $T_2$ with
$(K\vartheta_0)^{-1}e^{-\omega_0T_2/2}\le1/2$. Then $\|D\flow^{T_2}|\Es_x\|<e^{-(41/3+\omega_0/2)T_2}$ on $\att$, and, by
continuity of $\Es$, also on an open neighbourhood $U_\sharp\subset U_0$ of $\att$. The compact sets $\flow^t(K_*)$
decrease to $\att$, so there is $t_\sharp$ with $\flow^{t_\sharp}(K_*)\subset U_\sharp$; let $t_1\ge t_\sharp$. Then
$U_\star:=\flow^{t_1}(\interior K_*)$ is open ($\flow^{t_1}$ is a diffeomorphism onto an open set), contains
$\flow^{t_1}(\att)=\att$, is forward invariant (as for $W$ in Section~\ref{II:sec:foliation}), and has closure in
$\flow^{t_1}(K_*)\subset U_\sharp\cap K_*$. Write $t=kT_2+s$ with $0\le s<T_2$; the orbit of $y\in U_\star$ stays in $U_\sharp$, and
$\|D\flow^t|\Es_y\|\le C_1e^{-(41/3+\omega_0/2)t}$ with
$C_1:=\sup\{\|D\flow^s|\Es_y\|e^{(41/3+\omega_0/2)s}:y\in K_*,\,0\le s\le T_2\}$. Put $\omega:=\omega_0/2$.
\end{proof}

\begin{lemma}[Flow direction off $\Es$]\label{II:flowoff}
There are $d,m_f>0$ such that, if $t_1$ in Lemma~\ref{II:rate} is large enough, $\dist(f(y),\Es_y)\ge d|f(y)|$ and
$|f(y)|\ge m_f$ for all $y\in N\cap\cl U_\star$.
\end{lemma}

\begin{proof}
For $x\in\att\setminus\{0\}$, $f(x)\in\Ecu_x$ (Lemma~\ref{I:quotient}(b)), so $\dist(f(x),\Es_x)/|f(x)|\ge\vartheta(x)\ge
\vartheta_0$ on $\att\cap N$. The quotient is continuous on $N\cap U_0$, where $f\ne0$ ($0\notin\Sec$, and the other two
equilibria have $xy=72$, while $N\subset\{xy<72\}$ by Computation~\ref{cc:itinerary}), so it is at least
$\vartheta_0/2$ on $N\cap W'$ for an open neighbourhood $W'\subset U_0$ of $\Lam$ in $\RR^3$. The sets
$N\cap\flow^t(K_*)$ are compact and decrease to $N\cap\att=\Lam$, so $N\cap\cl\flow^{t_1}(K_*)\subset W'$ for $t_1$ large.
Take $d:=\vartheta_0/2$ and $m_f:=\min_N|f|>0$.
\end{proof}

From now on $t_1\ge t_\sharp$ is fixed so large that Lemma~\ref{II:flowoff} holds, and $U_\star:=\flow^{t_1}(\interior K_*)$;
Lemma~\ref{II:rate} holds for it.

On $N\cap\cl O\cap U_0$ the line field $\Es$ of Section~\ref{II:sec:choices} is the bundle of Theorem~\ref{imp:I1}(iii),
by invariance; so $L$ and $\Ecs$ are defined from it.

\begin{lemma}[Uniform entry]\label{II:entry}
There is $k_1$ such that $R^kx\in U_\star$ for every $k\ge k_1$ and $x\in N_k$.
\end{lemma}

\begin{proof}
Otherwise there are $x_j\in R^{n_j}(N_{n_j})\setminus U_\star$ with $n_j\to\infty$. A limit point $z$ lies outside the open
set $U_\star$ and, since the sets $R^m(N_m)$ decrease (Lemma~\ref{II:closure}), in $\cl R^m(N_m)\subset R^m(N_m)\cup\cH$ for
every $m$. So $z\in\bigcap_m(R^m(N_m)\cup\cH)=\Lam\cup\cH=\Lam\subset U_\star$ (Lemma~\ref{II:hits}(c)), a contradiction.
\end{proof}

\begin{lemma}[Eventual expansion]\label{II:expansion}
There is $c_2>0$ such that for every $y\in J$ and $n\ge0$ with $g^i(y)$ regular for $i<k_1+n$,
\[
  |(g^n)'(g^{k_1}(y))|\ge c_2e^{\omega\tmin n}.
\]
\end{lemma}

\begin{proof}
For $y$ on a forward orbit of a point of $N\cap U_\star$, $\Ecs_y=\Es_y\oplus\RR f(y)$ is a plane (Lemma~\ref{II:flowoff},
invariance). Let $Q'_y:=T_y\RR^3/\Ecs_y$ with the norm $|[w]'|:=\dist(w,\Ecs_y)$.

\emph{(a) Quotient expansion.} A linear map that preserves the flag $\Es\subset\Ecs\subset\RR^3$ is triangular in adapted
orthonormal bases, so $|\det|$ is the product of the norms of the maps it induces on $\Es$, on $\Ecs/\Es$ and on
$\RR^3/\Ecs$, with Euclidean quotient norms. $\Ecs/\Es$ is spanned by $[f]$, of norm $\dist(f,\Es)$, and $D\flow^tf=f\circ
\flow^t$. So for $y,\flow^ty\in N\cap U_\star$, by Lemmas~\ref{II:rate} and~\ref{II:flowoff},
\[
  \|D\flow^t(y)\text{ on }Q'_y\|=e^{-41t/3}\frac{\dist(f(y),\Es_y)}{\|D\flow^t|\Es_y\|\,\dist(f(\flow^ty),\Es_{\flow^ty})}
  \ge C_1^{-1}e^{\omega t}\,\frac{d\,m_f}{\max_N|f|}=:c_3e^{\omega t}.
\]

\emph{(b) Return map.} For $z\in N\cap U_\star\cap N_n$ and $u\in T_z\Sec$, $DR^n(z)u=D\flow^{\tau_n}u+bf$ for some $b$, with
$\tau_n\ge n\tmin$, so $|[DR^n(z)u]'|\ge c_3e^{\omega\tmin n}|[u]'|$; $R^nz=\flow^{\tau_n}z\in U_\star$ by forward
invariance.

\emph{(c) Leaf coordinate.} For $z\in\Nst$ let $\ellt_z$ be the holonomy along the leaf arc of $z$
(Lemma~\ref{II:holagree}). On $T_z\Sec$ both $D\ellt_z(z)$ and $w\mapsto|[w]'|$ vanish exactly on $L(z)$, so
$|D\ellt_z(z)w|=b(z)|[w]'|$ with $b(z)>0$. The proof of Lemma~\ref{II:holagree} shows that for $p'\in\Nst$ near $q_0$ the
lift of the leaf arc of $q_0$ from $p'$ is the leaf arc of $p'$; so $\ellt_{q_0}$ and $\ellt_{p'}$ have the same germ at
$p'$, and $b$ is continuous on $\Nst$. On the compact set $\Nst\cap\cl U_\star$, $b\in[b_0,b_1]$ with $b_0>0$.

\emph{(d) Chain rule.} Let $z\in\Nst\cap U_\star\cap N_n$. By Lemma~\ref{II:derivid}, with $u$ such that $D\ellt_z(z)u\ne0$,
\[
  |(g^n)'(\ell(z))|=\frac{b(R^nz)\,|[DR^n(z)u]'|}{b(z)\,|[u]'|}\ge\frac{b_0c_3}{b_1}e^{\omega\tmin n}.
\]

\emph{(e)} Given $y$ as in the statement, take $x$ on the leaf $y$. Since $g^i(y)$ is regular for $i<k_1$,
$R^ix\notin\Gamma$, so $z:=R^{k_1}x$ is defined; it lies in $U_\star$ (Lemma~\ref{II:entry}) and in $\Nst$, on the leaf
$g^{k_1}(y)$, and $z\in N_n$. Apply (d) and put $c_2:=b_0c_3/b_1$.
\end{proof}

\begin{lemma}[Escape]\label{II:escape}
Let $K\subset J$ be a nonempty open interval. There are $y\in K$ and $n\ge0$ with $g^n(y)\in\{0_R,0_L\}$.
\end{lemma}

\begin{proof}
Otherwise every $g^n$ is defined on $K$, and since $g$ is $C^1$ with $g'\ne0$ on each $J_X^\pm$
(Proposition~\ref{II:leafspace}(iii)), $g^n|_K$ is a $C^1$ diffeomorphism onto an interval in $J_R$ or $J_L$. Let
$K'\subset K$ be a compact non-degenerate interval. By Lemma~\ref{II:expansion},
\[
  |g^{k_1+n}(K')|=\int_{K'}|(g^n)'(g^{k_1}y)|\,|(g^{k_1})'(y)|\,\dd y\ge c_2e^{\omega\tmin n}|g^{k_1}(K')| ,
\]
with $|g^{k_1}(K')|>0$, while the left side is at most $x_b'-x_a'$. This fails for $n$ large.
\end{proof}

\subsection{Statements (L1) and (L2)}

Write $c_j:=\ell(h_{j+1})$ for those $j\ge0$ for which $h_{j+1}$ exists; $h_{j+1}\in\Lam\subset\Nst$, so $c_j\in J$ is a leaf
meeting $\Lam$, and $c_0=\ell(t^-)$. If $c_0,\dots,c_{j-1}$ are regular, then $h_{j+1}=R(h_j)$ and $c_j=g(c_{j-1})$. By
Lemma~\ref{II:hits}(c) and Computation~\ref{cc:itinerary}, $c_0,\dots,c_{25}$ are regular, $c_0\in J_R$,
$c_1,\dots,c_{25}\in J_L$ and $c_{26}\in J_R$.

Throughout this subsection, $\cO\subset J$ is an open set with $g(\cO\setminus\{0_R,0_L\})\subset\cO$ that contains a
nonempty open interval $\cV$ of leaves meeting $\Lam$. We prove:
\begin{enumerate}[label=\textup{(L\arabic*)}]
\item $\cO$ contains $0_R$ or $0_L$;
\item $\cO$ contains $c_j$ for some $j\ge1$ such that $c_0,\dots,c_{j-1}$ are regular.
\end{enumerate}

\begin{proposition}[Statement (L1)]\label{II:L1}
$\cO$ contains $0_R$ or $0_L$. More precisely, every component $I_c$ of $\cO$ has an iterate $g^n(I_c)$, with $g^i(I_c)$
regular for $i<n$, that contains a singular leaf, and that leaf lies in $\cO$.
\end{proposition}

\begin{proof}
Let $I_c$ be a component, an open interval. By Lemma~\ref{II:escape} let $n$ be least such that some $y\in I_c$ has $g^n(y)$
singular. For $i<n$ no leaf of $g^i(I_c)$ is singular, so $g^{i+1}(I_c)$ is connected, and by forward invariance and induction
$g^i(I_c)\subset\cO$ for $i\le n$. So $g^n(y)\in\cO$. Apply this to the component containing $\cV$.
\end{proof}

\begin{lemma}[Finite core]\label{II:core}
There is a set $U_C\subset\cO$ such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U_C$ is a finite union of open intervals and $g(U_C\setminus\{0_R,0_L\})\subset U_C$;
\item $U_C$ contains every singular leaf that $\cO$ contains, and a nonempty open interval of leaves meeting $\Lam$;
\item $\ell(\Lam)\setminus U_C$ is finite.
\end{enumerate}
\end{lemma}

\begin{proof}
For each singular leaf $0_Z\in\cO$ let $K_Z$ be the component of $\cO$ containing it (a \emph{central} component) and
$K_Z^\pm:=K_Z\cap J_Z^\pm$. For nonempty $K_Z^\pm$, $g(K_Z^\pm)$ is a connected subset of $\cO$; let $W_1$ be the component
containing it. If $W_1$ contains a singular leaf, stop; otherwise $g(W_1)$ is connected and in $\cO$, let $W_2$ be its
component, and so on. The chain stops after finitely many steps, since otherwise $g^i(W_1)$ would be regular for all $i$,
against Lemma~\ref{II:escape}; when it stops, its last component is central. Let $U_C$ be the union of the at most two
central components and of the components of the at most four chains. A regular leaf of $K_Z$ lies in $K_Z^+$ or
$K_Z^-$ and is mapped into the first component of that chain; a leaf of a non-central $W_i$ is mapped into $W_{i+1}$, or
into the central component that ends the chain. This is (a) and the first half of (b).

Let $W_{\cV}$ be the component of $\cO$ containing $\cV$. The chain construction started at $W_{\cV}$ reaches a central
component after some $n$ steps (Proposition~\ref{II:L1}), so $g^n(\cV)\subset U_C$, and $g^n(\cV)$ is an open interval. A leaf
$v\in\cV$ meets $\Lam$ at some $x$; the leaves $g^i(v)$, $i<n$, are regular, so $R^ix\notin\Gamma$, and $R^nx\in\Lam$
(Lemma~\ref{II:return}(d)) lies on $g^n(v)$. This is (b).

(c) $\Lam_C:=\Lam\cap\ell^{-1}(U_C)$ is relatively open in $\Lam$ ($\ell$ is continuous), nonempty by (b), and
$R(\Lam_C\setminus\Gamma)\subset\Lam_C$ by (a) and Lemma~\ref{II:return}(d). By transitivity, for every nonempty relatively
open $B\subset\Lam$ some $R^n(\Lam_C\cap N_n)\subset\Lam_C$ meets $B$; so $\Lam_C$ is dense in $\Lam$ and
$\ell(\Lam)\subset\cl\ell(\Lam_C)\subset\cl U_C$. Hence $\ell(\Lam)\setminus U_C$ lies in the boundary of $U_C$, which is
finite.
\end{proof}

\begin{theorem}[Failure of (L2) forces a finite leaf orbit of $t^-$]\label{II:finiteorbit}
Suppose that (L2) fails for $\cO$. Then the leaves $c_j$ with $c_0,\dots,c_{j-1}$ regular lie in the finite set
$\ell(\Lam)\setminus U_C$, and either
\begin{enumerate}[label=\textup{(\roman*)}]
\item some $c_m$ is singular and not in $\cO$; then $h_{m+1}\in\Gamma$ and the branch of $W^u(0)$ through $t^-$ is a
  homoclinic loop; or
\item all $c_j$ are regular and $c_{m+q}=c_m$ for some $m\ge0$, $q\ge1$; then $R^q$ maps the leaf $c_m$ into itself,
  has a fixed point $p$ on it, and the forward $R^q$-orbit of $h_{m+1}$ is asymptotic to $p$.
\end{enumerate}
Moreover $c_1,\dots,c_{25}$ are pairwise distinct; in case (i) $m\ge26$, and in case (ii) $m+q\ge26$.
\end{theorem}

\begin{proof}
Let $c_0,\dots,c_{j-1}$ be regular. Then $c_j$ meets $\Lam$, and $c_j\notin\cO$: for $j\ge1$ by failure of (L2), and for
$j=0$ because $c_0\in\cO$ would give $c_1=g(c_0)\in\cO$. As $U_C\subset\cO$, $c_j\in\ell(\Lam)\setminus U_C$, a finite set
(Lemma~\ref{II:core}). If the sequence meets a singular leaf, the first such leaf is $c_m\notin\cO$, so $h_{m+1}$ lies on
$0_X$, hence in $\Gamma$: its orbit tends to $0$. Otherwise the sequence is infinite with values in a finite set, so
$c_{m+q}=c_m$ for some $m\ge0$, $q\ge1$. Then $R^q$ maps the compact leaf arc $c_m$ into the leaf $g^q(c_m)=c_m$, so it
has a fixed point $p$ there, and by Proposition~\ref{II:foliation}(c), integrated along the arc, the length of
$R^{kq}$ of the sub-arc from $h_{m+1}$ to $p$ is at most $C_L\varrho^{kq}$ times its length.

If $c_i=c_k$ with $1\le i<k\le25$, then, all of $c_0,\dots,c_{25}$ being regular, $c_{l+k-i}=c_l$ for $i\le l\le26-(k-i)$,
and every $c_l$ with $1\le l\le26$ lies in $\{c_1,\dots,c_{25}\}\subset J_L$. But $c_{26}\in J_R$. So $c_1,\dots,c_{25}$ are
distinct, and as $c_0\in J_R\setminus\{c_1,\dots,c_{25}\}$ and $c_0,\dots,c_{25}$ are regular, the bounds on $m$ and $m+q$
follow.
\end{proof}

Call a leaf $y'$ meeting $\Lam$ with $y'$ regular and $g(y')=y$ a \emph{$\Lam$-preimage} of $y$.

\begin{proposition}[Counting]\label{II:counting}
Suppose that (L2) fails for $\cO$, and put $E_\Lam:=\ell(\Lam)\setminus U_C$. Then at most two leaves of $E_\Lam$ have two
or more distinct $\Lam$-preimages, and $c_1,\dots,c_{25}\in E_\Lam$.
\end{proposition}

\begin{proof}
$c_j\in E_\Lam$ for $j\le25$ by Theorem~\ref{II:finiteorbit}. If $y\in E_\Lam$ and $y'$ is a $\Lam$-preimage of $y$, then
$y'\notin U_C$ (otherwise $y=g(y')\in U_C$ by Lemma~\ref{II:core}(a)), so $y'\in E_\Lam\setminus\{0_R,0_L\}$. Each
$y\in E_\Lam\setminus\{c_0,c_0'\}$ has at least one $\Lam$-preimage: take $x\in\Lam$ on $y$; $x\ne t^\pm$, so by
Lemma~\ref{II:preimage} $x=R(x')$ with $x'\in\Lam\setminus\Gamma$, and $\ell(x')$ is a $\Lam$-preimage of $y$. Distinct
leaves have disjoint sets of $\Lam$-preimages. Counting the $\Lam$-preimages of leaves of $E_\Lam$, which all lie in
$E_\Lam$,
\[
  \#E_\Lam\ge\sum_{y\in E_\Lam}\#\{\Lam\text{-preimages of }y\}\ge(\#E_\Lam-2)+\#\{y\in E_\Lam:\ y\text{ has at least two}\}.
  \qedhere
\]
\end{proof}

\begin{corollary}\label{II:Dcor}
(L2) holds for $\cO$ provided
\begin{enumerate}[label=\textup{(D)}]
\item for at least three indices $j\in\{2,\dots,25\}$, the leaf $c_j$ has a $\Lam$-preimage other than $c_{j-1}$.
\end{enumerate}
For $2\le j\le25$, $c_{j-1}\in J_L$, so (D) holds at $j$ if $c_j=g(y)$ for some regular leaf $y\in J_R$ meeting $\Lam$.
\end{corollary}

\begin{proof}
For $2\le j\le25$, $c_{j-1}$ is a $\Lam$-preimage of $c_j$. Under (D), three of the pairwise distinct leaves
$c_2,\dots,c_{25}$ have two distinct $\Lam$-preimages. If (L2) failed, they would lie in $E_\Lam$
(Proposition~\ref{II:counting}), against the bound two.
\end{proof}

\begin{proposition}[Statement (L2)]\label{II:L2}
$\cO$ contains $c_j$ for some $j\ge1$ such that $c_0,\dots,c_{j-1}$ are regular.
\end{proposition}

\begin{proof}
Let $j\in\{9,10,11\}$, and let $q\in\Lam\cap N_R$, $q\notin\Gamma$, be the point of Computation~\ref{cc:D}, with $R(q)$ on
the leaf of $N_L$ through $h_{j+1}$. Since $\Lam\subset\Nst$, $y:=\ell(q)\in J_R$ is a leaf meeting $\Lam$, regular
because $q\notin\Gamma$ (Proposition~\ref{II:leafspace}(iii)), and $g(y)=\ell(R(q))=\ell(h_{j+1})=c_j$, the leaf of $N_L$
through $h_{j+1}$ being a leaf of $\Nst_L$. So (D) holds at $j=9,10,11$, and Corollary~\ref{II:Dcor} applies.
\end{proof}

\section{Proof of Proposition~\ref{I:I11}}\label{sec:I11proof}

Let $T$, the discs $D_j$, the functions $\theta_j$, the plaque projections $h_j=h_j^{F_0}$, the boxes $B_j=B_j^{F_0}$
and $\varepsilon$ be as in Proposition~\ref{I:S5}, $F_0=\flow^T$, and $H_j(x)\colon Q_x\to T_{h_j(x)}D_j$ as defined
after Lemma~\ref{I:linhol}. In this section the number of discs, called $J$ in Part~I, is written $\nD$, because $J$
denotes the leaf space of Section~\ref{II:sec:leafspace}; and $h_j$ always denotes a plaque projection, the hits of
$W^u(0)$ entering only through the leaves $c_j$. $\Eu(x)\subset Q_x$ and ``$\Eu(x)$ is defined'' are as in
Section~\ref{sec:setting}. We use $W$, $\Tsec$, $O$ and $\Ecs$ of Section~\ref{II:sec:foliation}.

Suppose, to reach a contradiction, that there are a $\mu$-null set $E$ and Borel maps $e_j$ from $D_j$ to the lines of
$TD_j$ such that
\begin{equation}\label{II:eq:hyp}
  H_j(x)\,\Eu(x)=e_j(h_j(x))
\end{equation}
for every $x\in\att\setminus E$ with $\Eu(x)$ defined and every $j$ with $\theta_j(x)\ge1/(2\nD)$.
Enlarging $E$ we may assume that it is Borel.

\subsection{Linear holonomy along strong stable leaves}

For $a\in W$ and $b\in\Wss(a)$ joined by a compact arc $\beta$ of $\Wss(a)$, let $\mathcal T_a$, $\mathcal T_b$ be $C^1$ surfaces through
$a$, $b$ transverse to $\Es$, and $\mathrm{hol}$ the holonomy of the strong stable foliation along $\beta$ from $\mathcal T_a$ to
$\mathcal T_b$, a $C^1$ map near $a$ (the foliation has $C^1$ charts on $W$). Put
$\Hol_{a\to b}:=[D\,\mathrm{hol}(a)]\colon Q_a\to Q_b$, where $T_a\mathcal T_a$ and $T_b\mathcal T_b$ are identified with $Q_a$, $Q_b$ by
the quotient maps.

\begin{lemma}\label{II:linhol}
$\Hol_{a\to b}$ does not depend on the transversals, $\Hol_{b\to c}\Hol_{a\to b}=\Hol_{a\to c}$, and for $t\ge0$
\[
  D\flow^t_Q(b)\circ\Hol_{a\to b}=\Hol_{\flow^ta\to\flow^tb}\circ D\flow^t_Q(a),
\]
the right-hand holonomy being along $\flow^t(\beta)$. If $f(a)\notin\Es(a)$ and $f(b)\notin\Es(b)$, then
$\Hol_{a\to b}[f(a)]=[f(b)]$. If
$\beta$ has length at most $4\varepsilon$ and lies in $U''$, $\Hol_{a\to b}$ is the map of Lemma~\ref{I:linhol}. Hence
for $z,z'\in B_j$ with $h_j(z)=h_j(z')$, $H_j(z')^{-1}H_j(z)=\Hol_{z\to z'}$.
\end{lemma}

\begin{proof}
In a strong stable chart, the holonomy from one transversal at $a$ to another at $a$ preserves the transverse
coordinate, whose derivative has kernel $\Es$; so its derivative at $a$ is the identity modulo $\Es_a$. Composing along a
chain of charts gives the independence and the composition rule. For $t\ge0$, $\flow^t$ maps $\mathcal T_a$, $\mathcal T_b$ to
surfaces transverse to $\Es$ ($D\flow^t$ is invertible and preserves $\Es$) and, by (W2), the arc $\beta$ and the nearby
leaf arcs into leaf arcs; so $\flow^t\circ\mathrm{hol}=\mathrm{hol}'\circ\flow^t$ near $a$, and differentiation modulo $\Es$
gives the identity. If $f(a)\notin\Es(a)$ and $f(b)\notin\Es(b)$, we may take $\mathcal T_a$ to contain the flow arc
$\flow^{(-\delta,\delta)}a$ and $\mathcal T_b$ to contain $\flow^{(-\delta,\delta)}b$. For $|s|<\delta$, $\flow^s(\beta)$ is a
$C^1$ curve tangent to $\Es$ joining $\flow^sa$ to $\flow^sb$ close to $\beta$ (W1), so $\mathrm{hol}(\flow^sa)=\flow^sb$;
differentiating at $s=0$ gives $D\,\mathrm{hol}(a)f(a)=f(b)$. The map of Lemma~\ref{I:linhol} is the derivative modulo $\Es$
of the holonomy along the integral curves of $\Es_{F_0}=\Es$, which are the strong stable leaves
(Proposition~\ref{I:S4}(a),(d)); so it is the same map. Finally, if $p:=h_j(z)=h_j(z')$, then by the definition of $H_j$
and the composition rule, $H_j(z')^{-1}H_j(z)=\Hol_{p\to z'}\Hol_{z\to p}=\Hol_{z\to z'}$.
\end{proof}

\subsection{The section of strong stable arcs}

\begin{lemma}[The section]\label{II:section}
For $z\in\Nst$ with leaf arc $\beta_z$ from $z$ to $b:=\ell(z)$ there is a number $\tau(z)$ with
$\iota(z):=\flow^{\Tsec+\tau(z)}(z)\in\Wss(\flow^{\Tsec}b)$, such that for $z$ on a leaf $y$ of $\Nst$, the arc
$\iota(y):=\{\iota(z):z\in y\}$ is an arc of the strong stable leaf of $\flow^{\Tsec}b$, and $\tau$ is bounded on $\Nst$.
Moreover every $q_0\in\Nst$ has an open neighbourhood $V$ in $O$ with a $C^1$ function $\tilde\tau$ on $V$ such that,
with $\ellt=\ellt_{q_0}$ as in Lemma~\ref{II:holagree}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\tilde\tau=\tau$ on $\Nst\cap V$, and $\tilde\iota:=\flow^{\Tsec+\tilde\tau}$ maps each $w\in V$ into the strong
  stable leaf of $\flow^{\Tsec}\ellt(w)$, the two points being joined by an arc of that leaf close to $\iota(\beta_{q_0})$;
\item $\tilde\iota$ is a $C^1$ immersion of $V$ into $W$, $D\tilde\iota(w)L(w)=\Es(\tilde\iota w)$, and $f(\tilde\iota w)\notin
  D\tilde\iota(w)T_w\Sec$.
\end{enumerate}
\end{lemma}

\begin{proof}
Cover $\flow^{\Tsec}(\beta_{q_0})$ by finitely many charts $\Theta_i$ of Lemma~\ref{II:cscharts}. By
Proposition~\ref{II:foliation}(f), $\flow^{\Tsec}$ maps plaques of $\cF$ into the surfaces $\{s=\mathrm{const}\}$ of these
charts. Two nearby points $P=\Theta_i(s,a,t)$ and $P'=\Theta_i(s,a',t')$ of one such surface satisfy: $\flow^{t'-t}P$ lies in
the local strong stable plaque of $P'$, and $t'-t$ is the only small number with this property, since that plaque is
transverse to the flow. For $w$ near $q_0$, choose points $w=w_0,w_1,\dots,w_k=\ellt(w)$ along the lift of
$\beta_{q_0}$ from $w$, consecutive ones in a common chart after applying $\flow^{\Tsec}$, depending $C^1$ on $w$ (each is
the image of $w$ under a holonomy of $\cF$ to a fixed transversal), and let $\tilde\tau(w)$ be the sum of the differences
of the $t$-coordinates of $\flow^{\Tsec}w_{i-1}$ and $\flow^{\Tsec}w_i$. By (W2), applied step by step, $\flow^{\tilde\tau(w)}
\flow^{\Tsec}w\in\Wss(\flow^{\Tsec}\ellt(w))$, joined by an arc close to $\flow^{\Tsec}$ of the lift. By the uniqueness of
the small differences, $\tilde\tau$ does not depend on the chain once its steps are short. It is $C^1$, as a sum of
differences of $C^1$ functions of $w$. For $z\in\Nst$, define $\tau(z)$ by the same construction along $\beta_z$; for $z$
near $q_0$ the lift of $\beta_{q_0}$ from $z$ is $\beta_z$ (proof of Lemma~\ref{II:holagree}), so $\tilde\tau=\tau$ on
$\Nst$ near $q_0$. $\tau$ is bounded since $\Nst$ is compact and covered by finitely many such $V$. Applying the
construction to the points of one leaf arc shows that $\iota(y)$ is an arc of one strong stable leaf.

(b) $D\tilde\iota(w)u=D\flow^{\Tsec+\tilde\tau}(w)u+(D\tilde\tau(w)u)f(\tilde\iota w)$. For $u\in L(w)$, $\tilde\iota$ maps the
plaque of $w$ into one strong stable leaf, so $D\tilde\iota(w)u\in\Es(\tilde\iota w)$. Modulo $\RR f$, $D\tilde\iota(w)$ is
$D\flow^{\Tsec+\tilde\tau}(w)$, which is injective on $T_w\Sec$ with image transverse to $f$ (since $f(w)\notin T_w\Sec$). So
$D\tilde\iota(w)$ is injective, its image does not contain $f$, and it maps $L(w)$ onto $\Es(\tilde\iota w)$.
\end{proof}

The \emph{section} is the family of arcs $\iota(y)$, $y\in J$; $\iota$ need not be injective on $\Nst$, and all
statements below are local, through the maps $\tilde\iota$. For $z\in\cl O$ we put $Q_z:=T_z\RR^3/\Es(z)$, with $\Es$ the
line field of Section~\ref{II:sec:choices}; on $\cl O\cap U_0$ this line field is the bundle of
Theorem~\ref{imp:I1}(iii), by the invariance of the latter, so $Q_z$ is then the quotient of Section~\ref{sec:setting}.
For $p\in\Nst$ the derivative $D\flow^{\Tsec+\tau(p)}(p)$ maps $\Es(p)$ onto $\Es(\iota p)$, by the definition of $\Es$ on
$\cl O$ and the invariance on $W$, so it induces $D\flow^{\Tsec+\tau(p)}_Q(p)\colon Q_p\to Q_{\iota p}$. For $p\in\Nst$ and
$x=\iota(p)$ put
\[
  v(p):=[D\tilde\iota(p)u]\in Q_x\qquad\text{for any }u\in T_p\Sec\text{ with }D\ellt(p)u=1 .
\]
This is well defined since $u$ is determined modulo $L(p)=\ker D\ellt(p)$ and $D\tilde\iota(p)L(p)=\Es(x)$; and
$[D\tilde\iota(p)w]=(D\ellt(p)w)\,v(p)$ for all $w\in T_p\Sec$. We write $u(p)$ for the vector of $T_p\Sec$ orthogonal
to $L(p)$ with $D\ellt(p)u(p)=1$; it depends continuously on $p\in\Nst$, so it is bounded on $\Nst$. Since
$D\tilde\iota(p)u=D\flow^{\Tsec+\tau(p)}(p)u+(D\tilde\tau(p)u)\,f(x)$ and $D\flow^tf=f\circ\flow^t$,
\begin{equation}\label{II:eq:vback}
  D\flow^{\Tsec+\tau(p)}_Q(p)\bigl([u(p)]+(D\tilde\tau(p)u(p))[f(p)]\bigr)=v(p).
\end{equation}

By Lemma~\ref{II:section}(b), $v(p)$ and $[f(x)]$ form a basis of $Q_x$, and they depend continuously on $p$: the germ
of $\ellt$ at $p\in\Nst$ does not depend on $q_0$ (proof of Lemma~\ref{II:expansion}(c)), and then neither does that of
$\tilde\tau$. Indeed, let $\tilde\iota_0$, $\tilde\iota_1$ be the maps of Lemma~\ref{II:section} for two points $q_0$, $q_1$
whose neighbourhoods contain $p$. For $w$ near $p$, $\tilde\iota_1(w)=\flow^{d(w)}\tilde\iota_0(w)$ with $d$ continuous and
$d(p)=0$. By (a) and its proof, both points are joined to $\flow^{\Tsec}\ellt(w)$ by arcs of one strong stable leaf
which, as $w\to p$, lie in any given neighbourhood of $\iota(\beta_p)$ (the lift of $\beta_{q_i}$ from $p$ is $\beta_p$).
Follow a chain of strong stable charts along $\iota(\beta_p)$: each of the two arcs runs through the
plaques of the chain that it meets, and since the arcs end at the same point they meet the same plaques; so
$\tilde\iota_0(w)$ and $\tilde\iota_1(w)$ lie in one local strong stable plaque at $\iota(p)$, joined by a short arc of it.
A non-zero small time shift does not map a point into its own local strong stable plaque, since the plaque is
transverse to the flow (Lemma~\ref{II:cscharts}); so $d(w)=0$.

\begin{lemma}\label{II:holv}
Let $p,p'$ lie on one leaf of $\Nst$, $x=\iota(p)$, $x'=\iota(p')$, and let $\Hol_{x\to x'}$ be taken along the arc of
$\iota$ of the leaf. Then $\Hol_{x\to x'}v(p)=v(p')$ and $\Hol_{x\to x'}[f(x)]=[f(x')]$.
\end{lemma}

\begin{proof}
Let $\tilde\iota,\ellt$ on $V$ and $\tilde\iota',\ellt'$ on $V'$ be the maps of Lemma~\ref{II:section} for $q_0=p$ and for
$q_0=p'$. Their germs at $p$ and $p'$ do not depend on these choices (see the paragraph before the lemma), so $v(p)$ and
$v(p')$ may be computed with them. The argument below applies to any $p,p'\in y$, whatever their position relative to
the base point $b$. Let $\alpha$ be a $C^1$ curve in $V$ with $\alpha(0)=p$, transverse to $L$, and let $\hat\alpha$ be its image under
the holonomy of $\cF$ along the leaf path in $y$ from $p$ to $p'$, to a $C^1$ transversal of $\cF$ at $p'$; for small
values of the parameter $\hat\alpha$ is a $C^1$ curve in $V'$ through $p'$. The leaf arc $\beta_{p'}$ is homotopic in the arc $y$, with fixed endpoints, to the leaf path from $p'$ to
$p$ followed by $\beta_p$; holonomy depends only on the homotopy class of the leaf path (as in the proof of
Lemma~\ref{II:derivid}), so $\ellt'\circ\hat\alpha=\ellt\circ\alpha$. Put $b_r:=\flow^{\Tsec}\ellt(\alpha(r))$. By
Lemma~\ref{II:section}(a) and its proof, $\tilde\iota(\alpha(r))$ and $\tilde\iota'(\hat\alpha(r))$ lie on the
strong stable leaf of $b_r$ and are joined to $b_r$ by arcs of it that are close to $\iota(\beta_p)$ and to
$\iota(\beta_{p'})$. So they are joined by a leaf path close to the path $\iota(\beta_p)$ followed by the reverse of
$\iota(\beta_{p'})$, a path from $x$ to $x'$ in the compact arc $\iota(y)$, which is homotopic in $\iota(y)$, with fixed
endpoints, to the arc of $\iota(y)$ from $x$ to $x'$.

The surfaces $\mathcal T_x:=\{\flow^s\tilde\iota(\alpha(r))\}$ and $\mathcal T_{x'}:=\{\flow^s\tilde\iota'(\hat\alpha(r))\}$,
$|s|,|r|$ small, are $C^1$ and transverse to $\Es$ (Lemma~\ref{II:section}(b)). A leaf path that starts on $\mathcal T_x$
near $x$ and stays close to a given path from $x$ to $x'$ is the lift of that path, since in a chain of strong stable
charts along the path it keeps to the plaques of the chain. By (W2), $\flow^s$ maps the leaf path from
$\tilde\iota(\alpha(r))$ to $\tilde\iota'(\hat\alpha(r))$ to a leaf path, close to the first one for $|s|$ small.
So the holonomy from $\mathcal T_x$ to $\mathcal T_{x'}$ along the arc of $\iota(y)$ from $x$ to $x'$, which by homotopy invariance is
the holonomy along the path above, maps $\flow^s\tilde\iota(\alpha(r))$ to $\flow^s\tilde\iota'(\hat\alpha(r))$.
Differentiating in $r$ at $0$ and reading modulo $\Es$ gives
$\Hol_{x\to x'}(D\ellt(p)\alpha'(0))v(p)=(D\ellt'(p')\hat\alpha'(0))v(p')$; the two coefficients are equal, by
$\ellt'\circ\hat\alpha=\ellt\circ\alpha$, and non-zero, since $\alpha$ is transverse to $L=\ker D\ellt$. Differentiating in
$s$ at $0$ gives $\Hol_{x\to x'}[f(x)]=[f(x')]$.
\end{proof}

\subsection{Typical points and the function $\psi$}

Let $E'$ be the set of $w\in\att$ for which $\{s\in\RR:\flow^sw\in E\}$ has positive Lebesgue measure. By Fubini and the
invariance of $\mu$, $\int\Leb\{s\in[-k,k]:\flow^sw\in E\}\,\dd\mu(w)=\int_{-k}^k\mu(\flow^{-s}E)\,\dd s=0$, so $E'$ is a Borel
$\mu$-null set; it is invariant under the flow. Let $G_0$ be the set of $w\in\att\setminus E'$ such that $\Eu(w)$ is
defined and $w\notin W^u(0)$. If $v\in Q_w$, then $D\flow^{-t}_Q(\flow^sw)D\flow^s_Q(w)v=D\flow^{s-t}_Q(w)v$, so the
definition of $\Eu$ gives $\Eu(\flow^sw)=D\flow^s_Q(w)\Eu(w)$ for all $s\in\RR$, one side being defined when the other is;
so $G_0$ is flow invariant. $\mu(W^u(0))=0$: $W^u(0)$ is the union of $\{0\}$
and two orbits that are not periodic, $\mu(\{0\})=0$ (Section~\ref{sec:setting}), and an ergodic flow-invariant
probability that charged a non-periodic orbit would be a finite translation-invariant measure on $\RR$. So
$\mu(G_0)=1$.

For $w\in G_0$, $\Eu(w)\ne\RR[f(w)]$: otherwise $|[f(\flow^{-t}w)]|=|D\flow^{-t}_Q[f(w)]|$ would decay exponentially;
since $f\in\Ecu$ on $\att\setminus\{0\}$ (Lemma~\ref{I:quotient}(b)) and the angle between $\Es$ and $\Ecu$ is bounded
below on $\att$, there is $C_f$ with $|f(z)|\le C_f|[f(z)]|$ for $z\in\att$, so $|f(\flow^{-t}w)|$ would decay too, and $\flow^{-t}w$ would tend to the only equilibrium $0$ of $\att$, that is $w\in W^u(0)$.
Hence for $p\in\Nst$ with $\iota(p)\in G_0$ there is a unique $\psi(p)\in\RR$ with
\[
  \Eu(\iota(p))=\RR\bigl(v(p)+\psi(p)[f(\iota p)]\bigr).
\]
Let $\cY$ be the set of leaves $y\in J$ that contain a point $p$ with $\iota(p)\in G_0$. Such $p$ lies on the orbit of a
point of $\att$, so $p\in\att\cap N=\Lam$; hence $\cY\subset\ell(\Lam)$.

\begin{lemma}\label{II:psiconst}
If $p,p'$ lie on one leaf $y$ and $\iota(p),\iota(p')\in G_0$, then $\psi(p)=\psi(p')$. So $\psi(y):=\psi(p)$ is well
defined for $y\in\cY$.
\end{lemma}

\begin{proof}
Let $x=\iota(p)$, $x'=\iota(p')$, and let $\beta$ be the arc of $\iota(y)$ from $x$ to $x'$. Since $x,x'\notin E'$, for almost
every $t\in(0,1)$ none of the points $\flow^{t+nT}x$, $\flow^{t+nT}x'$, $n\ge0$, lies in $E$; fix such $t$ and put
$s_n:=t+nT$. By (W3) the arc $\flow^{s_n}(\beta)$, which joins $\flow^{s_n}x\in\att$ to $\flow^{s_n}x'$ inside a strong stable
leaf, has length at most $c^{-1}\tilde\lambda^{s_n}\mathrm{length}(\beta)\to0$. Since $\att=\flow^1(\att)\subset\flow^1(U)\subset U_2$,
$\sum_j\theta_j(\flow^{s_n}x)=1$, so some $j=j(n)$ has $\theta_j(\flow^{s_n}x)\ge1/\nD$. The $\theta_j$ are uniformly
continuous; so for $n$ large, $\theta_{j(n)}\ge1/(2\nD)$ on all of $\flow^{s_n}(\beta)$, whose length is less than
$\varepsilon$. Fix such $n$, $j=j(n)$, and put $z:=\flow^{s_n}x$, $z':=\flow^{s_n}x'$. Then $z\in\supp\theta_j$, so
$\pd(z,h_j(z))<\varepsilon$ (Proposition~\ref{I:S5}(iv)(a)); $z'$ lies on the same integral curve of $\Es$ with
$\pd(z,z')<\varepsilon$, so $z'\in W^s_{F_0,4\varepsilon}(h_j(z))$ and $h_j(z')=h_j(z)$. Both points lie in
$\att\setminus E$ with $\Eu$ defined, and $\theta_j\ge1/(2\nD)$ at both. By \eqref{II:eq:hyp} and Lemma~\ref{II:linhol},
\[
  \Eu(z')=H_j(z')^{-1}e_j(h_j(z))=H_j(z')^{-1}H_j(z)\Eu(z)=\Hol_{z\to z'}\Eu(z).
\]
By Lemma~\ref{II:linhol} with $t=s_n$, and $\Eu(\flow^{s_n}w)=D\flow^{s_n}_Q\Eu(w)$, this gives
$\Eu(x')=\Hol_{x\to x'}\Eu(x)$. By Lemma~\ref{II:holv},
$\Eu(x')=\RR\bigl(v(p')+\psi(p)[f(x')]\bigr)$, so $\psi(p')=\psi(p)$.
\end{proof}

\begin{lemma}[The transformation rule]\label{II:psirule}
Let $y\in\cY$ be regular. Then $g(y)\in\cY$, and for every $p\in y$ with $\iota(p)\in G_0$,
\begin{equation}\label{II:eq:rule}
  \psi(g(y))=\frac{\psi(y)-r'(p)}{g'(y)},
\end{equation}
where $r'(p)$ is a real number with $|r'(p)|\le C_K$ for $p$ in any compact set $K\subset\Nst\setminus\Gamma$.
\end{lemma}

\begin{proof}
Let $p\in y$ with $x:=\iota(p)\in G_0$. Then $p\notin\Gamma$, $R(p)\in g(y)$, and $\iota(R(p))=\flow^r(x)$ for some $r\in\RR$,
so $\iota(R(p))\in G_0$ and $g(y)\in\cY$. Let $\tilde\iota$ and $\tilde\iota'$ be the maps of Lemma~\ref{II:section} near $p$ and
near $R(p)$, and $\Rt$ the continuation of $R$ near $p$ (Lemma~\ref{II:return}(b)). Then
$\tilde\iota'\circ\Rt=\flow^{\tilde r}\circ\tilde\iota$ near $p$, where $\tilde r:=\tilde\tau_R+\tilde\tau'\circ\Rt-\tilde\tau$ is $C^1$,
$\tilde\tau_R$ being the crossing time of Lemma~\ref{II:return}(b); $\tilde r(p)=r$. Let $u\in T_p\Sec$ with
$D\ellt(p)u=1$. Differentiating,
\[
  D\tilde\iota'(Rp)\,D\Rt(p)u=D\flow^r(x)\,D\tilde\iota(p)u+(D\tilde r(p)u)\,f(\flow^rx).
\]
Modulo $\Es$ the left side is $(D\ellt'(Rp)D\Rt(p)u)\,v(Rp)=g'(y)\,v(Rp)$ by Lemma~\ref{II:derivid} with $n=1$. So, with
$r'(p):=D\tilde r(p)u$,
\[
  D\flow^r_Q(x)\,v(p)=g'(y)\,v(Rp)-r'(p)\,[f(\flow^rx)] .
\]
Applying $D\flow^r_Q(x)$ to $\Eu(x)=\RR(v(p)+\psi(y)[f(x)])$ gives
$\Eu(\flow^rx)=\RR\bigl(g'(y)v(Rp)+(\psi(y)-r'(p))[f(\flow^rx)]\bigr)$, which is \eqref{II:eq:rule}. The number $r'(p)$ does
not depend on the choice of $u$ or of the local maps, by this identity, since $v(Rp)$ and $[f(\flow^rx)]$ are
independent. Taking $u=u(p)$, $r'(p)=D\tilde r(p)u(p)$ is continuous on $\Nst\setminus\Gamma$, which gives the
bound on compact sets.
\end{proof}

\subsection{Leaves on which $\psi$ is bounded}

Let $J_{\mathrm b}$ be the set of $y\in J$ that have an open interval neighbourhood $I$ in $J$ and a constant $C$ such that
every $y'\in I$ outside a null set lies in $\cY$ and satisfies $|\psi(y')|\le C$.

\begin{lemma}\label{II:bdd}
$J_{\mathrm b}$ is open in $J$, contains no endpoint of $J_R$ or $J_L$, and $g(J_{\mathrm b}\setminus\{0_R,0_L\})\subset
J_{\mathrm b}$.
\end{lemma}

\begin{proof}
Openness holds by definition. $\cY\subset\ell(\Lam)$ lies in the sub-interval $[x_a'+m,x_b'-m]$ of each $J_X$
(Proposition~\ref{II:leafspace}(iv)), so a neighbourhood of an endpoint of $J_X$ contains an interval disjoint from
$\cY$, of positive length; endpoints are not in $J_{\mathrm b}$. Let $y\in J_{\mathrm b}$ be regular, with $I$ and $C$ as in
the definition. Then $y\in\interior J_X$ for some $X$, and $y\in J_X^\pm$. Choose a compact interval $K\subset I\cap J_X^\pm$
with $y$ in its interior. By Proposition~\ref{II:leafspace}(iii), $g$ is $C^1$ on $K$ with $g'\ne0$, so $g|_K$ is a $C^1$
diffeomorphism onto a compact interval $g(K)$ with $g(y)$ in its interior, and it maps null sets to null sets. The set
$K':=\ell^{-1}(K)\cap\Nst$ is compact (Lemma~\ref{II:Nclosed}, Proposition~\ref{II:leafspace}(i)) and disjoint from $\Gamma$
(Proposition~\ref{II:leafspace}(iii)); let $C_{K'}$ be the bound of Lemma~\ref{II:psirule}. Let $Z\subset K$ be a null set
such that every $y'\in K\setminus Z$ lies in $\cY$ with $|\psi(y')|\le C$. For $y''\in g(K)\setminus g(Z)$, write
$y''=g(y')$ with $y'\in K\setminus Z$; by Lemma~\ref{II:psirule}, applied at a point $p\in y'$ with $\iota(p)\in G_0$
(so $p\in K'$), $y''\in\cY$ and $|\psi(y'')|\le(C+C_{K'})/\min_K|g'|$. So $g(y)\in J_{\mathrm b}$, with the
neighbourhood $\interior g(K)$.
\end{proof}

\subsection{Unstable arcs}

The map $\flow^T$ is a $C^\infty$ diffeomorphism of $\RR^3$ onto an open subset, $\mu$ is $\flow^T$-ergodic (Proposition~\ref{I:S5}(iii)) and
$\mu(\{0\})=0$, so by Lemma~\ref{I:quotient}(c) with $\tau=T$ the exponents of $D\flow^T$ with respect to $\mu$ are a
negative one along $\Es$, $0$, and $\Lambda_\mu>0$. By the theorem of Oseledets \cite{oseledets} and Pesin's unstable
manifold theorem \cite{fhy,pesin77}, for $\mu$-a.e.\ $x$ there is a $C^1$ embedded arc $W^u_{\mathrm{loc}}(x)$ through $x$,
the local unstable manifold of $\flow^T$ at $x$, such that $\dist(\flow^{-nT}w,\flow^{-nT}x)\to0$ for
$w\in W^u_{\mathrm{loc}}(x)$, and every tangent vector $v$ of $W^u_{\mathrm{loc}}(x)$ at a point $w$ satisfies
$|D\flow^{-nT}(w)v|\to0$ exponentially as $n\to\infty$. The unstable manifolds of $\flow^T$ are these arcs and their
images under $\flow^{nT}$. Let $\xi$ be a measurable partition, of a set of full measure, subordinate to the unstable
manifolds of $\flow^T$ in the sense of \cite{ledyoung}: for $\mu$-a.e.\ $x$, $\xi(x)$ is contained in an unstable manifold
of $\flow^T$ and contains a neighbourhood of $x$ in it. Such partitions exist by \cite{ledyoung}, applied to the time-$T$ map of a
compactification (Appendix~\ref{app:transplant}) and carried back by Lemma~\ref{app:tools}(b). Since $\mu$ is $\flow^T$-ergodic, Theorem~\ref{imp:I3}(ii) with $\tau=T$ says
that for $\mu$-a.e.\ $x$ the conditional measure of $\mu$ on $\xi(x)$ is equivalent to Lebesgue measure on $\xi(x)$.

\begin{lemma}[Unstable arcs]\label{II:pesin}
For $\mu$-a.e.\ $x\in\att$ there is a $C^1$ embedded arc $\gamma\colon(-1,1)\to\RR^3$ with $\gamma(0)=x$ and $\gamma'\ne0$ such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\gamma(r)\in\att$ for every $r$, and $\gamma(r)\in G_0$ for Lebesgue-a.e.\ $r$;
\item for every $s\in\RR$ and $r$, the vector $D\flow^s\,\gamma'(r)$ is not in $\Es\oplus\RR f$ at $\flow^s\gamma(r)$;
\item for every $s\in\RR$ and every $r$ with $\Eu(\flow^s\gamma(r))$ defined, $\Eu(\flow^s\gamma(r))=\RR[D\flow^s\,\gamma'(r)]$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $x\in G_0$ have a local unstable manifold, be such that $\xi(x)$ contains a neighbourhood of $x$ in it, and be such
that the conditional measure of $\mu$ on $\xi(x)$ is equivalent to Lebesgue measure and gives $\att\setminus G_0$
measure zero; since $\mu(\att\setminus G_0)=0$, this holds for $\mu$-a.e.\ $x$. Let $\gamma$ parametrise an open arc of
$W^u_{\mathrm{loc}}(x)$ around $x$ inside $\xi(x)$. Then $\gamma(r)\in G_0$ for a.e.\ $r$.

(a) Let $w=\gamma(r)$. Since $\flow^{-nT}x\in\att\subset\interior U_0$ and $\dist(\flow^{-nT}w,\flow^{-nT}x)\to0$, by compactness of
$\att$ we have $\flow^{-nT}w\in U_0$ for $n\ge n_0$, so $w\in\flow^{nT}(U_0)$ for $n\ge n_0$. The sets $\flow^t(U_0)$
decrease, so $w\in\bigcap_{t\ge0}\flow^t(U_0)=\att$ (Theorem~\ref{imp:I1}(iii)).

(b) Let $v:=D\flow^s\,\gamma'(r)$ at $w:=\flow^s\gamma(r)\in\att$. Then $D\flow^{-t}(w)v=D\flow^{s-t}(\gamma(r))\gamma'(r)$; writing
$t-s=nT-\sigma$ with $0\le\sigma<T$, this is $D\flow^{\sigma}D\flow^{-nT}(\gamma(r))\gamma'(r)$, and since $\|D\flow^\sigma\|$ is
bounded on $\att$ for $0\le\sigma\le T$, $|D\flow^{-t}(w)v|\to0$ exponentially as $t\to\infty$. Suppose $v=e+bf(w)$ with $e\in\Es_w$. The backward orbit of $w$ lies in $\att\subset U_0$, so
$|e|=|D\flow^t(D\flow^{-t}e)|\le c^{-1}\tilde\lambda^t|D\flow^{-t}e|$, that is $|D\flow^{-t}e|\ge c\tilde\lambda^{-t}|e|$.
Over $\att$ the splitting $\Es\oplus\Ecu$ is continuous with angle bounded below, $D\flow^{-t}e\in\Es$ and
$bf(\flow^{-t}w)\in\Ecu$ (Lemma~\ref{I:quotient}(b)); so $|D\flow^{-t}v|\ge\vartheta_0|D\flow^{-t}e|$, with $\vartheta_0$ as in
the proof of Lemma~\ref{II:rate}. This forces $e=0$. Then $v\ne0$ gives $b\ne0$, and $|f(\flow^{-t}w)|=|b|^{-1}|D\flow^{-t}v|\to0$;
the backward orbit lies in the compact set $\att$, on which $f$ vanishes only at $0$ (Theorem~\ref{imp:I1}(iv)), so
$\flow^{-t}w\to0$. As $\dist(\flow^{-nT}\gamma(r),\flow^{-nT}x)\to0$, also $\flow^{-nT}x\to0$, and since $\|D\flow^\sigma\|$ is
bounded near $0$ for $|\sigma|\le T$, $\flow^{-t}x\to0$: $x\in W^u(0)$, which is excluded by $x\in G_0$.

(c) $[v]\ne0$ by (b), and $|D\flow^{-t}_Q(w)[v]|\le|D\flow^{-t}(w)v|$ decays exponentially, so $[v]\in\Eu(w)$ by the
definition of $\Eu$. If $\Eu(w)$ is a line, it is $\RR[v]$.
\end{proof}

\begin{lemma}[Crossings]\label{II:crossing}
For $\mu$-a.e.\ $x$ the orbit of $x$ meets $\Lam\setminus\Gamma$.
\end{lemma}

\begin{proof}
\emph{Excursion bound.} Let $r>0$. There is $C_r$ such that for every $q\in N\setminus\Gamma$ the set of
$t\in[0,\tau(q)]$ with $|\flow^tq|\ge r$ has measure at most $C_r$. Choose $\varepsilon'\le\varepsilon_B$ with
$B_{\varepsilon'}$ inside the ball of radius $r$ about $0$. Suppose $q_m\in N\setminus\Gamma$ violate the bound with $C_r=m$;
pass to $q_m\to q\in N$. If $q\notin\Gamma$, then $\tau=\tilde\tau$ on $N$ near $q$ (Lemma~\ref{II:return}(b)), so
$\tau(q_m)$ is bounded, a contradiction. If $q\in\Gamma$, run the proof of Proposition~\ref{II:pointform} with $B_{\varepsilon'}$
in place of $B$, along a subsequence of constant sign: there are $T_0$ and $t^*$, independent of $m$, such that for $m$
large the orbit of $q_m$ has no downward crossing in $(0,T_0]$, stays in $B_{\varepsilon'}$ during $[T_0,T_0+s_m]$, and reaches
$R(q_m)$ within time $t^*+1$ after leaving $B_{\varepsilon'}$. So the time outside the ball is at most $T_0+t^*+1$, a
contradiction.

\emph{Frequency.} The map $(q,t)\mapsto\flow^tq$ is a diffeomorphism of $\interior N\times(0,\tmin)$ onto an open set $V$
(it is injective by Lemma~\ref{II:return}(a) and a local diffeomorphism since $f$ is transverse to $\Sec$), and
$\interior N\ne\emptyset$. $V$ lies in the topological basin of $\att$ (Proposition~\ref{app:basin}), so by
Theorem~\ref{imp:I2} Lebesgue-a.e.\ $x\in V$ has $\frac1t\int_0^t\delta_{\flow^sx}\,\dd s\to\mu$. Fix such
$x=\flow^{s_0}q_0$, $q_0\in N$. Let $Y_0$ be the set of points whose forward orbits tend to $0$. It is flow invariant,
and $\mu(Y_0)=0$: otherwise $\mu(Y_0)=1$ by ergodicity, and $\int\phi\,\dd\mu=\int\phi\circ\flow^t\,\dd\mu\to\phi(0)$ for
continuous bounded $\phi$, so $\mu=\delta_0$, against $\mu(\{0\})=0$ (Section~\ref{sec:setting}). Likewise $x\notin Y_0$,
since its empirical measures would tend to $\delta_0$. So $q_k:=R^kq_0\notin\Gamma$ for every $k$; let $t_k$ be the time
of $q_k$ on the orbit of $x$, so $t_{k+1}-t_k\ge\tmin$. Let $n(t):=\#\{k:0\le t_k\le t\}$. By the excursion bound, the
time in $[0,t]$ at which $|\flow^sx|\ge r$ is at most $C_r(n(t)+1)+s_0$. If $n(t)/t\to0$, then the empirical measures
give the open set $\{|\cdot|>r\}$ mass tending to $0$, so $\mu(\{|\cdot|>r\})=0$ for every $r>0$ and $\mu=\delta_0$, which is
excluded. So $\nu:=\limsup n(t)/t>0$. Let $\delta\in(0,\tmin)$ and $W_\delta:=\flow^{[0,\delta]}(N)$, a compact set. The
orbit of $x$ spends the disjoint time intervals $[t_k,t_k+\delta]$ in $W_\delta$, so its empirical measures give
$W_\delta$ mass at least $\delta(n(t)-1)/t$, and $\mu(W_\delta)\ge\delta\nu>0$. Since $\att$ is invariant and
$\mu(\att)=1$, $\mu(\flow^{[0,\delta]}(\Lam))=\mu(W_\delta\cap\att)>0$. Points of $\flow^{[0,\delta]}(\Gamma)$ lie in $Y_0$. So the
set $\flow^{\RR}(\Lam\setminus\Gamma)$ has positive measure; it is Borel, as the image of the $\sigma$-compact set
$\RR\times(\Lam\setminus\Gamma)$ under a continuous map, and flow invariant, so it has full measure by ergodicity of $\mu$
(Theorem~\ref{imp:I2}).
\end{proof}

\begin{lemma}\label{II:Vbdd}
$J_{\mathrm b}$ contains a nonempty open interval of leaves that meet $\Lam$.
\end{lemma}

\begin{proof}
By Lemmas~\ref{II:pesin} and~\ref{II:crossing} there is $x$ with an arc $\gamma$ as in Lemma~\ref{II:pesin} whose orbit
meets $\Lam\setminus\Gamma$, at $w=\flow^sx$. Let $\gamma_s:=\flow^s\circ\gamma$, a $C^1$ arc through $w$ with $\gamma_s(r)\in\att$, and
$\gamma_s(r)\in G_0$ for a.e.\ $r$ ($G_0$ is flow invariant). Since $f(w)\notin T_w\Sec$, the implicit function theorem gives
a $C^1$ function $t(r)$ near $0$ with $t(0)=0$ and $a(r):=\flow^{t(r)}\gamma_s(r)\in\Sec$. Then $a(r)\in\att$, and
\[
  a'(r)=D\flow^{t(r)}\gamma_s'(r)+t'(r)\,f(a(r)).
\]
We use Theorem~\ref{imp:T1}(iii) in the reading that $\att\cap\Sec_T=\Lam$ for a neighbourhood $\Sec_T$ of $N$ in $\Sec$
(Remarks~\ref{rem:T1readings}(b) and~\ref{app:rem:tucker}). For $|r|$ small, $a(r)\in\att\cap\Sec_T=\Lam\subset\Nst$ (Proposition~\ref{II:leafspace}(ii)).
By Lemma~\ref{II:pesin}(b), $D\flow^{t(r)}\gamma_s'(r)\notin\Ecs(a(r))$ ($\Es$ is the bundle of Theorem~\ref{imp:I1}(iii) on
$\att\cap\cl O$); since $f\in\Ecs$, $a'(r)\notin\Ecs(a(r))\supset L(a(r))$, so $D\ellt(a(r))a'(r)\ne0$ for the maps $\ellt$,
$\tilde\tau$, $\tilde\iota$ of Lemma~\ref{II:section} at $q_0=w$. Fix $r_1>0$ such that these hold for $|r|\le r_1$ and
$a([-r_1,r_1])$ lies in the neighbourhood where $\ellt=\ell$ on $\Nst$ (Lemma~\ref{II:holagree}). Then $\ell\circ a$ is a
$C^1$ diffeomorphism of $[-r_1,r_1]$ onto a compact interval $I_1$ with $\ell(w)$ in its interior, and
$\ell(w)\in\interior J$ (Proposition~\ref{II:leafspace}(iv)). Let $V:=\interior I_1$, an open interval of leaves meeting $\Lam$.

Let $|r|\le r_1$ with $\gamma_s(r)\in G_0$, and $p:=a(r)$; then $p\in G_0$, so $\iota(p)\in G_0$ and $\ell(p)\in\cY$. By
Lemma~\ref{II:pesin}(c), $\Eu(p)=\RR[D\flow^{t(r)}\gamma_s'(r)]=\RR\bigl([a'(r)]-t'(r)[f(p)]\bigr)$. Apply
$D\flow^{\Tsec+\tau(p)}_Q(p)$; with $[D\tilde\iota(p)a'(r)]=(D\ellt(p)a'(r))v(p)$ and
$D\tilde\iota(p)a'(r)=D\flow^{\Tsec+\tau(p)}a'(r)+(D\tilde\tau(p)a'(r))f(\iota p)$,
\[
  \Eu(\iota p)=\RR\Bigl((D\ellt(p)a'(r))\,v(p)-\bigl(D\tilde\tau(p)a'(r)+t'(r)\bigr)[f(\iota p)]\Bigr),
\]
so that
\[
  \psi(\ell(p))=-\frac{D\tilde\tau(p)a'(r)+t'(r)}{D\ellt(p)a'(r)} .
\]
The right side is continuous in $r\in[-r_1,r_1]$, so $|\psi(\ell(p))|\le C$ for some $C$. The set of $r$ with
$\gamma_s(r)\notin G_0$ is null, and so is its image under $\ell\circ a$. Hence every $y\in V$ outside a null set lies in $\cY$
with $|\psi(y)|\le C$ (Lemma~\ref{II:psiconst}), and $V\subset J_{\mathrm b}$.
\end{proof}

\subsection{Passage near the origin}

For $z\in\cl O$ and $t\ge0$ we use the plane $\Ecs(\flow^tz)=D\flow^t\Ecs(z)$ of Section~\ref{II:sec:choices}. For two
planes $P,P'$ we say that $P'$ is within $\varsigma$ of $P$ if every unit vector of either lies within distance $\varsigma$ of the
other.

\begin{lemma}[Inclination]\label{II:inclination}
Let $X\in\{R,L\}$, $\chi>0$ and $\delta>0$. There is a neighbourhood $I$ of $0_X$ in $J_X$ such that for every regular
$y\in I$, every $p\in y$ and every $\hat w\in T_p\RR^3$ with $\dist(\hat w,\Ecs(p))\ge\chi|\hat w|>0$, the angle between
$D\flow^{\tau(p)}(p)\hat w$ and $f(R(p))$ is less than $\delta$.
\end{lemma}

\begin{proof}
The constants are fixed in the following order. First the coordinates near $0$, with $\varepsilon_\Delta$,
$\lambda_\Delta$, $r_0$ and $C_\Delta$; then the exit data $t_*^\pm$, $\sigma^\pm$, $\varepsilon_0$ and $K_3$; then the
entry time bound $T_\Delta$; then $K_1$, $K_2$, $\chi_1$, $\kappa$ and $u_1$, which depend on $\chi$ and $T_\Delta$; then
$s_*$ and the modulus $\omega_\Delta$ of Step~3, which depend only on the constants already named; then the tolerance
$\varsigma$, which depends on $\delta$, $s_*$ and $\omega_\Delta$; and last $I$. Nothing is chosen in terms of a quantity
fixed later. In this proof $r_0$ is the size of the box $\Delta$ defined below, and $u$ is a coordinate in it.

\emph{Coordinates.} By the stable and unstable manifold theorems at the hyperbolic equilibrium $0$
\cite{hartmanode,palisdemelo}, its local stable and unstable manifolds are $C^\infty$ embedded discs of dimension two and
one, tangent at $0$ to the sums of the eigenspaces of $\lambda_s,\lambda_{ss}$ and to the eigenspace of $\lambda_u$. A
linear change of coordinates followed by a $C^\infty$ change that straightens both gives $C^\infty$ coordinates
$(u,\zeta)\in\RR\times\RR^2$ on a neighbourhood $V_1$ of $0$ in which the local stable manifold is $\{u=0\}$, the local
unstable manifold is $\{\zeta=0\}$, and $Df(0)=\mathrm{diag}(\lambda_u,A_s)$, $A_s=\mathrm{diag}(\lambda_{ss},\lambda_s)$.
Since the field is tangent to both, Hadamard's lemma gives
\[
  \dot u=u\bigl(\lambda_u+a(u,\zeta)\bigr),\qquad\dot\zeta=\bigl(A_s+\mathcal B(u,\zeta)\bigr)\zeta,
\]
with $a$, $\mathcal B$ smooth and vanishing at $0$. We use the Euclidean norm of these coordinates. Put
$\varepsilon_\Delta:=(\lambda_u-1)/10$, so that $|\lambda_s|-\varepsilon_\Delta>0$, and
$\lambda_\Delta:=\lambda_u+|\lambda_s|-2\varepsilon_\Delta>0$. Fix $r_0>0$ such that the box
$\Delta:=\{|u|\le r_0,\ |\zeta|\le r_0\}$ lies in $V_1\cap B$, with $B$ the box of Section~\ref{II:sec:box} (so
$\Delta\subset W$ and $\Delta\cap\Sec=\emptyset$), and such that on $\Delta$: $|a|\le\varepsilon_\Delta$,
$\|\mathcal B\|\le\varepsilon_\Delta$, the $u$-derivative of $\dot u$ is $\lambda_u+a_1$ with $|a_1|\le\varepsilon_\Delta$, and
the $\zeta$-derivative of $\dot\zeta$ is $A_s+\mathcal B_1$ with $\|\mathcal B_1\|\le\varepsilon_\Delta$. Let $C_\Delta$ be such
that the $\zeta$-derivative of $\dot u$ has norm at most $C_\Delta|u|$ and the $u$-derivative of $\dot\zeta$ has norm at
most $C_\Delta|\zeta|$ on $\Delta$. Since $\langle\zeta,A_s\zeta\rangle\le\lambda_s|\zeta|^2$, on $\Delta$:
\begin{enumerate}[label=\textup{($\Delta$\arabic*)}]
\item $\frac{\dd}{\dd t}|\zeta|\le-(|\lambda_s|-\varepsilon_\Delta)|\zeta|$ and $(\lambda_u-\varepsilon_\Delta)|u|\le\frac{\dd}{\dd t}|u|\le
  (\lambda_u+\varepsilon_\Delta)|u|$; in particular the face $\{|\zeta|=r_0,|u|<r_0\}$ is crossed transversally inwards,
  the set $\{u=0\}\cap\Delta$ is forward invariant, and a point of $\Delta$ whose forward orbit stays in $\Delta$ has
  $u=0$;
\item an orbit that enters $\Delta$ through that face at a point with $u=u_{\mathrm{in}}\ne0$ stays in $\Delta$, with $u$
  of constant sign, $|\zeta(t)|\le r_0e^{-(|\lambda_s|-\varepsilon_\Delta)t}$ and $|u_{\mathrm{in}}|e^{(\lambda_u-\varepsilon_\Delta)t}\le
  |u(t)|\le|u_{\mathrm{in}}|e^{(\lambda_u+\varepsilon_\Delta)t}$, until the time $\tau_\Delta$ at which $|u|=r_0$, and
  $\tau_\Delta\ge\log(r_0/|u_{\mathrm{in}}|)/(\lambda_u+\varepsilon_\Delta)$.
\end{enumerate}
In particular, as $|u_{\mathrm{in}}|\to0$, $\tau_\Delta\to\infty$ and the point at which the orbit reaches $|u|=r_0$ has
$|\zeta|\le r_0e^{-(|\lambda_s|-\varepsilon_\Delta)\tau_\Delta}\to0$.

\emph{Exit data.} Let $q_*^\pm$ be the two points of $\{\zeta=0\}$ with $u=\pm r_0$, labelled so that $q_*^+$ lies on
the branch of $W^u(0)$ through $q^+$. The arc of that branch from $0$ to $q_*^+$ lies in $\{\zeta=0\}\cap\Delta$, which
does not meet $\Sec$, so the first downward crossing of the forward orbit of $q_*^+$ is $t^-$, at a time
$t_*^+>0$; likewise the first downward crossing of the orbit of $q_*^-$ is $t^+=St^-$ (Lemma~\ref{II:hits}(b)), at a
time $t_*^->0$. Both crossings are transversal, since $t^\mp\in N$ and $\dot z<0$ on $N$. By the implicit function
theorem, as in the proof of Lemma~\ref{II:return}(b), there are compact neighbourhoods $V_*^\pm$ of $q_*^\pm$, continuous
functions $\sigma^\pm$ on $V_*^\pm$ with $\sigma^\pm(q_*^\pm)=t_*^\pm$ and $\sigma^\pm\le t_*^\pm+1$, and
$\varepsilon_0\in(0,1)$, such that for $e'\in V_*^\pm$ the time $\sigma^\pm(e')$ is a downward crossing of the orbit of
$e'$ and the orbit of $e'$ meets $\Sec$ at no other time within $\varepsilon_0$ of $\sigma^\pm(e')$. Let $K_3\ge1$ bound
$\|D\flow^\sigma(e')\|$ and $\|D\flow^\sigma(e')^{-1}\|$ for $e'\in V_*^+\cup V_*^-$ and $0\le\sigma\le\max(t_*^+,t_*^-)+1$.

\emph{Entry points.} Let $q\in0_X$. Its forward orbit tends to $0$, so it stays in $\Delta$ from some time on; let $t_q$
be the least such time. As $q\in\Sec$, $t_q>0$ and $e_q:=\flow^{t_q}q\in\partial\Delta$; by ($\Delta$1), $u=0$ along the
forward orbit of $e_q$, so $e_q$ lies on the face $\{|\zeta|=r_0\}$. We claim $\Ecs(e_q)=T_{e_q}\{u=0\}$. For $t$ large,
$\flow^te_q$ lies in $\{u=0,\ |\zeta|\le r_0/2\}$, and by (W2) and (W3) the points of a short arc of $\Wss(\flow^te_q)$
centred at $\flow^te_q$ have forward orbits uniformly close to that of $\flow^te_q$, hence in $\Delta$; by ($\Delta$1)
the arc lies in $\{u=0\}$, so $\Es(\flow^te_q)\subset T\{u=0\}$. The set $\{u=0\}\cap\Delta$ is forward invariant and contains the
orbit segment from $e_q$ to $\flow^te_q$, so $D\flow^{-t}$ maps $T_{\flow^te_q}\{u=0\}$ onto $T_{e_q}\{u=0\}$, and
$\Es(e_q)\subset T_{e_q}\{u=0\}$. Also $f(e_q)\in T_{e_q}\{u=0\}$, and $\Ecs(e_q)$ is a plane. This proves the claim.

By ($\Delta$1) and the implicit function theorem there are an open neighbourhood $V_q\subset O$ of $q$ in $\Sec$ and a
smooth function $t_q(\cdot)$ on $V_q$ with $t_q(q)=t_q$ such that $e_q(p):=\flow^{t_q(p)}p$ lies on the face
$\{|\zeta|=r_0,\ |u|<r_0\}$ for $p\in V_q$. Shrinking $V_q$, we may assume:
\begin{enumerate}[label=\textup{(V\arabic*)}]
\item $t_q(p)<t_q+1$ for $p\in V_q$;
\item no $p\in V_q\cap N\setminus\Gamma$ has a downward crossing at a time in $(0,t_q+1]$;
\item $u(e_q(q'))=0$ for every $q'\in0_X\cap V_q$.
\end{enumerate}
(V1) holds by continuity. For (V2): otherwise there are $p_k\to q$ in $N\setminus\Gamma$ with
$\tau(p_k)\in[\tmin,t_q+1]$ (Lemma~\ref{II:return}(a)), and a limit $\tau^*$ of a subsequence gives
$\flow^{\tau^*}q=\lim R(p_k)\in N$, a downward crossing of the orbit of $q\in\Gamma$ at a positive time, which is
impossible. For (V3): otherwise there are $q'_k\in0_X$ with $q'_k\to q$ and $u(e_q(q'_k))\ne0$; then
$u(e_q(q'_k))\to u(e_q)=0$. By ($\Delta$2) and the remark after it, the orbit of $e_q(q'_k)$ stays in $\Delta$ until it
reaches a point $e'_k$ with $|u|=r_0$, and the distance from $e'_k$ to $\{q_*^+,q_*^-\}$ tends to $0$; so for $k$ large $e'_k\in V_*^+\cup V_*^-$, and the
orbit of $e'_k$, hence that of $q'_k$, has a downward crossing at a positive time. But $q'_k\in0_X\subset\Gamma$, and a
point of $\Gamma$ has no downward crossing at a positive time (Section~\ref{II:sec:return}).

\emph{A uniform entry time.} Let $q'\in0_X\cap V_q$. By (V3) and ($\Delta$1) the forward orbit of $e_q(q')$ stays in
$\{u=0\}\cap\Delta$, so $t_{q'}\le t_q(q')<t_q+1$ by (V1). Thus $q'\mapsto t_{q'}$ is bounded on $0_X\cap V_q$. The leaf
$0_X$ is compact and covered by finitely many of the sets $V_q$, so
\[
  T_\Delta:=\sup_{q\in0_X}t_q+1<\infty .
\]

\emph{Constants for the passage.} Let $K_1\ge1$ bound $\|D\flow^t(z)\|$ and $\|D\flow^t(z)^{-1}\|$ for $z\in N$ and
$0\le t\le T_\Delta$, and let $K_2\ge1$ bound the derivative of the coordinate map and of its inverse on $\Delta$. Put
$\chi_1:=\chi/(K_1K_2)^2$ and $\kappa:=\min\bigl(\chi_1/2,\ \lambda_\Delta/(4C_\Delta r_0)\bigr)$, and choose
$u_1\in(0,r_0]$ with $C_\Delta u_1\le\lambda_\Delta\kappa/2$.

\emph{Step 1: entry.} Let $0<\varsigma\le\min(\chi_1/2,u_1)$. For $q\in0_X$ let $V_q^\varsigma\subset V_q$ be an open
neighbourhood of $q$ such that for $p\in V_q^\varsigma$: $|u(e_q(p))|<\varsigma$, and $\Ecs(e_q(p))$ is within $\varsigma$ of
$\{v_u=0\}$ (continuity of $\Ecs$ on $\cl O$, of $D\flow^t$ and of $t_q(\cdot)$, and $\Ecs(e_q)=T_{e_q}\{u=0\}$). Cover the
compact leaf $0_X$ by finitely many such $V_{q_i}^\varsigma$. By Lemma~\ref{II:uniform} there is a neighbourhood
$I_\varsigma$ of $0_X$ in $J_X$ such that every leaf $y\in I_\varsigma$ lies in $\bigcup_iV_{q_i}^\varsigma$.

Let $y\in I_\varsigma$ be regular, $p\in y$, and $p\in V_{q_i}^\varsigma$. Put $e:=e_{q_i}(p)$, $t(p):=t_{q_i}(p)$ and
$u_{\mathrm{in}}:=u(e)$. Then $t(p)<t_{q_i}+1\le T_\Delta$ by (V1), $|u_{\mathrm{in}}|<\varsigma$, and by (V2) the orbit of $p$
has no downward crossing in $(0,t(p)]$. Moreover $u_{\mathrm{in}}\ne0$: otherwise the forward orbit of $e$ stays in
$\{u=0\}\cap\Delta$, which does not meet $\Sec$, and tends to $0$, so that $p\in\Gamma$.

\emph{The entry cone.} Let $\hat w$ be as in the statement and $\hat w_{\mathrm{in}}:=D\flow^{t(p)}\hat w=(v_u,v_\zeta)$
in the coordinates. Since $\Ecs(e)=D\flow^{t(p)}\Ecs(p)$ and $t(p)\le T_\Delta$,
$\dist(\hat w_{\mathrm{in}},\Ecs(e))\ge K_1^{-1}\dist(\hat w,\Ecs(p))\ge K_1^{-2}\chi|\hat w_{\mathrm{in}}|$, and in the
coordinates the distance is at least $\chi_1|\hat w_{\mathrm{in}}|$. As $\Ecs(e)$ is within $\varsigma$ of $\{v_u=0\}$,
$\dist(\hat w_{\mathrm{in}},\Ecs(e))\le|v_u|+\varsigma|v_\zeta|$. Since $\varsigma\le\chi_1/2$,
$|v_u|\ge(\chi_1/2)|\hat w_{\mathrm{in}}|\ge\kappa|v_\zeta|$.

\emph{Step 2: passage.} Along the orbit of $e$ in $\Delta$, let $(v_u(t),v_\zeta(t))$ be the coordinates of
$D\flow^t\hat w_{\mathrm{in}}$ and, while $v_u\ne0$, $\rho:=|v_\zeta|/|v_u|$. From the bounds on the derivative of the
field, in the sense of upper Dini derivatives,
\[
  |v_\zeta|'\le-(|\lambda_s|-\varepsilon_\Delta)|v_\zeta|+C_\Delta|\zeta||v_u|,\qquad
  |v_u|'\ge(\lambda_u-\varepsilon_\Delta)|v_u|-C_\Delta|u||v_\zeta|,
\]
so
\[
  \rho'\le-\lambda_\Delta\rho+C_\Delta|u|\rho^2+C_\Delta|\zeta|,\qquad\rho(0)\le1/\kappa .
\]
\emph{Phase 1}: $0\le t\le t_{\mathrm I}$, where $t_{\mathrm I}$ is the first time with $|u|=u_1$ (recall $|u_{\mathrm{in}}|<\varsigma\le u_1$);
by ($\Delta$2), $t_{\mathrm I}\ge\log(u_1/|u_{\mathrm{in}}|)/(\lambda_u+\varepsilon_\Delta)$. While $\rho\le1/\kappa$, the quadratic
term is at most $C_\Delta u_1\rho/\kappa\le(\lambda_\Delta/2)\rho$, so
$\rho'\le-(\lambda_\Delta/2)\rho+C_\Delta r_0e^{-(|\lambda_s|-\varepsilon_\Delta)t}$; at $\rho=1/\kappa$ the right side is at
most $-\lambda_\Delta/(2\kappa)+C_\Delta r_0\le-C_\Delta r_0<0$. So $\rho\le1/\kappa$ (and $v_u\ne0$) throughout phase 1,
and with $\lambda_1:=\min(\lambda_\Delta/2,|\lambda_s|-\varepsilon_\Delta)$,
\[
  \rho(t_{\mathrm I})\le e^{-\lambda_\Delta t_{\mathrm I}/2}\kappa^{-1}+C_\Delta r_0\,t_{\mathrm I}e^{-\lambda_1t_{\mathrm I}}.
\]
\emph{Phase 2}: $t_{\mathrm I}\le t\le\tau_\Delta$, of duration at most $t_2:=\log(r_0/u_1)/(\lambda_u-\varepsilon_\Delta)$, independent of
$p$, with $|\zeta(t)|\le\epsilon_1:=r_0e^{-(|\lambda_s|-\varepsilon_\Delta)t_{\mathrm I}}$. There $\rho'\le C_\Delta r_0\rho^2+C_\Delta\epsilon_1$,
so $\rho$ is bounded by the solution of $\bar\rho'=C_\Delta r_0\bar\rho^2+C_\Delta\epsilon_1$, $\bar\rho(t_{\mathrm I})=\rho(t_{\mathrm I})$, as long as
that solution exists. As $u_{\mathrm{in}}\to0$, $t_{\mathrm I}\to\infty$, so the bounds above for $\rho(t_{\mathrm I})$ and $\epsilon_1$ tend
to $0$; the solution with initial value $0$ and $\epsilon_1=0$ is $\bar\rho\equiv0$, so by continuous dependence on initial
values and parameters $\sup_{[t_{\mathrm I},t_{\mathrm I}+t_2]}\bar\rho\to0$. Hence $\rho(\tau_\Delta)\to0$ as $u_{\mathrm{in}}\to0$, uniformly in
$\varsigma$, $p$ and $\hat w$: the bounds depend only on $|u_{\mathrm{in}}|$ and on the constants fixed before $\varsigma$.

At the exit point $e_{\mathrm{out}}:=\flow^{\tau_\Delta}e$, $|u|=r_0$ with the sign of $u_{\mathrm{in}}$, and
$|\zeta|\le r_0e^{-(|\lambda_s|-\varepsilon_\Delta)\tau_\Delta}\to0$. So $e_{\mathrm{out}}\to q_*^\pm$, and $f(e_{\mathrm{out}})\to
f(q_*^\pm)=(\pm r_0(\lambda_u+a(\pm r_0,0)),0)$, a non-zero vector along the $u$-axis. Since also $\rho(\tau_\Delta)\to0$,
the angle between $D\flow^{t(p)+\tau_\Delta}\hat w$ and $f(e_{\mathrm{out}})$ tends to $0$ as $u_{\mathrm{in}}\to0$, uniformly
in the same sense (the factor $K_2$ converts the angles).

\emph{Step 3: to the section.} For $|u_{\mathrm{in}}|$ small, $e_{\mathrm{out}}\in V_*^\pm$, and we claim
$R(p)=\flow^{\sigma^\pm(e_{\mathrm{out}})}e_{\mathrm{out}}$. The orbit of $p$ has no downward crossing in $(0,t(p)]$, by
Step~1, nor between $e$ and $e_{\mathrm{out}}$, since $\Delta\cap\Sec=\emptyset$. Its first downward crossing after
$e_{\mathrm{out}}$ is $R(p)\in N$; it is not at a time within $\varepsilon_0$ of $\sigma^\pm(e_{\mathrm{out}})$ other than
$\sigma^\pm(e_{\mathrm{out}})$. If it were at a time $s\in(0,\sigma^\pm(e_{\mathrm{out}})-\varepsilon_0]$ for points $p_k$
with $u_{\mathrm{in}}\to0$, a limit of the times $s_k$ and of the points $R(p_k)\in N$ along a subsequence would give a
point of $N$, hence a downward crossing, on the orbit of $q_*^\pm$ at a time in $(0,t_*^\pm-\varepsilon_0]$ (not at time
$0$, since $q_*^\pm\in\Delta$ is not in $\Sec$), before its first downward crossing $t_*^\pm$, which is impossible.
So there is $s_*>0$, depending only on the constants fixed before $\varsigma$, such that the claim holds when
$|u_{\mathrm{in}}|<s_*$. Then $\tau(p)=t(p)+\tau_\Delta+\sigma^\pm(e_{\mathrm{out}})$ and
$D\flow^{\tau(p)}\hat w=D\flow^{\sigma_{\mathrm o}}(e_{\mathrm{out}})D\flow^{t(p)+\tau_\Delta}\hat w$ with
$\sigma_{\mathrm o}:=\sigma^\pm(e_{\mathrm{out}})\le t_*^\pm+1$, so
$\|D\flow^{\sigma_{\mathrm o}}\|,\|(D\flow^{\sigma_{\mathrm o}})^{-1}\|\le K_3$, and
$D\flow^{\sigma_{\mathrm o}}f(e_{\mathrm{out}})=f(R(p))$. The sine of the angle between $Mv$ and $Mv'$ is at most $K_3^4$ times that
between $v$ and $v'$ when $\|M\|,\|M^{-1}\|\le K_3$. So the angle between $D\flow^{\tau(p)}\hat w$ and $f(R(p))$ is at most
$\omega_\Delta(|u_{\mathrm{in}}|)$, where $\omega_\Delta(s)\to0$ as $s\to0$ and $\omega_\Delta$ depends only on the constants
fixed before $\varsigma$.

\emph{Choice of $\varsigma$ and $I$.} Given $\delta$, choose $\varsigma\in(0,\min(\chi_1/2,u_1)]$ with $\varsigma\le s_*$ and
$\omega_\Delta(s)<\delta$ for $s<\varsigma$, and put $I:=I_\varsigma$. For regular $y\in I$ and $p\in y$, Steps 1--3 apply with
$|u_{\mathrm{in}}|<\varsigma$, and the angle is less than $\delta$.
\end{proof}

\subsection{The contradiction}

\begin{proof}[Proof of Proposition~\ref{I:I11}]
Suppose that $E$ and the maps $e_j$ exist, and let all objects be as above. By Lemmas~\ref{II:bdd} and~\ref{II:Vbdd},
$\cO:=J_{\mathrm b}$ is an open subset of $J$ with $g(\cO\setminus\{0_R,0_L\})\subset\cO$ that contains a nonempty open
interval of leaves meeting $\Lam$. By Proposition~\ref{II:L1} there is $X\in\{R,L\}$ with $0_X\in J_{\mathrm b}$, and by
Proposition~\ref{II:L2} there is $k\ge1$ with $c_0,\dots,c_{k-1}$ regular and $c_k\in J_{\mathrm b}$. Let $I_0$ be an open
interval around $0_X$ and $C$ a constant such that every $y\in I_0$ outside a null set lies in $\cY$ with $|\psi(y)|\le C$.

\emph{The angle bound.} Let $y\in I_0\cap\cY$ and $p\in y$ with $\iota(p)\in G_0$. By \eqref{II:eq:vback} and
$\Eu(\iota p)=D\flow^{\Tsec+\tau(p)}_Q\Eu(p)$,
\[
  \Eu(p)=\RR[\hat w(p)],\qquad\hat w(p):=u(p)+\bigl(\psi(y)+D\tilde\tau(p)u(p)\bigr)f(p).
\]
On the compact set $\ell^{-1}(\cl I_0)\cap\Nst$, $u$ and $D\tilde\tau\,u$ are bounded and $u(p)\notin\Ecs(p)$, since
$u(p)\in T_p\Sec\setminus L(p)$. The function $(p,b)\mapsto\dist(u(p)+bf(p),\Ecs(p))/|u(p)+bf(p)|$ is continuous and
positive on the compact set of pairs with $|b|\le C+\sup|D\tilde\tau\,u|$, so it is at least some $c_C>0$; hence
$\dist(\hat w(p),\Ecs(p))\ge c_C|\hat w(p)|$ whenever $|\psi(y)|\le C$.

\emph{Blow-up at $c_0$.} Near $t^-$, which is an interior point of $\Nst$ (Proposition~\ref{II:leafspace}(ii)), the vectors
$u(z)$, $f(z)$ and a unit vector of $\Es(z)$ form a basis of $\RR^3$ depending continuously on $z$; let $K_4$ bound the
coefficient functionals of this basis on a compact neighbourhood $N'$ of $t^-$ in $\Nst$, and let $K_5\ge\sup_{N'}|D\tilde\tau\,u|$.
Let $M>0$. Choose $\delta>0$ with $(1-K_4\delta')/(K_4\delta')\ge M+K_5$, where $\delta':=2\delta\max_{N'}|f|$, and apply
Lemma~\ref{II:inclination} with $\chi=c_C$ and $\delta$; it gives a neighbourhood $I\subset I_0$ of $0_X$. By
Proposition~\ref{II:leafspace}(iii) and Proposition~\ref{II:pointform}, shrinking $I$, for regular $y\in I\cap J_X^+$ and $p\in y$
we have $R(p)\in N_R$ close to $t^-$, so $R(p)\in N'$. Let $y\in I\cap J_X^+\cap\cY$ with $|\psi(y)|\le C$, and $p\in y$ with
$\iota(p)\in G_0$. Then $R(p)$ lies on $g(y)\in\cY$, and
$\Eu(R(p))=D\flow^{\tau(p)}_Q\Eu(p)=\RR[D\flow^{\tau(p)}\hat w(p)]$. By Lemma~\ref{II:inclination},
$D\flow^{\tau(p)}\hat w(p)$ is a multiple of $f(R(p))+e'$ with $|e'|\le\delta'$. Writing $e'=\alpha u(Rp)+\beta f(Rp)+e_s$ with
$e_s\in\Es$, $|\alpha|,|\beta|\le K_4\delta'$, we get $\Eu(R(p))=\RR\bigl(\alpha[u(Rp)]+(1+\beta)[f(Rp)]\bigr)$, while
$\Eu(R(p))=\RR\bigl([u(Rp)]+(\psi(g(y))+D\tilde\tau\,u(Rp))[f(Rp)]\bigr)$ by the first display, applied at $R(p)$. Comparing,
$\alpha\ne0$ and $|\psi(g(y))|\ge|1+\beta|/|\alpha|-K_5\ge M$.

$g$ is $C^1$ with $g'\ne0$ on $J_X^+$ and $g(y)\to c_0$ as $y\to0_X$ in $J_X^+$ (Proposition~\ref{II:leafspace}(iii)). So $g$
maps the interval $I\cap J_X^+$, of which $0_X$ is an endpoint, diffeomorphically onto an open interval $H$ with endpoint
$c_0$, and maps null sets to null sets. Hence every $y''\in H$ outside a null set is $g(y)$ with $y\in\cY$, $|\psi(y)|\le C$,
so $y''\in\cY$ and $|\psi(y'')|\ge M$. We have shown: for every $M$ there is an open interval with endpoint $c_0$ on which
every leaf outside a null set lies in $\cY$ and has $|\psi|\ge M$.

\emph{Transport to $c_k$.} Suppose this holds at $c_i$ for some $i<k$. The leaf $c_i$ is regular and meets $\Lam$, so it
is an interior point of some $J_Z^\pm$ (Proposition~\ref{II:leafspace}(iv)). Let $K$ be a compact interval in $J_Z^\pm$ with
$c_i$ in its interior, $\lambda_K:=\max_K|g'|$, and $C_{K'}$ the bound of Lemma~\ref{II:psirule} on
$K':=\ell^{-1}(K)\cap\Nst$. Given $M'$, take an open interval $H\subset K$ with endpoint $c_i$ for $M:=\lambda_KM'+C_{K'}$. Then
$g(H)$ is an open interval with endpoint $g(c_i)=c_{i+1}$, and for every $y''\in g(H)$ outside a null set,
$y''=g(y)$ with $y\in\cY$, $|\psi(y)|\ge M$, so $y''\in\cY$ and, by Lemma~\ref{II:psirule},
$|\psi(y'')|\ge(M-C_{K'})/\lambda_K=M'$. By induction the statement holds at $c_k$.

\emph{Contradiction.} Since $c_k\in J_{\mathrm b}$, there are an open interval $I'\ni c_k$ and $C'$ such that every leaf of
$I'$ outside a null set lies in $\cY$ and has $|\psi|\le C'$. Take an open interval $H$ with endpoint $c_k$ on which
$|\psi|\ge C'+1$ outside a null set. $H\cap I'$ has positive length, and almost every leaf of it would satisfy both bounds.
This contradiction proves Proposition~\ref{I:I11}.
\end{proof}

\bigskip\begin{center}\large\bfseries Part III. The certified computations\end{center}\medskip

Part~III proves Computations~\ref{cc:itinerary}, \ref{cc:D} and \ref{cc:A1}--\ref{cc:A4}. For each of them we state the
inequalities that a program checks, how they are checked, and, where it is needed, the argument that turns them into
the statement of Section~\ref{sec:computations}. The programs, their input files, the scripts that run them and the
logs of the runs on which the paper rests are in the directory \code{certificates/} of the repository at \leanrepo, in
three subdirectories: \code{itinerary/} for Computation~\ref{cc:itinerary}, \code{d_statement/} for
Computation~\ref{cc:D}, and \code{h0/} for Definition~\ref{def:centre} and Computations~\ref{cc:A1}--\ref{cc:A4}. The
file \code{certificates/REPLAY.md} lists the dependencies, the commands, the expected final lines and the SHA-256 of
every input file and log.

\section{Engines and conventions}\label{sec:cert-engines}

\subsection{What is certified}\label{III:sec:certified}
Every inequality on which a statement below rests is checked either in exact rational arithmetic or in interval
arithmetic with outward rounding, so that the computed interval contains the exact value of the quantity for every
point of the set it is computed on. Floating-point numbers occur only as choices: centres of boxes, frames,
subdivision points and the like. Each such double is then read as the exact rational number it represents, and the
statement is checked for that number. Nothing depends on how a choice was found.

We use the following libraries and trust them, together with the compilers (GCC 16.2.1) and the Python interpreter
(3.14.10). Each run script prints the versions it uses (those of Computation~\ref{cc:A2} print the compiler version
only).
\begin{itemize}
\item CAPD 6.1.0 \cite{capd}, with the interval arithmetic of filib++ \cite{filib}, compiled with
  \code{-frounding-math}. From it we use the interval Taylor integrator \code{IOdeSolver} (the $C^0$ and $C^1$
  Lohner method with adaptive step), in two configurations that we call the \emph{main} and the \emph{alternative}
  engine: order $20$ with the doubleton sets \code{C0Rect2Set}, \code{C1Rect2Set}, and order $30$ with the
  Hermite--Obreshkov sets \code{C0HORect2Set}, \code{C1HORect2Set}. The Poincar\'e map \code{IPoincareMap} is taken on
  a coordinate plane $\{z=c\}$ with crossing direction from $\{z>c\}$ to $\{z<c\}$. For a set $X$ it returns an interval
  box that contains the first crossing in that direction of every orbit starting in $X$ (after the orbit has left the
  plane, if $X$ lies on it), an enclosure of the crossing time, and in the $C^1$ case an enclosure of the derivative of
  the Poincar\'e map, the correction for the crossing time included. Every integration step whose enclosure meets the
  plane is checked for transversality of the field to the plane; if this fails, or an enclosure cannot be computed,
  the call ends with an error, and the program reports the check as failed.
\item The ball arithmetic of Arb, in FLINT 3.6.0 \cite{flint}, at $160$ bits, for a second, independent integrator
  used in Section~\ref{sec:cert-itinerary}.
\item The interval arithmetic \code{iv} of mpmath 1.4.1 \cite{mpmath}, at a precision fixed in each program ($30$ to $60$ decimal digits, or $120$ bits),
  exact rational arithmetic (Python's \code{fractions}), and SymPy 1.14.0 \cite{sympy} for exact identities between
  algebraic numbers.
\end{itemize}

Every run contains \emph{controls}: variants of the computation with a deliberately false hypothesis or a
deliberately false assertion, which the program must reject, and at the stated place. Every program exits with
status $0$ when it reports \code{CERTIFIED} and with status $1$ otherwise, and every run script exits with status $0$
if and only if each of its checks exits with $0$ and reports \code{CERTIFIED} and each of its controls reports
\code{NOT CERTIFIED} where it is expected to fail. Where an interval is subdivided, the endpoints of the pieces are exact rationals or doubles computed
once, so that neighbouring pieces share an endpoint, and the programs check that the first and the last endpoint are
the ends of the interval; the pieces then cover it exactly. Where a piece is replaced by an interval enclosure of it,
the enclosure contains the exact piece, so the enclosures cover as well. The runs used one core unless
stated otherwise, on a machine shared with other computations; the run times quoted are those printed at the end of
the logs and may vary by a factor of two.

\subsection{The field, the section and the map computed}\label{III:sec:field}
The Lorenz field is $f(x,y,z)=(10(y-x),\,28x-y-xz,\,xy-\beta z)$ with $\beta=8/3$; the programs enclose $8/3$ by an
interval. On $\Sec=\{z=27\}$ we have $\dot z=xy-72$. For $w\in\Sec$ we write $P(w)$ for the first downward crossing of
$\Sec$ by the orbit of $w$ at a positive time, when there is one; this is the map the programs compute. By
Theorem~\ref{imp:T1}(ii) and Remark~\ref{rem:T1readings}(a), $R=P$ on $N\setminus\Gamma$. We put $S(x,y,z)=(-x,-y,z)$.
Since $S$ commutes with the flow and preserves $\Sec$ and the direction of crossing, $P\circ S=S\circ P$.

\subsection{Tucker's data}\label{III:sec:tuckerdata}
The data file \code{ResultFile} that accompanies \cite{tucker} was obtained from
\url{https://pi.math.cornell.edu/~warwick/main/rodes/ResultFile}. It has $7259$ lines and SHA-256
\code{1761265eb566d74cf1118af426538d57c5389011ca73b635f956d13ceea50046}; every program that reads it checks this hash
first. It is not redistributed; the script \code{certificates/fetch_tucker.sh} downloads it and checks the hash. A
line has fifteen columns
\[
  u\ \ v\ \ 8\ \ c\ \ h\ \ a\ \ b\ \ e_{\mathrm{pre}}\ \ e_{\min}\ \ u_{\mathrm{lo}}\ \ v_{\mathrm{lo}}\ \ 0\ \
  u_{\mathrm{hi}}\ \ v_{\mathrm{hi}}\ \ 0 ,
\]
as written and read back by the program of \cite{tucker}. We use columns $1$, $2$, $6$ and $7$ only.
\begin{itemize}
\item Columns $1$--$3$ give the closed grid cell $2^{-8}[u-1,u+1]\times[v-1,v+1]$ in Tucker's coordinates
  $(x_1,x_2)$ of Theorem~\ref{imp:T1}. On every line the third column is $8$ and $u$, $v$ are odd, so the cells are
  squares of the grid with vertices in $2^{-8}(2\ZZ)^2$, and the closed squares of that grid cover the plane.
\item Columns $6$ and $7$ are the endpoints $a$, $b$, in degrees, of the sector attached to the cell
  (Remark~\ref{rem:T1readings}(d)): $C=\{t(\cos\vartheta,\sin\vartheta):\ t\in\RR,\ \vartheta\in[a,b]\}$ in the
  coordinates $(x_1,x_2)$, a closed double sector. The same sector is attached to the image of the cell under $S$.
  The endpoints are read from their decimal strings as intervals at $40$ digits; all angles lie in
  $[-1.51^\circ,53.35^\circ]$ and all openings $b-a$ in $[5^\circ,14.79^\circ]$ (read exactly from the decimal strings
  by \code{separation_check.py}, Section~\ref{III:sec:N}).
\end{itemize}
Let $F$ be the union of the $7259$ cells of the file. In the coordinates $(x_1,x_2)$ the map $S$ is
$(x_1,x_2)\mapsto(-x_1,-x_2)$, and $N=F\cup S(F)$, a union of $14518$ distinct cells. Section~\ref{III:sec:N} shows
that no cell of $N$ meets the line $\{y=x\}$, so that $N\cap\{y<x\}$ and $N\cap\{y>x\}=S(N\cap\{y<x\})$ are unions of
$7259$ cells each; these are the sets $N_R$ and $N_L$ of Computation~\ref{cc:itinerary}. The file does not list the
cells of $N\cap\{y<x\}$: of its $7259$ cells, $5798$ lie in $\{y<x\}$ and $1461$ in $\{y>x\}$.

In the Lorenz coordinates $(x,y)$ of $\Sec$, with $x=x_1+x_2$, $y=K_2x_1+K_3x_2$, a sector with endpoints $a,b$ is the
double sector spanned by $M(\cos a,\sin a)$ and $M(\cos b,\sin b)$, $M=\begin{psmallmatrix}1&1\\K_2&K_3\end{psmallmatrix}$.
Since all angles lie in $(-45^\circ,90^\circ)$, $\dd x=\cos\vartheta+\sin\vartheta\neq0$ on $C\setminus\{0\}$, and
\begin{equation}\label{III:eq:slopes}
  C=\{0\}\cup\{(\dd x,\dd y):\ \dd x\neq0,\ s(b)\le \dd y/\dd x\le s(a)\},\qquad
  s(\vartheta)=\frac{K_2+K_3\tan\vartheta}{1+\tan\vartheta},
\end{equation}
with $s$ decreasing; the interior of $C$ is the set where both inequalities are strict. The $x$-range of the cell with
centre $(u,v)$ is exactly $[(u+v-2)/256,\,(u+v+2)/256]$.

\emph{Cells met by a box.} Several programs need, for a closed box $X$ in the Lorenz coordinates of $\Sec$, the list of
grid cells that meet $X$. The list is computed by a separating-axis test on the edge normals of the box and of the
cell, in interval arithmetic: a cell is omitted only if the test proves that it is disjoint from $X$. So the list
contains every cell that meets $X$. We say that \emph{$X$ passes the cell test for a set $Z$} (with $Z=N$, $N_R$ or
$N_L$) if the list is nonempty and every cell on it is a cell of $Z$. Since the closed cells cover the plane, $X$ then
lies in $Z$.

\subsection{Where the programs are}\label{III:sec:where}
Each of the following sections ends with a list of its programs and logs. The run scripts are run from the directory
\code{certificates/}; they build the programs and write their output into a directory \code{out/} beside them. The
logs of the runs on which the paper rests are in \code{logs/}. Except for those of Computation~\ref{cc:A2}, they
were produced by the published programs and scripts and are copied from \code{out/} unchanged. The logs of
Computation~\ref{cc:A2} were produced by versions of the same programs that differ from the published ones in
comments, file paths and unused code; in the way a few checks report a failure (assertions there, which in the
published programs print \code{NOT CERTIFIED} and exit with $1$; none of them failed in those runs); and in two
additions to the published scripts: \code{run_a2_wedge_desc.sh} builds the program it runs, and the window programs
have an option to read the enclosure of $t^-$ from the alternative engine, whose default is what the runs without
it used. What is computed is the same.
\code{REPLAY.md} lists the differences and the normalisation of the machine-specific lines of those logs. Where a program reads
the output of an earlier computation, such as the enclosure of a hit, it reads it from \code{logs/}.

\section{The itinerary of the unstable manifold}\label{sec:cert-itinerary}

This section proves Computation~\ref{cc:itinerary} (the \emph{itinerary}). It has four parts: an isolating block at
the origin, which identifies a face crossed by the branch $W^u(0)^+$ of $W^u(0)$ that leaves $0$ into $\{x>0\}$; the
integration of that face to $27$ successive downward crossings of $\Sec$; three exact checks on $N$; and a
combinatorial check that $N_R$ is a disc.

\subsection{The block at the origin}\label{III:sec:block}
The slopes of the eigenvectors of $Df(0)$ in the $(x,y)$-plane are $K_2$, $K_3$, with eigenvalues $\lambda_u$ and
$\lambda_{ss}$ (Theorem~\ref{imp:I1}(iv)). For numbers $a\neq b$ let $x=u+s$, $y=au+bs$, that is
$(x,y,z)=Tw$ with $w=(u,s,z)$ and $T=\operatorname{diag}(M,1)$, $M=\begin{psmallmatrix}1&1\\a&b\end{psmallmatrix}$. In
the coordinates $w$ the field is the conjugate $\tilde f(w)=T^{-1}f(Tw)$; its linear part $T^{-1}Df(0)T$ is
$\Delta=\operatorname{diag}(\lambda_u,\lambda_{ss},-\beta)$ when $(a,b)=(K_2,K_3)$. For $\delta,\eta_s,\eta_z,q>0$ let $B=\{|u|\le\delta,\ |s|\le\eta_s,\ |z|\le\eta_z\}$ and
$Q=\operatorname{diag}(1,-q,-q)$. The program checks, in interval arithmetic over the faces and over $B$:
\begin{enumerate}[label=\textup{(B\arabic*)}]
\item\label{III:B1} $s\,\dot s<0$ on the faces $\{|s|=\eta_s\}$ and $z\,\dot z<0$ on the faces $\{|z|=\eta_z\}$;
\item\label{III:B2} $u\,\dot u>0$ on the faces $\{|u|=\delta\}$;
\item\label{III:B3} $QA+A^{\mathsf T}Q$ is positive definite for every matrix $A$ in the interval enclosure $[D\tilde f](B)$, by
  Gershgorin's theorem: every row has diagonal entry minus the sum of the moduli of the off-diagonal entries positive;
\item\label{III:B4} $q\ge1$.
\end{enumerate}
Three parameter sets are used, one per engine below:
\begin{center}\small
\begin{tabular}{lccccc}
  run & $\delta$ & $\eta_s$ & $\eta_z$ & $q$ & Gershgorin lower bounds (rows $u,s,z$)\\\hline
  CAPD main & $10^{-6}$ & $10^{-18}$ & $10^{-12}$ & $1$ & $23.65,\ 45.65,\ 5.33$\\
  CAPD alternative & $10^{-5}$ & $10^{-15}$ & $10^{-10}$ & $3$ & $23.65,\ 136.97,\ 16.00$\\
  Arb & $10^{-7}$ & $10^{-20}$ & $10^{-14}$ & $2$ & $23.65,\ 91.31,\ 10.67$
\end{tabular}
\end{center}
In the CAPD runs $a$, $b$ are the doubles $(9\pm\sqrt{1201})/20$ evaluated in floating point, close to $K_2$, $K_3$;
the change of coordinates with these exact rational entries is used, $M^{-1}$ is enclosed by intervals, and the linear
part $T^{-1}Df(0)T$ of $\tilde f$ is an interval matrix that is not diagonal. \ref{III:B1}--\ref{III:B3} are checked
for this field, and its interval Jacobian is $T^{-1}[Df](TB)\,T$. In the Arb run $a$, $b$ are balls containing $K_2$,
$K_3$, and the checks hold for $(a,b)=(K_2,K_3)$. The interval enclosure of $\beta$ is used throughout. The lemma
below uses only \ref{III:B1}--\ref{III:B4} for the field $\tilde f$ in the coordinates of the run, and $x=u+s$.

\begin{lemma}\label{III:block}
Assume \ref{III:B1}--\ref{III:B4}, and let $D:=B\cap\{u=\delta\}$. Then $D$ contains a point $p$ of $W^u(0)^+$, the arc
of $W^u(0)^+$ from $0$ to $p$ lies in $B$, and in particular it does not meet $\Sec$.
\end{lemma}

\begin{proof}
(i) For two solutions $w_1(t)$, $w_2(t)$ in $B$ put $d=w_1-w_2$. Then $\dot d=A(t)d$ with
$A(t)=\int_0^1D\tilde f(w_2+\theta d)\,\dd\theta$, which lies in $[D\tilde f](B)$ since $B$ is convex and the interval matrix is a
convex set containing $D\tilde f(B)$. By \ref{III:B3}, $\frac{\dd}{\dd t}\,d^{\mathsf T}Qd>0$ whenever $d\ne0$. Taking
$w_2\equiv0$: $Q(w(t))$ is strictly increasing along every orbit segment in $B\setminus\{0\}$.

(ii) The only full orbit in $B$ is $0$. If $w(t)\in B$ for all $t\in\RR$, the $\omega$- and $\alpha$-limit sets are
nonempty, invariant, in $B$, and $Q$ is constant on each of them (it is the limit of the monotone function
$Q(w(t))$). By (i) an invariant set in $B$ on which $Q$ is constant is $\{0\}$. So $Q(w(t))\to0$ as $t\to\pm\infty$,
and a strictly increasing function with equal limits does not exist unless $w\equiv0$.

(iii) In backward time, by \ref{III:B1} the faces $\{|s|=\eta_s\}$, $\{|z|=\eta_z\}$ are strict exit faces, and by
\ref{III:B2} the faces $\{|u|=\delta\}$ are strict entrance faces. Suppose every point of $D$ leaves $B$ in backward
time. By Wa\.zewski's principle \cite{wazewski} the backward exit time is continuous on $D$, and the exit point lies
in $\{|s|=\eta_s\}\cup\{|z|=\eta_z\}$; composing with $(u,s,z)\mapsto(\delta,s,z)$ gives a continuous map from the disc
$D$ into its boundary circle $\partial D=D\cap(\{|s|=\eta_s\}\cup\{|z|=\eta_z\})$, which is the identity on
$\partial D$ (exit time $0$ there). No such retraction exists. So some $p\in D$ has $\flow^tp\in B$ for all $t\le0$.
Its $\alpha$-limit set is a nonempty invariant subset of $B$, hence $\{0\}$ by (ii), and $p\in W^u(0)$.

(iv) Along $t\mapsto\flow^tp$, $t\le0$, $Q$ increases from the limit $Q(0)=0$, so
$u^2>q(s^2+z^2)\ge s^2$ by \ref{III:B4}. Hence $u\neq0$, so $u>0$ (as $u(p)=\delta$), and $|s|<u$, so $x=u+s>0$ on the
whole backward orbit of $p$. Since $W^u(0)$ is a curve ($Df(0)$ has one positive eigenvalue), the backward orbit of
$p$ is the arc of $W^u(0)^+$ from $0$ to $p$. It lies in $B\subset\{|z|\le\eta_z\}$, away from $\{z=27\}$.
\end{proof}

\subsection{Integration to the hits}\label{III:sec:hits}
The program integrates the face $D$, as an interval box, forward in time and computes $27$ successive downward
crossings of $\Sec$ by the orbits of all its points, each as an interval box $H_k$ with an enclosure of the crossing
time; on each $H_k$ it checks $xy-72<0$ and the sign of $y-x$, against the prescribed pattern $R\,L^{25}R$
($R$: $y<x$, $L$: $y>x$). Two independent integrators are used.

\emph{CAPD.} \code{IPoincareMap} on $\{z=27\}$, downward direction, called $27$ times; each call starts from the
previous box on the section. The main engine uses order $20$ and \code{C0Rect2Set}, the alternative engine order
$30$ and \code{C0HORect2Set}, each with its own block from the table above. A crossing cannot be missed inside a step,
since every step whose enclosure meets the section is checked for transversality; upward crossings are passed over.

\emph{Arb.} A Taylor method of order $24$ with step $h=1/128$, halved where the Picard inclusion fails: an a priori tube $W$ from the Picard inclusion
$X+[0,h]f(W)\subset W$, the Lagrange remainder $c_{25}(W)h^{25}$, the mean-value form with the Jacobian of the Taylor
polynomial, and a QR (Lohner) representation of the set. Crossings are found by the program itself: on every step whose
tube meets $\{z=27\}$ the interval $[0,h]$ is cut into $64$ pieces, each piece meeting the plane must have $\dot z$ of
one strict sign, and each maximal run of such pieces with $\dot z<0$, entered from $\{z>27\}$ and left in $\{z<27\}$,
is exactly one downward crossing of every trajectory of the set (at least one by the sides, at most one by the sign
of $\dot z$). The hit box is the hull of the run.

All three runs certify the pattern. Every crossing found is transversal, by the transversality checks and by
$xy-72<0$ on $H_k$. The smallest $|y-x|$ on a hit box is $0.6858$, at $H_2$. The CAPD boxes have widths up to about
$10^{-8}$ (at $H_{26}$), the Arb boxes about $10^{-2}$. The first hit is at time $t\in[1.73018784671197,1.73018784671203]$
after $D$ in the main run.

By Lemma~\ref{III:block}, applied to the block of each run, the point $p\in D$ lies on $W^u(0)^+$ and the arc before it
does not meet $\Sec$. So $H_1$ contains the first downward crossing $h_1$ of $W^u(0)^+$, and $H_k$ contains its $k$-th
downward crossing $h_k$. This gives the first sentence of Computation~\ref{cc:itinerary}. Once $h_k\in N$ is known
(Section~\ref{III:sec:N}), $h_k\notin\Gamma$ for $k\le26$, since its orbit has a further downward crossing, and $R(h_k)$
is by definition the first downward crossing after $h_k$, which is $h_{k+1}$.

\subsection{Three exact checks on \texorpdfstring{$N$}{N}}\label{III:sec:N}
\emph{Separation} (program \code{separation_check.py}, exact arithmetic in $\mathbb{Q}(\sqrt{1201})$). SymPy verifies that in
the coordinates $x=x_1+x_2$, $y=K_2x_1+K_3x_2$, $z=x_3$ the Lorenz field takes the form used in \cite{tucker}, with
diagonal linear part (Section~\ref{III:sec:A3}). On
$\Sec$, $20(y-x)=(\sqrt{1201}-11)x_1-(\sqrt{1201}+11)x_2$, a linear form whose sign at the four corners of each cell
is decided exactly. Result, each item part of the verdict: the $7259$ lines give $7259$ distinct cells; no cell of $F$
meets $\{y=x\}$, $5798$ lie in $\{y<x\}$ and $1461$ in $\{y>x\}$; and no cell of $F$ is the $S$-image of another. So
$N$ has $14518$ cells and $N_R=N\cap\{y<x\}\subset\{y<x\}$, $N_L=S(N_R)\subset\{y>x\}$. The program also reads
columns $6$ and $7$ as exact decimals: the smallest $a$ is $-1.5009\ldots$, the largest $b$ is $53.3477\ldots$, and
the openings $b-a$ lie in $[5,\,14.7855]$ (degrees). Control: the program counts the cells meeting the line
$\{x=0\}$ and requires a positive count ($15$), so that the corner test is seen to detect a line through cells.

\emph{Hits in $N$ and $N\subset\{xy<72\}$} (program \code{hits_in_N.py}, mpmath intervals at $60$ digits). Each of the
$27$ hit boxes of each of the three runs passes the cell test for $N$, here with the coarser list of all cells meeting
the interval hull of the box in the coordinates $(x_1,x_2)$ (a superset of the list of
Section~\ref{III:sec:tuckerdata}); on this list the CAPD boxes meet one cell each, the Arb boxes up to four. Over every cell of $N$, the interval upper bound of $xy-72$ is at most
$-16.06$. Controls: the hit boxes moved onto the line $\{y=x\}$ are rejected ($27$ of $27$ per run); the origin and the
equilibrium $C^+=(6\sqrt2,6\sqrt2,27)$ are not in $N$; and a box around $C^+$ fails $xy<72$.

\emph{$N_R$ is a closed disc} (program \code{nr_disc.py}, integer arithmetic). Regard $N$ as a set of closed squares of
the grid $2^{-8}(2\ZZ)^2$ in the coordinates $(x_1,x_2)$. The program computes the components of $N$ under edge
adjacency: there are two, of $7259$ cells each; one of them is the set of cells whose centre lies in $\{y<x\}$ (an
exact sign test of $p+q\sqrt{1201}$ with integers $p,q$), that is $N_R$, and the other is its $S$-image. For $N_R$ it
counts the vertices $n_0=8943$, edges $n_1=16201$ and squares $n_2=7259$ of the square complex, so
$n_0-n_1+n_2=1$, and it finds no \emph{pinch vertex}, that is, no grid vertex at which the squares of $N_R$ among the
four around it are exactly two diagonally opposite ones.

These facts give that $N_R$ is a closed disc. (1) The edges and vertices of the squares of $N_R$ form a plane graph,
connected since $N_R$ is edge-connected. Its faces are the $n_2$ open squares and the components of $\RR^2\setminus
N_R$, so Euler's formula gives $n_0-n_1+n_2+c=2$, with $c$ the number of components of $\RR^2\setminus N_R$; hence
$c=1$. (2) At a grid vertex the squares of $N_R$ present are none, all four, or, since there is no pinch vertex, a
nonempty run of consecutive ones in the cyclic order. So at each vertex of an edge that lies in exactly one square of
$N_R$ there are exactly two such edges, and near the vertex $N_R$ is a closed sector bounded by them. Hence the union
$J$ of these edges, which is the frontier of $N_R$, is a disjoint union of simple closed polygons, and near each point
of $J$ one side of $J$ lies in $N_R$ and the other in $\RR^2\setminus N_R$. (3) Let $J_1$ be one of these polygons; it
bounds a closed polygonal disc $\Delta_1$ (the polygonal Schoenflies theorem \cite{moise}). If $N_R$ lay on the
outer side of $J_1$, the connected set $\RR^2\setminus N_R$, which does not meet $J_1$ and contains points inside it,
would lie inside $J_1$, and could not be unbounded. So $N_R$ lies on the inner side near $J_1$; then the connected
set $\RR^2\setminus N_R$ contains points outside $J_1$, so it lies outside, and $\Delta_1\subset N_R$. Finally
$N_R\setminus\Delta_1$ is open and closed in $N_R$ (near $J_1$ its outer side is not in $N_R$), hence empty:
$N_R=\Delta_1$ is a closed disc, and so is $N_L=S(N_R)$. In an edge-connected union a pinch vertex would also give
$c\ge2$, so the pinch test is a redundant safeguard; the third control checks that it detects a pinch inside an
edge-connected set (there $n_0-n_1+n_2=-1$ as well). Controls, all rejected:
removing one interior cell gives $n_0-n_1+n_2=0$; adding one cell that touches $N_R$ only at a vertex gives two
components and a pinch vertex; removing the two cells north-west and south-east of an interior vertex leaves one
component with one pinch vertex.

\subsection{Controls of the integration}\label{III:sec:itinctrl}
Each engine also runs:
\begin{itemize}
\item the false pattern $R\,L^{26}$, which fails at hit $27$;
\item the face $\{u=-\delta\}$, which certifies the mirror pattern $L\,R^{25}L$, with boxes that are the $S$-images of
  the main ones up to rounding;
\item the parameter interval $\rho\in[13.92655740,13.92655742]$ with the section $\{z=20\}$. It contains the first
  homoclinic parameter of the Lorenz family, at which $W^u(0)^+$ returns to $0$ after its first crossing of
  $\{z=20\}$. Both engines certify $h_1$ and then fail, as they must: CAPD with a transversality error, Arb with a
  set that blows up. The intervals $[13.92650000,13.92650002]$ and $[13.92660000,13.92660002]$ of the same width
  certify $h_1$, $h_2$, with $h_2$ on opposite sides ($RR$ and $RL$).
\end{itemize}
Variants of the main block with $\eta_z=10^{-15}$ (the sign of $\dot z$ on the $z$-faces is lost), with
$\eta_s=10^{-6}$, and with $q=1/2$ (against \ref{III:B4}) are rejected by the block checks (CAPD main engine).

\subsection{Programs and logs}\label{III:sec:itinfiles}
Directory \code{certificates/itinerary/}. Programs: \code{capd_itinerary.cpp} (both CAPD engines),
\code{arb_itinerary.c}, \code{separation_check.py}, \code{hits_in_N.py}, \code{nr_disc.py}; run scripts
\code{run_engine.sh} (argument \code{capd}, \code{capd_alt} or \code{arb}; each runs the main computation, the
controls and the comparisons), \code{run_separation.sh}, \code{run_hits_in_N.sh}, \code{run_nr_disc.sh}. Logs in
\code{logs/}: \code{capd_main.log}, \code{capd_alt.log}, \code{arb_main.log} (the three runs; the hit boxes are read
from them by the later programs), the control logs \code{*_ctrl_*.log}, \code{*_cmp_*.log}, the summaries
\code{run_engine_*.log}, and \code{run_separation.log}, \code{run_hits_in_N.log}, \code{run_nr_disc.log}. Each
\code{run_engine.sh} takes $7$ to $12$\,s with the build, each exact check at most $3$\,s, on one core.

\section{Computation D}\label{sec:cert-D}

This section proves Computation~\ref{cc:D}, from which Proposition~\ref{II:L2} derives statement (D) of
Corollary~\ref{II:Dcor} for $j=9,10,11$. The idea: a short arc through a point $p\in N_R$ with
$P(p)\approx Sp$ is stretched by $G:=S\circ P$; a continuum of points with long backward $G$-orbits in a thin box $B$
around $p$ consists of points of $\Lam$; fifteen returns carry a piece of it across a box $D_j$ around $h_{j+1}$; and
inside $D_j$ the leaf of $h_{j+1}$ is pinned to a curve from the bottom to the top of $D_j$, which that piece must
cross. Throughout, $j\in\{9,10,11\}$.

\subsection{Choices}\label{III:sec:Dchoices}
All of the following are doubles, read as exact numbers, in the Lorenz coordinates $(x,y)$ of $\Sec$; they are listed in
\code{certificates/d_statement/dcert_params.txt}. A point $\tilde p=(2.1473676319201527,-2.0780482114606071)$ and
vectors $e_u$, $e_s$ at it; the box
\[
  B:=\{\tilde p+ue_u+ve_s:\ |u|\le a,\ |v|\le b\},\qquad a=10^{-4},\ b=10^{-7},
\]
with the edges $E_\pm:=B\cap\{u=\pm a\}$. For each $j$: a parameter interval $[s^j_{\mathrm{lo}},s^j_{\mathrm{hi}}]\subset[-a,0)$
(about $[-5.825,-5.820]\cdot10^{-5}$); a centre $\tilde h_{j+1}$, the midpoint of the main CAPD box of $h_{j+1}$
(Section~\ref{III:sec:hits}); vectors $f_u$, $f_s$ at it ($f_s$ close to the contracting direction of $DP^2$); and
\[
  D_j:=\{\tilde h_{j+1}+uf_u+vf_s:\ |u|\le\alpha,\ |v|\le H\},\qquad \alpha=10^{-2},\ H=5\cdot10^{-3},\qquad \kappa=1 .
\]
In $D_j$ we use the coordinates $(u,v)$, and $K:=\{uf_u+vf_s:\ |u|\ge\kappa|v|\}$ is a closed double cone of tangent
vectors.

\subsection{What is certified}\label{III:sec:Dcert}
The program \code{capd_dcert.cpp} encloses $P$ with the CAPD $C^0$ and $C^1$ Poincar\'e maps
(Section~\ref{III:sec:certified}) and checks the following, on both engines; \code{dcert_cone.py} (mpmath intervals at
$40$ digits) does the sector comparisons of \ref{III:D4}, and \code{dcert_chain_check.py} repeats the cell tests of
\ref{III:D3} with an independent implementation of the cell test of Section~\ref{III:sec:tuckerdata}.
\begin{enumerate}[label=\textup{(D\arabic*)}]
\item\label{III:D1} $B$ is cut into the $100$ pieces $U\times[-b,b]$, where the intervals $U$ cover $[-a,a]$ with shared
  endpoints (Section~\ref{III:sec:certified}; the program checks and prints this). Each piece passes the cell test for
  $N_R$, and on each piece $P$ is defined with a transversal crossing and its image passes the cell test for $N$ and
  lies in $\{y>x\}$.
\item\label{III:D2} \emph{Covering.} $u(G(E_+))\subset[-2.1711,-2.1709]\cdot10^{-4}$, so $u(G(E_+))<-\tfrac32a$;
  $u(G(E_-))>\tfrac32a$; and $|v(G(w))|<1.75\cdot10^{-8}<b$ for every $w\in B$. The last bound is computed on the
  $100$ pieces of \ref{III:D1} by the mean-value form
  $v(G(u,v))\in v\bigl(G(\{u_c\}\times[-b,b])\bigr)+[DG]_{vu}(U\times[-b,b])\,(u-u_c)$, $u_c$ the centre of $U$; the
  hull of the image of a whole piece would be far too wide.
\item\label{III:D3} \emph{Chains.} $[s^j_{\mathrm{lo}},s^j_{\mathrm{hi}}]$ is cut into $600$ intervals
  $[u_i,u_{i+1}]$ with shared endpoints, $u_0=s^j_{\mathrm{lo}}$, $u_{600}=s^j_{\mathrm{hi}}$ (checked by both programs,
  by \code{dcert_chain_check.py} against \code{dcert_params.txt}), $B_i:=\{u\in[u_i,u_{i+1}],\ |v|\le b\}\subset B$. Each $B_i$ is carried
  through $P$ fifteen times as one CAPD set, with boxes $Y_{i,k}\ni P^k(B_i)$, $1\le k\le15$. Every $Y_{i,k}$ has
  $xy-72<0$, passes the cell test for $N$ (in both implementations), and lies in $\{y>x\}$ for odd $k$ and in
  $\{y<x\}$ for even $k$.
\item\label{III:D4} \emph{Leaf box.} The box $H_{j+1}$ of $h_{j+1}$, widened by $10^{-13}$, lies in
  $\{|u|,|v|\le r_h\}$ with $r_h\le2.73\cdot10^{-11}$. The box $D_j$, cut into $40\times20$ pieces each widened by
  $10^{-6}$, passes the cell test for $N$, so $D_j\subset\interior N$. $D_j$ is cut into $8\times4$ pieces $Q$, products of
  intervals with shared endpoints that cover $[-\alpha,\alpha]$ and $[-H,H]$ (checked by \code{capd_dcert.cpp} and again by
  \code{dcert_cone.py} from the endpoints it reads); for each,
  the $C^1$ map gives $[P](Q)$, which passes the cell test for $N$ with a transversal crossing, and $[DP](Q)$. For every
  cell $r'$ meeting $[P](Q)$ and both signs, the interval vector $[DP](Q)(\kappa f_u\pm f_s)$, in the coordinates
  $(x_1,x_2)$, has $x_1$-component of one strict sign, the same for both signs, and its angle lies in
  $[a'+10^{-9}{}^\circ,\,b'-10^{-9}{}^\circ]$, where $[a',b']$ are the angles of $C_{r'}$. The worst angular margin is
  $2.23^\circ$ (main) and $2.16^\circ$ (alternative).
\item\label{III:D5} $\alpha-r_h-\kappa(H+r_h)>0$ (it exceeds $4.9999999\cdot10^{-3}$ for each $j$).
\item\label{III:D6} \emph{Crossing.} In the coordinates of $D_j$: among the $600$ boxes $Y_{i,15}$ one lies in
  $\{u<-\alpha,\ |v|<H\}$, one lies in $\{u>\alpha,\ |v|<H\}$, and every one that meets $\{|u|\le\alpha\}$ lies in
  $\{|v|<H\}$ (the largest $|v|$ there is $3.38\cdot10^{-3}$).
\end{enumerate}
The run also certifies, by a Krawczyk test, a point $p$ near $\tilde p$ with $P(p)=Sp$, and a cone condition for
$[DG](B)$; they explain the choice of $B$ and are not used below.

\begin{lemma}\label{III:D4cone}
Under \ref{III:D4}, for every piece $Q$, every $A\in[DP](Q)$ and every cell $r'$ meeting $[P](Q)$,
$A(K\setminus\{0\})\subset\interior C_{r'}$.
\end{lemma}

\begin{proof}
$K\setminus\{0\}$ is the set of $\lambda(\kappa f_u+f_s)+\mu(\kappa f_u-f_s)$ with $\lambda\mu\ge0$, $(\lambda,\mu)\neq0$.
The vectors $A(\kappa f_u\pm f_s)$ lie in one open nappe of the double sector $C_{r'}$, whose opening is less than
$180^\circ$; that nappe is a convex cone, so it contains every combination with $\lambda,\mu\ge0$ not both zero, and
the opposite nappe contains those with $\lambda,\mu\le0$.
\end{proof}

\subsection{From the inequalities to Computation~\ref{cc:D}}\label{III:sec:Dproof}
We use two facts of plane topology.

\begin{lemma}[Strip lemma]\label{III:strip}
Let $Z$ be a continuum in $\RR^2$, $c_1<c_2$, and suppose that $Z$ meets $\{u\le c_1\}$ and $\{u\ge c_2\}$. Then some
component of $Z\cap\{c_1\le u\le c_2\}$ meets both lines $\{u=c_1\}$ and $\{u=c_2\}$.
\end{lemma}

\begin{proof}
Put $Z'=Z\cap\{c_1\le u\le c_2\}$ and $A_i=Z\cap\{u=c_i\}$; they are compact, and $A_1$, $A_2$ are nonempty since $Z$ is
connected. If no component of $Z'$ meets both, then, since components and quasi-components of a compact Hausdorff
space coincide and $A_1$, $A_2$ are compact, there is a decomposition $Z'=X_1\sqcup X_2$ into closed sets with
$A_i\subset X_i$ \cite{engelking}. Then
$\bigl(X_1\cup(Z\cap\{u\le c_1\})\bigr)$ and $\bigl(X_2\cup(Z\cap\{u\ge c_2\})\bigr)$ are disjoint nonempty closed sets
with union $Z$, which is impossible.
\end{proof}

\begin{lemma}\label{III:graphcut}
Let $D=[-\alpha,\alpha]\times[-H,H]$, $g\colon[-H,H]\to(-\alpha,\alpha)$ continuous and $\gamma$ its graph
$\{(g(v),v)\}$. A connected set $Z\subset D$ meeting $\{u=-\alpha\}$ and $\{u=\alpha\}$ meets $\gamma$.
\end{lemma}

\begin{proof}
$D\setminus\gamma$ is the union of the disjoint relatively open sets $\{u<g(v)\}$ and $\{u>g(v)\}$, and $Z$ would meet
both.
\end{proof}

\begin{proof}[Proof of Computation~\ref{cc:D}]
\emph{Step 1: $R$ and $G$ on $B$.} By \ref{III:D1}, every $w\in B$ lies in $N_R$ and has a downward crossing at a
positive time, so $w\notin\Gamma$ and $R(w)=P(w)\in N_L$ (Section~\ref{III:sec:field}). Thus $G=S\circ R$ maps $B$
continuously into $N_R$.

\emph{Step 2: long backward orbits lie in $\Lam$.} Put $W_0:=B$ and $W_k:=B\cap G(W_{k-1})$; these are compact and
decreasing. If $z\in W_k$, then $z=G^k(z_k)$ with $z_k,G(z_k),\dots,G^{k-1}(z_k)\in B$; since $R$ commutes with $S$ and
$S^2=\id$, $z=S^kR^k(z_k)=R^k(S^kz_k)$ with $S^kz_k\in N$, so $z\in R^k(N)$. Hence
$\bigcap_kW_k\subset\bigcap_kR^k(N)=\Lam$.

\emph{Step 3: a continuum in $\Lam$ across $B$.} We show that each $W_k$ contains a continuum $C_k$ meeting $E_-$ and
$E_+$. For $k=0$ take $C_0=\{v=0\}\cap B$. Given $C_{k-1}$, the set $G(C_{k-1})$ is a continuum; by \ref{III:D2} it
lies in $\{|v|<b\}$ and meets $\{u>\frac32a\}$ (images of points of $E_-$) and $\{u<-\frac32a\}$ (images of points of
$E_+$). By Lemma~\ref{III:strip} a component $C_k$ of $G(C_{k-1})\cap\{|u|\le a\}$ meets $E_-$ and $E_+$; it lies in
$B\cap G(W_{k-1})=W_k$. The nonempty compact subsets of $B$ form a compact space under the Hausdorff metric, in which
continua form a closed set; a limit $C$ of a subsequence of $(C_k)$ is a continuum that meets $E_\pm$ and lies in every
$W_m$ (the $W_k$ decrease and are closed). So $C\subset\Lam\cap B$. Applying Lemma~\ref{III:strip} to $C$ and the
strip $\{s^j_{\mathrm{lo}}\le u\le s^j_{\mathrm{hi}}\}$ gives a continuum $K_j\subset C$ in that strip meeting both
of its lines. Its $u$-projection is $[s^j_{\mathrm{lo}},s^j_{\mathrm{hi}}]$, so $K_j$ meets every $B_i$ of \ref{III:D3}.

\emph{Step 4: fifteen returns.} Let $z\in K_j$, $z\in B_i$. The $k$-th downward crossing $P^k(z)$ lies in $Y_{i,k}$,
for $k\le15$. Since $Y_{i,k}\subset N$ and every $P^k(z)$ with $k\le14$ has a further downward crossing,
$P^k(z)\in N\setminus\Gamma$ and $R^k(z)=P^k(z)$ for $k\le15$. Put $\sigma_j:=R^{14}(K_j)$. By \ref{III:D3},
$\sigma_j\subset N\cap\{y<x\}=N_R$; $\sigma_j\cap\Gamma=\emptyset$; and $\sigma_j\subset\Lam$, since
$K_j\subset\Lam$ and $R(\Lam\setminus\Gamma)\subset\Lam$ (if $w=R^n(w_n)$ with $w_n\in N$ for all $n$, then
$R(w)=R^{n+1}(w_n)$, and $R(w)\in N$). The map $P$ is continuous near every point with a transversal crossing, so
$R(\sigma_j)=P^{15}(K_j)$ is a continuum, contained in $\bigcup_iY_{i,15}$ and meeting every $Y_{i,15}$.

\emph{Step 5: a continuum across $D_j$.} By \ref{III:D6}, $R(\sigma_j)$ meets $\{u<-\alpha\}$ and $\{u>\alpha\}$
(coordinates of $D_j$). By Lemma~\ref{III:strip} a component $Z_j$ of $R(\sigma_j)\cap\{|u|\le\alpha\}$ meets
$\{u=\pm\alpha\}$. Each point of $Z_j$ lies in a box $Y_{i,15}$ that meets $\{|u|\le\alpha\}$, hence in $\{|v|<H\}$ by
\ref{III:D6}. So $Z_j\subset D_j$ and $Z_j$ joins the edges $\{u=-\alpha\}$ and $\{u=\alpha\}$ of $D_j$.

\emph{Step 6: the leaf of $h_{j+1}$ in $D_j$.} Let $w\in D_j$ and let $Q$ be a piece of \ref{III:D4} containing $w$.
By \ref{III:D4}, $w\in N$ has a transversal downward crossing $P(w)\in[P](Q)\subset N$, so $w\notin\Gamma$, $R(w)=P(w)$
and $DR(w)=DP(w)\in[DP](Q)$. Let $r'$ be a cell of $N$ containing $R(w)$; it meets $[P](Q)$. By
Proposition~\ref{II:foliation}(b), $DR(w)L(w)=L(R(w))$, and by Proposition~\ref{II:foliation}(d), $L(R(w))$ does not lie
in $\interior C_{r'}$. By Lemma~\ref{III:D4cone}, $DR(w)$ maps $K\setminus\{0\}$ into $\interior C_{r'}$. Hence
$L(w)\cap K=\{0\}$:
\begin{equation}\label{III:eq:leafslope}
  \text{every tangent vector } uf_u+vf_s\neq0 \text{ of } \cF \text{ at a point of } D_j \text{ has } |u|<\kappa|v| .
\end{equation}
Let $\ell$ be the leaf of $\cF$ through $h_{j+1}=(u_h,v_h)$, $|u_h|,|v_h|\le r_h$ by \ref{III:D4}. Let $I\subset[-H,H]$
be the largest interval containing $v_h$ on which there is a $C^1$ function $g$ with $g(v_h)=u_h$, graph in $\ell$ and
$|g|\le\alpha$ (such a $g$ is unique where defined: by \eqref{III:eq:leafslope} the plaques of a foliation chart in
$D_j$ are graphs over $v$). By \eqref{III:eq:leafslope}, $|g'|<\kappa$ on $I$, so
$|g(v)|\le r_h+\kappa(|v|+r_h)<\alpha$ by \ref{III:D5}. The interval $I$ is closed: at an endpoint $v^*$ of its
closure, $g$ has a limit $u^*$ (it is Lipschitz), the point $(u^*,v^*)$ lies in $D_j\subset O$, and in a $C^1$
foliation chart at it (Proposition~\ref{II:foliation}(a)) the graph of $g$ near $v^*$ lies in one plaque
(Lemma~\ref{II:plaque}), which is closed
in the chart and contains $(u^*,v^*)$; so the point is on $\ell$, and by \eqref{III:eq:leafslope} the plaque is a
$C^1$ graph over $v$ near $v^*$, which extends $g$ to $v^*$. If $v^*\in I$ with $|v^*|<H$, the same chart extends $g$
beyond $v^*$, since $|g(v^*)|<\alpha$ and $D_j\subset\interior N\subset O$. So $I=[-H,H]$, and the graph $\gamma_j$ of
$g$ is a $C^1$ arc of $\ell$ in $D_j\cap\{|u|<\alpha\}$ from $\{v=-H\}$ to $\{v=H\}$. It lies in $N$ and is connected in
$\ell$, so it lies in the leaf of $N$ through $h_{j+1}$, which is the leaf of $N_L$ through $h_{j+1}$ because $N_L$ is
open and closed in $N$.

\emph{Step 7.} By Lemma~\ref{III:graphcut}, $Z_j$ meets $\gamma_j$: there is $q\in\sigma_j$ with $R(q)\in\gamma_j$. By
Step~4, $q\in\Lam\cap N_R$ and $q\notin\Gamma$, and $R(q)$ lies on the leaf of $N_L$ through $h_{j+1}$.
\end{proof}

\subsection{Controls}\label{III:sec:Dctrl}
Each must fail, at the place stated; all do, on both engines.
\begin{center}\small
\begin{tabular}{ll}
  variant & fails at\\\hline
  $B$ with $a=1$ & $B\not\subset N_R$\\
  side of $P(B)$ asserted to be $\{y<x\}$ & the side of $P(B)$\\
  covering with factor $2.5$ in place of $\frac32$ & covering at $E_+$\\
  cone condition with factor $5$ & cone condition\\
  chain started with the wrong side & side at step $1$\\
  second chain check with the wrong side & side at step $1$\\
  chain boxes moved onto $\{y=x\}$ (second cell test) & every box rejected\\
  $C^1$ map of a box meeting $\Gamma$ & integration error\\
  $D_9$ with $\alpha=10^{-1}$ & $D_9\not\subset\interior N$\\
  \ref{III:D4} with $\kappa=0$ & image vector of undetermined direction\\
  \ref{III:D4} with every sector rotated by $10^\circ$ & angle $[5.92,6.95]^\circ$ not in the open sector\\
  \ref{III:D6} with $H=10^{-3}$, each $j$ & no box crosses $D_j$\\
  \ref{III:D6} for boxes centred near $h_2$ and at $t^+$ & no box crosses
\end{tabular}
\end{center}
The factor $2.5$ exceeds the expansion $2.17$ of $G$ near $\tilde p$; the box meeting $\Gamma$ has half-width $10^{-3}$. The
Krawczyk test also has two controls (a shifted box, the wrong itinerary), which fail. The last two controls of the
table fail only because no chain box comes near those points; they show that the crossing test is not vacuous, not
that it is sharp.

\subsection{Programs and logs}\label{III:sec:Dfiles}
Directory \code{certificates/d_statement/}: \code{capd_dcert.cpp}, \code{dcert_cone.py}, \code{dcert_chain_check.py},
\code{tucker_cone.py} (reading of \code{ResultFile} and the cell test), the parameter file \code{dcert_params.txt}, and
\code{run_dcert.sh} (argument \code{main} or \code{alt}; it builds the program and runs all $30$ stages and controls).
Logs: \code{logs/dcert_main_*.log}, \code{logs/dcert_alt_*.log} and the summaries \code{logs/run_dcert_main.log},
\code{logs/run_dcert_alt.log}. A full run takes $370$\,s (main) and $483$\,s (alternative) on one core.

\section{The centre curve and Computations (A1)--(A4)}\label{sec:cert-A}

\subsection{The centre curve}\label{III:sec:curve}
The file \code{certificates/h0/centre_curve.txt} (SHA-256 \code{b5ef4d60853c887cb7255994b0d79b4294e0518f26beb1b52001e017be03edf1})
lists the $111$ coefficients, integers over $2^{44}$, of a uniform cubic B-spline $Y$ with knots $-11/2+i/8$,
$0\le i\le108$; so $Y$ is $C^2$ on $[-11/2,8]$ and a cubic polynomial with dyadic coefficients on each of the $108$
knot intervals. The program \code{centre_curve.py} evaluates $Y$ and $Y'$ exactly in rationals and gives, for a
rational interval $I$, a rational interval containing $Y(I)$ (the exact range where $Y$ is monotone on a piece, a
mean-value bound otherwise) and the exact range of $Y'$ over $I$ (a quadratic on each piece: ends and vertex). The $x$-range of $N_R$ is
$[-171/32,499/64]\subset[-11/2,8]$. How $Y$ was chosen does not matter for what follows; it was fitted to $\Lam\cap N_R$.

\subsection{Computation (A1)}\label{III:sec:A1}
Program \code{a1_cert.py} (exact rationals; the cone slopes \eqref{III:eq:slopes} as mpmath intervals at $40$ digits,
compared through their rational endpoints). For each of the $7259$ cells $r$ of $N_R$, with $x$-range $J_r$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $s(b_r)<\min_{J_r}Y'$ and $\max_{J_r}Y'<s(a_r)$, so $(1,Y'(x))\in\interior C_r$ for $x\in J_r$. The program
  records a lower bound $m_r$ (rounded down) for $\min\{\min_{J_r}Y'-s(b_r),\ s(a_r)-\max_{J_r}Y'\}$ and writes
  $L_r$, an upper bound of $1/m_r$ rounded up, to \code{L_r.txt}. All $7259$ cells pass; the smallest $m_r$ is
  $0.0688305$, so $\max_rL_r\le14.528442$. The file written is byte-identical to \code{certificates/h0/L_r.txt}
  (SHA-256 \code{d35df6abe7a63bdddd7af90018cb6c30d77def2124f1e1617bf2057fcc8eb5a7}).
\item The curve $\bar X_R$ over $[x_a',x_b']$ is covered by dyadic pieces $I$, and each box $I\times Y(I)$ (rational enclosure)
  passes the cell test for $N_R$. The interval $[x_a',x_b']$ was grown from the middle until a piece of length $2^{-14}$
  fails at each end.
\end{enumerate}

\emph{Deduction.} (i) gives the first assertion of Computation~\ref{cc:A1}. For the second, let $(\dd x,\dd\eta)$ be a
tangent vector at a point of $r$ with $x\in J_r$, so $\dd y=\dd\eta+Y'(x)\dd x$. If $|\dd\eta|\le|\dd x|/L_r$ and
$\dd x\neq0$, then $|\dd y/\dd x-Y'(x)|\le1/L_r<m_r$, and by (i) and \eqref{III:eq:slopes} the vector lies in
$\interior C_r$. So a non-zero vector outside $\interior C_r$ has $|\dd x|<L_r|\dd\eta|$ (if $\dd x=0$ then
$\dd\eta\neq0$). (ii) gives $\bar X_R\subset N_R$.

\emph{Controls.} $Y'+\frac12$ in place of $Y'$ fails on all $7259$ cells; the sector of the cell with the smallest
angular margin, narrowed to its centre $\pm0.01^\circ$, fails; $Y+\frac12$ on the middle piece is not in $N_R$; and a
point box at a grid vertex common to four cells meets all four, so that the cell list does not lose cells on grid
lines. The run \code{run_a1.sh} takes $23$\,s.

\subsection{Computation (A2)}\label{III:sec:A2}
We take $\delta=m=2^{-16}$, and let $W$ be the open interval of $x$ with ends $w_0=28999/10000$ and
$w_1=29001/10000$; the window of Computation~\ref{cc:A3}, which contains the point of $\bar X_R\cap\Gamma$, lies
in $W$. Write $\bar X_R(s)=(s,Y(s))$. Since $R$ commutes with $S$,
\[
  R(\bar X_L\setminus\Gamma)\cap N_R=S\bigl(R(\bar X_R\setminus\Gamma)\cap N_L\bigr);
\]
so the points $w$
of Computation~\ref{cc:A2} are $t^-$ and the points $R(\bar X_R(s))$ with $\bar X_R(s)\notin\Gamma$, reduced to $N_R$ by
$S$ when they lie in $N_L$. All tests below are in exact rationals, with CAPD for the maps.

\emph{The box test.} Given a closed box $[x_0,x_1]\times[\eta_{\mathrm{lo}},\eta_{\mathrm{hi}}]$ in the coordinates
$(x,\eta)$ that contains $w$, put $E=\max(|\eta_{\mathrm{lo}}|,|\eta_{\mathrm{hi}}|)$ and, for a number $L$,
\[
  \mathrm{Reg}(L):=\{(x,Y(x)+\eta):\ x\in[x_0-LE-\delta,\,x_1+LE+\delta],\ \eta\in[\min(0,\eta_{\mathrm{lo}})-\delta,\,\max(0,\eta_{\mathrm{hi}})+\delta]\}.
\]
For any $L'\le L$, the enlarged box $B^\delta_{L'}(w)$ of Computation~\ref{cc:A2} lies in $\mathrm{Reg}(L)$. $\mathrm{Reg}(L)$ is covered by columns
$[k,k+1]2^{-10}\times(\text{$\eta$-range rounded outward to }2^{-12})$, each turned into a box in $(x,y)$ by the rational
enclosure of $Y$; every column must pass the cell test for $N_R$, so $\mathrm{Reg}(L)\subset N_R$. With a bound $\bar L(r)$
per cell, $L$ is iterated from the largest $\bar L(r)$ over the cells met by the box until $L\ge\bar L(r)$ for every cell
$r$ met by the columns; finally the $x$-range of $\mathrm{Reg}(L)$ must lie in $[x_a'+m,x_b'-m]$. The box passes if all
this succeeds.

\emph{Bulk} (programs \code{a2_bulk.py}, \code{a2_c0map.cpp}; $\bar L(r)=L_r$). $[x_a',x_b']\setminus W$ is cut into
pieces on the grid $2^{-10}$ and the ends of $W$, bisected on failure down to depth $40$. For a piece $I$, CAPD
encloses $P(I\times Y(I))$ (with the rational enclosure of $Y(I)$, rounded outward to doubles) in a box; the box must lie in $\{y<x\}$ or in
$\{y>x\}$, and in the second case it is replaced by its image under $S$; then it must pass the box test. Main engine:
$19738$ pieces pass, none is given up, and the program checks in rationals that they tile
$[x_a',x_b']\setminus W$; the largest $L$ used is $14.2142$ and the smallest $x$-margin $0.0040$. Alternative engine:
$19786$ pieces, the same bounds. Every piece that passes has a transversal image, so it does not meet $\Gamma$. Control:
every certified image box is tested again with $10L$ in place of $L$, and the run requires that some fail; $300$
(main) and $302$ (alternative) do.

\emph{Window} (programs \code{a2_window.py}, \code{a2_c1map.cpp}; $\bar L(r)=L_{\mathrm{pb}}(r)$). Let
$A_0$, $A_1$ be the CAPD boxes of $P(\bar X_R(w_0))$, $P(\bar X_R(w_1))$, each
reduced to $\{y<x\}$ by $S$ if needed, and let $T$ be the main CAPD box of $h_1=t^-$ (Section~\ref{III:sec:hits}),
widened by $10^{-13}$. For a slope interval $\sigma$, the \emph{wedge} from side $i$ is the union over the columns
$X_k=[k,k+1]2^{-10}$ meeting the hull of the $x$-ranges of $A_i$ and $T$ of the boxes
$X_k\times\bigl((\eta(A_i)+\sigma(X_k-x(A_i)))\cap(\eta(T)+\sigma(X_k-x(T)))\bigr)$. The program finds
$\sigma^*=[-0.112500737,0.102315424]$ such that every cell met by a wedge column (rounded outward to $2^{-12}$ in
$\eta$) is a cell of $N_R$ and its cone slopes minus $Y'(X_k)$ lie in $\sigma^*$. For each cell $r$ of $N_R$ that a
box test meets, the bounding box of $r$ is cut into $4\times4$ pieces $Q$ with shared endpoints (into $8\times8$, and then
$16\times16$, if the bound below cannot be certified on one of them) and CAPD gives $[P](Q)$ and $[DP](Q)$.
For a cell $r'$ meeting $[P](Q)$, with cone slopes $s_1,s_2$ in the coordinates $(x,y)$ and a vector $v=(t,Y't+1)$ (so
$\dd x=t$, $\dd\eta=1$), $DP\,v\in\interior C_{r'}$ if and only if $(\alpha_1t+\beta_1)(\alpha_2t+\beta_2)<0$, where
$\alpha_i$, $\beta_i$ are affine in the entries of $DP$ and in $Y'$. If $\alpha_1\alpha_2<0$ is certified, then every
$v$ with $DP\,v\notin\interior C_{r'}$ has $|t|\le\max_i|\beta_i/\alpha_i|$. The program sets
$L_{\mathrm{pb}}(r):=(1+2^{-20})$ times the largest interval upper bound of $|\beta_i/\alpha_i|$ over $Q$, $r'$, $i$; so
for every $z\in r$, every cell $r'\ni P(z)$ and every non-zero $v=(\dd x,\dd\eta)$ with $DP(z)v\notin\interior C_{r'}$,
$|\dd x|<L_{\mathrm{pb}}(r)|\dd\eta|$. (No inverse of $[DP](Q)$ is needed; $\det DP$ is about $10^{-10}$ there.) All
$2407$ wedge columns, as boxes, and the box $T$ pass the box test. Main engine: $L_{\mathrm{pb}}$ on $617$ cells, in
$[1.628,2.452]$, smallest $x$-margin $0.1027$. Alternative engine: $626$ cells, largest $2.879$; it was run with $T$
from the main and, separately, from the alternative engine's own box of $h_1$, with the same result. Control: the
columns are tested again with $10L_{\mathrm{pb}}$, and the run requires a failure; it occurs at the $53$rd (main) and
$44$th (alternative) column, where the region leaves $N_R$.

\emph{Containment} (program \code{a2_wedge_desc.py}, exact rationals). With $\sigma_0$ the hull over all $7259$ cells
of $N_R$ of (cone slopes $-Y'$ over the cell's $x$-range), $\sigma_0=[-0.371046850,0.386754624]$, and $\sigma_{k+1}$
the hull of the same quantities over the cells of $N_R$ that meet the column cover of the wedge with slopes
$\sigma_k$, the program finds $\sigma_1=\sigma_2=\sigma^*$ on both sides. Control: $\sigma^*$ shrunk by $1\%$ does not
contain the limit.

\begin{proof}[Proof of Computation~\ref{cc:A2}]
Let $w$ be as in the statement. If $w=t^-$, it lies in $T$, which passes the window box test. If $w$ comes from
$\bar X_R(s)$ with $s\notin W$, it lies in the (reduced) image box of a bulk piece, which passes the box test with
$\bar L=L_r$; this is case (i) of the statement. It remains to treat $s\in W$, $\bar X_R(s)\notin\Gamma$.

By Computation~\ref{cc:A3} (Section~\ref{III:sec:A3}), $\bar X_R\cap\Gamma=\{\bar X_R(s_\Gamma)\}$ with $s_\Gamma\in W$.
Consider the half-window $J_0=[w_0,s_\Gamma)$ (the other is symmetric) and the arc $\omega:=R(\bar X_R(J_0))$, reduced
by $S$ when on $\{y>x\}$. Since $J_0$ is connected, $R$ is continuous on $\bar X_R(J_0)$, $R(N\setminus\Gamma)\subset N$
and $N_R$, $N_L$ are disjoint and closed, the arc lies entirely on one side, and after reduction $\omega\subset N_R$
starts at a point of $A_0$. It is a $C^1$ arc with tangent $DR\,(1,Y')$; by Computation~\ref{cc:A1}, $(1,Y')$ lies
in $\interior C_r$ for the cells $r$ containing the point, and by Theorem~\ref{imp:T1}(iv) its image lies in $C_k$ for
every cell $C_k$ containing the image point (the sectors are the same for $S$-related cells). All sectors have angles
in $[-1.51^\circ,53.35^\circ]$, so they contain no vector with $\dd x=0$; hence $\omega$ is a graph $\eta=\varphi(x)$
over an interval, with $\varphi'(x)\in(\text{cone slopes of }c)-Y'(x)$ for every cell $c\ni(x,\varphi(x))$. By
Proposition~\ref{II:pointform}, as $s\to s_\Gamma$ the points $R(\bar X_R(s))$ accumulate only at $t^-$ or $t^+=St^-$, and
they do accumulate, since $N$ is compact; so the reduced arc $\omega\subset N_R$ accumulates only at $t^-$, as $t^+\in N_L$. So $\omega$
is the graph of $\varphi$ over the interval between $x(\bar w)$, $\bar w\in A_0$, and $x(t^-)$.

Now $\varphi'\in\sigma_0$ everywhere, so integrating from both ends, $\omega$ lies in the wedge with slopes $\sigma_0$
(from the box $A_0$ and the box $T$). If $\omega$ lies in the wedge with slopes $\sigma_k$, each point of $\omega$ lies in
a cell of $N_R$ meeting its column cover, so $\varphi'\in\sigma_{k+1}$ and $\omega$ lies in the wedge with slopes
$\sigma_{k+1}$. Hence $\omega$ lies in the wedge with slopes $\sigma^*$, that is, in the union of the certified
columns. So $w$ lies in a column box that passes the box test with $\bar L=L_{\mathrm{pb}}$, which gives
case (ii) of the statement: $L\ge L_{\mathrm{pb}}(r)$ for every cell $r$ met by $B^\delta_L(w)$, and for $z\in r$,
$R(z)=P(z)$ (Section~\ref{III:sec:field}; $r\cap\Gamma=\emptyset$ since $P$ is defined on $r$).

The statement for $N_L$ is the image of this one under $S$: $R$ commutes with $S$, $S$ maps the cells of $N_R$ to those
of $N_L$ with the same sectors, and $\bar X_L=S\bar X_R$.
\end{proof}

\subsection{Computation (A3)}\label{III:sec:A3}
We use Tucker's eigen-coordinates at the origin, $x=x_1+x_2$, $y=K_2x_1+K_3x_2$, $z=x_3$, in which
\[
  \dot x_1=\lambda_ux_1-cxz,\qquad \dot x_2=\lambda_{ss}x_2+cxz,\qquad \dot x_3=xy-\beta x_3,\qquad c=10/\sqrt{1201}
\]
(checked exactly with SymPy), and $Q:=[-e,e]^2\times[-1,1]$, $e=1/100$.

\emph{(a) The block} (program \code{a3_block.py}, mpmath intervals at $120$ bits, faces cut into $6\times6$ and $Q$
into $6^3$ boxes). $\pm\dot x_1\ge0.1125$ on $\{x_1=\pm e\}$; $\mp\dot x_2\ge0.2225$ on $\{x_2=\pm e\}$;
$\mp\dot x_3\ge2.666$ on $\{x_3=\pm1\}$; and with $V=\operatorname{diag}(1,-1/4,-1/100)$, $VM+M^{\mathsf T}V$ has all
Gershgorin lower bounds $\ge0.0455$ for every $M$ in the interval hull of $Df$ over each of the $6^3$ boxes. Since
positive definiteness of $VM+M^{\mathsf T}V$ is a convex condition on $M$, it holds on the convex hull of $Df(Q)$.

\begin{lemma}\label{III:A3block}
The set of points of $Q$ whose forward orbit stays in $Q$ is the graph $x_1=\psi(x_2,x_3)$ of a function with
$|\psi(x_2,x_3)-\psi(x_2',x_3')|^2\le\frac14(x_2-x_2')^2+\frac1{100}(x_3-x_3')^2$ and $|\psi(x_2,x_3)|\le|x_2|/2$.
These points tend to $0$. Every other point of $Q$ leaves $Q$ through $\{|x_1|=e\}$.
\end{lemma}

\begin{proof}
For two orbits in $Q$, $d=\flow^tp-\flow^tq$ satisfies $\dot d=M(t)d$ with $M(t)$ in the convex hull of $Df(Q)$, so
$\frac{\dd}{\dd t}d^{\mathsf T}Vd\ge m|d|^2$, $m=0.0455$. If both orbits stay in $Q$ and $d\neq0$, then
$d^{\mathsf T}Vd<0$ at $t=0$: otherwise $d^{\mathsf T}Vd\ge0$ grows at least like $e^{mt}$, since $|d|^2\ge d_1^2\ge
d^{\mathsf T}Vd$, against boundedness. On a segment $\{|x_1|\le e\}\times\{(x_2,x_3)\}$ the endpoints leave $Q$ at once
and the faces $\{|x_2|=e\}$, $\{|x_3|=1\}$ are strict entrance faces; by Wa\.zewski's principle some point of the
segment stays in $Q$, and two such points would have $d=(d_1,0,0)$, $d^{\mathsf T}Vd=d_1^2\ge0$; so exactly one stays.
This gives $\psi$ and the Lipschitz bound. The axis $\{x_1=x_2=0\}$ is invariant ($x=0$ there) with
$\dot x_3=-\beta x_3$, so $\psi(0,x_3)=0$ and $|\psi(x_2,x_3)|\le|x_2|/2$. For a staying point $p$ and $q=0$,
$d^{\mathsf T}Vd$ is increasing and bounded, so $\int_0^\infty|\flow^tp|^2\dd t<\infty$; $\flow^tp$ is uniformly
continuous, so it tends to $0$. A point off the graph leaves $Q$, and only through the exit faces $\{|x_1|=e\}$.
\end{proof}

\emph{(b) The window} (programs \code{a3_window_prep.py}, \code{a3_window.cpp}). $W_3:=[\tilde s-2^{-23},\tilde s+2^{-23}]$,
$\tilde s=12754359902783/2^{42}$, cut into $256$ dyadic pieces, each with the rational enclosure of $Y$ and the exact range of $Y'$. CAPD $C^1$
(orders $20$ and $30$) maps each box $(\text{piece})\times Y(\text{piece})\times\{27\}$ to its first downward crossing of
$\{z=1\}$ and checks: (P0) $xy-72<0$ at the start; (P1) the hit lies in the top face of $Q$, with $|x_1|\le0.00724$,
$|x_2|\le1.02\cdot10^{-4}$; (P2) along $\bar X_R$, with $(\dd x_1/\dd s,\dd x_2/\dd s)$ enclosed from $[DP]\,(1,Y',0)$
on the piece, $\dd x_1/\dd s-\frac12|\dd x_2/\dd s|>0$ (the smallest ratio $(\dd x_1/\dd s)/|\dd x_2/\dd s|$ is
$108.6$; $\dd x_1/\dd s\approx6.067\cdot10^4$, $\dd x_2/\dd s\approx558.4$); (P3) $z<27$ or $\dot z<0$ on each of $400$
time pieces of the $C^0$ solution, with shared endpoints covering $[0,T]$, $T$ the upper end of the enclosure of the
hitting time, so there is no crossing of $\Sec$ in between; (P4) $x_1+\frac12|x_2|<0$ at $s=\tilde s-2^{-23}$ and
$x_1-\frac12|x_2|>0$ at $s=\tilde s+2^{-23}$.

\emph{(c) The rest of the curve} (programs \code{a3_cover_curve.py}, \code{a3_cover.cpp}). $[x_a',x_b']\setminus W_3$ is
covered by dyadic pieces ($868$ at order $20$, $1104$ at order $30$, bisected where CAPD fails), checked in rationals to
abut exactly; each box starts with $xy-72<0$ and has a first downward crossing of $\Sec$, at return time $\ge0.548$.
The verdict is taken from the last run of \code{a3_cover} over the whole cover, which must exit with status $0$, report
the full number of pieces with none failed, and end \code{CERTIFIED}; its summary lines are copied into the log.

\emph{(d) The exit faces} (program \code{a3_cover.cpp}). The faces $\{x_1=\pm e,\ |x_2|\le e,\ |x_3|\le1\}$, with
$e$ the interval enclosure of $1/100$, in $64\times64$ boxes (intervals $e\cdot[a,b]$ with dyadic $a$, $b$, so that
neighbouring boxes overlap): every box has a downward crossing of $\Sec$ (return times $\le0.961$), at both orders.

\begin{proof}[Proof of Computation~\ref{cc:A3}]
By (b) and the transversality of the hit ($\dot x_3\le-2.666$ on the top face), the hit point $(x_1(s),x_2(s))$ of
$\bar X_R(s)$, $s\in W_3$, depends continuously on $s$. Put $F(s):=x_1(s)-\psi(x_2(s),1)$. By (P4) and
$|\psi(x_2,1)|\le|x_2|/2$, $F<0$ at the left end and $F>0$ at the right end of $W_3$. For $s<s'$ in $W_3$, by (P2) and
the Lipschitz bound,
\[
  F(s')-F(s)\ge x_1(s')-x_1(s)-\tfrac12|x_2(s')-x_2(s)|\ge\int_s^{s'}\bigl(\dd x_1/\dd s-\tfrac12|\dd x_2/\dd s|\bigr)\,\dd s>0,
\]
since $x_1$, $x_2$ are $C^1$ in $s$ (the hit is transversal). So $F$ has exactly one zero
$s_\Gamma$. By (P3) and Lemma~\ref{III:A3block}, the orbit of $\bar X_R(s_\Gamma)$ has no downward crossing of $\Sec$
before the top face, then stays in $Q\subset\{z\le1\}$ and tends to $0$: $\bar X_R(s_\Gamma)\in\Gamma$ (it lies in $N$
by Computation~\ref{cc:A1}). Every other point of $\bar X_R(W_3)$ leaves $Q$ through $\{|x_1|=e\}$ and then, by (d),
has a downward crossing of $\Sec$; every point of $\bar X_R\setminus\bar X_R(W_3)$ has one by (c). Points with a
downward crossing at a positive time are not in $\Gamma$.
\end{proof}

\emph{In $N$.} As a check of Theorem~\ref{imp:T1}(ii) on these crossings, the run \code{run_a3_inN.sh} repeats (c) at
order $20$ with the cell test for $N$ on every return box ($10809$ pieces, all in $N$), and (d) on the parts
$\{x_3\ge-1/4\}$ of the faces ($2560$ boxes each, all in $N$). Orbits from the top face cannot reach $\{x_3<-1/4\}$
inside $Q$: there $\dot x_3=xy+\frac23\ge0.66597>0$ on $\{x_3=-1/4\}\cap Q$ (program \code{a3_x3bound.py}). On the
whole face $\{x_1=e\}$ the test fails, for the $22272$ boxes of side $1/128$ in the rows $x_3\in[-1,-41/128]$ and for
no other box, as it should (the control of this check). This check is not used in the proof above.

\emph{Controls.} The block test with $V=\operatorname{diag}(1,+1/4,+1/100)$ fails (bound $-11.8$), and the sign test of
(a) on $\{x_1=e\}$ fails with $|x_3|\le40$ in place of $|x_3|\le1$; (P4) with the ends exchanged fails; the window shifted by
$10^{-3}$ fails (CAPD loses the set), and shifted by $2^{-22}$ (the adjacent window) fails at (P1), at piece $48$;
test (c) on the pieces of $W_3$ fails on $42$ of them; test (d) on the plane $\{x_1=0\}$ fails on $8$ boxes. The run
\code{run_a3.sh} takes $330$\,s on one core.

\subsection{Computation (A4)}\label{III:sec:A4}
In the coordinates of Section~\ref{III:sec:A3}, let $Q_4=[-\varepsilon,\varepsilon]^3$, $\varepsilon=1/100$,
$\kappa=1/2$, $K=\{x\in Q_4:\ x_1^2+x_3^2\le\kappa^2x_2^2\}$, $F_\pm=\{x_2=\pm\varepsilon,\ |x_1|,|x_3|\le\kappa\varepsilon\}$,
and $V_L:=x^2+y^2+(z-38)^2$. The programs \code{a4_cone.py} (mpmath intervals) and \code{a4_wss.cpp} (CAPD, both
engines) check:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $VM+M^{\mathsf T}V+10V$ is positive definite, Gershgorin bound $\ge4.578$, for every $M$ in the interval hull of
  $Df$ on each of $4^3$ boxes covering $Q_4$, with $V=\operatorname{diag}(1,-\kappa^2,1)$;
\item $-\dot x_2/x_2\ge22.82$ on $K\setminus\{x_2=0\}$;
\item $V_L\le233.3$ on every cell of $N$;
\item each face $F_\pm$, as $8\times8$ affine sets (each the hull of interval enclosures of its corners, so that
  neighbouring sets overlap), integrated backward over $[-0.34,0]$: $z\le14.63$ on each of $2000$ time pieces with shared
  endpoints covering $[-0.34,0]$, and $V_L\ge1651$ at time $-0.34$.
\end{enumerate}

\begin{proof}[Proof of Computation~\ref{cc:A4}]
(1) $\dot V_L=2(-10x^2-y^2-\beta z^2+38\beta z)$, negative outside the ellipsoid
$\{10x^2+y^2+\beta(z-19)^2\le361\beta\}$, on which
$V_L\le\max_z\bigl(\beta(361-(z-19)^2)+(z-38)^2\bigr)=23104/15<1541$ (take $x=0$; the maximum is at $z=38/5$). So $\{V_L>1541\}$ is invariant under the backward
flow. (2) For $x\in Q_4$, $f(x)=A(x)x$ with $A(x)=\int_0^1Df(\theta x)\dd\theta$ in the hull of $Df(Q_4)$; along the
backward flow $\frac{\dd}{\dd t}x^{\mathsf T}Vx=-x^{\mathsf T}(VA+A^{\mathsf T}V+10V)x+10\,x^{\mathsf T}Vx$, which is
negative on $\partial K\setminus\{0\}$, where $x^{\mathsf T}Vx=0$. So $K$ is invariant under the backward flow as long as
the orbit is in $Q_4$, and by (b) $|x_2|$ grows backward until the orbit leaves $Q_4$ through $F_+\cup F_-$. (3) A point
$p\in\Wss(0)\setminus\{0\}$ tends to $0$ tangent to the $x_2$-axis (the eigenvalue $\lambda_{ss}$ is the most negative), so
$\flow^{t_0}p\in K$ for large $t_0$, with its forward orbit in $Q_4$. By (2) its backward orbit stays in $Q_4$ until it
reaches a point of $F_\pm$, and by (d) and (1) from there backward $z<27$ until $V_L>1541$, and $V_L>1541$ afterwards.
So $\Wss(0)$ meets $\{z=27\}$ only where $V_L>1541$, and by (c) $\Wss(0)\cap\cl N=\emptyset$ ($N$ is closed).
\end{proof}

\emph{Controls.} (a) with $V=\operatorname{diag}(1,+\kappa^2,1)$ fails ($-8.96$), and with the cone around the weak
stable direction, $V=\operatorname{diag}(1,1,-\kappa^2)$, fails ($-35.7$); (d) with the threshold $z<7$ in place of
$z<27$ fails on all $64$ pieces of each face. The run \code{run_a4.sh} takes $24$\,s.

\subsection{Programs and logs}\label{III:sec:Afiles}
Directory \code{certificates/h0/}: the data \code{centre_curve.txt}, \code{L_r.txt}; \code{centre_curve.py},
\code{nr_cells.py} (the cells of $N_R$ and the cell test), \code{a1_cert.py} with \code{run_a1.sh}; in \code{a2cert/}
the programs \code{a2_c0map.cpp}, \code{a2_c1map.cpp}, \code{a2_bulk.py}, \code{a2_window.py}, \code{a2_wedge_desc.py}
and the scripts \code{run_a2_bulk.sh}, \code{run_a2_window.sh}, \code{run_a2_wedge_desc.sh}; \code{a3_block.py},
\code{a3_window_prep.py}, \code{a3_window_prep_lib.py}, \code{a3_window.cpp}, \code{a3_cover.cpp},
\code{a3_cover_inN.cpp}, \code{a3_cover_curve.py}, \code{a3_x3bound.py} with \code{run_a3.sh}, \code{run_a3_inN.sh};
\code{a4_cone.py}, \code{a4_wss.cpp} with \code{run_a4.sh}. Logs in \code{logs/}: \code{a1_cert.log};
\code{a2_bulk_main.log}, \code{a2_bulk_alt.log} ($1260$\,s and $1225$\,s on $6$ processes),
\code{a2_window_main.log}, \code{a2_window_alt.log}, \code{a2_window_alt_talt.log} ($688$, $759$ and $381$\,s on one
core), \code{a2_wedge_desc.log}; \code{a3/} and \code{a3_inN/} (with \code{a3_x3bound.log}); \code{a4/}.

\appendix

\section{The region \texorpdfstring{$N$}{N} lies in the basin of the attractor}\label{app:sec:basin}

Let $U$ be the region of Proposition~\ref{I:S1}. It is a compact neighbourhood of $\att$ with $\flow^t(U)\subset\interior U$
for $t>0$, and $\bigcap_{t\ge0}\flow^t(U)=\att$: the intersection lies in $\bigcap_{t\ge0}\flow^t(U_0)=\att$ since $U\subset
U_0$ (Theorem~\ref{imp:I1}(iii)), and contains the invariant set $\att\subset U$. Put
\[
  B_U:=\bigcup_{t\ge0}\flow^{-t}(\interior U),
\]
the set of points whose forward orbits enter $\interior U$; it is open. The sets $\flow^t(U)$ are compact and decrease to
$\att$, so for every $r>0$ some $\flow^{t_r}(U)$ lies in the $r$-neighbourhood of $\att$; hence every point of $B_U$ has
$\dist(\flow^tx,\att)\to0$. Conversely a point with $\dist(\flow^tx,\att)\to0$ enters the neighbourhood $\interior U$ of
$\att$. So $B_U$ is the topological basin of $\att$. It is invariant under the flow: if $\flow^tx\in\interior U$, then
$\flow^{s}x\in\flow^{s-t}(\interior U)\subset\interior U$ for $s\ge t$.

\begin{proposition}\label{app:basin}
$N\subset B_U$.
\end{proposition}

\begin{proof}
Put $K_m:=\cl R^m(N_m)$, a compact subset of $N$. By Lemma~\ref{II:closure}, $K_{m+1}\subset K_m$ and $K_m\subset
R^m(N_m)\cup\cH$. So
\[
  \bigcap_{m\ge0}K_m\subset\bigcap_{m\ge0}\bigl(R^m(N_m)\cup\cH\bigr)=\Lam\cup\cH=\Lam\subset\att\subset\interior U,
\]
by Lemma~\ref{II:hits}(c) and Theorem~\ref{imp:T1}(iii). Decreasing compact sets whose intersection lies in an open set
are eventually inside it, so $K_{m_0}\subset\interior U$ for some $m_0$. Let $x\in N$. If $x\in N_{m_0}$, then
$R^{m_0}x=\flow^tx$ for some $t\ge0$ and lies in $K_{m_0}\subset\interior U$, so $x\in B_U$. Otherwise $R^kx\in\Gamma$ for
some $k<m_0$, the forward orbit of $x$ tends to $0\in\att\subset\interior U$, and again $x\in B_U$.
\end{proof}

The proof uses from Theorem~\ref{imp:T1} only $R(N\setminus\Gamma)\subset N$ and $\Lam\subset\att$, through
Lemmas~\ref{II:return}, \ref{II:hits} and~\ref{II:closure} and Proposition~\ref{II:pointform}; none of these uses
Proposition~\ref{app:basin}. Since $B_U$ is open and $N$ compact, a neighbourhood of $N$ lies in $B_U$.

\section{The theorems on the flow near the attractor}\label{app:transplant}

The theorems of \cite{mpp}, \cite{appv}, \cite{am17}, \cite{ly} and \cite{ledyoung} quoted in Theorems~\ref{imp:I1} and~\ref{imp:AMW}--\ref{imp:I3}, and
the theorems of Oseledets, Pesin and Ruelle, are stated for $C^2$ flows or diffeomorphisms of compact boundaryless
manifolds, while the Lorenz field lives on $\RR^3$. We show that they hold for the Lorenz flow near $\att$, in the form in
which they are used. Item (i) of Theorem~\ref{imp:I1} is taken as stated for the Lorenz flow on $\RR^3$, as in
\cite[Section~2]{am17}; Lemma~\ref{lem:Kstar} uses only (i). Item (ii), and the statement used for (iv) that every
equilibrium in $\att$ has real eigenvalues, rest on \cite{mpp}, which is stated for flows on closed manifolds; they are
transplanted in Lemma~\ref{app:mpp}.

\subsection{The region}

Let $V\colon B(\att)\to[0,\infty)$ be the Lyapunov function of the proof of Proposition~\ref{I:S1}: a smooth proper
function on the basin $B(\att)$ of the asymptotically stable set $\att$ with $V^{-1}(0)=\att$ and $\nabla V\cdot f<0$ on
$B(\att)\setminus\att$, given by the theorem of Wilson \cite{wilson}. Asymptotic stability follows from
Lemma~\ref{lem:Kstar}, applied to any neighbourhood of $\att$, as in that proof; so the construction of $V$ uses only
Theorem~\ref{imp:I1}(i) (through Lemma~\ref{lem:Kstar}) and \cite{wilson}, and not the sets $U_0$, $U_0'$ or $K_*$. In this
appendix we fix $c_*>0$ and let $U:=\{V\le c_*\}$, which is compact since $V$ is proper. The sets $U_0$ and $U_0'$ constructed below
lie in $\interior U$, and the region of Proposition~\ref{I:S1} is a smaller sublevel set of $V$, chosen afterwards inside
$U_0$; so using $U$ here involves no circularity. It is a compact neighbourhood of $\att$ with
\begin{equation}\label{app:eq:U}
  \flow^t(U)\subset\interior U\ (t>0),\qquad\bigcap_{t\ge0}\flow^t(U)=\att .
\end{equation}
Indeed $\flow^t(U)\subset\{V<c_*\}\subset\interior U$ for $t>0$, since $V$ decreases strictly along orbits off $\att$; and
the intersection contains the invariant set $\att\subset U$ and lies in $\att$ because $\nabla V\cdot f<0$ off $\att$ and
$V^{-1}(0)=\att$: if $x\in\flow^t(U)$ for all $t\ge0$, then $t\mapsto V(\flow^{-t}x)$ is non-decreasing and bounded by
$c_*$, so it converges; the $\alpha$-limit set of $x$ is a nonempty
compact invariant set on which $V$ is constant, hence contained in $\att$, so the limit is $0$ and $V(x)=0$. As in
Appendix~\ref{app:sec:basin}, with this $U$ in place of the region of Proposition~\ref{I:S1}, the topological basin $B_U$ of
$\att$ equals $\bigcup_{n\in\NN}\flow^{-n}(\interior U)$.

\subsection{Compactifications}

A \emph{compactification} is a quadruple $(M,g,O_e,e)$: a compact boundaryless $3$-manifold $M$, a $C^2$ vector field $g$
on $M$ with flow $\psi^t$, an open set $O_e\supset U$ of $\RR^3$, and an open $C^\infty$ embedding $e\colon O_e\to M$ with
$e_*f=g$ on $e(O_e)$.

\begin{lemma}\label{app:compact}
For every compact set $K\subset\RR^3$ there is a compactification with $K\subset O_e$ and $g$ of class $C^\infty$.
\end{lemma}

\begin{proof}
Choose $R_0$ with $U\cup K$ inside the open ball $B_{R_0}$, a $C^\infty$ function $\chi\colon\RR^3\to[0,1]$ with $\chi=1$ on
$B_{2R_0}$ and support in $B_{3R_0}$, and $L>3R_0$. The field $\chi f$ is $C^\infty$ with support in $(-L,L)^3$, so it
induces a $C^\infty$ field $g$ on $M:=\RR^3/(2L\ZZ)^3$. Take $O_e:=B_{2R_0}$ and $e$ the restriction of the quotient map.
\end{proof}

\begin{lemma}[Identification]\label{app:ident}
Let $(M,g,O_e,e)$ be a compactification.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $e(\flow^tx)=\psi^t(ex)$ for $x\in U$ and $t\ge0$.
\item $\flow^s(\att)=\att$ for every $s\in\RR$, so $e\circ\flow^t=\psi^t\circ e$ on $\att$ for every $t\in\RR$.
\item $De(\flow^tx)\,D\flow^t(x)=D\psi^t(ex)\,De(x)$ for $x\in\interior U$ and $t\ge0$, and for $x\in\att$ and all $t$.
\item $e(\att)$ is an attracting set of $\psi$: $V_e:=e(\interior U)$ is open, $\cl\psi^t(V_e)\subset V_e$ for $t>0$, and
  $\bigcap_{t\ge0}\psi^t(V_e)=e(\att)$.
\item $e(\interior U)$ lies in the topological basin of $e(\att)$ for $\psi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $t\ge0$, $\flow^tx\in U\subset O_e$, so $t\mapsto e(\flow^tx)$ solves $\dot y=g(y)$ with initial value $ex$; by
uniqueness it is $\psi^t(ex)$. (ii) The sets $\flow^t(U)$ decrease in $t$ and $\flow^s$ is injective, so for $s\ge0$,
$\flow^s(\att)=\bigcap_{t\ge0}\flow^{s+t}(U)=\bigcap_{t\ge s}\flow^t(U)=\att$; hence also $\flow^{-s}(\att)=\att$, and (i)
extends to negative times on $\att$. (iii) For $t\ge0$ the identity (i) holds on the open set $\interior U$, so it can be
differentiated; over $\att$ it extends to $t<0$ by $D\flow^{-t}(x)=D\flow^t(\flow^{-t}x)^{-1}$ and the same for $\psi$.
(iv) $e(U)$ is compact and $\psi^t(e(U))=e(\flow^t(U))\subset e(\interior U)$ for $t>0$, which is open since $e$ is an open
embedding. So $\cl\psi^t(V_e)\subset\psi^t(e(U))\subset V_e$, and $\psi^t(e(U))\subset\psi^{t/2}(V_e)\subset\psi^{t/2}(e(U))$
gives $\bigcap_t\psi^t(V_e)=\bigcap_te(\flow^t(U))=e(\att)$. (v) The compact sets $\psi^t(e(U))$ decrease to $e(\att)$.
\end{proof}

\begin{lemma}[Singular hyperbolicity]\label{app:mpp}
Theorem~\ref{imp:I1}(ii) holds for the Lorenz flow on $\RR^3$, and every equilibrium in $\att$ has real eigenvalues.
\end{lemma}

\begin{proof}
We use the robust transitivity of $\att$ for $f$ \cite{tucker} in the form in which \cite[Section~2]{am17} recalls it
before applying \cite{mpp}, read for the flow on $\RR^3$ with a bounded isolating set: there is a bounded open set
$U_T\supset\att$ such that $\att$ is the set of points that have a full orbit inside $U_T$, and such that for every
$C^1$ vector field $Y$ on a neighbourhood of $\cl U_T$ that is $C^1$-close to $f$ on $\cl U_T$, the set $\Lambda_Y$ of
points that have a full $Y$-orbit inside $U_T$ is transitive and is neither an equilibrium nor a periodic orbit. Take a
compactification with $\cl U_T\subset O_e$ (Lemma~\ref{app:compact}). An orbit of $\psi$ that stays in $e(U_T)$ is the
image under $e$ of an orbit of $\flow$ that stays in $U_T$, by uniqueness of solutions as in the proof of
Lemma~\ref{app:ident}(i); so $e(\att)$ is the set of points that have a full $\psi$-orbit inside the open set $e(U_T)$. If
a $C^1$ vector field $Y$ on $M$ is $C^1$-close to $g$, then $e^*Y:=(De)^{-1}\,Y\circ e$ is $C^1$-close to $f$ on
$\cl U_T$, since $e$ is a $C^\infty$ embedding of a neighbourhood of the compact set $\cl U_T$; and the set of points
that have a full $Y$-orbit inside $e(U_T)$ is $e(\Lambda_{e^*Y})$, which is transitive and is neither an equilibrium nor
a periodic orbit. So $e(\att)$ is a robustly transitive isolated invariant set of the $C^\infty$ flow $\psi$ on the closed
$3$-manifold $M$, in the sense of \cite[Section~2]{am17}, and it contains the equilibrium $e(0)$. By \cite{mpp}, as
recalled in \cite[Section~2]{am17}, $e(\att)$ is a singular hyperbolic attractor or repeller of $\psi$, and its equilibria
have real eigenvalues.

It is not a repeller. Indeed $e(\att)$ is attracting for $\psi$ (Lemma~\ref{app:ident}(iv)); if it were also attracting
for the reversed flow, the first part of the proof of Lemma~\ref{lem:Kstar}, applied to $\psi$ and to the reversed flow
with a compact neighbourhood $V$ of $e(\att)$ inside both attracting open sets, would give a neighbourhood of $e(\att)$
whose points have their full orbits in $V$; such points lie in $e(\att)$, so $e(\att)$ would be open in $M$ and
$\att=e^{-1}(e(\att))$ open in $\RR^3$, which a nonempty compact set is not. So $e(\att)$ is singular hyperbolic for
$\psi$.
By Lemma~\ref{app:ident}(ii),(iii), $De^{-1}$ carries the splitting over $e(\att)$ to a continuous $D\flow^t$-invariant
splitting over $\att$, with the contraction, domination and area expansion of Theorem~\ref{imp:I1}(ii) and other
constants, since the Euclidean metric and the pull-back of a Riemannian metric of $M$ are uniformly equivalent on the
compact set $\att$; and at an equilibrium $p\in\att$, $Df(p)$ is conjugate to $Dg(e(p))$ by $De(p)$.
\end{proof}

\begin{lemma}[The hypotheses at $e(\att)$]\label{app:hyp}
$e(\att)$ is a singular hyperbolic attractor of the $C^\infty$ flow $\psi$ on the compact boundaryless manifold $M$, in the
sense of \cite[Definitions~1.1--1.3]{appv} and \cite[Section~2]{am17}, with the splitting $De(\Es\oplus\Ecu)$. The strong
stable foliation of $\psi$ given by \cite[Theorem~4.2]{am17} is $C^{1.278}$ on a neighbourhood of $e(\att)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{app:ident}(ii), $\psi$ on $e(\att)$ is conjugate by $e$ to $\flow$ on $\att$; so $e(\att)$ is transitive and
its only equilibrium is $e(0)$, where $Dg$ is conjugate to $Df(0)$, with the eigenvalues of Theorem~\ref{imp:I1}(iv). By
Lemma~\ref{app:ident}(iii), $De$ carries the splitting of Theorem~\ref{imp:I1}(ii) to a continuous $D\psi^t$-invariant
splitting over $e(\att)$; the contraction, domination and area expansion inequalities hold for it with other constants,
since a Riemannian metric on $M$ and the push-forward of the Euclidean metric are uniformly equivalent on the compact set
$e(U)$. With Lemma~\ref{app:ident}(iv), $e(\att)$ is a singular hyperbolic attractor.

For the smoothness we use \cite[Theorem~4.12 and Remark~4.13(b)]{am17}: if the bunching condition \cite[(4.2)]{am17},
\[
  \|D\psi^t|\Es_x\|\cdot\|D\psi^{-t}|\Ecu_{\psi^tx}\|\cdot\|D\psi^t|\Ecu_x\|^q<1\quad\text{for all }x\in e(\att),
\]
holds for some $t>0$, then the strong stable foliation is $C^q$ on a neighbourhood of $e(\att)$, with $C^q$ foliation
charts. For $\flow$ and $q=1.278$, the proof of \cite[Theorem~5.2]{am17}, with the estimates of \cite[Remark~5.3 and
Corollary~5.4]{am17} for the classical Lorenz field, gives $C,\beta>0$ with $\exp\eta_t(x)\le Ce^{-\beta t}$ for all $t>0$
and $x\in\att$, where $\eta_t(x)$ is the logarithm of the product in \cite[(4.2)]{am17} for $\flow$ with the Euclidean
metric. That proof uses only that $\att$ is compact and invariant, the singular hyperbolic splitting (contraction,
domination and area expansion), the uniform bound for subadditive cocycles all of whose ergodic rates are negative
\cite{schreiber,sturmanstark}, and the derivative of the field on $\att$; every quantity in its hypothesis and its proof is computed on $\att$. Let $K\ge1$ bound $\|De\|$ and $\|De^{-1}\|$
on $\att$. For $x\in\att$, $D\psi^t(ex)=De\,D\flow^t(x)\,De^{-1}$, and $De$ carries $\Es$ and $\Ecu$ of $\flow$ to those of $\psi$,
the unique dominated splitting; each of the three norms changes by a factor at most $K^2$, so the product for $\psi$ at
$ex$ is at most $K^{2(2+q)}Ce^{-\beta t}<1$ for $t$ large.
\end{proof}

We fix a compactification as in Lemma~\ref{app:compact} with $K=U$. The neighbourhood of \cite[Section~3.1]{am17}, the
extension of $\Es$ of \cite[Proposition~3.2]{am17} and the foliation of \cite[Theorem~4.2]{am17} for $\psi$ live on forward
invariant neighbourhoods of $e(\att)$; we intersect them with $e(\interior U)$, which keeps them forward invariant, and pull them
back by $e$. By Lemma~\ref{app:ident}(i),(iii) the pull-backs have, for $\flow$, the properties stated in
Theorem~\ref{imp:I1}(iii) and Theorem~\ref{imp:AMW}. On the neighbourhood $U_0'$ where the foliation is $C^{1+\varepsilon}$
the line field $\Es$ is $C^1$, and the leaves are its integral curves.

\begin{lemma}[The physical measure]\label{app:phys}
Let $\mu_\psi$ be the physical measure of $\psi$ on $e(\att)$ given by \cite[Theorem~B]{appv}. Then
$\mu:=(e^{-1})_*\mu_\psi$ is a $\flow$-invariant ergodic probability on $\att$, it does not depend on the compactification,
and Lebesgue-a.e.\ point of $B_U$ lies in its basin. It is the unique physical measure of $\flow$ supported on $\att$.
\end{lemma}

\begin{proof}
By \cite[Theorem~B]{appv}, $\mu_\psi$ is ergodic and its basin contains Lebesgue-a.e.\ point of the topological basin of
$e(\att)$, hence (Lemma~\ref{app:ident}(v)) of $e(\interior U)$. $\mu$ is $\flow$-invariant and ergodic by
Lemma~\ref{app:ident}(ii). For $x\in U$, the time averages $m_T(x):=\frac1T\int_0^T\delta_{\flow^tx}\,\dd t$ are supported in
$U$, and $e_*m_T(x)$ are the time averages of $ex$ for $\psi$ (Lemma~\ref{app:ident}(i)). Since $e\colon U\to e(U)$ is a
homeomorphism, measures on $U$ converge weak-$*$ if and only if their images do (continuous functions extend from the
compact sets $U$ and $e(U)$ by the theorem of Tietze). So $x\in\interior U$ lies in the basin of $\mu$ if and only if $ex$ lies
in that of $\mu_\psi$, and $e$ preserves Lebesgue-null sets; so Lebesgue-a.e.\ $x\in\interior U$ lies in the basin of $\mu$.
If two compactifications give $\mu_1$ and $\mu_2$, a point of $\interior U$ in both basins has time averages converging to
both, so $\mu_1=\mu_2$. Let $E$ be the null set of points of $\interior U$ outside the basin of $\mu$. The basin is invariant
under time shifts, since $m_T(\flow^nx)-m_T(x)$ has total variation at most $2n/T$; so $B_U$ minus the basin lies in
$\bigcup_n\flow^{-n}(E)$, and each $\flow^{-n}(E)$ is null, $\flow^n$ being a diffeomorphism from its open domain onto an
open set. Finally let $\nu$ be a physical measure of $\flow$ supported on $\att$. If $m_T(x)\to\nu$, then
$\liminf_Tm_T(x)(\interior U)\ge\nu(\interior U)=1$, so the orbit of $x$ enters $\interior U$ and $x\in B_U$. So the basin of
$\nu$ is a subset of $B_U$ of positive measure; it meets the basin of $\mu$, and $\nu=\mu$.
\end{proof}

\begin{lemma}[SRB for every time]\label{app:srb}
$\mu$ satisfies the entropy formula $h_\mu(\flow^1)=\int\sum\chi_i^+(\flow^1)\,\dd\mu$, has a positive Lyapunov exponent at
a.e.\ point, and for every $\tau>0$ is an SRB measure of $\flow^\tau$ in the sense of \cite[Definition~1.1]{ly}.
\end{lemma}

\begin{proof}
(a) \emph{Entropy formula for $\flow^1$.} \cite[Corollary~2]{appv} gives
$h_{\mu_\psi}(\psi^1)=\int\log\|D\psi^1|F_z\|\,\dd\mu_\psi(z)$, where $F$ is the central unstable direction along which the
exponent is positive; the right side is the integral of the sum of the positive exponents of $\psi^1$. By
Lemma~\ref{app:ident}(ii), $(\att,\flow^1,\mu)$ and $(e(\att),\psi^1,\mu_\psi)$ are isomorphic, so the entropies agree, and by
Lemma~\ref{app:ident}(iii) and the equivalence of norms on $e(U)$ the exponents agree pointwise.

(b) \emph{Positive exponent.} $\mu\ne\delta_0$: $\delta_0$ has entropy $0$ and the positive exponent $\lambda_u$, against (a).
$\mu$ is ergodic and $0$ is the only equilibrium in $\att$, so $\mu(\{0\})=0$. For $\mu$-a.e.\ $x$, $f(x)\ne0$,
$|D\flow^nf(x)|=|f(\flow^nx)|\le\max_\att|f|$, and by Poincar\'e recurrence $|f(\flow^{n_k}x)|\ge|f(x)|/2$ along some
$n_k\to\infty$; so the exponent of $f(x)$ is $0$. The splitting $\Es\oplus\Ecu$ is invariant and continuous; the exponent on $\Es$
is at most $\log\tilde\lambda<0$, and the two exponents in $\Ecu$ add up to $\lim\frac1n\log|\det D\flow^n|_{\Ecu}|$, which
is positive by the uniform area expansion. Writing $f(x)=v_s+v_{cu}$, the exponent $0$ of $f(x)$ is the larger of those of
$v_s$ and $v_{cu}$, so $v_{cu}\ne0$ has exponent $0$, which is one of the exponents in $\Ecu$; the other is positive.

(c) \emph{Every $\tau$.} By Abramov's theorem \cite{abramov}, $h_\mu(\flow^\tau)=\tau h_\mu(\flow^1)$. Since $\|D\flow^s\|$ and
$\|(D\flow^s)^{-1}\|$ are bounded on $\att$ for $|s|\le1$, at an Oseledets regular point the limit of
$\frac1t\log|D\flow^tv|$ along real $t$ exists when the one along integers does, so the exponents of $\flow^\tau$ are $\tau$ times
those of $\flow^1$. Both sides of the entropy formula scale by $\tau$, and the positive exponent stays positive. By
Lemma~\ref{app:ident}(ii),(iii), $(\att,\flow^\tau,\mu)$ and $(e(\att),\psi^\tau,\mu_\psi)$ are isomorphic with the same
entropy and exponents, so $\mu_\psi$ satisfies the entropy formula for the $C^\infty$ diffeomorphism $\psi^\tau$ of the
compact manifold $M$, and by the theorem of Ledrappier and Young \cite{ledyoung}, quoted in \cite{ly} after
Definition~1.1, it is an SRB measure of $\psi^\tau$. By Lemma~\ref{app:tools}(b), with $T=\tau$, the unstable manifolds of
$\psi^\tau$ through $e(\att)$, and measurable partitions subordinate to them, correspond under $e$ to those of $\flow^\tau$,
with arc length changed by a continuous positive density; so $\mu$ is an SRB measure of $\flow^\tau$.
\end{proof}

\begin{lemma}[The ergodic-theoretic tools]\label{app:tools}
Let $T>0$ and let $\nu$ be a $\flow^T$-invariant probability on $\att$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The theorems of Oseledets \cite{oseledets}, Abramov \cite{abramov} and Abramov--Rokhlin \cite{abramovrokhlin}, and
  Ruelle's inequality \cite{ruelle}, hold for $(\att,\flow^T,\nu)$ with the cocycle $D\flow^T$.
\item For $x\in\att$, the Pesin unstable manifold of $\flow^T$ at $x$ lies in $\att$, and $e$ maps it onto the unstable
  manifold of $\psi^T$ at $ex$; so Pesin's unstable manifold theorem \cite{fhy,pesin77} holds for $\flow^T$ and $\nu$ as for
  $\psi^T$ and $e_*\nu$.
\item If $\nu$ is $\flow^T$-ergodic and an SRB measure of $\flow^T$, and $\xi$ is a measurable partition subordinate to the
  unstable manifolds of $\flow^T$ in the sense of \cite{ledyoung}, then for $\nu$-a.e.\ $x$ the conditional measure of $\nu$
  on $\xi(x)$ is equivalent to Lebesgue measure on $\xi(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Oseledets, Abramov and Abramov--Rokhlin need only a measure-preserving system and, for Oseledets, a measurable cocycle
with log-integrable norm; the continuous invertible cocycle $D\flow^T$ over the compact $\att$ qualifies. For Ruelle's
inequality, $(\att,\flow^T,\nu)$ is isomorphic to $(e(\att),\psi^T,e_*\nu)$ with equal exponents
(Lemma~\ref{app:ident}(ii),(iii)), and the inequality holds for the $C^1$ diffeomorphism $\psi^T$ of $M$.

(b) Let $y$ be such that $\flow^{-nT}y$ is defined for all $n$ and $\limsup\frac1n\log\dist(\flow^{-nT}y,\flow^{-nT}x)<0$.
Then $\flow^{-nT}y\in\interior U$ for $n\ge n_0$, so $y\in\flow^{nT}(U)$ for all large $n$, and $y\in\att$ by
\eqref{app:eq:U}. On $\att$, $e$ conjugates $\flow^T$ and $\psi^T$ for all times. Conversely a point of the unstable
manifold of $\psi^T$ at $ex$ has its backward orbit in $e(\interior U)$ from some time on, hence lies in
$\bigcap_n\psi^{nT}(e(U))=e(\att)$. So the unstable manifolds correspond under $e$, with their $C^1$ structure, $e$ being a
diffeomorphism on $O_e$.

(c) Apply \cite[Lemma~3.1]{ly} to the $C^\infty$ field $Tg$ on $M$, whose time-one map is $\psi^T$ and for which $e(\att)$
is singular hyperbolic (Lemma~\ref{app:hyp}, with the rates raised to the power $T$). $e_*\nu$ is $\psi^T$-ergodic and SRB
for $\psi^T$ (isomorphism and equal exponents, and (b) for the conditional measures). By (b) the unstable manifolds of
$\flow^T$ and $\psi^T$ correspond under $e$, so $e(\xi)$ is a measurable partition subordinate to the unstable manifolds of
$\psi^T$, and the conditional measures of $e_*\nu$ on it are equivalent to Lebesgue measure on its elements. Since $e$
changes arc length by a continuous positive density, the conclusion holds for $\nu$ and $\xi$.
\end{proof}

\begin{proposition}\label{app:transplantthm}
Theorem~\ref{imp:I1}(ii) and~(iii), the real eigenvalues used for Theorem~\ref{imp:I1}(iv), Theorem~\ref{imp:AMW},
Theorem~\ref{imp:I2} and Theorem~\ref{imp:I3} hold for the Lorenz flow as stated, with $U_0$ and $U_0'$ the pull-backs described after Lemma~\ref{app:hyp}. The measure $\mu$ of
Theorem~\ref{imp:I2} is that of Lemma~\ref{app:phys}, and it is an SRB measure of $\flow^\tau$ for every $\tau>0$.
\end{proposition}

\begin{proof}
Theorem~\ref{imp:I1}(ii) and the real eigenvalues: Lemma~\ref{app:mpp}. Theorem~\ref{imp:I1}(iii) and
Theorem~\ref{imp:AMW}: the paragraph after Lemma~\ref{app:hyp}, with Lemma~\ref{app:hyp}
for the smoothness. Theorem~\ref{imp:I2}: uniqueness, ergodicity and the basin are Lemma~\ref{app:phys}; the positive
exponent and the entropy formula are Lemma~\ref{app:srb}; the absolute continuity of the conditional measures on strong
unstable manifolds is \cite[Corollaries~2 and~4]{appv} for $\psi$, transferred by Lemma~\ref{app:tools}(b).
Theorem~\ref{imp:I3}(i): \cite[Theorem~1]{ly} applied to $\psi$ gives a unique SRB measure on $e(\att)$, ergodic and physical,
hence $\mu_\psi$ by \cite[Theorem~B]{appv}; a flow-invariant probability on $\att$ as in (i) is carried by $e$ to one for
$\psi$ with the same entropy and exponents, by Lemma~\ref{app:ident}(ii),(iii). Theorem~\ref{imp:I3}(ii) is
Lemma~\ref{app:tools}(c) with $T=\tau$ and $\nu=\mu$, which is SRB for every $\flow^\tau$ by Lemma~\ref{app:srb}.
\end{proof}

\subsection{Readings of the sources}

Page numbers for \cite{appv}, \cite{am17} and \cite{ly} are those of the arXiv versions arXiv:math/0511352v3,
arXiv:1604.06924v2 and arXiv:1505.01478v3; for \cite{tucker} they are journal pages.

\begin{remark}[The SRB property]\label{app:rem:srb}
\cite[Corollary~2, p.~7]{appv} states: if $\Lam$ is a singular-hyperbolic attractor for a $C^2$ three-dimensional flow $X_t$,
then the physical measure supported in $\Lam$ satisfies the entropy formula $h_\mu(X_1)=\int\log\|DX_1|F_z\|\,\dd\mu(z)$. The
paragraph that follows (p.~7) states that $\mu$ has absolutely continuous disintegration along the strong unstable
direction, along which the exponent is positive, so that $\mu$ is a $u$-Gibbs state. \cite[Corollary~4, p.~7]{appv}
states the same for the Lorenz equations. \cite[Theorem~B, p.~4]{appv} gives the physical measure, unique, ergodic and
hyperbolic, where hyperbolic (p.~5) includes a positive exponent along the central unstable direction.
\cite[Definition~1.1, p.~3]{ly} defines an SRB measure by a positive exponent a.e.\ and absolutely continuous conditional
measures on unstable manifolds; the entropy-formula characterisation is the theorem of \cite{ledyoung}, quoted there. So
$\mu$ is an SRB measure of $\flow^1$. For $\flow^\tau$, step (c) of the proof of Lemma~\ref{app:srb} uses Abramov's formula,
and so does not apply \cite[Corollary~4]{appv}, which is stated for the Lorenz equations, to the field $\tau f$.
\end{remark}

\begin{remark}[Leplaideur and Yang]\label{app:rem:ly}
\cite[Theorem~1, p.~3]{ly} is stated for a $C^2$ vector field on a manifold and gives a unique SRB measure supported on the
attractor, which is moreover ergodic and physical; with the uniqueness in \cite[Theorem~B]{appv} it is $\mu$.
\cite[Lemma~3.1, p.~8]{ly} states that for an ergodic SRB measure of the time-one map, almost every conditional measure
on unstable manifolds is equivalent to Lebesgue measure on them. It is stated for the time-one map; Theorem~\ref{imp:I3}(ii)
applies it to the field $\tau f$, whose time-one map is $\flow^\tau$, and has ergodicity of $\mu$ for $\flow^\tau$ as a
hypothesis; it holds for all $\tau$ outside a countable set.
\end{remark}

\begin{remark}[Ara\'ujo and Melbourne]\label{app:rem:am}
The neighbourhood $U_0$ is that of \cite[Section~3.1, p.~4]{am17}, a forward invariant neighbourhood with
$\bigcap_{t\ge0}\flow^t(U_0)=\att$, and the extension of $\Es$ over $U_0$, invariant and uniformly contracted, is \cite[Proposition~3.2, p.~6]{am17}. The topological foliation is
\cite[Theorem~4.2, p.~8]{am17}. \cite[Theorem~4.12, p.~15]{am17} gives $\Es$ of class $C^q$ over a smaller neighbourhood (our
$U_0'$) under the condition \cite[(4.2), p.~14]{am17}, which is imposed at the points of the attractor only, and \cite[Remark~4.13(b),
p.~16]{am17} gives $C^q$ foliation charts and holonomies. \cite[Theorem~5.2, p.~16]{am17} derives (4.2) from $q$-strong
dissipativity, a condition on the equilibria in the attractor and on the supremum over the attractor of a function of the
derivative of the vector field; its proof prints the bound $\exp\eta_t(x)\le Ce^{-\beta t}$ for $t>0$ and $x$ in
the attractor. \cite[Remark~5.3 and Corollary~5.4, p.~17]{am17} state that the
stable foliation of the classical Lorenz attractor is at least $C^{1.278}$.
\end{remark}

\begin{remark}[Tucker]\label{app:rem:tucker}
\cite[p.~104]{tucker} defines $\Sec=\{x_3=27\}$. \cite[p.~59]{tucker} prints $R(N\setminus\Gamma)\subset N$, that this gives
the flow an attracting set $\att$ with a large basin of attraction, $\att\cap\Sec=\bigcap_{n\ge0}R^n(N)=\Lam$, the expansion
$|DR^n(x)v|\ge C\lambda^n|v|$, and that $R$ is topologically transitive on $\Lam$; \cite[p.~106]{tucker} prints the cone
inclusion $DR(N_i)C_i\subset C_k$ when $R(N_i)\cap N_k\ne\emptyset$. \cite[p.~54]{tucker} says only that a forward invariant
open set containing the origin \emph{appears to exist}; that $N$ lies in a trapping region is not printed, and
Proposition~\ref{app:basin} replaces it. The equality $\att\cap\Sec=\Lam$ cannot hold with $\Sec$ the whole plane, since
$\att$ crosses $\{z=27\}$ upwards where $xy>72$. Section~\ref{II:sec:return} uses it as $\att\cap N=\Lam$, and
Lemma~\ref{II:Vbdd} in the form $\att\cap\Sec_T=\Lam$ for a neighbourhood $\Sec_T$ of $N$ in $\Sec$, Tucker's return section.
\end{remark}

\end{document}